\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Linear Commuting Pointwise Ergodic Problem Reduces to One Simplex Parity Test on Zero-Entropy Binary Fields},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\op}{\mathrm{op}}

\title[Simplex Parity Test for Commuting Ergodic Averages]{The Linear Commuting Pointwise Ergodic Problem Reduces to One Simplex Parity Test on Zero-Entropy Binary Fields}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25773613}{December 30, 2026, 01:38 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/VJLXH.DQPHP}{mathpreprints.org/VJLXH.DQPHP}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Fix $k\ge2$. We prove that almost sure convergence of the linear multiple ergodic averages for $k$ commuting probability-preserving automorphisms and bounded measurable observations at a common starting point is equivalent to a single test on stationary binary fields on $\mathbb Z^k$: averaging the parity signs $(-1)^{L_n(w)}$ of all bits inside successive growing nonnegative lattice simplices. It suffices to test fields supported on a free strictly ergodic binary subshift of zero topological entropy that simultaneously have zero entropy per sampled site on a rich family of sparse digit-sum sets. Moreover, for any prescribed integer $R\ge1$, one may require the same witness law to carry independent fair bits on every union of $R$ arbitrary graphs over coordinate hyperplanes (allowing mixed coordinate directions), and in particular---taking $R$ sufficiently large depending on the number of simplices---on the complete boundaries of any fixed number of lattice simplices. Extending this framework, we establish exact endpoint-degree equivalences for polynomially weighted simplex averages on circle fields, prove pointwise convergence simultaneously against all nilsequences when all coordinate shifts agree after a common positive power on intersections of separating directional pasts, remove character-support hypotheses via partial grid interpolation, and develop the accompanying uniform theory of sparse prediction, uniform maximal tails over arbitrary stationary couplings, conditional entropy budgets, and sharp polynomial-weight cancellation thresholds. The unrestricted pointwise convergence problem for $k\ge3$ commuting maps remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/VJLXH.DQPHP}{mathpreprints.org/VJLXH.DQPHP} and \href{https://github.com/david44hello/paper_binary_simplex_criterion_multiple_ergodic_averages/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 01:38 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25773613}{doi:10.5281/zenodo.25773613} (latest \href{https://doi.org/10.5281/zenodo.25773612}{25773612}) \textperiodcentered{} \href{https://github.com/david44hello/paper_binary_simplex_criterion_multiple_ergodic_averages/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_binary_simplex_criterion_multiple_ergodic_averages/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Let $(X,\mathcal B,\mu)$ be a probability space equipped with $k$ commuting invertible measure-preserving transformations $S_1,\ldots,S_k$ with measurable inverses. For bounded measurable observations $f_1,\ldots,f_k$, the linear commuting pointwise ergodic problem asks whether the Ces\`aro averages
\[
  \frac{1}{N}\sum_{n=1}^{N}\prod_{j=1}^{k} f_j(S_j^{n}x)
\]
converge for $\mu$-almost every starting point $x\in X$. Denote this universal assertion at fixed arity $k$ by $P_k$. Norm convergence in $L^2(\mu)$ was proved by Tao~\cite{Tao} (with seminorm bounds by Host~\cite{Host}), and pointwise convergence for $k=2$ commuting transformations was recently established by van Doorn, Durcik, Roos, Slav\'ikov\'a and Thiele~\cite{Pair} and independently by Guo, Xiao and Zhang~\cite{GXZ}. In an earlier paper~\cite{Spatial}, we proved pointwise convergence at arbitrary arity $k$ after averaging the starting point along $k-2$ commuting spatial directions. By contrast, here all $k$ orbits start at the same single point $x$ with no spatial averaging; for $k\ge3$, the unrestricted assertion $P_k$ remains open.

This paper establishes a sharp reduction of the full pointwise problem $P_k$ to a single explicit observable on stationary binary fields on $\mathbb Z^k$, together with a systematic theory of polynomially weighted simplex averages, directional-past criteria, partial grid interpolation, sparse prediction, and uniform maximal cancellation.

\subsection*{Main results}

\begin{itemize}
\item \textbf{A single binary simplex criterion (Sections~\ref{sim:sec:simplex}--\ref{sim:sec:strictsimplex}).}
For $w\in\mathbb F_2^{\mathbb Z^k}$ let $L_n(w)=\sum_{i\in\mathbb Z_{\ge0}^k,\,i_1+\cdots+i_k\le n-k} w(i)\pmod 2$ be the parity of the bits in the nonnegative lattice simplex of radius $n-k$. Theorem~\ref{sim:thm:simplex} proves that for every $k\ge1$, $P_k$ is equivalent to almost sure convergence of $\frac1N\sum_{n=1}^N (-1)^{L_n(w)}$ under every (equivalently, every ergodic) stationary law on $\mathbb F_2^{\mathbb Z^k}$. Theorems~\ref{sim:thm:simplexentropy} and~\ref{sim:thm:simplexdigits} show that it suffices to test fields of zero lattice entropy that simultaneously satisfy $H(w|_{F_p})=o(|F_p|)$ along every admissible sequence of sparse digit-sum sets $F_p=D_1+\cdots+D_p$, and Theorem~\ref{sim:thm:simplexrank} characterizes what survives projection to lower-dimensional subactions and towers of relatively compact kernel extensions. For $k\ge2$, Theorem~\ref{sim:thm:strictsimplex} upgrades the test class to free strictly ergodic binary subshifts of zero topological entropy. Finally, for every prescribed integer $R\ge1$, Theorem~\ref{sim:thm:simplexslabs} shows that the same strictly ergodic zero-entropy witness law may additionally carry independent fair bits on every union of $R$ arbitrary graphs over coordinate hyperplanes---and in particular, choosing $R$ sufficiently large depending on the number of simplices, on the complete boundaries of any fixed number of lattice simplices of arbitrary sizes and locations. (An alternative restriction places all ones on a single random translate of $m\mathbb Z^k$ for any prescribed $m\ge1$.)

\item \textbf{Polynomially weighted simplices, directional pasts, and partial grids (Appendices~\ref{app:weighted}--\ref{app:grids}).}
For $k\ge2$, replacing the constant simplex weight $1$ by a nonzero integer-valued polynomial $C(i_1,\ldots,i_k)$ on stationary circle fields $\mathbb T^{\mathbb Z^k}$, Appendix~\ref{app:weighted} proves that almost sure convergence of the weighted simplex averages is equivalent to pointwise convergence for $k$ commuting maps with moving polynomial phases whose degrees are bounded by the exact separate degrees of $C$, and establishes exterior-determination and smooth-marginal criteria. Appendix~\ref{app:past} proves simultaneous convergence against all nilsequences whenever all coordinate shifts agree after a common positive power on the intersection of the remote pasts in directions separating the simplex vertices, together with a fiber-counting converse for merged classes. Appendix~\ref{app:class} computes the exact symbolic endpoint degrees when coordinate shifts agree after powers within arbitrary partitions of classes, and gives a projected-value test retaining the maximum degree. Appendix~\ref{app:grids} proves that universal ordinary convergence for any list of moving polynomial degrees implies simultaneous convergence against all nilsequences (Theorem~\ref{pg:thm:allupgrade}), constructs an exact countable representation on partial product-orbit grids via mixed interpolation, and eliminates the character-support hypotheses of Appendix~\ref{app:class} at the summed multiplicities.

\item \textbf{Sparse prediction, uniform maximal tails, conditional entropy, and polynomial weights (Appendices~\ref{app:sparse}--\ref{app:onepoly}).}
Appendix~\ref{app:sparse} establishes uniform vanishing of integrated maximal tails for a martingale difference sequence at one position against arbitrary commuting lifts at all other positions, derives sparse noisy prediction in remote orthants, proves a compact-group character criterion with a common deterministic weight, and proves a singular-projection theorem for the past of the exterior product. Appendix~\ref{app:uniform} characterizes when the expected maximal tail of bilinear ergodic averages vanishes uniformly over all varying stationary couplings of a word to $T^n x$---both unweighted and simultaneously over nilsequence classes---precisely by vanishing of the Host--Kra--Ziegler box seminorm, computes the exact extremum with an additional zero-relative-entropy observation via the relative Pinsker factor, and extends the vanishing upper bound to additional box and compact or distal factors. Appendix~\ref{app:entropy} extends this to positive conditional entropy budgets, determining the exact supremal maximal tail via projection onto factors and exposing the limits of pair laws under rare edits. Appendix~\ref{app:polyweights} determines the exact polynomial degree threshold forcing uniform maximal cancellation for $d=1$ or $2$ commuting maps (the highest degree with irrational coefficient must strictly exceed $d+l$ when a degree-$l$ phase may vary with the starting point and length) and exhibits sharp spectral concentration on Gaussian systems. Appendix~\ref{app:onepoly} supplies the self-contained quantitative jump bound and almost sure convergence proof for moving polynomial phases along a single transformation, which combines with Theorem~\ref{pg:thm:allupgrade} to provide the single-position moving polynomial phase ingredient used in Appendices~\ref{app:weighted}--\ref{app:class}.
\end{itemize}

\subsection*{Relation to prior work}

This paper builds on a substantial body of prior work in ergodic theory and harmonic analysis. Tao~\cite{Tao} proved norm convergence for commuting multiple ergodic averages, and Host~\cite{Host} introduced the directional box seminorms governing them; see also Host and Kra~\cite{HK1,HK}, Chu, Frantzikinakis and Host~\cite{CFH}, Eisner and Zorin-Kranich~\cite{EZK}, Jamneshan and Machado~\cite{JM}, and Ziegler~\cite{Z} for uniformity seminorms, nilsequences, and box-factor structure theorems. For two commuting transformations, pointwise convergence was established by van Doorn, Durcik, Roos, Slav\'ikov\'a and Thiele~\cite{Pair} and Guo, Xiao and Zhang~\cite{GXZ}; our uniform bilinear estimates in Appendix~\ref{app:uniform} build on the matrix method of~\cite{GXZ}. Our martingale conditioning, Pinsker reduction, directional box, and simultaneous nilsequence arguments build on Paik and Shmalo~\cite{PS} (notably~\S\S9--10, Theorem~21, and Theorems~27--30). For the strictly ergodic zero-dimensional model in Section~\ref{sim:sec:strictsimplex} we apply the singleton-face observation of Weiss~\cite[Corollary~1]{W} together with the model theorem of Frej and Huczek~\cite[Theorem~1.2]{FH}. In Appendices~\ref{app:class}--\ref{app:grids} we use the multidimensional recurrence theorem of Furstenberg and Katznelson~\cite[Theorem~A]{FKcorners}. In Appendix~\ref{app:entropy}, our conditional entropy analysis builds on classical source coding of Gray, Neuhoff, Omura and Ornstein~\cite{GNO,GNOr}, the strong functional representation lemma of Li and El Gamal~\cite{LEG}, generic-point lifting of Downarowicz and Weiss~\cite{DWlift}, and recent work of Pouly~\cite{PoulyBohr,PoulyJoin,PoulyNormal} on Bohr chaos, strict sign bounds, and normality. In Appendix~\ref{app:polyweights}, our polynomial degree thresholds compare with the norm-cancellation and interval-mean constructions of Frantzikinakis, Lesigne and Wierdl~\cite{FLW}. All of these works are cited explicitly where used.

\section{Idea of the proof}\label{sec:sketch}

The core mechanism of the binary simplex reduction in Sections~\ref{sim:sec:simplex}--\ref{sim:sec:strictsimplex} combines five ingredients.

First, write $A_j f=f\circ S_j$ ($1\le j\le k$) and $A_0=1$. The simplex sum $H_{n-k}(A)=\sum_{i_1+\cdots+i_k\le n-k}A_1^{i_1}\cdots A_k^{i_k}$ satisfies the exact integer Vandermonde identity
\[
  D\,H_{n-k}(A)=\sum_{j=0}^{k}(-1)^j A_j^n D_j,\qquad D=\prod_{0\le r<s\le k}(A_r-A_s),
\]
where $D_j$ omits every factor involving $A_j$. Solving $Du=c$ measurably on a commuting Haar-measure extension turns any stationary binary or circle simplex phase $(-1)^{L_n(w)}$ into a product of an initial factor and $k$ ordinary endpoint observations, so $P_k$ implies simplex convergence. Conversely, given any $k$ binary sign functions $f_j$, adjoining independent modulo-$(k+1)$ residue counters with carry rules encodes $F_n=\sum_{j=1}^k A_j^n f_j$ into the residue-$k$ simplex parities $L_{(k+1)n+k}(w)=F_n$ while forcing $L_\ell(w)=0$ at all other radii. Thus a single stationary binary simplex average captures all of $P_k$ (Theorem~\ref{sim:thm:simplex}).

Second, if $P_k$ fails, measurable witness lengths and signs define uniformly $L^2$-bounded linear functionals at each coordinate whose weak limits $h\neq0$ must be orthogonal to every bounded martingale difference ordered by an irrational linear height $\ell(g)=\sum_i\alpha_i g_i$ (because Cauchy--Schwarz over horizontal shifts converts a single height-adapted difference into orthogonal products with $O_k(N^{-1/2^k})$ decay). Testing $h$ against conditionally independent noisy signs $Y_g$ of mean $c\tanh(h\circ S^g)$ forces $h$ to be measurable over the strict noisy past $\mathcal P$ for arbitrarily weak noise $c\downarrow0$. Replacing each observation by $\operatorname{sign}(h)$ preserves failure while driving the lattice entropy per site to zero (Theorem~\ref{sim:thm:simplexentropy}). Carrying out the same shifted-past cancellation along random translated digit words $\omega_j\in D_j$ yields simultaneous zero entropy per site $H(w|_{F_p})=o(|F_p|)$ on every admissible sparse digit-sum sequence (Theorem~\ref{sim:thm:simplexdigits}), and projects cleanly onto separating lower-dimensional subactions (Theorem~\ref{sim:thm:simplexrank}).

Third, to achieve a free strictly ergodic binary subshift of zero topological entropy for $k\ge2$ (Theorem~\ref{sim:thm:strictsimplex}), we multiply the pre-encoded joint sign system by $k$ dyadic odometers to make the ambient Cantor action free, pass to a uniquely ergodic model via Frej and Huczek's theorem~\cite{FH} on a singleton face~\cite{W}, approximate the endpoint signs by clopen signs \emph{before} taking growing simplex parities (so $L^1$ approximation controls the limiting tail diameter by Birkhoff's theorem), and adjoin a rationally independent circle rotation read on two canceling unused residues so that the binary image remains free.

Fourth, to force independent fair bits on every union of $R$ arbitrary coordinate-hyperplane graphs without destroying failure or zero entropy (Theorem~\ref{sim:thm:simplexslabs}), we add modulo two an independent binary mask $v=Du$ built from sparse active local parity constraints on $u$. Because $D H_{n-k}$ splits into separated vertex neighborhoods at large $n$, the mask has a strictly positive constant mean simplex sign, so adding it cannot cancel an existing failure of convergence. Conversely, inverting $D$ in formal power series shows that any nonempty finite parity test on $v$ supported inside a union of $R$ graphs cannot equal a union of active sets without containing a full lattice cube $(M+1)^k$ violating the thin-projection bound. Implementing the mask supplies from strictly ergodic axis-wise polynomial skew products over $\mathbb T$ keeps both strict ergodicity and sparse zero entropy intact.

Fifth, the appendices expand this architecture in two directions. Appendices~\ref{app:weighted}--\ref{app:grids} replace the unweighted operator $H_{n-k}$ by polynomially weighted simplex sums via pole-multiplicity partial fractions, directional-past projections, Furstenberg--Katznelson recurrence on subgrids, and partial-grid interpolation; Appendices~\ref{app:sparse}--\ref{app:onepoly} develop the accompanying quantitative theory of uniform maximal tails over arbitrary lifts and varying stationary couplings via Host--Kra--Ziegler box seminorms, matrix-concatenation bounds, conditional entropy coding, Weyl/polynomial cancellation thresholds, and a self-contained single-transformation moving polynomial phase bound.

\section{A single binary field on growing simplices}\label{sim:sec:simplex}

Fix $k\ge1$. Write $P_k$ for almost sure convergence of
\[
       \frac1N\sum_{n=1}^N\prod_{j=1}^k f_j(S_j^n x)
\]
for every choice of commuting probability automorphisms
$S_1,\ldots,S_k$ and bounded measurable observations, at the
same initial point. For a binary array
$w\in\mathbb F_2^{\mathbb Z^k}$ put
\[
       L_n(w)=\sum_{\substack{i\in\mathbb Z_{\ge0}^k\\
                             i_1+\cdots+i_k\le n-k}} w(i)
                         \quad\text{in }\mathbb F_2 .
\]
Take an empty sum to be zero. A stationary law means a Borel
probability invariant under all lattice translations.

\begin{theorem}\label{sim:thm:simplex}
The assertion $P_k$ is equivalent to almost sure convergence of
\[
                 \frac1N\sum_{n=1}^N (-1)^{L_n(w)}
\]
under every stationary law on this binary array space.
It suffices to test ergodic stationary laws. The shape, the
observable and the full sequence of lengths are fixed.
\end{theorem}

\begin{proof}
For commuting transformations on any system write
$A_j f=f\circ S_j$ on additive functions and $A_0=1$.
In the integer polynomial ring put
\[
   H_s(A)=\sum_{i_1+\cdots+i_k\le s,\ i_j\ge0}
                 A_1^{i_1}\cdots A_k^{i_k},\qquad
   \sum_{s\ge0} H_s(A) z^s=\prod_{j=0}^k(1-zA_j)^{-1},
\]
where $H_s=0$ for $s<0$. In particular the simplex reading
of the orbit array of $c$ is $H_{n-k}(A)c$.

\paragraph{The forward implication.}
Let $D=\prod_{0\le i<j\le k}(A_i-A_j)$ and let $D_j$ be the
same product with all factors involving $A_j$ omitted. Then
\begin{equation}\label{sim:eq:vandsimplex}
           D H_{n-k}(A)=\sum_{j=0}^k(-1)^j A_j^n D_j
                  \qquad(n\ge0).
\end{equation}
Indeed sum the right hand side against $z^n$, clear the
denominators $\prod_j(1-zA_j)$ and compare with $D z^k$.
The two polynomials of degree at most $k$ agree at all
$z=1/A_i$ in the rational function field, by the product
formulas. This proves the integer identity, so one can
evaluate it on circle or binary functions without division.

On a commuting extension we can solve $D u=c$ for any
measurable $c$ valued in $\mathbb F_2$ or $\mathbb T$.
Here is the construction with either alphabet $G$.
Put $U_0=1$ and let $U_j$ act on $G^{\mathbb Z^k}$ by adding
the $j$th coordinate vector to the argument. Given $x$ use
Haar probability on the solution coset
\[
         D(U)W=\big(c(S_1^{i_1}\cdots S_k^{i_k}x)\big)_{i\in\mathbb Z^k}.
\]
Every difference $U_r-U_s$ is onto, since after an invertible
shift one solves a first difference along a nonzero lattice
vector. Set one entry per orbit equal to zero at a fixed
representative and solve recursively in both directions.
This gives measurable right inverses, also for the product
by composition. The kernel is a fixed compact subgroup, so
the translated Haar measures are measurable. Lift $S_j$
by $U_j$ on the array. This preserves the joint probability
since the shifts commute and transport the conditional laws.
Take $u(x,W)=W(0)$. This construction also works if some
original maps agree. The lifted maps need only commute.

By \eqref{sim:eq:vandsimplex} the simplex phase is therefore an
initial factor and $k$ ordinary endpoint factors. For binary
functions use $v\mapsto(-1)^v$. Applying $P_k$ on the extension
and taking sections gives the asserted almost sure convergence
on the original system. In particular one can use the lattice
shifts under a stationary law with $c(w)=w(0)$.

\paragraph{Encoding arbitrary signs in one field.}
Conversely assume the assertion on stationary binary fields.
It holds in particular for the orbit array of any single
binary observation on any commuting probability system,
by pushing the probability to array space. It suffices
to prove $P_k$ for sign observations $(-1)^{f_j}$, with
$f_j$ now binary. Indeed indicators are linear combinations
of signs and constants, and simple functions approximate
bounded functions uniformly. In the binary function space
put $F_n=\sum_{j=1}^k A_j^n f_j$ and $m=k+1$. Define the
binary functions $c_s$ by
\[
       \sum_{s=0}^{k^2} z^s c_s
         =(1-z)\sum_{j=1}^k
               \left(\prod_{1\le i\le k,\ i\ne j}
                                      (1-z^m A_i)\right) f_j .
\]
The right side has degree at most $1+m(k-1)=k^2$.

Adjoin independent uniform residues
$r_j\in\{0,\ldots,m-1\}$ for $1\le j\le k$. Use the
commuting maps $B_j$ advancing counter $j$
by one modulo $m$ and applying $S_j$ to the point exactly on
wraparound. These are invertible and probability preserving.
Starting at all counters zero, the point at site
$i=m a+r$ is $(\prod_j S_j^{a_j}x,r)$.
Choose one residue vector $r(s)$ for each $s=0,\ldots,k^2$
whose coordinate sum is $s$. This is possible since the
sums cover all integers from zero through $k(m-1)=k^2$.
Use the observation $c_s(x)$ on the residue $r(s)$ and
zero elsewhere. Write $w$ for its orbit array.

At zero initial counters, a site $m a+r(s)$ with all $a_j\ge0$
first contributes to $L_l$ at $l=k+s+m\sum_j a_j$ and
contributes at every subsequent length. Thus
\[
 \begin{aligned}
   \sum_{l\ge0} z^l L_l(w)
    &=\frac{z^k}{1-z}\left(\prod_{i=1}^k(1-z^m A_i)^{-1}\right)
                      \sum_{s=0}^{k^2}z^s c_s\\
    &= z^k\sum_{j=1}^k(1-z^m A_j)^{-1}f_j
     = z^k\sum_{n\ge0} z^{mn}F_n ,
 \end{aligned}
\]
evaluating the function coefficients at $x$.
These are formal power series in characteristic two.
Consequently $L_{mn+k}(w)=F_n(x)$, and at all other indices
the parity is zero. The simplex signs there are identically
one. By hypothesis the unweighted simplex averages converge
almost surely, hence also for almost every original point
with all counters zero, an event of positive probability.
Taking the prefix through $mN+k$, subtracting the deterministic
ones and the single $n=0$ term and dividing the remaining sum
by $N$ gives the original sign average through $N$.
Since $(mN+k)/N\to m$, this proves $P_k$.

Finally, the convergence event is Borel. If it has full
measure on every ergodic stationary law, integrating the
ergodic decomposition gives full measure under every stationary
law. This proves the final assertion.
\end{proof}

In particular $P_k$ is also equivalent to the identical
simplex test on circle-valued stationary fields, using the
phase $e(t)=\exp(2\pi\mathrm i t)$, since the forward argument
works there and the circle contains the order-two subgroup.
The identity also allows arbitrary additional observations at
the same $k$ endpoints, by multiplying them into the lifted
observations. At $k=2$, applying the known commuting pair pointwise theorem of van Doorn, Durcik, Roos, Slav\'ikov\'a and Thiele~\cite{Pair} and Guo, Xiao and Zhang~\cite[Theorem~1.1]{GXZ} (both credited in Paik and Shmalo~\cite[\S1.2]{PS}) to the induced stationary binary and circle fields yields almost sure convergence of the planar triangular simplex averages.
For $k\ge3$ the equivalence leaves the convergence question open.

\subsection{Zero entropy is sufficient}\label{sim:sec:zeroentropy}

For a binary stationary field $w$ write $Q_L=[0,L)^k\cap\mathbb Z^k$.
Call the field zero entropy if
\[
                   L^{-k}H(w|_{Q_L})\longrightarrow0,
\]
where $H$ is Shannon entropy with natural logarithms.
This uses the full lattice. Individual directional entropies
may be positive.

\begin{theorem}\label{sim:thm:simplexentropy}
In the simplex criterion of Theorem~\ref{sim:thm:simplex} it suffices
to test ergodic stationary binary fields of zero entropy.
\end{theorem}

We include the argument using ordered pasts and prediction
from noisy signs so the reduction applies at a fixed arity
without an induction hypothesis. Write $S^g=\prod_i S_i^{g_i}$
for the given $\mathbb Z^k$ action. Choose positive real
numbers $\alpha_i$ linearly independent over $\mathbb Q$
and define the height $\ell(g)=\sum_i\alpha_i g_i$.

\paragraph{One difference.}
Suppose $Z_g=Z_0\circ S^g$ is a bounded real stationary process,
adapted to a filtration in height. Precisely, $Z_g$ is measurable
with respect to the information through height $\ell(g)$ and
has conditional mean zero given all information at strictly
smaller heights. Then for any distinguished $i$ and any fixed
bounded observations $f_j$ on the system,
\[
          \frac1N\sum_{n=1}^N Z_{n e_i}(x)
                       \prod_{j\ne i} f_j(S_j^n x)\longrightarrow0
                       \quad\text{almost surely}.
\]
Here $e_i$ is the $i$th basis vector. Normalize to real unit
bounds by scaling and expansion.

For completeness shift the start by $\prod_{j\ne i} S_j^{h_j}$
with $1\le h_j\le N$ and set $v=n+\sum_{j\ne i} h_j$.
Integrate the absolute value and average the shifts.
In the translated product the factor for $j\ne i$ no longer
uses $h_j$. The distinguished entry is
\[
 B(h,v)=\mathbf1_{\{1\le v-\sum h_j\le N\}}\,
               Z_{v e_i+\sum_{j\ne i}h_j(e_j-e_i)}(x),
                   \qquad 1\le v\le kN.
\]
At fixed $x$ align the row averages by signs depending on $h$.
Apply Cauchy--Schwarz in each $h_j$ in turn, squaring in the
remaining variables to drop the factor missing $h_j$ and
duplicating $h_j$ in the expansion. This bounds the $2^{k-1}$-st
power of the mean absolute row average with denominator $kN$
by
\[
     \mathbb E_{h^0,h^1}
       \left|\mathbb E_v\prod_{\omega\in\{0,1\}^{k-1}}
                               B(h^\omega,v)\right|,
\]
where $h^\omega$ selects one of two independent draws at
each index. The aligning signs have disappeared after taking
absolute values in the $v$ average. This formula also covers
$k=1$ with no duplications.

Coincident draws on any axis cost at most $(k-1)/N$.
Otherwise the product has a unique largest height
$\alpha_i v+\max_\omega\sum_{j\ne i}(\alpha_j-\alpha_i)h_j^{\omega_j}$,
by coordinatewise maximization. As $v$ increases this height
strictly increases. Each product has conditional mean zero
given the past of its largest height, so the products at
different $v$ are orthogonal in $L^2$. The expected inner
absolute mean is at most $(kN)^{-1/2}$. By Jensen and
invariance the $L^1$ norm of the original mean is therefore
$O_k(N^{-1/2^k})$. Sum this estimate at $N=l^{2^{k+1}}$ and
use the unit bounds between consecutive such lengths. This
proves the claim.

\paragraph{Successive sign choices.}
Suppose $P_k$ fails, using real bounded observations by
expansion. Choose measurable integer lengths $a_l,b_l\ge l$
and signs $\sigma_l(x)$ for which the integrals of the signed
differences of the averages at $b_l,a_l$ have a fixed positive
lower bound. Indeed on a set of positive measure the tail
diameters exceed a fixed threshold at every $l$. Use first
witnesses from an enumeration there and equal lengths elsewhere.

Keep these lengths and signs. Consider one position $i$
with all other observations fixed. Each signed integral
is a bounded real linear functional of the input at $i$,
with norm on $L^2$ bounded uniformly in $l$, by the ordinary
one-map maximal inequality. Take a subsequence on which
the representing vectors converge weakly to $h\in L^2$.
The positive bound ensures $h\ne0$.

Adjoin independent uniform random variables at all lattice
sites with the coordinate shifts, independently of the given
point. The lifted representing vectors for the same lengths
and signs and the lifted remaining observations are the
pullbacks of the original ones. Indeed at each fixed original
point and time, integrating a new input at its endpoint
over the entire independent field replaces it by its field
mean at the same endpoint. Hence their weak limit is the
pullback of $h$. By the preceding paragraph this limit is
orthogonal to each bounded difference at position $i$ on
this extension. The convergence there gives vanishing at
both chosen lengths, and bounded convergence gives vanishing
of the signed integral.

Fix $0<c<1$ and use the independent variables to draw signs
$Y_g$ of conditional means $c\tanh(h(S^g x))$, independently
given $x$. Take the filtration of these signs by height,
and write $\mathcal P=\sigma(Y_g:\ell(g)<0)$.
The translates of $Y_0-\mathbb E[Y_0\mid\mathcal P]$
are differences of exactly the required kind. Put
$P=\mathbb E[h\mid\mathcal P]$. Orthogonality gives
\[
  0=\mathbb E[(h-P)Y_0]
    =c\,\mathbb E[(h-P)(\tanh h-\tanh P)] .
\]
The last equality uses independence of the noise at the
origin from the other noise given $x$. Strict monotonicity
gives $h=P$ almost surely.

Take $a(x)$ equal to the sign of $h(x)$, choosing one at
zero. It has entropy zero on the lattice. Indeed for each
$\epsilon>0$ a finite subset of the strict past suffices
to make its conditional entropy below $\epsilon$, by
martingale convergence. Except for $o(L^k)$ sites in $Q_L$
the corresponding translated predictors only use $Y|_{Q_L}$.
Writing $a_L=(a(S^g x))_{g\in Q_L}$, conditional subadditivity
gives
\[
 H(a_L\mid Y|_{Q_L})\le\epsilon L^k+o(L^k).
\]
The mutual information of $a_L$ with these signs is at most
that of $x$ with them, at most
$L^k(\log2-H_2((1+c)/2))$ by conditional independence,
where $H_2$ denotes binary entropy. Let $\epsilon$ and then
$c$ decrease to zero. The sign $a$ is independent of the
choice of noise strength. Replacing the input by $a$ gives
signed integrals tending to $\int |h|>0$ along the chosen
subsequence.

Repeat at the other positions, taking further subsequences.
The resulting tuple of signs still witnesses failure, since
almost sure convergence would force the signed integrals to
vanish. Their joint lattice process has zero entropy by
subadditivity.

\paragraph{Passing to one binary process.}
In the counter construction of Theorem~\ref{sim:thm:simplex},
the functions $c_s$ use only finitely many fixed translates
of the sign bits. The output field in $Q_L$ is determined by
the initial counter values and the joint input bits in
$Q_{\lceil L/m\rceil+C_k}$ for a fixed $C_k$, including
for nonzero initial counters. Thus its block entropy is
$o(L^k)$ and its simplex averages fail on a set of positive
measure. Finally the entropy per site for any stationary law
exists by tiling large cubes by cubes of a fixed side and
using subadditivity. On ergodic decomposition the mean of
the component block entropies is at most the original block
entropy by concavity. Fatou therefore gives zero entropy on
almost every component, and at least one such component has
positive probability of failure. This proves
Theorem~\ref{sim:thm:simplexentropy}.

\subsection{Arbitrarily separated ones}\label{sim:sec:simplexpacking}

For any prescribed integer $m\ge1$, the criterion of
Theorem~\ref{sim:thm:simplexentropy} may be restricted further to
fields whose ones all lie on a single random translate of
$m\mathbb Z^k$. In particular, if $P_k$ fails, then ergodic
zero entropy witnesses can have arbitrarily small marginal
probability of one with exactly the same distribution of the
limsup and liminf of the averages.

Indeed let $w$ be such an ergodic zero entropy field before
the restriction. Choose independently a uniform
$r\in\{0,\ldots,m-1\}^k$. Set $w'(ma+r)=w(a)$ for every
$a\in\mathbb Z^k$ and put zeros at all other sites.
This law is stationary. A lattice shift changes the residue
and translates $w$ by the corresponding quotient shift.
Invariance under the sublattice $m\mathbb Z^k$ makes every
fully invariant event have probability zero or one conditional
on each $r$, by ergodicity of $w$. Transitivity on residues
makes these conditional probabilities equal. Entropy zero
persists since $w'|_{Q_L}$ is determined by the residue and
$w|_{Q_{\lceil L/m\rceil}}$. The marginal density is divided
by $m^k$.

For $n\ge k+\sum_i r_i$ one has
\[
       L_n(w')=L_{k+\lfloor(n-k-\sum_i r_i)/m\rfloor}(w).
\]
Indeed all coordinates of $ma+r$ are nonnegative precisely when
all coordinates of $a$ are. Thus after a bounded initial segment
each original sign is repeated $m$ times. The upper and lower
limits of the Ces\`aro averages are unchanged.

\section{Entropy on sparse sums in the original coordinates}
\label{sim:sec:simplexdigits}

Write $e_0=0$ and use the standard basis $e_1,\ldots,e_k$. (Throughout this section and the next, $D_j\subset\mathbb Z^k$ denotes a finite digit set, distinct from the omitted-factor difference operators $D_j$ of Section~\ref{sim:sec:simplex}.)
Take finite sets $D_j\subset\mathbb Z^k$, $j\ge1$, of uniformly
bounded size. Assume that for every $0\le r<s\le k$ the
difference set $D_j-D_j$ contains a nonzero multiple of
$e_s-e_r$, and that all sums in
\[
       F_p=D_1+\cdots+D_p
\]
have unique representations. Put
$L_p=2+\sum_{j\le p}\max_{u\in D_j}\|u\|_\infty$.
Assume $\log\log L_p=o(p)$.

\begin{theorem}\label{sim:thm:simplexdigits}
In Theorem~\ref{sim:thm:simplexentropy} we may require in addition
that the same field satisfy, for every such sequence,
\[
                 H(w|_{F_p})=o(|F_p|).
\]
The restriction to a single translate of any prescribed scalar
sublattice in Section~\ref{sim:sec:simplexpacking} remains available.
\end{theorem}

For example one can take $D_j=a_j\{0,e_1,\ldots,e_k\}$ for
positive integers $a_{j+1}>2\sum_{h\le j}a_h$ satisfying the
growth bound. This tests just $(k+1)^p$ sites, allowing even
$a_j=\lceil\exp(\exp(\sqrt j))\rceil$ for all sufficiently
large $j$. The choice $D_j=2^{j-1}\{0,1\}^k$ includes ordinary
dyadic boxes.

\begin{proof}
Suppose $P_k$ fails. By the sign reduction and coding all lattice
translates of the signs, we can start on a stationary finite
alphabet shift. Take an ergodic component with positive
probability of failure before making the successive substitutions
in Section~\ref{sim:sec:zeroentropy}. Keep those substitutions and
the corresponding weak limits $h$ fixed. They use no digits.
Fix a slot $i$ and its $h$, and retain the conditionally independent signs
$Y_g$ of conditional means $c\tanh(h\circ S^g)$ from that proof.
Write the extended action also as $S$. We give the sparse
prediction argument since the digit sets need not be products.

\paragraph{Translated pasts.}
Fix any integer $q\ge1$. Draw $\omega_j$ independently and
uniformly in $D_j$. For sequences $\omega'$ differing at only
finitely many indices set
\[
 t(\omega,\omega')=q^{-1}\sum_j(\omega'_j-\omega_j).
\]
Let $G(\omega)$ be the set of these vectors that belong to
$\mathbb Z^k$. With the height $\ell$ of
Section~\ref{sim:sec:zeroentropy} put
\[
 \mathcal P_\omega=\sigma(Y_g:g\in G(\omega),\ \ell(g)<0),
 \quad Z_\omega=Y_0-\mathbb E[Y_0\mid\mathcal P_\omega],
 \qquad Z=\mathbb E_\omega Z_\omega .
\]
Conditional expectations here are in the sign experiment
including the original point, with the digits fixed.
Use finite changes among the first $p$ positions, then
martingale convergence, for joint measurability.
If $t=t(\omega,\omega')$ is integral then
$G(\omega')=G(\omega)-t$. In particular for any fixed
$g_*$ the variables $Z_{\omega'}\circ S^{g_*+t}$, as $t$
ranges over a finite list of distinct such offsets, are
differences in the increasing order of $\ell(t)$. Indeed
each uses only signs at $g_*+G(\omega)$ through its own
height and is centered over the strict past there.

\paragraph{Producing independent choices of shifts.}
For large $N$ take $p$ maximal with $L_p\le N$. Partition
the first $p$ positions into consecutive blocks of $q$ digits,
ignoring an incomplete block. Assign the blocks cyclically
to the $k$ directions
\[
              e_i,\qquad e_j-e_i\quad (1\le j\le k,\ j\ne i).
\]
For a block assigned to $v$ choose two letters in each digit
differing by a positive integer multiple of $v$. Among those
$q$ integers some nonempty consecutive sum is divisible by
$q$, by comparing the $q+1$ partial sums including zero.
Consequently two block words differ in sum by $qb v$ with
$b$ a positive integer, by switching the corresponding letters
and keeping the other letters fixed.

Reveal whether each block word lies in its chosen pair.
Reveal every unpaired word, the ignored digits and the
infinite tail. Each paired block leaves an independent fair
bit. Their indicators were independent with probabilities
at least $2/(\sup_j |D_j|)^q$. Except on a set of probability
$O(\exp(-c_1 p))$ every direction has at least $c_1 p$ paired
blocks, by the elementary exponential bound for independent
indicators, for some $c_1>0$. On a good outcome write
$\omega^*$ for the choices with all remaining bits zero,
orienting the switches positively. The offsets from $\omega^*$
are then
\[
             t=h_0 e_i+\sum_{j\ne i} h_j(e_j-e_i)
\]
with $h_0$ and the $h_j$ independent uniform on sets of at
least $M=2^{c_1p}$ integers each. Indeed each is a sum of the
corresponding positive $b$'s with independent bits and
uniqueness of the digit sums excludes repetitions. Their
absolute values are at most $2N$.

\paragraph{Cancellation of the averaged difference.}
We claim that using $Z$ at position $i$ with the other fixed
real unit observations gives averages tending to zero almost
surely. For a fixed $N$ first condition the digit average
on the revealed information. Bad outcomes cost
$O(\exp(-c_1 p))$ in $L^1$. For a good outcome use the triangle
inequality on the horizontal choices $(h_j)_{j\ne i}$,
leaving the $h_0$ average inside the absolute value.
For each horizontal choice shift the initial point by
$\prod_{j\ne i} S_j^{h_j}$, preserving the integral.
Substitute $u=n+\sum_{j\ne i}h_j-h_0$. This lies in a fixed
interval of length $O_k(N)$, independent of the choices.
At each $u$ the distinguished entry is
\[
 B(h_0,(h_j)_{j\ne i})=
   \mathbf1_{\{1\le u+h_0-\sum_{j\ne i}h_j\le N\}}\,
           Z_\omega\circ S^{u e_i+t}.
\]
The other entry at position $j$ omits $h_j$ since the exponent
of $S_j$ there is $u+h_0-\sum_{l\ne i,j}h_l$, with the sum
over the other horizontal choices.

Take absolute values separately for each $u$.
As in the one-difference argument, align horizontal rows by
signs independent of $h_0$ and duplicate the horizontal
choices in turn by Cauchy--Schwarz. The $2^{k-1}$-st power
of the resulting horizontal mean of absolute inner averages
is at most
\[
   \mathbb E_{h^0,h^1}
      \left|\mathbb E_{h_0}\prod_{\nu\in\{0,1\}^{k-1}}
                                  B(h_0,h^\nu)\right|
\]
at each point. Horizontal coincidences cost $O_k(1/M)$.
Otherwise the product has a unique latest entry in height,
and this latest height increases strictly with $h_0$.
By the translated past identity with $g_*=u e_i$ the products
are orthogonal as $h_0$ varies. Thus the integral of the
last display is $O_k(M^{-1/2})$, using $|Z_\omega|\le2$.
Jensen and summation over $u$ with denominator $N$ give an
$L^1$ bound $O(\exp(-c_2p))$ for some $c_2>0$.

By maximality of $p$ we have $\log\log N=o(p)$.
The bound is therefore summable on $N=\lfloor(1+\epsilon)^l\rfloor$
for every fixed $\epsilon>0$. Boundedness between consecutive
lengths and a countable sequence $\epsilon\downarrow0$ give
the claimed convergence.

\paragraph{Entropy and the counters.}
The lifted weak limit $h$ is therefore orthogonal to $Z$ by
the same signed integral argument as before. Write
$P_\omega=\mathbb E[h\mid\mathcal P_\omega]$.
The calculation with the origin noise gives
\[
  0=c\,\mathbb E_\omega\mathbb E
       [(h-P_\omega)(\tanh h-\tanh P_\omega)] .
\]
Hence $h=P_\omega$ almost surely for almost every $\omega$.
For the sign $a=\operatorname{sign}(h)$ with the same convention
at zero, the conditional entropy given just the signs of the
strict past with changes among the first $p$ digits tends
to zero on average over $\omega$, by martingale convergence.

For any fixed $r\in\mathbb Z^k$ put
$B_p(r)=\{\lfloor(s+r)/q\rfloor:s\in F_p\}$, taking floors
coordinatewise. A root $s=\sum_{j\le p}\omega_j$ is uniform
on $F_p$. Every sign used for prediction at this root translates
to a sign in $Y|_{B_p(r)}$ when the root is moved to
$\lfloor(s+r)/q\rfloor$, because each allowed change in $s$
is a multiple of $q$ coordinatewise. By stationarity and
conditional subadditivity,
\[
 H\left((a\circ S^g)_{g\in B_p(r)}\ \middle|\ Y|_{B_p(r)}\right)
       =o(|F_p|).
\]
One can sum over $s$ even if some floors coincide. As in
Section~\ref{sim:sec:zeroentropy}, the mutual information is
bounded by $|F_p|(\log2-H_2((1+c)/2))$. Sending $c$ to zero
gives entropy $o(|F_p|)$ for these sign readings and also for
each fixed translate. This holds at every slot.

In the counter encoding take $q=k+1$. Given the initial
counters $r$, the field on $F_p$ uses only finitely many
fixed translates of those sign readings on $B_p(r)$, with
the list independent of $p$. The counters add only bounded
entropy. The counter system is ergodic since the sublattice
$q\mathbb Z^k$ acts ergodically on each residue and the whole
action permutes the residues transitively. Its field factor
is thus ergodic. For separation by a further integer $m$,
the sparse encoding uses the same argument with $q=m(k+1)$.
Indeed for residue $d$ of the sparse sublattice, occupied
sites $s$ use original indices
$\lfloor(s-d+mr)/(m(k+1))\rfloor$ up to the same fixed
translations. Section~\ref{sim:sec:simplexpacking} preserves
ergodicity and failure. All constructions of the law preceded
the choice of the digits, proving the simultaneous assertion.
\end{proof}

\subsection{What survives projection to fewer directions}
\label{sim:sec:simplexrank}

Let $S$ be the lattice shift on a field satisfying the entropy
conclusion of Theorem~\ref{sim:thm:simplexdigits}. For every finite
measurable partition $\beta$ and every allowed sequence there,
\begin{equation}\label{sim:eq:sparseall}
       H\left(\bigvee_{s\in F_p} S^s\beta\right)=o(|F_p|),
       \qquad S^s\beta=\beta\circ S^s .
\end{equation}
Indeed this holds for finite blocks by subadditivity and
invariance. Approximating $\beta$ by a finite block with
one-site conditional entropy below $\epsilon$ costs at most
$\epsilon|F_p|$.

For the next implication let $S$ be any probability preserving
$\mathbb Z^k$ action satisfying \eqref{sim:eq:sparseall} for every
finite partition and every digit sequence as above.
Let $T$ be a probability preserving $\mathbb Z^d$ action
on the same space, $d\ge1$, and $\mathcal B$ an algebra
invariant under both actions. For a real $d$ by $k$ matrix $A$
put $m(s)=\lfloor As\rfloor$ coordinatewise. Consider a finite
partition $\alpha$ such that for every $\epsilon>0$ there
is one finite partition $\beta$ satisfying
\begin{equation}\label{sim:eq:rankpredict}
   \sup_{s\in\mathbb Z^k}
   H(T^{m(s)}\alpha\mid S^s\beta\vee\mathcal B)<\epsilon .
\end{equation}
Thus given the base, a fixed observation at the lattice site
can predict the observation at the projected site, allowing
the predictor to depend on the site.

\begin{theorem}\label{sim:thm:simplexrank}
If $0,Ae_1,\ldots,Ae_k$ are pairwise distinct, then
\eqref{sim:eq:sparseall} and \eqref{sim:eq:rankpredict} imply
\[
 \lim_{L\to\infty} L^{-d}
 H\left(\bigvee_{v\in[0,L)^d\cap\mathbb Z^d}T^v\alpha
                                   \ \middle|\ \mathcal B\right)=0 .
\]
For every matrix failing this separation, the implication
from these two conditions alone can fail even with trivial
$\mathcal B$ and commuting actions.
\end{theorem}

\begin{proof}
Let $\delta>0$ and $C$ be the minimum and maximum distances
between distinct projected vertices in the supremum norm.
Choose integers $b>1+2C/\delta$ and $a>2/\delta$.
Take $D_j=ab^{j-1}\{0,e_1,\ldots,e_k\}$.
The sums have unique representations and the projected
integer sites $m(s)$ for $s\in F_p$ are distinct.
Indeed at the last differing digit $j$ the distance before
rounding is at least
\[
       ab^{j-1}\delta-a C\sum_{l=1}^{j-1}b^{l-1}.
\]
This exceeds one by the choices of $a,b$.
By conditional subadditivity,
\[
 H\left(\bigvee_{s\in F_p} T^{m(s)}\alpha
                  \ \middle|\ \mathcal B\right)
       \le o(|F_p|)+\epsilon |F_p|
\]
using \eqref{sim:eq:sparseall} on $\beta$.

For any nonempty finite $E\subset\mathbb Z^d$, the limsup
of the normalized cube entropies in the assertion is at most
$H(\bigvee_{v\in E}T^v\alpha\mid\mathcal B)/|E|$.
Indeed order the cube lexicographically, use the chain rule,
and bound each term off the boundary by its conditional entropy
given only the predecessors among a fixed finite set of
negative offsets and $\mathcal B$. The boundary fraction tends
to zero for each fixed set. Increase to the entire strict
lexicographic past by martingale convergence. Conversely each
term of the chain rule on $E$ is bounded below by that infinite
past entropy, by invariance and monotonicity of conditioning.
Apply this bound with $E=m(F_p)$ and send $p$ to infinity
and then $\epsilon$ to zero.

For sharpness take an iid fair field $x$ on $\mathbb Z^d$
and an independent uniform $u\in[0,1)^d$. With $\sigma$
the lattice shift, use the commuting translations
\[
       R^v(x,u)=(\sigma^{\lfloor u+v\rfloor}x,\{u+v\}),
               \qquad v\in\mathbb R^d ,
\]
using coordinatewise fractional parts. These preserve the law
by independence and invariance. Take $S^s=R^{As}$ and $T^n=R^n$,
and let $\alpha$ read $x(0)$. Its $T$ entropy per site is
$\log2$. The observations in \eqref{sim:eq:rankpredict}, translated
back by $S^s$, are $\alpha\circ R^{-\{As\}}$. These read
one of $2^d$ neighboring bits selected by threshold tests on
$u$. A fixed fine rectangular grid on $u$ together with those
bits predicts them with uniformly small conditional entropy,
since the grid cells crossing a threshold have uniformly small
total measure.

If two vertices project to the same point then each $D_j$
in \eqref{sim:eq:sparseall} has at least one pair with the same
image, by the difference assumption. For $M=\sup_j|D_j|$,
\[
                    |A F_p|\le (1-1/M)^p |F_p|.
\]
There are at most this many different transformations
$S^s$ on the indicated sites. Subadditivity proves
\eqref{sim:eq:sparseall} for every finite partition.
For an integral surjection $A:\mathbb Z^k\to\mathbb Z^d$
one may simply omit $u$ and use the binary field $w(s)=x(As)$,
which determines all of $x$.
\end{proof}

\paragraph{Subactions and relatively compact extensions.}
For an integral surjection $A$ take a homomorphic section $J$
and $T^v=S^{Jv}$. In this case \eqref{sim:eq:rankpredict} says
that all the $\ker A$ translates of $\alpha$ can be predicted
given $\mathcal B$ and a single finite partition with uniformly
small conditional entropy. Indeed $JAs-s$ runs through $\ker A$.
It holds in particular for every partition on a relatively
compact extension of $\mathcal B$ for the kernel action.

Here are details of the last assertion. In the usual finite
module description, approximate each atom indicator in $L^2$
by a sum of functions in finitely many invariant modules
with finite orthonormal frames over the base. Truncate the
base coefficients in $L^2$ so they are bounded. For variable
ranks restrict first to bounded ranks, losing arbitrarily
little in $L^2$. Under every kernel translate the resulting
approximations are sums in the same frames with the same
coefficient norm bounds, since the frame changes are unitary
over the base. A finite quantization of the frames with small
$L^2$ error therefore gives uniformly accurate approximations
measurable over its join with the base. Selecting the largest
real part gives arbitrarily small classification error by
Chebyshev's inequality. The entropy cost is at most the binary
entropy of the error probability plus that probability times
the logarithm of the alphabet size, by revealing the error
indicator. This proves \eqref{sim:eq:rankpredict}.

Consequently, for separating $A$, the subaction $T$ has zero
entropy relative to $\mathcal B$ on every tower of such kernel
extensions by lattice-invariant factors. To see transitivity,
if an intermediate factor has zero relative entropy, condition
a fixed finite block in the upper factor on a finite partition
of that intermediate factor and the base, approximating the
conditional entropy given the entire intermediate factor.
Tile a large cube by these blocks and first reveal all translates
of that finite partition on the cube, at cost $o(L^d)$ given
the base. Sum the conditional block costs and charge the
boundary at the full one-site cost. Increasing the block size
gives zero relative entropy. At increasing joins approximate
finite partitions in conditional entropy from a previous stage.
This proves the tower assertion.

\section{A free strictly ergodic binary subshift}
\label{sim:sec:strictsimplex}

\begin{theorem}\label{sim:thm:strictsimplex}
For $k\ge2$, in the simplex criterion we can require all
the restrictions of Theorem~\ref{sim:thm:simplexdigits} and
also that the support be a free strictly ergodic binary
subshift of zero topological entropy. Here free means that
no point has a nonzero period vector, and strictly ergodic
means minimal with a unique invariant probability. The
convergence test is almost everywhere for that probability.
\end{theorem}

\begin{proof}
Suppose $P_k$ fails. Use the ergodic joint sign process
\emph{before} encoding by counters in the proof of
Theorem~\ref{sim:thm:simplexdigits}. Its coordinate signs
witness failure. For every digit sequence there, each
$q\ge1$ and $r\in\mathbb Z^k$, observations of the joint
symbol on $B_p(r)$ have entropy $o(|F_p|)$, and likewise on
any fixed finite union of translates. These estimates refer
to the law, so all are retained on the same process.

First multiply the shift space by the product of $k$ copies
of the dyadic odometer with lattice action by coordinatewise
addition. Take an ergodic component of the product measure
projecting to the original sign law. Such components have
full decomposition measure by extremality of that law.
The new compact zero-dimensional space has a free action
even outside the support, since the integers embed in the
dyadic integers. All the preceding entropy bounds persist
for every fixed finite-valued measurable observation on
this extension. Indeed first use a finite block of the
joint sign process and the residues of the odometers at a
fixed finite level. The latter cost bounded entropy over
any set of sites. Then approximate a finite-valued observation
by these functions with one-site conditional entropy below
$\epsilon$. By invariance and conditional subadditivity
the additional cost on $B_p(r)$ is at most $\epsilon|F_p|$.
This uses only the known projection of the component and
does not require intersecting exceptional sets indexed by
digit sequences.

Apply Frej and Huczek \cite[Definition~1.1 and Theorem~1.2]{FH}
to this free Cantor system and the singleton face given by
the ergodic component. Thus there is a uniquely ergodic
zero-dimensional compact model isomorphic in measure to the
extension. Restrict to its support to obtain a strictly
ergodic model $X$ with invariant probability $\mu$. Indeed
any nonempty closed invariant subset carries an invariant
probability by averaging translates over cubes. The bounds
for measurable observations pass through the isomorphism.

On $X$ approximate the $k$ signs by continuous signs so that
failure persists. To see this, the integral of the limiting
tail diameter is strictly positive for the original tuple.
Its change is at most twice the sum of the $L^1$ errors by
telescoping products and applying Birkhoff in each individual
direction to the absolute errors. Clopen sets approximate
measurable sets in measure by regularity and zero-dimensionality.
This is why the approximation is made at the endpoints,
before taking simplex parities.

A binary factor could lose freeness. To prevent this, multiply
$X$ by a circle on which $g\in\mathbb Z^k$ acts by adding
$\alpha\cdot g$. Choose $1,\alpha_1,\ldots,\alpha_k$
rationally independent and such that for each nonzero integer
$h$ the character $g\mapsto e(h\alpha\cdot g)$ is not an
eigenvalue of the action on $L^2(\mu)$, where
$e(t)=\exp(2\pi\mathrm i t)$. This excludes only a null set
of choices by separability. The product has unique invariant
probability $\mu$ times Haar. Indeed every invariant law
projects to $\mu$, and the conditional Fourier coefficients
of its circle coordinate are eigenfunctions for the indicated
characters unless zero. Hence all nonconstant coefficients
vanish. The product law has full support.

Adjoin the same counters of modulus $m=k+1$ with the same
carry rule as in Theorem~\ref{sim:thm:simplex}. The resulting
compact system is strictly ergodic. Every invariant law is
uniform on residues and conditionally invariant under the
$m\mathbb Z^k$ action on each residue, which there acts as
the full product action. Use the binary encoding for the
continuous signs. Among the residues of coordinate sum two
there are at least three choices. In addition to $r(2)$
choose two distinct unused ones, and at both read the same
indicator of the half-circle in the circle coordinate.
At initial counters zero these extra bits enter in pairs
at the very same simplex size for every nonnegative quotient
site. They cancel exactly. Failure therefore persists on a
positive-measure set.

This coding is continuous except on a null set for the unique
law, as are all finite pattern indicators. Every such pattern
has a uniform frequency along translated cubes, since continuous
functions have uniform averages by unique ergodicity and the
pattern indicators admit continuous upper and lower bounds
with arbitrarily small integral gap. These uniform bounds pass
to the support of the binary field by continuity of every
fixed finite pattern average in binary array space. This gives
uniqueness there and hence minimality by full support.
If some point had period $g\ne0$, the closed invariant set of
points with this period would be the entire support. Thus
$mg$ would be a period almost surely, including at initial
counters zero. At one extra residue this would identify the
half-circle indicator almost everywhere with its translate
by $\alpha\cdot g$, which is impossible.

The sparse entropy bounds hold by the same floor calculation
as in Theorem~\ref{sim:thm:simplexdigits}. Conditional on the
initial counters, the extra circle bits over $F_p$ use at
most $|F_p|$ translated half-circles with determined shifts,
giving at most $O(1+|F_p|)$ patterns by subdivision at their
endpoints. This costs only $o(|F_p|)$ in entropy. The final
separation by any prescribed scalar sublattice preserves
these estimates, using the combined modulus as before.
It preserves strict ergodicity as a continuous factor of the
analogous finite counter extension, and also freeness since
any period multiplied by the separation modulus induces the
original period on the occupied residue lattice.

Finally the number $N_L$ of cube patterns of side $L$ in
the support satisfies $\log N_L=o(L^k)$. For completeness
choose a uniform such pattern and let $\lambda_{L,b}$ be
the distribution of its subblock of side $b$ at a uniformly
chosen fitting origin. For each fixed $b$, uniform frequencies
give convergence of $\lambda_{L,b}$ to the invariant block law.
Tile by disjoint $b$-cubes for each offset modulo $b$, using
whole cubes and charging the remainder at most
$O_k(b L^{k-1})$ bits. Average the entropy subadditivity
bounds over these offsets. Concavity of entropy yields
\[
       \log N_L\le
        \frac{(L-b+1)^k}{b^k}H(\lambda_{L,b})
                     + O_k(b L^{k-1}).
\]
Let $L$ tend to infinity after division by $L^k$, then
$b$ tend to infinity using zero entropy per site. This is
the zero topological entropy assertion.
\end{proof}

\subsection{Independent fair bits on unions of graphs}\label{sim:sec:simplexslabs}

Let $\pi_i$ delete coordinate $i$. Given a positive integer
$R$ consider sets $S\subseteq\mathbb Z^k$ satisfying
\begin{equation}\label{sim:eq:thinproj}
       |F|\le R\sum_{i=1}^k |\pi_i F|
                     \qquad\text{for every finite }F\subseteq S .
\end{equation}
This includes any union of $k$ sets $S_i$ where $S_i$ meets
each line parallel to $e_i$ in at most $R$ points. These are
unions of graphs of arbitrary partially defined functions,
using different coordinate directions. The bound counts the
points of $F$ separately on each $S_i$.

\begin{theorem}\label{sim:thm:simplexslabs}
Fix $k\ge2$ and $R\ge1$. In the criterion of
Theorem~\ref{sim:thm:strictsimplex}, omit the restriction of the
ones to a residue lattice. We may require instead that the
bits on every set satisfying \eqref{sim:eq:thinproj} be independent
and fair. The same law satisfies all these conditions, is
supported on a free strictly ergodic subshift of zero
topological entropy, and has the sparse entropy bounds
of Theorem~\ref{sim:thm:simplexdigits}.
\end{theorem}

For example the union of any prescribed number of slabs
$|a\cdot g-b|\le W$, $\|a\|_\infty=1$, with arbitrary different
orientations and fixed width bound, works by choosing $R$
large enough. Indeed use a direction of maximal normal component
for each slab, costing at most $2W+1$ per line in that direction.
This includes the complete boundaries of any fixed number of
lattice simplices of arbitrary sizes and locations, with
independence on their union. The parameter $R$ is fixed before
the law is chosen.

\begin{proof}
Start with a witness of failure given by
Theorem~\ref{sim:thm:strictsimplex}. We add modulo two an independent
binary field with the required independent bits and with
strictly positive constant expected simplex sign for all
large lengths.

\paragraph{A local rule.}
Write $P,P_j$ for the supports of the nonzero polynomials
$D,D_j$ in \eqref{sim:eq:vandsimplex} over $\mathbb F_2$,
with $A_0=1$. They lie in $[0,k]^k$. On each lattice site
supply a candidate flag of probability $1/2$, a uniform type
in $\{0,\ldots,k\}$ and a fair bit, mutually independent.
First consider independent supplies over all sites.
Put
\[
 M=1+kR(2k+1)^{k-1},\quad H=2k+(k^2+k)M,\quad C=H+3k .
\]
Use the sup norm for lattice distances. A candidate $g$ is
active if there is no other candidate within distance $H$.
For every active $g$ of type $j$, impose even parity on
$g+P_j$ by replacing the bit at its lexicographically first
site by the sum of the other bits there. These sets are
disjoint. Call the resulting bit array $u$. Conditional on
all flags and types, the bits on each such set have the
uniform law subject to even parity, independently across
sets and independently of all unused fair bits. Hence for
any finite $E$, the conditional expectation of the sign of
its parity in $u$ is one if $E$ is a union of whole active
sets and zero otherwise. This follows by flipping one used
and one unused bit of a partially tested set, or flipping
one tested bit outside the sets.

Use the added field $v=D u$, with monomials acting by
translation of the argument. Each $v(g)$ uses only the
supplies within distance $C$ of $g$. By
\eqref{sim:eq:vandsimplex} its simplex sign is
\[
        (-1)^{L_n(v)}=
           \prod_{j=0}^k (-1)^{\sum_{h\in P_j}u(ne_j+h)},
                        \qquad e_0=0.
\]
For $n>2C$ the factors use disjoint neighborhoods and have
constant positive expectations. Indeed the candidate at
$ne_j$ can be active and of type $j$ with positive probability,
and the conditional expectations are nonnegative.

\paragraph{Inverting the product of differences.}
For a nonempty finite $F\subseteq S$ as in \eqref{sim:eq:thinproj},
the parity of $v$ there tests $u$ on the support of
$D\sum_{g\in F} A^g$, a nonzero Laurent polynomial.
Suppose this support is a union of whole active sets. Then
\[
                 D\sum_{g\in F} A^g=\sum_{(g,j)} A^g D_j
\]
for a nonempty finite collection of active centers with their
types. Use height $\ell(g)=\sum_{i=1}^k i g_i$.
For each type $j$ define
\[
 b_j=\sum_{l\ne j}e_{\min(j,l)},\qquad
 v_{jl}=e_{\max(j,l)}-e_{\min(j,l)} \quad (l\ne j),
\]
with indices in $\{0,\ldots,k\}$. Dividing by $D$ gives
\begin{equation}\label{sim:eq:activecones}
          \sum_{g\in F}A^g
       =\sum_{(g,j)} A^{g-b_j}
                   \prod_{l\ne j}\sum_{m\ge0} A^{m v_{jl}} .
\end{equation}
Indeed for each omitted factor take out its lower monomial
and invert the remaining binomial by a geometric series in
characteristic two. These products are defined in formal
series having only finitely many terms below any fixed height
since $1\le\ell(v_{jl})\le k$. For each $j$ the $k$ vectors
$v_{jl}$ form a lattice basis. For $j=0$ this is the standard
basis, and otherwise they give $e_j$ and the differences
$e_l-e_j$ up to sign. Thus each individual series has
coefficient one throughout its indicated cone.

Choose a vertex $z=g-b_j$ of least height in
\eqref{sim:eq:activecones}. All the $(M+1)^k$ points
\[
                z+\sum_{l\ne j} m_l v_{jl},
                       \qquad 0\le m_l\le M ,
\]
belong to $F$. Indeed each is within distance $kM$ of $z$
and has height at most $\ell(z)+k^2M$. If it belonged to
a second cone it would be within distance $k^2 M$ of the
second vertex, since height increases by at least one per
step. But different vertices have distance greater than
$H-2k$. This proves the assertion without any cancellation.
Taking these points as the finite subset of $S$ in \eqref{sim:eq:thinproj}
now gives $(M+1)^k\le Rk(2kM+1)^{k-1}$, impossible by
the choice of $M$. Consequently all nonempty finite parity
tests on $S$ have expectation zero. This proves independence
and fairness by the character expansion on each finite cube.

\paragraph{Which supplies must be independent?}
A union of $l$ translates of a set satisfying
\eqref{sim:eq:thinproj} satisfies the same bound with $lR$,
by splitting the tested set among the translates. In
particular it suffices for the supplies to have their
independent law on sets satisfying that bound with
\[
             B=(R+k+1)(2C+1)^k
\]
in place of $R$. This covers the $C$-neighborhood of $S$
and, separately, the neighborhoods of the $k+1$ vertices
tested for a simplex sign. Every nonempty finite subset
of such a set has a nonempty coordinate line with at most
$d=kB$ of its points. Otherwise every projection has size
strictly below the cardinality divided by $kB$.

For each $i$ we construct a source of circle readings on
the lattice. In direction $i$ call a line a column. The
columns will be independent given an auxiliary coordinate,
and on each column any at most $d$ distinct readings will
be independent uniform circles conditional on this coordinate.
Use independent sources for different $i$ and add their
readings modulo one. This sum has independent uniform readings
on every set just required. Indeed test a nonconstant finite
character. On its support choose the short nonempty column
above. The expectation vanishes in that direction's source
by integrating first over this column. The other independent
sources do not affect the vanishing. Divide the resulting
circle into $4(k+1)$ equal half-open intervals to supply
the three marks at each site.

\paragraph{A strictly ergodic source of supplies.}
Let $(X,\mu)$ be the current strictly ergodic compact metric
system with generators $S_j$. For direction $i$ write a site $g$ as $(n,y)$ with $n$ its coordinate in that direction and $y=\pi_i g$. Adjoin a circle with coordinate
$\theta$ translated by $\beta\cdot y$ under $(n,y)$.
Choose $1$ and the coordinates of $\beta$ rationally independent,
avoiding all nonzero multiples of the first coordinate of
$\beta$ modulo one in the eigenfrequencies of the corresponding
transverse generator of $X$. This excludes a null set by
separability. As in the preceding strict model proof, the only
invariant law on this product is the product with Haar.

For each $y$ take an independent Haar vector
$(t_{y,0},\ldots,t_{y,d-1})\in\mathbb T^d$, independent also
of $(x,\theta)$. Use the polynomials modulo one
\[
       p_y(n)= f(\theta+\beta\cdot y)n^d
                   +\sum_{s=0}^{d-1} t_{y,s} n^s,\qquad
       f(t)=\frac1{5-4\cos(2\pi t)} .
\]
The transverse actions shift the column indices and translate
$\theta$. The action in direction $i$ replaces $p_y(n)$ by
$p_y(n+1)$, fixing $\theta$. These continuous commuting
homeomorphisms preserve the product law by the triangular
coefficient change with diagonal one. At any $l\le d$ distinct
integers the $l$ readings of one polynomial are jointly Haar
conditional on $\theta$, by the full row rank of the integer
Vandermonde matrix, hence surjectivity on tori. Use $p_y(n)$ as the reading at $(n,y)$.

To check uniqueness, take any invariant probability and
condition on $\theta$. Almost every conditional law is invariant
in direction $i$ and has marginal $\mu$ on $X$. The degree
$d-1$ coefficients translate by $d f(\theta+\beta\cdot y)$.
Every nontrivial finite integral combination of these translation
amounts is a nonconstant analytic function of $\theta$. Indeed
$f$ has nonzero Fourier coefficients at every positive integer
by the geometric series for $|1-e(t)/2|^{-2}/4$. Vanishing of
the corresponding combination at all positive frequencies
would contradict the Vandermonde determinant for the distinct
$e(\beta\cdot y)$. Thus almost surely all these combinations
avoid the countable eigenfrequencies of $S_i$ modulo one.
Conditional Fourier coefficients over $X$ show that this
coefficient layer has product Haar law independent of $X$.

Descend in degree. If all layers above $s$ already have this
joint law, take a finite character whose lowest nonzero
frequency layer is $s<d-1$, and multiply by a bounded test
of $x$. Its distinct translates by powers of direction $i$
are orthogonal. Indeed in their quotient of characters the
$s$ layer cancels and the frequency difference at $s+1$ is
the original vector at $s$ times $s+1$ times the difference
of the powers. Its integral against the translated base tests
therefore vanishes. Invariance and averaging orthogonal
translates give mean zero. This proves the induction by
Fourier uniqueness. The unique product law has full support.

\paragraph{Entropy and the final sum.}
Iterate this construction over all axes, each time using
the full product already obtained as $X$. The invariant law
on the resulting compact system is unique, and makes all
the sources independent of each other and of the initial field.

For a digit sequence of Theorem~\ref{sim:thm:simplexdigits}
with $|D_j|\le B_0$, the set $F_p$ meets at most
$(1-1/B_0)^p|F_p|$ columns of each direction since each
digit has a colliding pair under each projection. Its
$C$-neighborhood costs a fixed multiple in these counts.
The marks on this neighborhood have entropy $o(|F_p|)$.
Indeed allow all $d+1$ coefficients on each of the columns
of all sources to vary independently in the unit cube,
including the leading coefficients. The dimension $m$ of
the resulting parameter cube is $O_{k,C,d}((1-1/B_0)^p|F_p|)$. At each site
the sum of the real polynomial readings is a linear function
of these variables with magnitude $O_{k,C,d}(L_p^d)$.
Cut at the interval boundaries including all relevant
integer shifts. This gives $O_{k,C,d}(L_p^{d+k})$ affine
hyperplanes since the number of sites is $O_{k,C}(L_p^k)$.
For $h$ hyperplanes in dimension $m$ the number of open
regions is at most $\sum_{j=0}^m\binom hj\le(h+1)^m$
by adding one plane at a time and bounding the cuts on it
in dimension $m-1$. Boundary readings have probability zero.
Thus the entropy costs $O_{k,C,d}(m\log L_p)=o(|F_p|)$ by
$\log L_p=\exp(o(p))$.

Add $v$ to the initial binary field. Pattern indicators of the
sum are continuous off a null set for the unique product law.
As in Theorem~\ref{sim:thm:strictsimplex}, uniform frequencies
give a strictly ergodic support. The sparse bounds persist by
subadditivity, and the dyadic box case gives zero topological
entropy by the same tiling argument. On every set satisfying
\eqref{sim:eq:thinproj}, addition preserves the law of the independent
fair bits of $v$. Any two distinct sites qualify since $k\ge2$.
A period at any point of the minimal support would therefore
give a contradiction to this pair law, since it would be a
period almost surely. Finally if the new simplex averages
converged almost surely, integrating out the independent
added field would give convergence for the original field
by bounded convergence and the constant positive expectation
at large lengths. Thus failure persists.
\end{proof}

\appendix

\section{Polynomial weights on lattice simplices and determination by the exterior}\label{app:weighted}

Throughout this appendix, fix $k\ge2$, write $\mathbb T=\mathbb R/\mathbb Z$ and $e(t)=\exp(2\pi\mathrm i t)$, and call a map $P:\mathbb Z\to\mathbb T$ a \emph{circle polynomial} of degree at most $d$ if it is the reduction modulo one of a real polynomial of degree at most $d$ (equivalently, a polynomial of degree at most $d$ in the integer binomial basis with coefficients in $\mathbb T$).

\subsection{One polynomial weight on a simplex}
\label{wf:sec:simplexweights}

Fix $k\ge2$ and a nonzero integer-valued polynomial $C$
on $\mathbb Z^k$. It has rational coefficients by the
binomial expansion. Write $d_j$ for its degree in variable
$j$ separately, $D=\sum_j d_j$, and $e(t)=\exp(2\pi\mathrm i t)$
on the circle $\mathbb T$. For a circle field $w$ put
\[
 L_n^C(w)=\sum_{\substack{i\in\mathbb Z_{\ge0}^k\\ |i|_1\le n}}
                                     C(i)w(i).
\]
Here $|i|_1$ is the coordinate sum on the nonnegative
orthant. We index simplices by radius, starting at zero.

\begin{theorem}\label{wf:thm:simplexweights}
The following two assertions are equivalent.
\begin{enumerate}
\item For all commuting probability automorphisms $S_j$ and
bounded measurable $f_j$, and all measurable families
$P_{j,x}(t)$ of circle polynomials in the integer $t$ of degree
at most $d_j$, the averages
\[
  \frac1N\sum_{n=0}^{N-1} \prod_{j=1}^k
           f_j(S_j^n x)\, e(P_{j,S_j^n x}(n))
\]
converge almost surely.
\item For every stationary circle field the averages
\[
           \frac1N\sum_{n=0}^{N-1} e(L_n^C(w))
\]
converge almost surely. It suffices to test ergodic laws.
\end{enumerate}
\end{theorem}

Thus the separate degrees alone determine the test, even if
$C$ has no term attaining all these degrees at once. For
example $i+j$ and $ij$ yield equivalent tests in dimension
two. The weight $i+1$ tests the unrestricted moving frequency
at the first endpoint. We do not settle that question here.

\paragraph{Solving a lattice equation.}
Write $A_j f=f\circ S_j$ additively, $A=(A_1,\ldots,A_k)$.
On a commuting probability extension one may solve $B(A)u=c$
for any nonzero integer polynomial $B$ and any measurable
circle function $c$. Indeed on circle arrays use the coordinate
shifts $U_j$ adding $e_j$ to the argument. For the equation
$B(U)W=(c(S^g x))_{g\in\mathbb Z^k}$ choose an integral linear
height taking distinct values on the finite monomial support.
If the extreme heights are $l,h$ with $l<h$, assign zero
on levels $l,\ldots,h-1$. Solve the equations based at level
zero for level $h$, then those based at level one for $h+1$,
and so on. Solve also at levels $-1,-2,\ldots$ in that order
for levels $l-1,l-2,\ldots$. A unique extreme monomial makes
each new site appear once on its level and every nonzero
integer multiplier is onto on the circle with a measurable
choice of root. A single monomial can be handled directly.
Thus a solution can be chosen measurably. Translate Haar
measure of the fixed closed kernel by it and lift the original
actions by the shifts. These preserve the joint law since
they transport the solution cosets bijectively, and one can
use $u(x,W)=W(0)$. This works for finitely many right hand
sides simultaneously by the same construction with vector
values. In particular any square polynomial matrix with
nonzero formal determinant can be solved on an extension,
by first solving for its determinant and then applying its
adjugate. Existing relations among the base maps cause no
problem since the auxiliary shifts use the free lattice.

\paragraph{The rational functions.}
Temporarily take $A_1,\ldots,A_k$ as indeterminates and work
over the field $K=\mathbb Q(A_1,\ldots,A_k)$. For a nonzero
rational polynomial $P$ of separate degrees $h_j\le d_j$ put
\[
 Q(z)=\prod_j(1-zA_j)^{d_j+1},\qquad
 U_P(z)=\sum_{a\in\mathbb Z_{\ge0}^k}P(a)z^{|a|_1}A^a,\qquad
 W_P(z)=U_P(z)\prod_j(1-zA_j).
\]
Then $W_P$ is bounded at infinity and its only possible poles
are at $1/A_j$, with orders exactly $h_j$ (zero means regular).
Indeed for $\binom{a_j}{l}$ use the series
$X^l/(1-X)^{l+1}$ at $X=zA_j$. The top coefficient in the
binomial expansion in $a_j$ is a nonzero polynomial in the
other variables. Its generating function is nonzero since
its values on the nonnegative lattice do not all vanish.
At $z=1/A_j$ the other arguments $A_i/A_j$ are algebraically
independent, so that coefficient cannot cancel. The same
formulas show that $Q U_P$ has degree at most $D$ and belongs
to $\mathbb Z[A_1,\ldots,A_k][z]$ whenever $P$ is integer-valued.

\begin{proof}[Proof of Theorem~\ref{wf:thm:simplexweights}]
On the shift space of a stationary field put $c(w)=w(0)$.
The series of simplex readings is $U_C(z)c/(1-z)$.
By partial fractions in $z$ and clearing denominators in $A$
we have an identity
\[
 \frac{B(A) U_C(z)}{1-z}
   =\frac{B_0(A)}{1-z}
    +\sum_{j=1}^k\sum_{l=1}^{d_j+1}
                         \frac{B_{jl}(A)}{(1-zA_j)^l}
\]
with integer polynomials and $B\ne0$. All coefficient
identities are integral, so they apply to circle functions.
Solve $B(A)u=c$ on an extension as above. Comparison on $u$
gives the simplex reading as a fixed initial term plus the
sum of $\binom{n+l-1}{l-1}(B_{jl}(A)u)(S_j^n x)$ over $j,l$.
Thus the first assertion gives the second by taking sections.
Ergodic decomposition suffices since the convergence event
is Borel.

Conversely absorb unit phases into the constant coefficients
of the endpoint polynomials. It suffices to recover the
exponentials of
\[
                    F_n(x)=\sum_{j=1}^k P_{j,S_j^n x}(n),
\]
since simple functions are linear combinations of signs and
uniform approximation handles bounded observations. By the
one-variable binomial series already used,
\[
                \sum_{n\ge0} z^n F_n=\frac{N(z)}{Q(z)},
                \qquad \deg N\le D+k-1 ,
\]
with circle-valued function coefficients in the numerator.

\paragraph{One progression of radii.}
Take $m$ a sufficiently large even integer depending on $k,D$,
and $b=m/2$. Use independent uniform counters modulo $m$,
the $j$th action advancing counter $j$ and applying $S_j$
on wraparound. Starting at zero counters, the observation
at $ma+r$ is $c_r(S^a x)$ for functions $c_r$ indexed by
$r\in\{0,\ldots,m-1\}^k$. We first prescribe just the readings
at radii $mn+b$. With
\[
        l(r)=\left\lceil (|r|_1-b)/m\right\rceil,\qquad
        C_r(a)=C(ma+r),
\]
the series of these readings in $z^n$ is
\[
              \frac1{1-z}\sum_r z^{l(r)} U_{C_r}(z)c_r .
\]
Indeed $a$ contributes for precisely $n\ge |a|_1+l(r)$.
All $l(r)$ lie between zero and $k$.

We claim the columns $z^{l(r)}Q(z)U_{C_r}(z)$ span
$K[z]_{\le D+k}$. This will allow us to prescribe the numerator
$(1-z)N(z)$ and thereby realize all $F_n$ on this progression.
Importantly, the columns have integer polynomial entries.
Once the claim is proved, choose an invertible square minor
over $K$ and use the lattice equation construction for that
matrix on the desired coefficient functions. Put zero on
the remaining columns. The extension used for this is taken
before the counters, lifting all $S_j$.

\paragraph{Interpolation of pole coefficients.}
For each fixed $l=0,\ldots,k$, the residues with $l(r)=l$
contain a Cartesian block of $D+1$ consecutive choices per
coordinate. Indeed the open unit cube has a nonempty open
intersection with $l-1/2<\sum_j x_j<l+1/2$, and we take
$m$ large. By interpolation in $r$, the rational span of
the corresponding $C_r(a)$ contains every partial derivative
of $C$ evaluated at $ma$, including $C(ma)$ itself. These
are the Taylor coefficients up to nonzero scalar multiples.

Now divide the proposed columns by the common polynomial
$\prod_j(1-zA_j)^{d_j}$. It suffices to span the rational
functions with poles at $1/A_j$ of orders at most $d_j$
and a polynomial part of degree at most $k$, with no other
poles. We have all $z^l W_P(z)$ for $0\le l\le k$ for each
of the nonzero derivatives $P(a)=(\partial^\nu C)(ma)$.
These products belong to the stated space.
Process the derivatives in order of increasing total degree.
A nonzero constant already supplies every polynomial of degree
at most $k$. Keep the largest order seen at each pole.
Each new derivative increases every such order by at most one.
Indeed if $P$ has degree $h_j>0$ in variable $j$, differentiating
it there gives, up to a scalar, an earlier member of degree
$h_j-1$ in that variable.

At the poles whose orders increase, the new highest coefficients
of $W_P$ are nonzero. Multiplying by a polynomial of degree at
most $k-1$ prescribes these coefficients independently by
interpolating its values at the at most $k$ distinct points
$1/A_j$. After matching them, the remaining rational function
has the previous pole bounds and polynomial part of degree
at most $k$. Induction gives the claim since $C(ma)$ attains
all final orders. This argument uses rational scalars only
to establish formal rank.

\paragraph{Removing the other radii.}
For each residue $s\ne b$, $0\le s<m$, we add an independent
auxiliary field so that its reading vanishes at every $mn+b$
and the expectation of its exponential vanishes at $mn+s$
for all sufficiently large $n$. These statements concern
zero initial counters throughout. The extra randomness consists
of one independent iid Haar circle field $Y_a$ on the coarse
lattice for each $s$, with the original maps lifted by the
corresponding coordinate shifts before adjoining the counters.

Fix $s$ and let $h$ be its representative in $(b,b+m)$.
Choose $d_1+2$ consecutive residue vectors
$r(t)=r(0)+t e_1$, $0\le t\le d_1+1$, with sums in
$(b,b+m]$ split into sums $\le h$ and sums $>h$, both
nonempty, at least one side having exactly one sum.
Indeed take either $h,h+1,\ldots,h+d_1+1$ or
$h-d_1,\ldots,h,h+1$, choosing the side with room. These
are realized by splitting the first sum as evenly as possible
between coordinates one and two, using zero elsewhere,
and then increasing coordinate one. Since the sums are between
$m/2$ and $3m/2$, there is room for these bounded increments
when $m$ is large. This is where we use $k\ge2$.

At each of these residues add
$(-1)^t\binom{d_1+1}{t}Y_0$ to $c_{r(t)}$.
For each $a$ the full contribution of the block of residues
is zero by the $(d_1+1)$-st difference of $C(ma+r(t))$.
At radius $mn+b$ every block is either wholly included or
absent. At radius $mn+s$ only one shell
\[
                    |a|_1=n+(s-h)/m
\]
has partially included blocks, cut after the sum $h$.
Each such block contributes $\pm C(ma+r_*)Y_a$, where $r_*$
is the single residue on a singleton side (either side
if $d_1=0$) and the sign is immaterial.
This coefficient is nonzero somewhere on
every sufficiently large shell. Indeed the polynomial
$C(ma+r_*)$ is nonzero, so one can fix nonnegative integer
values of $a_2,\ldots,a_k$ making it a nonzero polynomial
in $a_1$. It then has just finitely many roots. Integration
in the independent Haar variable at a nonzero site proves
the required vanishing.

Use all these additions in the single observation defining
the stationary orbit field. By the second assertion the
averages converge almost surely, hence also on the positive
probability event of zero initial counters. Integrate out
the independent fields by bounded convergence at almost
every remaining point. Through radius $mN-1$ the resulting
average is
\[
                   \frac1{mN}\sum_{n=0}^{N-1} e(F_n)+o(1),
\]
since only finitely many off-progression terms can survive.
This proves the first assertion.
\end{proof}

\paragraph{Weighting the distance to the outer face.}
For $k=2$ and $C=1$, multiplying each site by
$\binom{n-i_1-i_2+r}{r}$ for any fixed $r\ge0$ gives almost
sure convergence, simultaneously against all nilsequences.
Indeed in the forward argument this only replaces $1-z$ by
$(1-z)^{r+1}$. The extra polynomial phase is evaluated at the
starting point, so it is a nilsequence there. Apply
\cite[Theorem~29]{PS} on the extension with the product weight.
Linear combinations of these polynomials with integer
coefficients work as well by using the same extension for
the finitely many decompositions and combining the endpoint
observations.

\subsubsection{Independent circles on sets missing a cube}
\label{wf:sec:weightgraphs}

Retain $C,D,k$ and $L_n^C$ from Theorem~\ref{wf:thm:simplexweights}.
Fix an integer $R\ge2$ and put $E_R=\{0,\ldots,R-1\}^k$.

\begin{theorem}\label{wf:thm:weightgraphs}
In testing almost sure convergence of the averages of
$e(L_n^C(w))$ over all stationary circle fields, one may
restrict to ergodic laws of full support with
independent uniform circles on every set $S\subseteq\mathbb Z^k$
containing no translate of $E_R$. One may further require that the law
on each finite set of sites dominate a positive multiple of
product Haar measure, with the multiple depending on that set.
\end{theorem}

For instance one can delete any single residue vector
modulo $R$ and obtain independent circles on the remaining
set of density $1-R^{-k}$. Every union of fewer than $R$
graphs over coordinate hyperplanes also qualifies, since
each graph meets a translated cube in at most $R^{k-1}$
points. The same law works for all the sets at the given $R$.

We construct one stationary circle field $v$ by a
translation-equivariant local rule on independent identically
distributed marks. Besides the stated independence and domination,
it satisfies
\begin{equation}\label{wf:eq:weightedbias}
     \mathbb E e(L_n^C(v))=c>0
                        \qquad\text{for all sufficiently large }n .
\end{equation}
In fact for every fixed $w$ and almost every draw of $v$,
the averages for $w+v$ equal those for $w$ multiplied by
a fixed nonzero complex number depending on the draw, up to
an error tending to zero.

\begin{proof}
Put $A_0=1$, $e_0=0$, and use indeterminates $A_1,\ldots,A_k$
acting by shifts of the argument. Regard an integer Laurent
polynomial $P=\sum_g P_g A^g$ as a character on circle arrays
by $u\mapsto e(\sum_g P_g u(g))$. The sum $D$ of the separate
degrees bounds the total degree. We use a new denominator
and coefficients below to work in ordinary powers of $n$.

\paragraph{The expansions at a vertex.}
Taking partial fractions in $z$ of
$\prod_{j=0}^k(1-zA_j)^{-1}$ and extracting degree $n$ gives
\[
  \sum_{g\ge0,\ \sum_i g_i\le n} A^g
      =\sum_{j=0}^k A_j^n \prod_{l\ne j}(1-A_l/A_j)^{-1}.
\]
Apply $C$ in the commuting Euler operators
$A_i\partial/\partial A_i$, $1\le i\le k$, to both sides.
This multiplies each monomial on the left by $C(g)$.
On the right the $j$th term becomes $A_j^n Q_j(n,A)$
with $Q_j$ polynomial in $n$ of degree at most $D$ and
rational functions of $A$ as coefficients. Choose a nonzero
common integer polynomial denominator $B(A)$ such that
\[
             B Q_j(n,A)=\sum_{h=0}^D n^h B_{jh}(A)
                            =: C_j(n,A)
\]
with integer Laurent polynomials $B_{jh}$. At $j=0$ only
$h=0$ is needed. For $v=B(A)u$ we have the exact identity
\[
 e(L_n^C(v))=\prod_{j=0}^k e\big((C_j(n,A)u)(n e_j)\big).
\]
Only this cleared integer identity acts on circle entries.

For $l\ne j$ put $v_{jl}=e_{\max(j,l)}-e_{\min(j,l)}$.
For each $j$ these $k$ vectors are a lattice basis since
they give the standard basis when $j=0$, and otherwise
$e_j$ and the differences $e_l-e_j$ up to sign.
Use height $\ell(g)=\sum_{i=1}^k i g_i$, so that
$1\le\ell(v_{jl})\le k$. Set
\[
          b_j=\sum_{l<j}v_{jl},\qquad
          z_j(r)=b_j+\sum_{l\ne j}r_l v_{jl}.
\]
In formal series having only finitely many terms below
any given height, we have
\begin{equation}\label{wf:eq:weightedcone}
       Q_j(n,A)=(-1)^j\sum_{r_l\ge0,\ l\ne j}
                       C(n e_j+z_j(r)) A^{z_j(r)} .
\end{equation}
Indeed before differentiating, expand $(1-A_l/A_j)^{-1}$
directly for $l>j$ and as $-(A_j/A_l)/(1-A_j/A_l)$ for
$l<j$. The series are locally finite in height. Euler
operators act termwise and obey the product rule there,
giving the formula after removing $A_j^n$. The identity
holds coefficientwise as a polynomial in $n$, since it
holds for every $n\ge0$.

Consequently, if $U$ is a nonzero rational linear combination
of the $B_{jh}$ at a fixed $j$, the series for $U/B$ on this
cone has coefficients given by a nonzero polynomial in $r$
of degree at most $D$. Indeed use the same combination of
the coefficients in $n$ in \eqref{wf:eq:weightedcone}. If the
result were zero then multiplication by $B$ would give $U=0$.
Cancellation of $B$ in these series is valid even with
several lowest monomials. The least-height parts of two
nonzero series are finite Laurent polynomials whose product
is nonzero and gives the least-height part of the product.

\paragraph{Local constraints.}
Choose a positive integer
\[
     M>2kR+D R^k .
\]
Take a box $K=[-J,J]^k\cap\mathbb Z^k$ containing all $b_j$
and all supports of $B_{jh}$ and $B$. Put
$H=2J+(k+k^2)M$, using sup norm.
At each site take independent marks consisting of a fair
candidate flag, a uniform type $j\in\{0,\ldots,k\}$, a Haar
circle and an independent collection of further marks, one
for each possible type as specified below. A candidate
is active when no other candidate is within distance $H$.

For each type $j$ let $W_j\subseteq\mathbb Q^K$ be the rational
span of the coefficient vectors of $B_{jh}$, $0\le h\le D$.
For the further mark of type $j$ use Haar measure
on the image in $\mathbb T^K$ of the real space orthogonal
to $W_j$. This image is a compact subtorus, being the image
of a torus under the integer matrix with columns a basis of integral
vectors of the real space obtained by clearing denominators in
a rational basis. A character of $\mathbb T^K$ integrates
to one on the subtorus precisely when its vector belongs to
$W_j$, and to zero otherwise, by orthogonality and rationality.
All draws are independent across sites.

Start with the independent Haar circles as the entries of $u$.
At every active $g$ of type $j$ replace $u$ on $g+K$ by the
further mark of type $j$ there. These boxes are disjoint.
Conditional on the flags
and types a character of $u$ has expectation zero or one,
and the latter occurs exactly when its polynomial is a
finite sum of the form
\[
               \sum_{(g,j)} A^g \sum_{h=0}^D a_{g,h} B_{jh}
\]
with active centers and their types and rational coefficients.
In particular the endpoint at $ne_j$ has conditional
expectation one whenever that site is active of type $j$.

The expectation of each endpoint is eventually constant.
Translate its center to zero. Only finitely many configurations
of flags and types can affect the character on $K$.
For each configuration, conditional expectation one is
membership of $C_j(n,A)$ in a fixed rational subspace of
polynomials. Since the coefficients are polynomials in $n$,
this occurs for either all $n$ or only finitely many.
Thus each expectation stabilizes and is bounded below by
the positive probability of the specified type and activity.
For large $n$ the $k+1$ neighborhoods used in the endpoint
formula are disjoint, proving \eqref{wf:eq:weightedbias}.
Write the product as $Z_0 Z_n'$ with $Z_0$ the fixed
$j=0$ factor. Then $\mathbb E Z_n'=c'>0$ for large $n$,
and $Z_n',Z_{n'}'$ are independent for large $n,n'$ with
$|n-n'|$ sufficiently large. For each fixed $w$, the variance
of the mean of the first $N$ terms
$e(L_n^C(w))(Z_n'-c')$ is $O(1/N)$ and its expectation tends
to zero. Hence this mean tends to zero almost surely along
squares and then all lengths by boundedness. This gives
the claimed multiplier $c' Z_0$.

\paragraph{Independence on sets missing a cube.}
Test $v$ by a nonzero character $P$ supported on a finite
subset of $S$ containing no translate of $E_R$. If it had
nonzero conditional expectation then $BP$ would have the
displayed representation by active centers, with some nonzero
summands because $BP\ne0$. Divide by $B$ and use
\eqref{wf:eq:weightedcone} at every such center. Pick a vertex
$g+b_j$ of least height among these summands. In the range
$0\le r_l\le M$ no other cone contributes to its coefficients.
Indeed each point in this range has distance at most $kM$
from the vertex and height at most $k^2M$ above it. Any
other contributing vertex would therefore be within
$k^2M$ of that point by the positive steps, whereas the
vertices have distances greater than $H-2J$.

Write $V$ for the basis matrix with columns $v_{jl}$,
$l\ne j$, and $p(r)$ for this cone's nonzero coefficient
polynomial, of degree at most $D$. For $h\in E_R$ the
integer vector $V^{-1}h$ has sup norm at most $kR$.
Indeed for $j>0$ the coefficient along $e_j$ is the sum of
the coordinates of $h$, and the others are signed coordinates.
The polynomial
\[
                   \prod_{h\in E_R} p(t+V^{-1}h)
\]
is nonzero of degree at most $DR^k$. By interpolation in
each variable it is nonzero at some integer point $t$ of
$[kR,M-kR]^k$. Thus the support of $P$ contains
$g+b_j+Vt+E_R$, a contradiction. This proves the required
Haar law by Fourier uniqueness.
On any fixed finite set the field $v$ even dominates a
positive multiple of product Haar measure. With positive
probability there are no candidates in the finite neighborhood
used there. Conditional on this event we see $B(A)$ applied
to independent Haar circles, having the product Haar law
since $BP\ne0$ for every nonzero character $P$.

\paragraph{Adding the field.}
If convergence fails, take an ergodic witness $w$ and add $v$ independently.
The new field is ergodic since the independent mark shift
is mixing. For instance on the product of the two systems
the cube averages of tensors with centered cylinder function
in the marks and bounded coefficient in $w$ tend to zero in
mean square by disjointness of distant supports. The remaining
tensors reduce to ergodicity of $w$, and the new field is
a factor. The required Haar laws and finite-set lower bounds
are preserved by independent addition. If convergence held
for $w+v$, conditioning on $w$ and using bounded convergence
and \eqref{wf:eq:weightedbias} would give convergence for $w$.
This proves the assertion.
\end{proof}

\subsection{Exterior tests for the unweighted simplex}
\subsubsection{Determination by the exterior and smooth finite marginals}
\label{wf:sec:simplexrigid}

Here $C=1$. Write $S^g$ for the shift adding $g$ to the
argument and $Q_n=\{a\in\mathbb Z_{\ge0}^k:|a|_1\le n\}$.
For a finite set $F\subset\mathbb Z^k$ put
\[
     Z_F(w)=e\left(\sum_{g\in F}w(g)\right),\qquad
     \mathcal O_F=\sigma(w(g):g\notin F).
\]

\begin{theorem}\label{wf:thm:exteriordetermination}
Let the circle field be stationary and ergodic.
If for some finite $F$ the sum in $\mathbb T$ over $F$
is not determined almost surely by $\mathcal O_F$, then
for any prescribed nonempty finite lists $\mathcal W_N$ of
deterministic disk words of length $N$ with $\log|\mathcal W_N|=o(N)$,
\[
      \max_{a\in\mathcal W_N}\left|
                   \frac1N\sum_{n=0}^{N-1} a_n Z_{Q_n}\right|
                         \longrightarrow0\quad\text{almost surely}.
\]
The exceptional set may depend on the lists.
\end{theorem}

\begin{proof}
Write $\rho=|\mathbb E[Z_F\mid\mathcal O_F]|$ and
$\gamma=\int\rho$. The hypothesis gives $\gamma<1$ by
the equality case for conditional expectation of a unit
variable. Fix an integer $p\ge1$ and $\epsilon>0$.
With $B_L=[-L,L]^k\cap\mathbb Z^k$ take $L$ large enough
that $F\subset B_L$ and
\[
       G=\mathbb E[Z_F\mid \sigma(w(g):g\in B_L\setminus F)]
       \quad\text{satisfies}\quad
       \|G-\mathbb E[Z_F\mid\mathcal O_F]\|_1<\epsilon .
\]
This is possible by martingale convergence.

Choose $p$ shifts $v_j$ such that the $v_j+B_L$ are disjoint,
lie in $\{g:g_1\le0\}$, and $n e_1+v_j+B_L\subset Q_n$
for all sufficiently large $n$. We can also ensure that
\[
                   \int\prod_{j=1}^p \rho\circ S^{v_j}
                         \le\gamma^p+\epsilon .
\]
Indeed choose the shifts one at a time. After previous choices,
average the integral with one more factor over an arbitrarily
large cube of shifts far enough inside the cone
$g_j>0$ for $j\ge2$, $\sum_j g_j<0$, avoiding the previous
boxes with their $L$ margins. These translated cube averages
of $\rho$ converge in $L^2$ to $\gamma$ by ergodicity and
the mean ergodic theorem, uniformly in the translation
by invariance. Choose a shift with integral at most
$\gamma$ times the preceding integral plus $\epsilon/p$.
The geometric conditions follow by taking the margins larger
than $kL$.

In $a_n Z_{Q_n}$ replace successively each block factor
$Z_F\circ S^{n e_1+v_j}$ by $G\circ S^{n e_1+v_j}$,
ignoring the finitely many initial terms. We show that each
replacement changes the averages by a sequence whose limiting
upper modulus has integral at most $\epsilon$.
Write $\mathcal H_n=\sigma(w(g):g_1\le n)$ and
\[
     G_j=\mathbb E[Z_F\mid
            \sigma(w(g):g_1\le -(v_j)_1,\ g\notin F)] .
\]
At the indicated shift this conditions on the half space
through height $n$ with the shifted block deleted.
Every remaining factor at this step is measurable there,
including all earlier replacements by disjointness of the
boxes. Thus replacing the block by the shifted $G_j$ gives
a difference measurable in $\mathcal H_n$ and centered on
$\mathcal H_{n-H}$ for a fixed integer $H>0$ large enough
that the whole block has first coordinate greater than $n-H$.
Along each residue modulo $H$ these differences are bounded
martingale differences. For each word the conditional
exponential moments of both real and imaginary parts are
bounded at parameter $t$ by $\cosh(2t)\le\exp(2t^2)$
by convexity on $[-2,2]$. Iterating over each residue
and using the exponential Markov inequality with both
signs gives a bound $4H\exp(-c_H\delta^2 N)$ on the
probability of a mean of modulus above $\delta$ for $N\ge H$.
This is summable after multiplying by $|\mathcal W_N|$ for
every fixed $\delta>0$, so the maxima vanish almost surely.

The conditioning algebra for $G_j$ contains that for $G$
and lies in $\mathcal O_F$. Hence
$\|G_j-G\|_1<\epsilon$ by contraction. Birkhoff along
$S^{e_1}$ on $|G_j-G|\circ S^{v_j}$ gives the claimed error.
The modulus after all replacements is bounded by
$\prod_j |G|\circ S^{n e_1+v_j}$. Birkhoff once more and
telescoping the difference from the product of the $\rho$
give the bound
\[
 \int\limsup_N\max_{a\in\mathcal W_N}
        \left|\frac1N\sum_{n=0}^{N-1}a_n Z_{Q_n}\right|
                    \le \gamma^p+(2p+1)\epsilon .
\]
Let $\epsilon$ decrease to zero and then $p$ increase to infinity.
\end{proof}

\begin{theorem}\label{wf:thm:smoothsimplex}
For $C=1$, any fixed $R\ge2$ and $0<\eta<1$, the test of
Theorem~\ref{wf:thm:weightgraphs} can additionally require both
of the following properties.
\begin{enumerate}
\item On every finite set $E$ the density relative to product
Haar measure is a trigonometric polynomial bounded pointwise
between $(1-\eta)^{|E|}$ and $(1+\eta)^{|E|}$.
\item For every finite $F$ the circle sum on $F$ is determined
almost surely by the field outside $F$.
\end{enumerate}
There exist laws with all these properties for which the
simplex averages have a nonzero almost sure limit.
\end{theorem}

\begin{proof}
Set $A_0=1$ and let $A_j$ shift the array argument by $e_j$,
$1\le j\le k$. Use
\[
      V=\prod_{0\le i<j\le k}(A_i-A_j),\qquad
      V_j=\prod_{\substack{0\le l<h\le k\\l,h\ne j}}(A_l-A_h).
\]
Take an independent iid circle field $\xi$ of density
$1+\eta\cos(2\pi t)$ per site and put $v=V\xi$.
For any finite $E$ choose the lexicographically greatest
exponent $u$ in $V$ and condition on all $\xi$ outside
$E+u$. The readings $v|_E$ are an affine triangular map
of the remaining $|E|$ circles with diagonal entries $\pm1$.
Indeed the greatest term in row $g$ reads $g+u$ and all
other terms read earlier sites. The coefficient is $\pm1$
by the Vandermonde determinant expansion, whose distinct
permutations still give distinct monomials after $A_0=1$
since the omitted exponent is fixed by the others.
The triangular map is a Haar-preserving torus automorphism
followed by a translation. Its conditional density thus has
the stated bounds and is a trigonometric polynomial with a
fixed finite frequency set independent of the translation.
Averaging and then adding any independent field preserves
both conclusions.

The Vandermonde identity, equivalently partial fractions of
$\prod_{j=0}^k(1-z A_j)^{-1}$ with denominators cleared,
gives
\[
      Z_{Q_n}(v)=
        \prod_{j=0}^k e\big((-1)^j(V_j\xi)((n+k)e_j)\big),
                            \qquad e_0=0 .
\]
Each $V_j$ has $k!$ distinct terms of coefficient $\pm1$
by the same determinant argument. Each factor therefore has
expectation $(\eta/2)^{k!}>0$. For large $n$ the factors
have disjoint supports, giving a fixed positive expectation
for the product.

If convergence fails, start with the ergodic witness of
Theorem~\ref{wf:thm:weightgraphs} and add $v$ independently.
The new law is ergodic by mixing of the auxiliary shift,
has the same independent Haar readings on all sets missing
a translate of the prescribed cube, and has the stated
finite densities. Convergence would descend by integrating
over $\xi$, using the constant positive expectation at all
large radii. Hence this law still witnesses failure, so
Theorem~\ref{wf:thm:exteriordetermination} forces the second
property as well.

Finally, instead of a witness add $v$ to the independent
auxiliary field constructed in Theorem~\ref{wf:thm:weightgraphs}
for $C=1$. In each product formula separate the time-independent
factor at $j=0$. The product of the remaining factors has
eventually constant positive expectation, and its values at
sufficiently large radii separated by a sufficiently large
fixed gap are independent by disjointness of the underlying
mark neighborhoods. The variance bound $O(1/N)$, square
lengths and bounded interpolation give convergence to this
positive expectation almost surely. Restoring the fixed
unit factors gives a nonzero limit. The resulting law is
ergodic and has the asserted independence and densities,
so the preceding cancellation theorem again gives exterior
determination.
\end{proof}

\subsubsection{Determination along the edges}\label{wf:sec:simplexedges}

Keep $C=1$, $Q_n,Z_F,\mathcal O_F$ and the prescribed lists
from Theorem~\ref{wf:thm:exteriordetermination}. We only assume
stationarity here. Set $e_0=0$ and define linear forms
\[
        \lambda_l(g)=g_l\quad(1\le l\le k),\qquad
        \lambda_0(g)=-\sum_{l=1}^k g_l .
\]
For an edge $E=\{i,j\}$ of the simplex, put
\[
  K_E=\{g:\lambda_l(g)\ge0\text{ for }l\notin E\},
  \qquad \mathcal I_E=\mathcal I(S^{e_j-e_i}).
\]
For each finite $F\subset\mathbb Z^k$ define
\[
 \rho_{E,F}=\left|\mathbb E[Z_{F\cap K_E}\mid\mathcal O_F]\right|,
 \quad r_{E,F}=\mathbb E[\rho_{E,F}\mid\mathcal I_E],
 \qquad B_E=\bigcap_F\{r_{E,F}=1\}.
\]
The conditioning deletes all of $F$, including the part
outside $K_E$. Each event $B_E$ is invariant along its edge.
Thus its value at $S^{ne_i}w$ equals its value at $S^{ne_j}w$
almost surely simultaneously for all $n$.

\begin{theorem}\label{wf:thm:simplexedges}
Choose either endpoint $i(E)$ for each edge. Put
$M_n=\prod_E \mathbf1_{B_E}\circ S^{n e_{i(E)}}$.
Then almost surely
\[
 \max_{a\in\mathcal W_N}
   \left|\frac1N\sum_{n=0}^{N-1} a_n(1-M_n)Z_{Q_n}\right|
                                               \longrightarrow0 .
\]
If one edge translation is ergodic, a necessary condition
for failure of cancellation is that for every finite $F$
and every line parallel to this edge the sum of $w$ on
the intersection of $F$ with the line be determined by
$\mathcal O_F$. In particular if all edge translations are
ergodic this applies to every edge direction.
\end{theorem}

\begin{proof}
First take one edge $E=\{i,j\}$ with $i\ne0$ and one block
$F$. Abbreviate $\rho=\rho_{E,F}$, $r=r_{E,F}$ and
$A=\{r<1\}$. We show cancellation with the multiplier
$\mathbf1_A\circ S^{ne_i}$, allowing additionally a product
of fixed disk functions read at the other vertices
$S^{ne_l}w$, $l\ne i$, including the start. We may read the
event at $S^{ne_j}w$ by invariance. Approximate all these
additional factors, including the indicator at $j$, by
disk functions of finitely many sites to arbitrary $L^1$
precision. Telescoping and Birkhoff bound the integral of
the limsup of the maximal error by the sum of these errors.
For the indicator use a $[0,1]$-valued approximant $H$.

Fix $p,\epsilon$ as in Theorem~\ref{wf:thm:exteriordetermination}
and take the local approximation $G$ there, now for
$Z_{F\cap K_E}$ and still excluding all of $F$.
There are arbitrarily large positive integers $t_1,\ldots,t_p$
with arbitrarily large pairwise gaps such that, writing
$v_s=t_s(e_j-e_i)$, one has
\[
       \int\mathbf1_A\prod_{s=1}^p \rho\circ S^{v_s}
                    \le \int\mathbf1_A r^p+\epsilon .
\]
Indeed average over independent uniform choices in a long
positive interval. The mean of the product is the $p$-th
power of the interval mean of $\rho$, converging in $L^1$
to $r^p$ by the mean ergodic theorem. The proportion with
a gap below any fixed threshold tends to zero.

With these gaps and shifts sufficiently large, the boxes
$v_s+B_L$ are disjoint and lie in $g_i\le0$. For all
sufficiently large $n$,
\[
             (n e_i+v_s+F)\cap Q_n
                   = n e_i+v_s+(F\cap K_E).
\]
Indeed at $(n-t_s)e_i+t_s e_j$ the two simplex coordinates
for $i,j$ are $n-t_s,t_s$, both larger than the block margins.
All other simplex coordinates are zero, giving precisely
the inequalities in $K_E$ after adding $g\in F$.

Replace the indicated block products by the translates of
$G$ as in Theorem~\ref{wf:thm:exteriordetermination}, now using
the half space through coordinate $i$ at $n$ and deleting
the full translated $F$. The auxiliary finite-site functions
at vertices other than $i$ have bounded $i$-coordinates,
so eventually lie in this half space outside every deleted
block. Previous replacements are still disjoint from the
current block. Thus the same spaced martingale differences,
exponential bound and Birkhoff error estimates apply, at
integrated cost at most $p\epsilon$ for the limiting maximal
error. For the remaining absolute bound keep only the product
of the local moduli and the factor $H\circ S^{ne_j}$.
Replacing this last factor back by $\mathbf1_A\circ S^{ne_i}$
costs at most $\|H-\mathbf1_A\|_1$ in the same sense.
The remaining bound is now an ordinary average along
$S^{e_i}$. After integration and comparison with $\rho$
it costs at most
\[
              \int\mathbf1_A r^p+(p+1)\epsilon .
\]
Send the approximation errors and $\epsilon$ to zero, then
$p$ to infinity, using $r<1$ on $A$.

For the full complement of $B_E$ use increasing finite
unions of the events $\{r_{E,F}<1\}$. A finite union
can be partitioned by the first event occurring, since
all preceding indicators are edge invariant and can be
inserted at $j$. Birkhoff controls the cost of the omitted
tail by its measure after integration. Finally telescope
$1-M_n$ over edges. In the term for $E$ every previous
edge can use an endpoint different from $i$, as required
by the preceding proof. This gives the simultaneous product
assertion.

If the translation for $E$ is ergodic, $B_E$ is null or
conull. In the null case the theorem gives cancellation.
In the conull case $\rho_{E,F}=1$ almost surely for every
$F$, giving determination of the sum on $F\cap K_E$ by
$\mathcal O_F$. By stationarity the same holds with any
integer translate of $K_E$. The map
$g\mapsto(\lambda_l(g))_{l\notin E}$ maps $\mathbb Z^k$
onto $\mathbb Z^{k-1}$ with kernel $\mathbb Z(e_j-e_i)$,
since the full list of simplex coordinates has just the
relation that their sum is zero. Thus all coordinatewise
lower thresholds can be imposed by translating $K_E$.
Taking one finite difference per threshold recovers each
individual line sum from these determined sums.
\end{proof}

\paragraph{The line test can be strictly stronger.}
For every $k\ge2$, $R\ge2$ and $0<\eta<1$ there is a field
satisfying all the conditions in Theorem~\ref{wf:thm:smoothsimplex}
for which Theorem~\ref{wf:thm:simplexedges} gives cancellation
because one diagonal line sum is undetermined.

Take independent fair candidate flags at all lattice sites.
A site is active if it is a candidate with no other candidate
within sup distance $H=2kR$. Given the flags take independent
circles $u(g)$, with density $1+\eta\cos(2\pi t)$ at active
sites and density one elsewhere. Set
\[
           w=\prod_{j=1}^k(1-A_j)u
\]
with the coordinate shifts used above. Each site uses only
a fixed finite neighborhood of independent marks, so the field
is mixing along every nonzero lattice vector by independence
for distant cylinders. The triangular argument of
Theorem~\ref{wf:thm:smoothsimplex}, now conditional on all the
flags as well, gives the same trigonometric polynomial densities
with the stated bounds.

To check independence on sets missing an $R$-cube, suppose
a nonzero character with Laurent polynomial $P$ has nonzero
expectation. Then for some configuration the support of
$B=P\prod_j(1-A_j)$ consists entirely of active sites,
by integrating at each inactive site. Take a site $g$
of least coordinate sum in this nonempty support.
In
\[
               P=B\prod_j\sum_{l\ge0} A_j^l
\]
only $g$ can contribute to the coefficients at
$g+\{0,\ldots,R-1\}^k$. Indeed any other contributing site
must be coordinatewise below or equal to the tested point
and have coordinate sum at least that of $g$, hence must
be within sup distance $kR$ of $g$. Thus every coefficient
there is $B_g\ne0$, proving the asserted independence by
Fourier uniqueness.

For $B_n=[-n,n]^k\cap\mathbb Z^k$ the phase $Z_{B_n}(w)$
is the exponential of the alternating sum of $u$ at the
$2^k$ corners with coordinates $-n,n+1$, by telescoping.
For large $n$ those entries are independent, so the expectation
is the fixed number
\[
           c=\big(\mathbb P(0\text{ is active})\eta/2\big)^{2^k}>0.
\]
The products for sufficiently separated large radii use disjoint
marks. The variance bound $O(1/N)$ and interpolation from
squares therefore give almost sure convergence of the means
to $c$. For every finite $F$, the means of $Z_{B_n\setminus F}$
then converge to $c\,\overline{Z_F}$, recovering the sum
on $F$ from its exterior.

Finally let $F=\{-1,0\}^k$. The line through the origin
parallel to $e_1-e_2$ meets $F$ only at zero. The exterior
of $F$ uses no $u(0)$, whereas $w(0)$ includes $u(0)$
with coefficient one. Even conditioning on all flags and
all other $u$ leaves a positive density for $w(0)$.
This proves the failure of line determination and hence
the claimed cancellation on simplices.

\subsection{Exterior tests for polynomial weights}
\subsubsection{Conditional distributions for nonconstant weights}
\label{wf:sec:conditionalweights}

Keep $C,L_n^C,D$ of Theorem~\ref{wf:thm:simplexweights}, now
with $C$ nonconstant. Let $w$ have an ergodic stationary
law $\mu$ and write $S^t$ for the shift adding $t$ to the
argument. For a nonempty finite block $G\subset\mathbb Z^k$
use the circle polynomial
\[
       P_{G,w}(t)=\sum_{g\in G} C(g+t)w(g)
           =\sum_{|\nu|_1\le D}\binom t\nu Y_\nu(w),
       \qquad
       \binom t\nu=\prod_j\binom{t_j}{\nu_j}.
\]
Here $\nu$ is a nonnegative multi-index. The coefficients
are well defined by finite differences, since $C$ is
integer-valued. Write $\mathcal O_G$ for the algebra of all
sites outside $G$.

\begin{theorem}\label{wf:thm:conditionalweights}
If for some $G$ the conditional law of $(Y_\nu)_{1\le|\nu|_1\le D}$
given $\mathcal O_G$ fails to be purely atomic with positive
probability, then for any fixed nonempty finite lists
$\mathcal W_N$ of deterministic disk-valued words of length
$N$ with $\log|\mathcal W_N|=o(N)$,
\[
     \max_{a\in\mathcal W_N}
      \left|\frac1N\sum_{n=0}^{N-1}a_n e(L_n^C(w))\right|\longrightarrow0
                              \qquad\text{almost surely}.
\]
This includes the ordinary averages.
In particular, it suffices that the conditional law of the sum
of the entries of some finite block given its exterior have
a nonatomic part of positive mass with positive probability.
This includes the single-site condition.
\end{theorem}

Indeed any nonzero binomial coefficient at the actual highest
total degree of $C$
is a nonzero integer and gives the same coefficient of
$P_{G,w}$ as that integer times the block sum. Multiplication
by this integer has finite fibers, so preserves nonatomicity
of a nonatomic part.

\begin{proof}
All kernels may be taken Borel since we work on the circle
array space. A draw is said to be outside the atoms if its
conditional singleton mass is zero. This event is measurable
by decreasing metric balls.

\paragraph{Estimation at a vertex.}
Fix a direction $i$. For an integer $a$ let $\mathcal F_a$
record all sites $g$ with $g_i\le a$ and let
$X_n=e(L_n^C(w))$. For $h\ge1$ fixed,
\[
       X_n-\mathbb E(X_n\mid\mathcal F_{n-h})
\]
has weighted averages tending to zero almost surely uniformly
over the lists. On each residue modulo $h$ these are martingale
differences since $X_n$ is $\mathcal F_n$-measurable. For one
word the real and imaginary parts after multiplication by $a_n$
are centered conditionally and bounded by two. At parameter
$s$ each conditional exponential moment is at most
$\cosh(2s)\le\exp(2s^2)$ by the chord bound. Iterating on
each residue and using the exponential Markov inequality in
both signs gives probability at most
$4h\exp(-c_h\epsilon^2 N)$ that the absolute weighted mean
exceeds $\epsilon$, for $N\ge h$. A union bound over the
list is summable for each fixed $\epsilon>0$.

The sites of the simplex above level $n-h$, for $n\ge h$,
are precisely $ne_i+K_h$ with
\[
        K_h=\{g:-h<g_i\le0,\quad g_l\ge0\ (l\ne i),
                              \quad\textstyle\sum_l g_l\le0\}.
\]
Take two conditionally independent samples $w',w''$ of
the whole field given $\mathcal F_{-h}$, using the recorded
past of $w$. Write $\lambda_h$ for their joint law after
averaging this past. Put
\[
      Q(n;w',w'')=\sum_{g\in K_h} C(ne_i+g)
                                      (w'(g)-w''(g)).
\]
The squared modulus of $\mathbb E(X_n\mid\mathcal F_{n-h})$
is the conditional integral of $e(Q(n;w',w''))$ with the
past taken at $S^{ne_i} w$. Indeed the lower sites have a
common phase in the two draws, which cancels, and the
remaining sites have precisely these shifted conditional laws.

These squared moduli have almost surely convergent averages.
Realize the pair drawn from the conditional kernel by a
measurable function of the past and one independent uniform
variable. For instance encode the pair space in a Borel
subset of $[0,1]$ and use the quantile map. On the product of
the original space with this uniform variable use $S^{e_i}$
on the first component and the identity on the second.
The phase just described is a polynomial in $n$ of degree
at most $D$ with measurable coefficients at the moving point.
Apply Theorem~\ref{mp:thm:movingpoly} to get almost sure convergence.
Fubini and bounded convergence in the uniform variable give
the assertion for the squared moduli.

Write $A^*(w)$ for the limsup of the displayed maxima in the
theorem. By the residue argument and Cauchy--Schwarz its
square is bounded by this last limit. Integrating gives
\begin{equation}\label{wf:eq:atomtest}
       \int (A^*)^2\,d\mu
           \le\lambda_h\{Q\text{ has rational nonconstant
                              coefficients modulo one}\}.
\end{equation}
Indeed at each $n\ge h$ the integral on the kernel side is
the integral of $e(Q(n;w',w''))$ against $\lambda_h$ by
invariance. For a fixed pair its mean tends to zero whenever
some nonconstant binomial coefficient is irrational, and
otherwise is bounded by one in modulus. To see the vanishing,
pass to ordinary powers and restrict to progressions removing
the rational higher terms. For the remaining irrational leading
coefficient use the geometric sum in degree one, and induct
by van der Corput differencing at each fixed positive lag.
Bounded convergence proves \eqref{wf:eq:atomtest}.

\paragraph{Testing blocks within the finite upper region.}
For any $t$ with $G+t\subseteq K_h$, put
\[
      Z_t(w)=P_{G,w}(t+e_i)-P_{G,w}(t)
            =\sum_{|\nu|_1\le D-1}\binom t\nu Y_{\nu+e_i}(w).
\]
Let $B_t$ be the event that $Z_t(w)$ is outside the atoms
of its law given $\mathcal O_G$. On the event in
\eqref{wf:eq:atomtest} the first binomial coefficient of $Q$
is rational. For $\lambda_h$-almost every such pair one has
$S^t w'\notin B_t$. In fact, condition on $w''$ and the sites
of $w'$ outside $G+t$. The law of the remaining block is
the original conditional law given its exterior, since the
common past belongs to that exterior and the two samples
were independent over the past. The first binomial coefficient
of $Q$ is then a fixed translate of $Z_t(S^t w')$. Hitting
the countable set of rational circle values outside the
conditional atoms has probability zero. Intersecting over
any finite list $T$ of allowed $t$ gives
\begin{equation}\label{wf:eq:atomavoid}
             \int(A^*)^2\,d\mu\le
               \mu\{ S^t w\notin B_t\text{ for all }t\in T\}.
\end{equation}

\paragraph{Finding the translates.}
By hypothesis there is an $i$ for which
$Y=(Y_{\nu+e_i})_{|\nu|_1\le D-1}$ is outside the atoms
of its conditional law given $\mathcal O_G$ on an event $B$
of probability $p>0$. Otherwise the full vector would be
conditionally supported on a product of finitely many
countable sets. Fix this $i$ in the preceding argument.

For any translated integer cube $T$ of side $m$,
\begin{equation}\label{wf:eq:atomexception}
          \frac1{|T|}\sum_{t\in T}\mu(B\setminus B_t)
                               \le (D-1)/m .
\end{equation}
Here $Z_t,B_t$ are defined by the same formulas at every $t$.
To prove the bound, condition on the exterior of $G$.
For almost every draw in $B$ the rows
$(\binom t\nu)_{|\nu|_1\le D-1}$ for which $Z_t$ is an atom
do not span the full rational row space. Otherwise finitely
many such rows form a square integer matrix with nonzero
determinant. Its map on coefficient tori has finite fibers
by the adjugate formula, and the corresponding tuple of atoms
has only countably many possible values. The resulting
countable set of coefficient vectors has zero probability
outside the atoms. There are only countably many choices
of rows. Thus the exceptional $t$ for almost every such draw
lie in the zero set of a nonzero polynomial of degree at most
$D-1$. This costs at most $(D-1)m^{k-1}$ points of $T$.
Indeed induct on dimension using the leading coefficient
in the last variable. For degree $l$ in this variable the
leading coefficient has degree at most $D-1-l$. Count
whole fibers over its zeros and at most $l$ points in each
remaining fiber. Integration proves \eqref{wf:eq:atomexception}.

Take $T$ of side $m$ with coordinates in $[m,2m)$ off axis
$i$ and $[-3km,-3km+m)$ on that axis. For all sufficiently
large $m$, $G+t\subset K_h$ for every $t\in T$ with $h=4km$.
The average of $\mathbf1_B(S^t w)$ over $T$ tends to $p$ in
$L^2$ by ergodicity and the mean ergodic theorem on cubes.
Translation of the cube preserves the norm of the error.
By invariance and \eqref{wf:eq:atomexception} the mean absolute
cost of replacing $B$ by $B_t$ in this average tends to zero.
Thus the right side of \eqref{wf:eq:atomavoid} tends to zero,
proving the theorem.
\end{proof}

\subsubsection{A common denominator for every block}
\label{wf:sec:caprigid}

Retain the notation of Theorem~\ref{wf:thm:conditionalweights}.
We allow any nonzero $C$, including constants. Put
$\mathcal I_b=\mathcal I(b\mathbb Z^k)$ for the algebra
invariant under shifts by $b\mathbb Z^k$, $b\ge1$.
Write $A^*$ for the limsup of the maxima in that theorem.

\begin{theorem}\label{wf:thm:caprigid}
Suppose the law is stationary and ergodic and
$\mu\{A^*>0\}>0$. There is a single positive integer $q$
such that for every finite $G$ all the coefficients
$qY_\nu$ of $qP_{G,w}$, including the constant, are
determined almost surely by $\mathcal O_G$.
There are also a positive integer $b$ and a set
$B\in\mathcal I_b$ containing $\{A^*>0\}$ up to null sets
such that for every finite $G$,
\[
     \left|\mathbb E[e(P_{G,w}(0))\mid\mathcal O_G]\right|=1
                        \quad\text{almost surely on }B .
\]
In particular, if all finite-index sublattices act ergodically,
one may take $q=1$.
\end{theorem}

The last assertion follows from the second one. In that case
$B$ is conull, and applying the conclusion to $G+t$ and
translating back determines $P_{G,w}(t)$ for every integer
$t\in\mathbb Z^k$. Finite differences give the coefficients.
Thus even two possible block sums differing by an irrational
number on a positive measure set force cancellation for any
ergodic law, since the highest coefficient identity above also
works in degree zero.

\begin{proof}
Fix $i$ and use $\mathcal F_a,K_h$ from the vertex estimate.
In the coordinates centered at the moving vertex put
\[
  U_h(w,n)=e\left(\sum_{g\in K_h} C(ne_i+g)w(g)\right),
  \qquad F_h(w,n)=\overline{U_h(w,n)}
           \mathbb E[U_h(\cdot,n)\mid\mathcal F_{-h}](w).
\]
For each $n$, $F_h$ is the orthogonal projection of $1$
onto $\overline{U_h}L^2(\mathcal F_{-h})$. These subspaces
decrease with $h$ because $K_{h'}\setminus K_h$ lies in the
past at $-h$ when $h'\ge h$. In particular
\[
 \int |F_h-F_{h'}|^2\,d\mu
       =\int F_h\,d\mu-\int F_{h'}\,d\mu,\qquad
 \int F_h\,d\mu=\int |F_h|^2\,d\mu .
\]

Denote ordinary Ces\`aro mean in $n\ge0$ by $\mathsf M$.
For fixed $h$, each $F_h(w,n)$ is a probability mixture
of polynomial phases in $n$, by a draw given the past.
Consequently all finite products of fixed translates and
conjugates of such functions have means pointwise almost
everywhere and in $L^1$, also on progressions. Indeed use
independent draws for the factors, polynomial averaging as
in \eqref{wf:eq:atomtest}, and bounded convergence.
Write
\[
              c_h=\mathsf M\int F_h\,d\mu,\qquad c=\lim_h c_h .
\]
By the vertex estimate, for every measurable $H$,
\begin{equation}\label{wf:eq:capmass}
 \int_H (A^*)^2\,d\mu \le
   \mathsf M\int \mathbf1_H(S^{-ne_i}w)|F_h(w,n)|^2\,d\mu(w).
\end{equation}
Indeed the right side before changing variables comes from
the almost surely convergent averages of the squared conditional
moduli. Bounded convergence allows insertion of $\mathbf1_H$.
In particular $c\ge\int(A^*)^2\,d\mu>0$.

\paragraph{Fixed shifts with nonzero correlation.}
For a function $f(w,n)$ put
$\Delta_a f(w,n)=f(w,n+a)\overline{f(w,n)}$.
For any $r\ge0$ and prescribed $m\ge1$ there are fixed
positive multiples $a_1,\ldots,a_r$ of $m$ for which
\[
         Z_h=\mathsf M \Delta_{a_r}\cdots\Delta_{a_1} F_h
                      \longrightarrow Z\quad\text{in }L^1(\mu),
                  \qquad \int Z\,d\mu\ne0 .
\]
For any fixed choices the convergence follows by telescoping
the $2^r$ factors. The $L^1$ cost of replacing $h$ by
$h'\ge h$ is at most $2^r\sqrt{c_h-c_{h'}}$ by the
projection identity and shift invariance of the mean.
The integral is nonzero at $r=0$. Given a product $f_h$
with limiting integral $z\ne0$ of its mean, apply
Cauchy--Schwarz to the mean and integral of
$L^{-1}\sum_{j=1}^L f_h(w,n+jm)$. The square of its modulus
is bounded by the mean integral of the squared modulus.
The diagonal costs at most $1/L$. The other terms pair
to real parts of mean integrals of $\Delta_{lm} f_h$,
$1\le l<L$. Take $L>|z|^{-2}$ and pass to the limit in
$h$. Some such limiting real part is positive, giving the
next shift.

\paragraph{An interpolation observation.}
Use cubes $T_L$ of side $L$ deep in the vertex cone, as
at the end of the preceding proof. Thus $\min_{t\in T_L}
\|t\|_\infty\to\infty$ and $G+t\subseteq K_{4kL}$ for
all sufficiently large $L$ for each fixed finite $G$.
Suppose $(w,\widetilde w)$ has a joint distribution $\pi$
with both marginals $\mu$, and $p(t)$ is a random circle
polynomial of total degree at most $D$ on this pair space.
If for a fixed $Z$ as above
\begin{equation}\label{wf:eq:remote}
 \int |Z(S^{-t}w)|\,|1-e(p(t))|\,d\pi\longrightarrow0
                 \quad\text{uniformly for }t\in T_L
\end{equation}
as $L\to\infty$, then some fixed integer $M\ge1$ depending
only on $Z,\mu,D,k$ kills every coefficient of $p$ almost
surely.

To see this, take $\delta>0$ with
$\beta=\mu\{|Z|\ge\delta\}>0$. By the mean ergodic theorem
the fraction of $t\in T_L$ with $|Z(S^{-t}w)|\ge\delta$
tends to $\beta$ in $L^2$, since translations preserve the
error norm. By \eqref{wf:eq:remote} the average of $|1-e(p(t))|$
with this indicator tends to zero in $L^1(\pi)$. Pass to a
common subsequence of almost sure convergence. For almost
every pair, at least $\beta/2$ of the sites then have
$\|p(t)\|_{\mathbb T}$ tending uniformly to zero on the
chosen sets of sites, by Markov's inequality.

Choose a fixed integer $l$ with $D/l<\beta/4$.
By tiling, for each sufficiently large cube there is a
subcube $u+\{0,\ldots,l-1\}^k$ with more than $\beta/4$
of its sites good. The rows of binomials of total degree
at most $D$ on their offsets span by the polynomial zero
count in \eqref{wf:eq:atomexception}. Take $M_0$ a common
multiple of the absolute nonzero full minors on this fixed
grid. By the adjugate formula every binomial coefficient of
$M_0 p(u+\cdot)$ tends to zero in the circle, with uniform
bounds since there are only finitely many minors.
At total degree $D$ these coefficients are unchanged by
translation, so $M_0 p$ has degree at most $D-1$. Repeat
on the same sites, including in $M_0$ also the minors
for all smaller degrees. Thus $M=M_0^{D+1}$ works.

\paragraph{Descending through the time degrees.}
Fix any finite block $G$. Let $\pi$ draw $w,\widetilde w$
independently given their common exterior $\mathcal O_G$.
Write
\[
    p(t)=P_{G,w}(t)-P_{G,\widetilde w}(t),\qquad
    p(t+ne_i)=\sum_{j=0}^D \binom nj p_j(t).
\]
Each $p_j(t)$ has degree at most $D$.
For $t\in T_L$ and $h=4kL$ with $L$ large,
\begin{equation}\label{wf:eq:twistpair}
  F_h(S^{-t}w,n)= e(-p(t+ne_i))F_h(S^{-t}\widetilde w,n).
\end{equation}
Indeed the two shifted fields differ only on $G+t\subset K_h$,
so the past and conditional expectation agree. The quotient
of their unit factors gives exactly the displayed phase.

Suppose that for all such $G$ the coefficients of all $p_j$
with $j>r$ have a common annihilator $q_0$, initially $1$
for $r=D$. Take $m=q_0 D!$. Each term of time degree above
$r$ is periodic in $n$ with period $m$, by the binomial
addition formula and $q_0\mid\binom ml$ for $1\le l\le D$.
For $r>0$, take the $r$ multiplicative differences with
the shifts just obtained for this $m$ and average in $n$.
The twist in \eqref{wf:eq:twistpair} becomes the constant
$e(-a_1\cdots a_r p_r(t))$. Thus
\[
   Z_h(S^{-t}w)=e(-a_1\cdots a_r p_r(t)) Z_h(S^{-t}\widetilde w).
\]
For $r=0$, take instead $Z_h$ to be the mean of $F_h$
on one progression $n\equiv a\bmod m$ for which the limit
has nonzero integral. All these means converge in $L^1$
by the projection bound with the squared cost increased by
at most $m$, and their average has limiting integral $c$.
The twist is now $e(-p(t+ae_i))$.

In either case replace $Z_h$ by its limit in $L^1$ using
invariance of both marginals. Moreover
\[
       \int |Z(S^{-t}w)-Z(S^{-t}\widetilde w)|\,d\pi=o(1)
\]
uniformly for $t\in T_L$. Approximate $Z$ in $L^1$ by
a function of finitely many sites, on which the shifted
arrays eventually agree. This proves \eqref{wf:eq:remote}
for the indicated constant-in-time twist. Interpolation
therefore gives a common annihilator for the coefficients
of $p_r$ at $r>0$, and for all of $p$ at $r=0$, translating
back by $ae_i$ in the latter case. All the choices are
independent of $G$. Inductively enlarge $q_0$ by taking
common multiples. This proves the first assertion, since
agreement of two conditionally independent copies means
the conditional law is a point mass.

\paragraph{Exact determination on the contributing components.}
Take $b=qD!$, so $p(t)$ has period $b$ in every coordinate
almost surely. For each residue $a\bmod b$ let $Z_a$ be
the $L^1$ limit of the means of $F_h$ on that progression.
Use \eqref{wf:eq:twistpair} on that progression as before,
now averaging the resulting \eqref{wf:eq:remote} over
$t\in T_L$ with $t\equiv-ae_i\bmod b$. The twist is
$e(-p(0))$ there. The mean ergodic theorem on the sublattice
gives
\[
       \int \mathbb E[|Z_a|\mid\mathcal I_b](S^{ae_i}w)
                        |1-e(p(0))|\,d\pi=0 .
\]
Indeed the sampled sets after scaling are translated boxes
whose side lengths differ by at most one. Take $B$ to be
the union over $a$ of the positivity sets of the first
factor. This is in $\mathcal I_b$. For each $G$, conditional
on $w$ the second draw has the conditional law given its
exterior. Thus the desired conditional modulus equals one
on $B$.

Finally apply \eqref{wf:eq:capmass} with $H=B^c$.
Within each residue $a$ we can replace $S^{-ne_i}$ by
$S^{-ae_i}$ in the indicator. This shifted indicator is
$\mathcal F_{-h}$-measurable up to null sets, since its
finite-site approximations can be shifted arbitrarily far
into that past by multiples of $be_i$ without changing the
$L^1$ error. Thus inside the integral $|F_h|^2$ may be
replaced by $F_h$ by conditional expectation.
Letting $h$ increase yields
\[
 \int_{B^c}(A^*)^2\,d\mu
   \le \frac1b\sum_{a=0}^{b-1}
              \int\mathbf1_{B^c}(S^{-ae_i}w)Z_a(w)\,d\mu(w)=0
\]
by the definition of $B$. This proves the theorem.
\end{proof}

\subsubsection{A sharp power for the common denominator}
\label{wf:sec:denomdensity}

Let $d$ be the actual total degree of $C$, which can be
smaller than the sum of its separate degrees.

\begin{theorem}\label{wf:thm:denomdensity}
In Theorem~\ref{wf:thm:caprigid} write
$\beta=\mu\{A^*>0\}>0$. For $d\ge1$ the common denominator
for all the blocks can be taken to satisfy
\[
                          q\le C_d\beta^{-d},
\]
independently of the dimension and the polynomial coefficients.
The exponent cannot be decreased, even for a single fixed
polynomial with just the constant word one and under the
additional restrictions in Theorem~\ref{wf:thm:weightgraphs}.
For $d=0$ one may always take $q=1$.
\end{theorem}

\paragraph{Zero sets of rational circle polynomials.}
We prove the estimate we need. If a circle polynomial in
$k$ variables of total degree at most $d\ge1$ has finite
additive order $q$, the density of its zeros on integer
cubes is at most $C'_d q^{-1/d}$. Its binomial coefficients
have common denominator $q$, minimal by finite differences,
so the zero set is periodic. We include the prime power
argument to keep a constant independent of the number of
prime factors.

First, for a nonzero polynomial of total degree $r$ over
the field of $p$ elements, the sum of the multiplicities
of its zeros over the whole $k$-dimensional grid is at most
$r p^{k-1}$. Use multiplicity zero off the zeros, and at
each zero use the least degree of a nonzero term after
translation there. For $k=1$ this is the root bound with
multiplicities. In general take degree $l$ in the last
variable. At a fixed point in the first $k-1$ variables
let $a$ be the multiplicity of the leading coefficient,
whose degree is at most $r-l$. After translating these
variables to that point, some monomial of degree $a$ has
a coefficient polynomial of degree $l$ in the last variable.
At each point of this fiber the full multiplicity is at
most $a$ plus the multiplicity of that polynomial. Summing
over the fiber costs at most $pa+l$, giving the assertion
by induction.

Let $f$ be an integer polynomial of degree at most $d$
which is nonzero modulo $p$, and let $r$ be its degree
after reduction. The fraction of sites modulo $p^n$ where
$f$ vanishes modulo $p^n$, for $n\ge1$, is at most
\[
        K_r p^{-n/d},\qquad
        K_r=\begin{cases}
          1 & p\ge d^2,\\
          r! & p<d^2.
        \end{cases}
\]
Induct on $n$. If $r=0$ the fraction is zero. At a zero
$u$ modulo $p$ of multiplicity $a\ge1$, take an integral
lift of $u$ and write
$f(u+pX)=p^s f_u(X)$ with $f_u$ nonzero modulo $p$.
Then $1\le s\le a$, since some term of degree $a$ in
$f(u+X)$ has coefficient prime to $p$. The reduced degree
$r'$ of $f_u$ is at most $s$ since each term of degree
above $s$ acquires more than $s$ powers of $p$.
The conditional fraction above $u$ is at most
$K_{r'}p^{(s-n)/d}$ by induction when $s<n$ and trivially
otherwise, including the base case.

In both ranges of primes we have
\[
                K_{r'} p^{s/d}\le K_r\,p\,a/r .
\]
For small primes, if $r'<r$ then $K_{r'}\le K_r/r$,
and otherwise $a=r$. For $p\ge d^2$ the desired inequality
follows from $p^{a/d}/a\le p/d$ for $1\le a\le d$.
Indeed the logarithm of the left side is convex in $a$,
and the inequality at the two endpoints follows from
$p\ge d^2$ for $d\ge2$, with $d=1$ immediate.
Average over $u$ and use the multiplicity bound to complete
the induction.

Write the original circle polynomial as $P/q$ modulo one
with $P$ an integer combination of binomial monomials.
For each prime dividing $q$ some binomial coefficient of
$P$ is prime to that prime. Set $f=d!P$, now an integer
polynomial in ordinary powers. The common power of $p$ in
its coefficients is at most $p^{v_p(d!)}$, since divisibility
of all values implies divisibility of all binomial coefficients.
For $p^n$ exactly dividing $q$, the zero test requires
$p^{n+v_p(d!)}\mid f$. After removing the common power this
implies at least the modulus $p^n$ for a polynomial nonzero
modulo $p$. The preceding estimates therefore multiply by
the Chinese remainder theorem. Only primes below $d^2$ cost
a factor larger than one, proving the zero density bound.

\begin{proof}[Proof of Theorem~\ref{wf:thm:denomdensity}]
Let $q_0,b,B$ be given by Theorem~\ref{wf:thm:caprigid},
using $q_0$ for its initial denominator. For almost every
$w$ the set
\[
                  T(w)=\{t\in\mathbb Z^k:S^{-t}w\in B\}
\]
is periodic modulo $b$ and has density $\mu(B)\ge\beta$
by ergodicity. Indeed the fraction in one period is invariant
under all shifts and integrates to $\mu(B)$.
Let $H(w)$ be the finite abelian group of circle polynomials
of degree at most $d$ killed by $q_0$ which vanish on $T(w)$.
It is measurable by countably many tests. Its exponent is
almost surely a single integer $q$, since shifting $w$
translates $T(w)$ and argument translation gives an isomorphic
group. The trivial group has exponent one.

For each $G$ draw two fields $w,\widetilde w$ independently
over the common exterior of $G$. Almost surely the difference
$P_{G,w}-P_{G,\widetilde w}$ belongs to $H(w)$. Indeed
$q_0$ kills it by the first conclusion of
Theorem~\ref{wf:thm:caprigid}. For each $t$ the pair shifted by
$-t$ is the conditional pair for $G+t$. When $S^{-t}w\in B$,
the second conclusion makes the two corresponding constant
terms agree almost surely, since given the first field the
other has the exterior conditional law. These terms are
exactly the two evaluations at $t$. Hence $q$ works for
all blocks by conditional independence and finite differences.

A finite abelian group has an element of its exponent's
order, by adding elements of maximal order in its primary
parts. Applying the zero density estimate to such an element
gives $\beta\le C'_d q^{-1/d}$ for $d\ge1$. For $d=0$ a
constant vanishing on a nonempty set is zero.

\paragraph{Sharpness.}
Fix $C(i)=i_1^d$ with $d\ge1$ and $k\ge2$.
For any $m\ge2$ choose a uniform residue $r$ modulo $m$.
On all sites $g$ with $g_1\equiv r\bmod m$ put independent
uniform values in the order $m^d$ subgroup of the circle.
Put zero elsewhere. This law is stationary and ergodic since
the sublattice preserving each residue acts ergodically there
by independence of distant cylinders, and the full lattice
permutes the residues transitively.

Use just the constant word one. For $r=0$ every weighted
sum is zero in the circle. For $1\le r<m$ each shell
of radius $n\ge r$ includes $(r,n-r,0,\ldots,0)$ with
weight $r^d$ not divisible by $m^d$. The simplex phases
therefore have mean zero conditional on the residue and
all earlier shells. Their averages tend to zero almost surely
by orthogonality, square lengths and bounded interpolation.
Thus $\beta=1/m$. For $G=\{0\}$ the exterior determines
the residue almost surely by the infinitely many independent
draws. On $r=0$ the origin retains its full uniform law.
Since $P_{G,w}(e_1)=w(0)$, any common denominator must be
divisible by $m^d$, and that denominator suffices.

Now add the independent field $v$ constructed in
Theorem~\ref{wf:thm:weightgraphs} for this $C$ and any
prescribed cube size. The resulting ergodic law satisfies
all the additional restrictions there. Its value of $\beta$
is still $1/m$, since the averages change almost surely by
a nonzero fixed multiplier up to an error tending to zero,
by that construction and Fubini. If $q(w(0)+v(0))$ is
determined by the new exterior, it is determined even
given the whole of $v$, the residue and all the original
sites except zero. On $r=0$ the remaining original site
is still uniform on the order $m^d$ subgroup, so $m^d$
must divide $q$. This proves sharpness under the additional
restrictions as well.
\end{proof}

\subsubsection{Line moments and finite perturbations}
\label{wf:sec:capedges}

Use the edges, forms and cones of Theorem~\ref{wf:thm:simplexedges}.
Orient an edge $E=\{i,j\}$ with $i\ne0$, and put
$d=e_j-e_i$. On the lattice choose coordinates $(y,z)$
with $y=(\lambda_l)_{l\notin E}$ and $z=-\lambda_i$,
so addition of $d$ increments $z$. These are integral
coordinates since the forms sum to zero and omitting any one
gives a lattice basis of the dual. Write
\[
 C(y,z)=\sum_{s=0}^r c_s(y)\binom zs,\qquad c_r\ne0 ,
 \qquad m_E=\gcd\{|c_r(y)|: y\in\mathbb Z^{k-1}\}.
\]
Here $r=r_E$ is the degree along the edge, which may be zero.

\begin{theorem}\label{wf:thm:capedges}
Assume $\mu\{A^*>0\}>0$ as in Theorem~\ref{wf:thm:caprigid}.
For each edge with ergodic shift $S^d$ there is an integer
$Q_E\ge1$ such that, for every finite $G$, every $y$ and
$0\le s\le r_E$, the following circle value is determined
by $\mathcal O_G$.
\[
              Q_E\sum_{z:(y,z)\in G}\binom zs w(y,z).
\]
If $S^d$ is totally ergodic, one may take $Q_E=m_E^{r_E+1}$.
For $C=1$ one may take $Q_E=1$ under ergodicity alone.

In particular let $\delta=w-\widetilde w$ be the finitely
supported difference of two conditionally independent draws
over $\mathcal O_G$. Write $\mathcal E$ for all edges with
ergodic shifts and $Q$ for any common multiple of their $Q_E$.
Almost surely there exists a finitely supported circle array $u$
such that, with $A_i$ as in Theorem~\ref{wf:thm:smoothsimplex},
\[
                Q\delta=
                  \prod_{E=\{i,j\}\in\mathcal E}
                            (A_i-A_j)^{r_E+1}u.
\]
\end{theorem}

\begin{proof}
We first restrict the resampling argument to a single ray.
For fixed $G$ and the two draws as above, use
\[
  p(t,n)=\sum_{g\in G\cap K_E} C(g+td+ne_i)\delta(g)
                     \qquad(t,n\in\mathbb Z).
\]
We claim that some common integer $q_E>0$ kills this entire
polynomial almost surely, uniformly in $G$.
Repeat the proof of Theorem~\ref{wf:thm:caprigid} at vertex $i$
with $L\le t<2L$ and $h=4kL$.
The difference of the arrays shifted by $-td$ occurs in
$G+td$, entirely above level $-h$ in coordinate $i$.
Moreover $(G+td)\cap K_h=(G\cap K_E)+td$ for large $L$,
since the inequality in direction $j$ is automatic and the
remaining transverse inequalities are unchanged.
When $j=0$ the automatic inequality is the one on the
coordinate sum. Thus \eqref{wf:eq:twistpair} holds with
$S^{-td}$ and twist $e(-p(t,n))$.
The same fixed shifts in $n$ give \eqref{wf:eq:remote} with
$S^{-td}$ and a polynomial in the single variable $t$.
The interpolation proof needs only ergodicity along this
ray and the one-variable zero count. This gives a common
annihilator for the coefficients of the positive orders
in the binomial expansion in $n$. For the last step it
gives one for $p(t,a)$ at one residue $a$. Subtracting the
already controlled terms gives one for $p(t,0)$ as well.
This proves the claim.

Under total ergodicity we can do better. Select a residue
$a$ modulo $q_ED!$ with nonzero limiting mean integral of
$F_h$ on that progression in $n$. Apply \eqref{wf:eq:remote}
on each progression in $t$ of the same modulus. The twist
there is constant in both indices by periodicity, and the
average of the translated modulus of the limiting mean
tends in $L^1$ to its positive integral by total ergodicity.
Thus $p(t,a)=0$ almost surely for every $t$, with the same $a$
for all $G$. For an ergodic edge without total ergodicity
we retain $q_E p(t,0)=0$.
In what follows put $(q',a)=(1,a)$ in the former case and
$(q_E,0)$ in the latter.

\paragraph{Recovering the lines.}
Set $\tau=(\lambda_l(ae_i))_{l\notin E}$. Translating the
finite block by every lattice vector and using stationarity
gives almost surely
\[
 \sum_{y+v\ge0}\sum_z q'\delta(y,z) C(y+v+\tau,z+l)=0
           \qquad(v\in\mathbb Z^{k-1},\ l\in\mathbb Z).
\]
Indeed the cone cuts at $y+v\ge0$ independently of the time
residue. That residue shifts the transverse argument in $C$
by $\tau$ (at index zero the shift is $-a$ when $j\ne0$),
and its longitudinal contribution is absorbed into $l$.
The conditional
pair on a translated block has precisely the translated joint
law. The inequality is coordinatewise.

We use an elementary injectivity fact. For any integer function
$K$ supported on the nonnegative orthant whose values have gcd
one, the map on finitely supported circle arrays $X$ given by
\[
                     X\longmapsto
                     \left(\sum_y K(v+y)X(y)\right)_v
\]
is injective. For a fixed finite input support the integer
matrix has full column rank modulo every prime. In fact,
reducing $K$ modulo that prime gives a nonzero formal power
series, and multiplication by it is injective on Laurent
polynomials, here with exponents $-y$. This follows also
by clearing negative exponents and multiplying the first
nonzero homogeneous parts. The maximal minors therefore have
gcd one, so a finite integer combination is one. Applying
the adjugates of those minors proves injectivity on circles.
We apply this with
$K(y)=\mathbf1_{\{y\ge0\}}c_r(y+\tau)/m_E$. The gcd of the values
of $c_r$ on this translated orthant is still $m_E$. Finite
differences at $\tau$ recover the integer binomial coefficients
about $\tau$, which generate all values on the entire lattice.

Put $X_s(y)=\sum_z\binom zs\delta(y,z)$. The coefficient of
$\binom l{r-s}$ in the translated identity involves only
$X_0,\ldots,X_s$ by binomial addition, with term at $X_s$
equal to $q'm_E\sum_y K(v+y)X_s(y)$. Starting with $s=0$,
multiply the identity for this coefficient by $m_E^s$ to
kill the earlier terms and obtain $q'm_E^{s+1}X_s=0$ by
injectivity. This proves the line assertion. The case $C=1$
under ergodicity follows from Theorem~\ref{wf:thm:simplexedges}.

\paragraph{Combining the directions.}
Vanishing moments through order $r$ along lines in direction
$d$ are equivalent to being an $(r+1)$-fold difference
along $d$ of a finitely supported array. Indeed a finite
sequence with zero sum is a first difference of a finite
sequence by summing from one end. For $b(z+1)-b(z)$ the
moment of order $s\ge1$ equals
$-\sum_z \binom{z-1}{s-1}b(z)$ by summation by parts.
These lower polynomials form a triangular basis with unit
diagonal. Apply this recursively on the finitely many lines.

Dividing out a difference along a different edge preserves
the vanishing moments along $d$. Indeed that other direction
has nonzero transverse projection $v$. For a first difference
in that direction the zeroth moment is the difference
in direction $v$ of the zeroth moments of its primitive.
Such a difference is injective on finitely supported arrays.
Inductively the same holds for the moment of order $s$ once
the lower ones of the primitive vanish, by binomial addition.
Thus all the required differences can be divided out in turn.
The translations relating first differences to $A_i-A_j$
preserve the conditions. This proves the last assertion.
\end{proof}

\subsection{A projection for polynomial phases at moving endpoints}
\label{wf:sec:atomendpoint}
Let $S_1,\ldots,S_k$ be commuting probability automorphisms
on a standard probability space $(X,\mu)$. Write
$S^g=\prod_i S_i^{g_i}$ for $g\in\mathbb Z^k$.
For fixed disk functions $f_i$ and measurable maps
$p_i:X\to\mathbb T^{d_i}$, $d_i\ge0$, write
\[
       F_{i,n}(x)=f_i(x)e(p_i(x)\cdot b_i(n)),\qquad
              b_i(n)=\left(\binom nr\right)_{1\le r\le d_i}.
\]
Absorb constant coefficients into $f_i$. We use $e(t)=\exp(2\pi\mathrm i t)$.
For each $i$ choose separately an additive height
$\ell_i:\mathbb Z^k\to\mathbb R$ with
\[
           \ell_i(e_i)>0,\qquad \ell_i(e_j)\ne\ell_i(e_i)
                                               \quad(j\ne i).
\]
Use increasing completed algebras $\mathcal F_{i,s}$, $s\in\mathbb R$,
such that composition by $S^g$ takes $\mathcal F_{i,s}$
onto $\mathcal F_{i,s+\ell_i(g)}$, and both $p_i,f_i$
are measurable on $\mathcal F_{i,0}$. For example, record
the translates of these two functions at sites of height
at most $s$. Put $\mathcal T_i=\bigcap_{m\ge1}\mathcal F_{i,-m}$.

At a point $x$, let $K_{i,x}$ be the conditional law of
$(p_i,f_i)$ given $\mathcal T_i$. Define
\[
 G_{i,n}(x)=\sum_{u}\ e(u\cdot b_i(n))
                   \int_{\{u\}\times\mathbb C}z\,dK_{i,x}(v,z),
\]
summing over the atoms of the first marginal. The sum is
absolutely convergent with sum of absolute values at most one.
These atoms have a measurable enumeration. For instance Borel
code the torus in the unit interval and sample the quantile
function at all rational probabilities strictly between zero
and one, retaining atoms without repetitions. Empty positions
can carry zero amplitude. For $d_i=0$ this is just
$\mathbb E(f_i\mid\mathcal T_i)$.

\begin{theorem}\label{wf:thm:atomendpoint}
For any fixed nonempty finite lists $\mathcal W_N$ of
deterministic disk words of length $N$ with
$\log|\mathcal W_N|=o(N)$, almost surely
\[
 \max_{a\in\mathcal W_N}\left|
   \frac1N\sum_{n=1}^N a_n
       \left(\prod_i F_{i,n}(S_i^n x)
                    -\prod_i G_{i,n}(S_i^n x)\right)
                                      \right|\longrightarrow0 .
\]
In particular, the original means tend to zero uniformly
over the lists if one coefficient vector has nonatomic
conditional law over its remote past.
\end{theorem}

We first adapt the martingale argument of Appendix~\ref{app:sparse} (Subsection~\ref{gr:sec:grid}).
The new point is to remove exterior polynomials depending
on the running time as well as on the moving endpoint.

\paragraph{One bounded difference.}
Fix $i$ and abbreviate $\ell=\ell_i$, $\mathcal F_s=\mathcal F_{i,s}$.
Let $Z_n$ be arbitrary disk functions measurable on $\mathcal F_0$
with $\mathbb E(Z_n\mid\mathcal F_{-m})=0$ for some fixed
integer $m\ge1$. We claim almost sure cancellation for
\[
         \frac1N\sum_{n=1}^N a_n Z_n(S_i^n x)
                              \prod_{j\ne i} F_{j,n}(S_j^n x)
\]
uniformly over the lists. If there are no other positions,
the residue-class martingale exponential estimate applies
directly. Otherwise put $r=\sum_{j\ne i}(d_j+1)$.
Take $r$ independent horizontal labels $h_{j,l}$ uniform
in $[1,N]\cap\mathbb Z$, $j\ne i$, $1\le l\le d_j+1$.
Write $h_j=\sum_l h_{j,l}$, $H=\sum_{j\ne i}h_j$.
Shift the starting point by $\prod_{j\ne i} S_j^{h_j}$
and change variable to $v=n+H$ in $[1,(1+r)N]$.
The entry at $i$, including the word, becomes
\[
 B_a(h,v)=\mathbf1_{[1,N]}(v-H)a_{v-H}
       Z_{v-H}\left(S^{v e_i+\sum_{j\ne i}h_j(e_j-e_i)} x\right),
\]
zero outside its mask. At every position $j\ne i$ the point
read is
\[
              S_j^{v-\sum_{b\ne i,j}h_b}
                        \prod_{b\ne i,j}S_b^{h_b}x .
\]
It omits all $d_j+1$ individual labels of group $j$.
The phase there is a polynomial of degree at most $d_j$
in these labels, using real representatives for the circle
coefficients at this point. Every ordinary monomial therefore
omits at least one of the labels. Group the exponentials
of monomials by a label they omit, assigning the amplitude
to any one group. Thus the exterior product is a product
of $r$ disk factors each missing its own horizontal label.
These factors are independent of the chosen word.

For each row $h$ at a fixed point choose a maximizing word
$a(h)$ and a phase making its average nonnegative.
Cauchy--Schwarz in the complement of each horizontal label
in turn removes the corresponding exterior factor and
duplicates that label. Taking the absolute value after the
last duplication removes the row phases. The $2^r$-th
power of the horizontal mean of the row maxima, now normalized
by $(1+r)N$, is bounded by
\[
       \mathbb E_{h^0,h^1}\left|\mathbb E_v
          \prod_{\omega\in\{0,1\}^r}\mathcal C^{|\omega|_1}
                     B_{a(h^\omega)}(h^\omega,v)\right|.
\]
Here $\mathcal C$ denotes conjugation and the corners choose
one of the two labels independently in each coordinate.

Except for an $O_{m,\ell,r}(1/N)$ fraction of label pairs,
every difference of two copies of a label in group $j$ has
absolute value at least $m/|\ell(e_j)-\ell(e_i)|$.
Fix one such cube and fix the $2^r$ words in advance.
At each $v$ the largest height in the product is unique
and at least $m$ above all others, by choosing the maximizing
copy separately in each coordinate. It equals
$v\ell(e_i)$ plus a constant. Thus on each residue class
of $v$ modulo $\lceil m/\ell(e_i)\rceil$ these products
are martingale differences. When any mask vanishes take
the product to be zero. The conditional exponential bound
for bounded differences gives probability
$O_{m,\ell,r}(\exp(-c_{m,\ell,r}\epsilon^2 N))$ that
the inner absolute mean exceeds $\epsilon>0$.
Indeed each real or imaginary part has conditional exponential
moment at most $\cosh s\le\exp(s^2/2)$ by convexity and
centering. Iterate and use both signs on each residue.

A union bound costs at most $N^{2r}|\mathcal W_N|^{2^r}$
choices. Hence outside a set of exponentially small probability
all the averages on good cubes have modulus at most $\epsilon$,
also for the maximizing rows. 
To pass to maximal tails, fix $\delta>0$ and choose $\epsilon$
small and $t\ge2$ large enough that
$\epsilon+r/t<(\delta/(1+r))^{2^r}$.
At a point outside this exceptional set the rows with
original maximum greater than $\delta$ cannot contain a
product of $t$ labels per coordinate with the required spacing.
Indeed repeat Cauchy--Schwarz on the product, now with the
uniform law on these labels. Coincidences cost at most $r/t$.

For completeness, if the fraction of such rows is $p$,
sample $t$ independent labels with replacement on each of
the first $r-1$ coordinates. The expected fraction of final
labels completing the entire grid is at least $p^{t^{r-1}}$
by successive Jensen inequalities, duplicating one coordinate
at a time with the others fixed. Spacing failure costs
$O_{t,m,\ell,r}(1/N)$, and otherwise the final set has
bounded size by greedy spacing. Thus $p^{t^{r-1}}\ll 1/N$.
Integrating and undoing the shifts gives probability
$O_\delta(N^{-1/t^{r-1}})$ of an original maximum above
$\delta$, with the other data fixed. At $N=2^j$ use the
union of all lists at lengths in $(N/2,N]$, padding by zeros.
Its log size is still $o(N)$ and the change in normalization
costs a factor at most two. Summation over $j$ and a sequence
$\delta\downarrow0$ proves the claim.

\paragraph{The scalar polynomial mean.}
Suppress $i$ from $p_i,f_i,d_i,b_i,\mathcal T_i$.
For $u\in\mathbb T^d$ write
\[
           W(u)=\lim_{N\to\infty}\frac1N\sum_{n=1}^N
                                      e(u\cdot b(n)).
\]
For every $\epsilon>0$ the set where $|W|\ge\epsilon$
is finite. We give details. Irrational nonconstant
coefficients give zero by polynomial differencing after
removing the rational higher terms on residue classes.
Rational coefficients give periodic phases. In degree one
only zero can give a nonzero mean. In higher degree, average
the first $H$ translates of the phase, square and use
Cauchy--Schwarz. For $H>2/\epsilon^2$ some difference
of lag $1\le h<H$ has limiting mean of modulus at least
$\epsilon^2/2$, by expanding the square of this shifted
average and bounding the diagonal by $1/H$. Ignoring its
constant term, induction gives finitely many possibilities
for the coefficients of this difference. The matrix from
$(u_2,\ldots,u_d)$ to these coefficients is triangular with
diagonal $h$ by binomial translation, so has finite fibers.
The higher coefficients thus come from finitely many
rational lists. For each list the higher phase has a fixed
period, so only finitely many linear frequencies can give a
nonzero total mean. This proves the finiteness.

\paragraph{Deleting the nonatomic part.}
Let $E$ be the event that $p$ is outside the atoms of its
conditional distribution given $\mathcal T$. It is
$\mathcal F_0$-measurable. Put
\[
              U_n=\mathbf1_E f e(p\cdot b(n)),\qquad
              U_{n,m}=\mathbb E(U_n\mid\mathcal F_{-m}).
\]
The difference divided by two satisfies the first paragraph.
For each fixed $m$ the averages of
$|U_{n,m}(S_i^n x)|^2$ converge almost surely. In fact, draw
two independent copies of $(\mathbf1_E,f,p)$ conditionally
on $\mathcal F_{-m}$, using a fixed auxiliary uniform variable
for the pair. Such draws use only probability kernels on a
compact metric space, for example via Borel coding and the
quantile map. The squared modulus is the integral over the
uniform variable of the product of the two amplitudes, the
second conjugated, times the exponential of the difference
polynomial. Apply Theorem~\ref{mp:thm:movingpoly} to $S_i$ times the
identity on the auxiliary variable. The coefficients and
amplitudes are measurable at the moving point with the given
uniform variable. Fubini and bounded convergence prove the
claim.

Let $\lambda_m$ be the law of the pair after averaging the
conditioning point, and let $\lambda_\infty$ denote the
analogous law over $\mathcal T$. By reverse martingale
convergence on products of continuous functions,
$\lambda_m\to\lambda_\infty$ weakly. Write the pair as
$(a,z,u),(a',z',u')$. By invariance, the integral of the
almost sure limit just obtained is
\[
             \int a a' z\overline{z'}\,W(u-u')\,d\lambda_m .
\]
This tends to zero. Indeed for fixed $\epsilon$ it has modulus
at most $\epsilon$ plus the measure of the closed set where
$a=a'=1$ and $u-u'$ lies in the finite set from the preceding
paragraph. This set has $\lambda_\infty$ measure zero by
conditional independence and the definition of $E$.
The weak limit inequality and then $\epsilon\downarrow0$
give the assertion. By Cauchy--Schwarz this bounds the
integral of the squared limsup for the maximal averages
with $U_n$ at position $i$, since for each $m$ the difference
from $U_{n,m}$ gives cancellation. Thus this part is zero
almost surely.

\paragraph{Retaining the atomic contributions.}
For each enumerated atom $u(x)$ use
$f_u=f\mathbf1_{\{p=u(x)\}}$, setting it to zero at empty
positions. For fixed $m$ the sequence
\[
      \big(f_u-\mathbb E(f_u\mid\mathcal F_{-m})\big)
                                      e(u(x)\cdot b(n))
\]
divided by two satisfies the bounded difference condition,
since $u$ is $\mathcal T$-measurable. By reverse martingale
convergence the conditional expectations converge in $L^1$
to $\mathbb E(f_u\mid\mathcal T)$. Birkhoff on the absolute
error at $S_i^n x$ bounds the integrated limiting maximal
error by this $L^1$ distance. This leaves exactly the stated
summand of $G_{i,n}$. The tails of the lists of atoms on
both sides are bounded by the ordinary $S_i$ averages of
the remaining event indicator and its conditional expectation
respectively, with integrals tending to zero.

Finally telescope over the positions. At previously replaced
positions use a finite truncation of each $G_{j,n}$, a finite
sum of ordinary moving polynomial terms. The argument above
works for each such term, and the same Birkhoff tail bound
removes the truncation since all partial sums have modulus
at most one. This proves Theorem~\ref{wf:thm:atomendpoint}.

\subsubsection{A test using the coefficient process alone}
\label{wf:sec:phaseonly}

In Theorem~\ref{wf:thm:atomendpoint}, fix a position $i$ and
abbreviate $p=p_i$. Take an injective additive height
$\ell:\mathbb Z^k\to\mathbb R$ with $\ell(e_i)>0$. Use an
arbitrary stationary joining of the coefficient process
$P(x)=(p(S^g x))_g$ with a binary mask $M$ with
$\Pr(M_0=1)>0$. Observe
\[
      Y_g=\begin{cases}p(S^g x)&M_g=1,\\ *&M_g=0,\end{cases}
       \qquad \mathcal P=\sigma(Y_g:\ell(g)<0)
\]
with a separate blank symbol. Use the conditional law
$\kappa$ of $Y_0$ given $\mathcal P$ on this joining.
Write $\nu_P$ for the conditional mask law at the
coefficient path $P$. Define
\[
             b(x)=\nu_{P(x)}\{M:M_0=1,\ \kappa(\{p(x)\})=0\}.
\]
Versions agree almost everywhere in $x$. This test uses
only the coefficient law and the chosen joining.

\begin{theorem}\label{wf:thm:phaseonly}
One may replace $f_i$ by $\mathbf1_{\{b=0\}}f_i$ in the
original averages with an error tending almost surely to
zero uniformly over the prescribed lists, for all fixed
amplitudes and other data. This holds on every commuting
probability extension with the specified coefficient vector
pulled back. At each position one may use the essential
intersection of the retained events over all such heights
and masks.
\end{theorem}

Thus at a retained point, almost every mask seeing the
origin makes the actual coefficient vector an atom given
the sampled strict past. Examples include independent
sampling with arbitrarily small fixed probability, and a
uniform translate of any finite-index sublattice, optionally
followed by independent erasures.

\begin{proof}
We need a finite information observation. For a stationary
process $Y$ on a compact metric alphabet and any jointly
stationary process $A$ on a finite alphabet, write
$\mathcal A^-=\sigma(A_g:\ell(g)<0)$. With probability one
a draw of $Y_0$ outside the atoms given $\mathcal P$ is
also outside the atoms given $\mathcal P\vee\mathcal A^-$.

Indeed let $Y^m$ be finite quantizations increasing to
the full reading and use the corresponding past $\mathcal P_m$.
For a stationary finite alphabet process the entropy per
site on cubes equals the conditional entropy at zero given
the strict past. Order each cube by the injective height and
use the chain rule. Each term is at least the full past
entropy, and except on a vanishing fraction of sites it is
at most the entropy given any fixed finite part of that
past. Increase those finite parts. Applying this to $Y^m$
and to $(Y^m,A)$ gives
\[
 H(Y^m_0\mid\mathcal P_m)
 \le H(Y^m_0,A_0\mid\mathcal P_m\vee\mathcal A^-)
 \le H(Y^m_0\mid\mathcal P_m\vee\mathcal A^-)+H(A_0).
\]
The difference between the two entropies of $Y^m_0$ can
only decrease on replacing $Y^m_0$ by $Y^l_0$ for $l\le m$,
by the chain rule. Take $m\to\infty$ with $l$ fixed.
The resulting difference is the expected relative entropy
of the two conditional laws on the $l$th partition, finer
conditioning first. It is bounded by $H(A_0)$ for every $l$.
Thus the more conditioned law is absolutely continuous
relative to the less conditioned one almost surely. To see
this directly, the relative entropies increase under refinement,
so are almost surely bounded in $l$. For a union of cells
with probabilities $s,t$ under the two laws this bound is
at least $s\log(1/t)-\log 2$ by the binary partition.
Approximation in the sum of the two measures extends the
implication $t=0\Rightarrow s=0$ to every Borel set.
This proves the observation.

On the given system adjoin a mask with conditional law
$\nu_{P(x)}$ given $x$. The coordinate shifts on the mask
lift the action since these conditional laws are equivariant
almost surely by stationarity and uniqueness of disintegration.
First take any finite-valued
disk amplitude $a(x)$ and put $A_g=a(S^g x)$. Use the
filtration generated by $(Y_g,A_g)$ through height $s$.
Use coefficient $p(x)$ on retention and vector zero on
erasure, and use amplitude
\[
               a(x)\mathbf1_{\{M_0=1,\ \kappa(\{p(x)\})=0\}} .
\]
Both are measurable through height zero. The remote past
$\mathcal T$ is contained in $\mathcal P\vee\mathcal A^-$.
Every $\mathcal T$-measurable proposed coefficient value
has probability zero of matching the actual reading on the
indicated event, by the observation. This applies to every
enumerated conditional atom of the new coefficient vector
over $\mathcal T$. Hence the atomic replacement at this
position vanishes. The single-position proof of
Theorem~\ref{wf:thm:atomendpoint} gives cancellation with all
other positions unchanged.

Integrate out the mask by bounded convergence, bounding
the maximum after integration by the integral of the
maximum. The remaining summand has amplitude $a(x)b(x)$
at the $i$th endpoint since the conditional mask law is
equivariant.
Uniform approximation extends cancellation to arbitrary
bounded measurable $a$. Take $a=f_i\mathbf1_{\{b\ge1/m\}}/b$
on $\{b\ge1/m\}$, zero elsewhere. Let $m$ increase, using
Birkhoff on the omitted indicators along $S_i$. This proves
the replacement. On a commuting extension the coefficient
and mask law is unchanged and the same argument works
for any amplitude there.

Finally the essential union of the deleted events is
a countable union modulo null sets, by maximizing the
measure of countable unions. Take disjoint first occurrences
in this union and absorb their indicators into the amplitude.
Birkhoff controls the tail as before. Telescope over the
positions to finish.
\end{proof}

\section{Pointwise convergence on growing simplices from intersections of directional pasts}\label{app:past}

Throughout this appendix, write $\mathbb T=\mathbb R/\mathbb Z$ and $e(t)=\exp(2\pi\mathrm i t)$, and fix $k\ge2$ and a nonzero integer-valued polynomial $C$ on $\mathbb Z^k$ of separate degrees $d_1,\ldots,d_k$. A stationary circle field is a Borel probability on $\mathbb T^{\mathbb Z^k}$ invariant under the lattice shifts $(S^t w)(g)=w(g+t)$. Put $S_j=S^{e_j}$ for the coordinate basis vectors $e_1,\ldots,e_k$, together with $e_0=0$ and $S_0=1$. The weighted simplex averages are
\[
  \frac1N\sum_{n=0}^{N-1} b_n e(L_n^C(w)),\qquad
  L_n^C(w)=\sum_{g\in\mathbb Z_{\ge0}^k,\ \sum_i g_i\le n} C(g)w(g).
\]
We ask for convergence almost surely on one conull set simultaneously for all nilsequences $b$, where nilsequences are uniform limits of basic nilsequences of bounded step (taking the union over steps, a basic nilsequence sampling a continuous function on a compact nilmanifold along a translation orbit). For a list of nonnegative degrees $(d_j)$, the \emph{simultaneous moving endpoint assertion} asks for almost sure convergence of
\[
  \frac1N\sum_{n=0}^{N-1} b_n\prod_j F_{j,n}(S_j^n x),\qquad
  F_{j,n}(x)=f_j(x)e\!\left(\sum_{l=1}^{d_j}p_{j,l}(x)\binom nl\right)
\]
for all commuting invertible measure-preserving transformations with measurable inverses on standard probability spaces, bounded measurable $f_j$, and measurable circle coefficients $p_{j,l}$, on a single conull set for all nilsequences $b$ for each fixed choice of the other data. A list of length zero asks simply for existence of nilsequence means.

\subsection{Removing vertices at isolated heights}\label{pf:sec:isolatedvertices}

Keep the setup fixed at the start of Appendix~\ref{app:past}
and set $d_0=0$, $e_0=0$. Let $w$ be a stationary circle field.
For an additive height $\ell:\mathbb Z^k\to\mathbb R$ put
\[
          \mathcal B=\bigcap_{m\ge1}
                   \sigma(w(g):\ell(g)\le-m)
\]
using completed algebras. Choose a nonempty subset
$I\subseteq\{1,\ldots,k\}$ such that
\[
         \ell(e_i)\ne\ell(e_j)
           \qquad(i\in I,\ 0\le j\le k,\ j\ne i).
\]
Put $J=\{0,\ldots,k\}\setminus I$. The heights in $J$
may repeat.

\begin{theorem}\label{pf:thm:isolatedvertices}
Suppose for some integer $b\ge1$ the shifts by $b\mathbb Z^k$
fix $\mathcal B$ pointwise modulo null sets. Then the averages
of $e(L_n^C(w))$ converge almost surely simultaneously against
all nilsequences, provided the following assertion holds.
The simultaneous moving endpoint assertion of Appendix~\ref{app:past} holds for the
positions in $J$ other than zero with their degrees $d_j$.

In particular the conclusion holds without this proviso if
at most one moving position remains, or if two remain and
both have degree zero.
\end{theorem}

For two remaining positions of degree zero use
\cite[Theorem~29]{PS}. For one remaining position use
Theorem~\ref{mp:thm:movingpoly} combined with Theorem~\ref{pg:thm:allupgrade} with both maps the same, common base
the whole system and second observation one. Take measurable
real lifts of the binomial coefficients of the phase before
expanding in ordinary powers and reducing modulo one.
With no moving
positions only nilsequence means are needed. Thus in dimension
two it suffices to have a periodic coordinate tail in either
direction for any site polynomial. In dimension three a
periodic tail in coordinate $i$ suffices for any polynomial
in that coordinate alone. In every dimension, if a height separating all vertices has
the stated periodic tail, the polynomial is arbitrary.

\begin{proof}
Use the partial fractions in the proof of
Theorem~\ref{wf:thm:simplexweights}. With shifts $A_j$ of the
array argument, $A_0=1$, they give a nonzero integer polynomial
$B$ and integer Laurent polynomials $P_j(n,A)$ with binomial
dependence on $n$ of degree at most $d_j$ such that
\begin{equation}\label{pf:eq:isolatedpartial}
 B(A)\sum_{g\ge0,\ \sum g_l\le n} C(g)A^g
           =\sum_{j=0}^k A_j^n P_j(n,A).
\end{equation}
Indeed the factors $\binom{n+h-1}{h-1}$ there are integer
linear combinations of binomials in $n$. Lift $w$ by a circle
array $u$ Haar distributed on the solutions of $B(A)u=w$.
Denote the coordinate shifts on this system by $S_j$, with
$S_0$ the identity, and put $S^g=\prod_j S_j^{g_j}$.
We can use just the array $u$ since it determines $w$.
For an integer Laurent polynomial $P$ put
$\chi_P(u)=e((P(A)u)(0))$. The sequence under study is
\[
                       \prod_{j=0}^k\chi_{P_j(n,A)}(S_j^n u).
\]

\paragraph{The lifted tail.}
Use $\mathcal T$ for the tail in the same height of $u$.
Let $K=\ker B(A)$ on the full circle array group.
Its translations preserve the lifted law and every past
algebra. Its invariant part on $\mathcal T$ is precisely
$\mathcal B$ pulled back. One inclusion follows from
$B(A)u=w$ and finite support. For the converse use that
the finite characters $\chi_P$ supported on sites of
height at most $-m$ span a dense subspace of $L^2$ on
that past. Averaging over $K$ gives zero unless $P=BQ$
for an integer Laurent polynomial $Q$. Indeed a character
trivial on $K$ descends through the continuous surjection
$B(A)$ to a continuous character of the full array group,
hence to a finite integer combination of coordinates.
The surviving character is $\chi_Q(w)$. The largest heights
add in a product of nonzero Laurent polynomials since the
two highest parts have nonzero product. Thus $Q$ uses
only sites of height at most $-m-c$ where $c$ is the
largest height in $B$. By density and contraction of
averaging the assertion follows on intersecting the pasts.

For a character $\gamma$ of $K$ let $B_\gamma$ be the
essential union of the nonzero supports of its eigenfunctions
on $\mathcal T$. Here the eigenfunction identity means
$f(u+v)=\gamma(v)f(u)$ in $L^2$ for each $v\in K$.
Each support belongs to $\mathcal B$ by invariance.
A countable subfamily suffices by maximizing the measure
of countable unions. Patch the normalized first available
eigenfunctions to get one unit eigenfunction on $B_\gamma$,
extended by zero elsewhere. Ratios of unit eigenfunctions
on a common support are $\mathcal B$-measurable. The set
\[
                 \Lambda(u)=\{\gamma:u\in B_\gamma\}
\]
is a subgroup almost surely by products and conjugation
since the character group of the compact metrizable abelian
group $K$ is countable. Use additive notation for that group.
Write $(A_j\gamma)(v)=\gamma(S_jv)$ on $K$.
Composition with $S_j$ changes the eigencharacter by $A_j$
and transports the support accordingly. All these assertions
are taken modulo null sets with countably many choices of
characters and shifts. Projection of $\chi_P$ to $\mathcal T$
has eigencharacter $\chi_P|_K$ by equivariance, and vanishes
off the corresponding support.

\paragraph{Simultaneous replacement.}
At the positions in $I$, replace $\chi_{P_i(n,A)}$ by
its conditional expectation given $\mathcal T$ before
evaluation at $S_i^n u$. The error in the averages tends to
zero almost surely simultaneously against all nilsequences.
Here are the details for applying Theorem~\ref{wf:thm:atomendpoint}.

Use at each such position the filtration through height
$s+c'$ in $u$, with a fixed offset $c'$ covering all
coefficient supports at $s=0$. For a negative $\ell(e_i)$
run the time labels $v$ of the bounded difference estimate
in decreasing order and use modulus $\lceil m/|\ell(e_i)|\rceil$.
The largest height still increases in that order. At other
moving positions take the constant full filtration with
any height allowed in that theorem. The initial factor at
zero is independent of $n$. The full conditional expectation
can replace the atom sum, since the argument for $U_{n,m}$
there with conditioning directly on $\mathcal T$ gives
almost sure mean square zero for the omitted part at the
moving point. Indeed on that part the two independent
coefficient draws differ by a rational vector with probability
zero. Boundedness controls the cost against all disk words.

For the simultaneous weights, the only step of the projection
argument depending on the lists is the bounded difference
estimate. For each fixed positive tolerance in that estimate
the proof allows lists of size at most $\exp(\eta N)$ for
some $\eta>0$, even with padding up to the next dyadic
length, by decreasing $\eta$ in the exponential union bound.
The counting argument in \cite[proofs of Corollaries~25--26]{PS}
therefore applies. For clarity take a finite rational disk
alphabet and a fixed block length $l$. Words of length $N$
whose empirical law on overlapping $l$-blocks has entropy
at most $ls$ number at most a polynomial in $N$ times
$\exp(s(N+l))$ with constants depending on the alphabet
and $l$. By concavity one residue of block starts modulo
$l$ has this entropy bound, and its disjoint blocks leave
fewer than $2l$ letters outside. There are polynomially many
block counts and the number of orderings is at most the
exponential of the number of blocks times their entropy.
Choose $s<\eta$ and intersect the almost sure conclusions
over $l$, the alphabets and a sequence of tolerances tending
to zero. By the approximation in the cited proof each basic
nilsequence bounded by one is uniformly approximable by such
words whose limiting block entropies divided by block length
tend to zero. Thus for every prescribed $s$ a sufficiently
accurate approximating sequence meets the test eventually
at some fixed $l$. Pass to uniform limits and rescale.
All other error estimates in Theorem~\ref{wf:thm:atomendpoint}
use absolute averages independent of the weights, so the
same simultaneous conclusion follows by taking subsequences
with summable integrated errors where needed.

\paragraph{Progressions and the active supports.}
On a residue $n=b t+r$ consider for each $i\in I$ the
character polynomial
\[
            \gamma_i(t)=A_i^r\big(\chi_{P_i(bt+r,A)}|_K\big).
\]
At the point $u$, the projected term at $S_i^n u$ vanishes
unless $\gamma_i(t)\in\Lambda(u)$. Indeed shift the projected
function first by $S_i^r$, then use invariance of its support
under $S_i^b$. If the condition holds at fewer than $d_i+1$
distinct times for some $i$, the averages on this residue
are immaterial. Otherwise in the quotient by $\Lambda(u)$
an integer $q_i>0$ kills all coefficients of $\gamma_i$.
To see this apply the adjugate of the binomial evaluation
matrix at $d_i+1$ of the indicated times, taking $q_i$ to be
the absolute value of its nonzero determinant. Hence the
membership condition is periodic in $t$ with period
$q_i d_i!$, by binomial addition.

All choices can be made on countably many
$\mathcal B$-measurable pieces by taking first witnessing
tuples. Subdivide by the common periods and the residues
on which all membership conditions hold. We are left with
progressions $n=q l+a$, $0\le a<q$, with $b\mid q$.
For each progression work on a piece $B_*$ of positive
measure, invariant under every $S_j^q$, where the characters
\[
                     A_i^a\big(\chi_{P_i(ql+a,A)}|_K\big)
                     \qquad (i\in I)
\]
belong to $\Lambda(u)$ at every $l\ge0$. Here one may replace
$r$ by $a$ since $S_i^{a-r}$ fixes $\mathcal B$ and therefore
$A_i^{a-r}$ preserves $\Lambda(u)$, by transport of the
supports in both directions. All binomial coefficients of
these character polynomials belong to the same subgroup by
finite differences.

For each $i$ choose the unit eigenfunctions on $B_*$
corresponding to those coefficients and multiply their
binomial powers. This gives $e(H_{i,l})$ with $H_{i,l}$
a circle polynomial in $l$ of degree at most $d_i$ with
tail-measurable coefficients. It has the indicated
eigencharacter. Thus on the piece
\[
 \mathbb E(\chi_{P_i(ql+a,A)}\mid\mathcal T)\circ S_i^a
                          = c_{i,l} e(H_{i,l}),\qquad
 c_{i,l}=\mathbb E\!\left[
       (\chi_{P_i(ql+a,A)}\circ S_i^a)e(-H_{i,l})
                            \mid\mathcal B\right].
\]
Indeed multiplying the projected function by $e(-H_{i,l})$
makes it invariant under $K$. Take $T_j=S_j^q$ and let
$D_j$ denote composition with $T_j$ on circle functions.
The multipliers $c_{i,l}$ do not change on composing with
$T_i^l$, since $b\mid q$. At each point in a common conull
set they are mixtures of fixed polynomial phases in $l$,
using the conditional distribution of the finitely many
coefficients in the last formula. The remaining product
over $I$ after these multipliers is $e(W_l)$ with
\[
                       W_l=\sum_{i\in I}D_i^l H_{i,l}.
\]

\paragraph{Two recurrences.}
For the forward time shift $E$ and $L=I,J$ set
\[
                 \mathcal R_L=\prod_{j\in L}(E-D_j)^{d_j+1},
            \qquad M_L=\sum_{j\in L}(d_j+1).
\]
We have $\mathcal R_I W=0$ by binomial differencing.
Also $(\mathcal R_J W)_l$ is $\mathcal B$-measurable
on $B_*$. Indeed the character on $K$ of $e(W_l)$ is the
sum over $I$ of the characters in \eqref{pf:eq:isolatedpartial}
at $n=ql+a$. On $K$ this is the negative of the sum over
$J$. The character at $j\in J$ has form
$A_j^{ql+a}(\chi_{P_j(ql+a,A)}|_K)$, killed by
$(E-A_j^q)^{d_j+1}$. Thus $e((\mathcal R_J W)_l)$ is invariant
under $K$ on this piece, proving the assertion.
As $\mathcal R_I$ acts by $(E-1)^{M_I}$ on
$\mathcal B$-measurable sequences and commutes with
$\mathcal R_J$, it follows that
\[
                       (E-1)^{M_I}\mathcal R_J W=0 .
\]

\paragraph{Solving the remaining recurrence.}
On a commuting extension of the powered system on $B_*$
for the remaining $T_j$, $j\in J\setminus\{0\}$, we can
therefore write
\[
       W_l=\sum_{h=0}^{M_I}\binom lh u_{0h}
           +\sum_{j\in J\setminus\{0\}}\sum_{h=0}^{d_j}
                            \binom lh D_j^l u_{jh}.
\]
If $J=\{0\}$ this is the ordinary finite difference formula.
Otherwise match the first $M_I+M_J$ values. The square
matrix has nonzero formal determinant over indeterminates
$D_j$ for the remaining moving positions. Its columns are
initial segments of solutions of the indicated monic
recurrence of order $M_I+M_J$, so a relation over the
rational function field extends to all $l\ge0$.
The series $(zD_j)^h/(1-zD_j)^{h+1}$, including $D_0=1$,
are linearly independent by successive highest poles at
distinct points. The lattice equation construction of
Theorem~\ref{wf:thm:simplexweights} thus solves the matrix system
in circle functions on an extension. Both sides satisfy the
monic recurrence there, giving the identity for all $l$.
None of the eliminated maps need to lift in this step.

Combine these new endpoint phases with the original ones
for $j\in J\setminus\{0\}$. At $n=ql+a$ the latter use
coefficients precomposed with $S_j^a$, evaluated at the
$l$th power of the lifted $T_j$. Each total degree in $l$
at this endpoint is at most $d_j$. The initial polynomial
and the restriction of any nilsequence weight to the
progression give a nilsequence at each start. For every
fixed selection of polynomial phases from the mixtures
$c_{i,l}$ the weight stays a nilsequence. Hence the
hypothesis for the remaining positions gives convergence
on one conull set for all these choices, or simply use
nilsequence means if there are no positions left.
At each such point integrate the polynomial parameters
by bounded convergence. Taking sections on the extension
and combining the countably specified pieces and their
finitely many progressions proves the result upstairs.
Since the original readings are functions of $w$ alone,
this proves the theorem.
\end{proof}

\subsubsection{Periodicity only at the removed positions}
\label{pf:sec:tailcompletion}

The other shifts need not act periodically on the original
tail. We give the additional argument, retaining simultaneous
weights in the hypothesis for the remaining positions. This
matters because the scalar polynomials below can depend on
the original tail point.

\begin{theorem}\label{pf:thm:tailcompletion}
For a stationary circle field $w$ and an additive height
$\ell:\mathbb Z^k\to\mathbb R$ put
\[
             \mathcal T_0=\bigcap_{m\ge1}
                     \sigma(w(g):\ell(g)\le-m)
\]
with completions. Let $I$ be a nonempty subset of
$\{1,\ldots,k\}$ such that for every $i\in I$ the height
$\ell(e_i)$ is different from zero and from every other
$\ell(e_j)$, $1\le j\le k$, $j\ne i$. Assume that $S_i^b$
fixes $\mathcal T_0$ pointwise modulo null sets for every
$i\in I$, for some common integer $b\ge1$.
Put $J=\{0,\ldots,k\}\setminus I$, $e_0=0$, $d_0=0$.

Suppose on standard probability spaces the moving endpoint
averages for the indices in $J\setminus\{0\}$ with degrees
$d_j$ converge almost surely simultaneously against all
nilsequence weights, for each fixed choice of the data.
Then so do the averages of $e(L_n^C(w))$. In particular
this applies when one moving position remains with arbitrary
degree, or two remain with degree zero.
\end{theorem}

For one position use Theorem~\ref{mp:thm:movingpoly} combined with Theorem~\ref{pg:thm:allupgrade} (for a single moving position)
with only the common base and a moving polynomial, and for
two ordinary positions use \cite[Theorem~29]{PS}. With no
remaining moving positions use existence of nilsequence means.

\begin{proof}
Use the free lattice lift $B(A)u=w$, the group
$K=\ker B(A)$ and the vertex polynomials $P_j(n,A)$
of the preceding reduction. Thus $S_j$ also denotes the
shift of $u$, and with $A_0=1$, $S_0$ the identity,
\[
     \sum_{j=0}^k (P_j(n,A)u)(ne_j)= L_n^C(w),\qquad n\ge0 .
\]
For $v\in K$ the left side with $v$ in place of $u$ is zero.
The polynomial character identity on $K$ holds for all
integer $n$ as well. Indeed the sum is killed by the monic
recurrence $\prod_{j=0}^k(E-A_j)^{d_j+1}$, with $E$
advancing $n$ and with invertible constant operator, so
zero propagates backwards.

Write $\mathcal T$ for the lifted tail. We recall the
parts of the reduction that do not use periodicity on $J$.
The $K$-invariant part of $\mathcal T$ is the pullback of
$\mathcal T_0$ by the height argument for characters.
Projection at the isolated positions replaces the factors
$\chi_{P_i(n,A)}$ by their conditional expectations onto
$\mathcal T$ before evaluation at $S_i^n u$. Here
$\chi_P(u)=e((P(A)u)(0))$. This replacement is simultaneous
for nilsequence weights, by the same martingale word estimate
and the conditional mean-square bounds. These facts use only
the height separation for the positions being removed.

\paragraph{The support at the starting point.}
For clarity, at each restricted character $\gamma$ on $K$
use the essential union of the supports of tail eigenfunctions
of that character for translations by $K$. It lies in
$\mathcal T_0$ by invariance. On that set choose one unit
representative by normalizing on disjoint first occurrences
from a countable covering family. Products and conjugates
show that the available characters form a subgroup at
almost every point, simultaneously for the countably many
characters used here. The projection of each $\chi_P$ is
zero outside the corresponding support.

Fix an initial residue $a_0$ modulo $b$. On $n=bl+a_0$
move the initial translate $S_i^{a_0}$ inside each
projected factor, so the new character is that of
$\chi_{A_i^{a_0}P_i(bl+a_0,A)}$. Its availability at
$S_i^{bl}u$ is the same as at $u$, since the support lies
in $\mathcal T_0$. At a fixed starting point, this polynomial
in $l$ modulo the subgroup of available characters either
vanishes at at most $d_i$ integers or has periodic zeros.
Indeed interpolation at $d_i+1$ distinct zeros annihilates
its coefficients by the absolute determinant of the binomial
evaluation matrix, giving a period by binomial translation.

Consequently it suffices to treat countably many progressions
$n=ql+a$ with $b\mid q$ and $0\le a<q$, on the event $B_*$
where all the characters of the polynomials
\[
             \chi_{A_i^a P_i(ql+a,A)},\qquad i\in I ,
\]
are available for every integer $l$. More explicitly, first
refine in the variable $l$ on the progression modulo $b$,
using a common period at each point. Moving the further
initial translate inside does not change availability since
this translate is a multiple of $b$. Here one uses that
shifts transport the corresponding character supports by
conjugation of the $K$ action. Outside the retained residues
a projected product is zero, except at finitely many terms.
All events $B_*$ belong to $\mathcal T_0$, hence are fixed
by the removed $S_i^q$. They need not be invariant under
the remaining shifts.

Fix $q,a$. On $B_*$ choose unit tail eigenfunctions for
the binomial coefficients in $l$ of each indicated character,
which are available by finite differences. Multiplying
their binomial powers gives $e(H_{i,l})$ with $H_{i,l}$ a
tail-measurable circle polynomial in $l$ of degree at most
$d_i$. Extend its coefficients by zero off $B_*$.
Writing $T_j=S_j^q$, the product of the projected factors
at the removed positions on $B_*$ is
\[
     e(W_l(u))\prod_{i\in I} c_{i,l}(u),\qquad
     W_l=\sum_{i\in I} H_{i,l}\circ T_i^l ,
\]
where
\[
 c_{i,l}=\mathbb E\left[
       \chi_{A_i^a P_i(ql+a,A)}e(-H_{i,l})
                       \,\middle|\,\mathcal T_0\right].
\]
Indeed on $B_*$ the product inside the expectation has
trivial character, so its projection onto $\mathcal T$
is already measurable on $\mathcal T_0$. This projection
is fixed by $T_i$. Each $c_{i,l}(u)$ is a mixture of scalar
polynomial phases in $l$ with one probability kernel for
all $l$, by conditioning the finite list of coefficients.

\paragraph{A group of arrays.}
Put $\Gamma=\mathbb Z^{J\setminus\{0\}}$,
$T^g=\prod_{j\in J\setminus\{0\}}T_j^{g_j}$.
Work on $\mathbb T^{\Gamma\times\mathbb Z}$ with shifts
$D_j$ in the coordinate of $g$ indexed by $j$, $D_0=1$,
and $E$ in the time coordinate $l$. For $v\in K$ form
the array
\[
        X_v(g,l)=\sum_{i\in I}
           (P_i(ql+a,A)\, T^g v)((ql+a)e_i) .
\]
Take the closed subgroup $\mathcal L$ generated by the
arrays $X_v$ and \emph{all their time translates}.
It is also stable under every transverse shift in both
directions since $K$ is invariant. Every member is killed by
\[
                      \mathcal R=\prod_{j\in J}(E-D_j)^{d_j+1}.
\]
In fact by the identity on $K$ each $X_v$ is the negative
sum of the analogous remaining terms. For the $j$th of
these terms a time step advances the reading by $q e_j$
and a transverse step $D_j$ advances it by the same amount.
Each difference therefore lowers the polynomial degree.

\paragraph{Completion of the specified rows.}
Let $M=\sum_{i\in I}(d_i+1)$. For each $u$ prescribe on
every row $g$ with $T^g u\in B_*$ the values
\[
                X(g,l)=((E-1)^M W)_l(T^g u)
                    \qquad(l\in\mathbb Z).
\]
Almost surely these prescriptions admit a completion
$X\in\mathcal L$. To prove this, take any finitely
supported integer array $m_{g,l}$ annihilating $\mathcal L$
as a character. Let $B_m$ be the event that its entire
support is on prescribed rows. Then $B_m\in\mathcal T_0$
and it is fixed by each $T_i$, $i\in I$.
For every integer $s$ consider the circle function
\[
      Z_s(u)=\mathbf1_{B_m}(u)\sum_{g,l} m_{g,l} W_{l+s}(T^g u).
\]
It is tail-measurable and invariant under $K$.
Indeed on $B_m$ the change under translation by $v\in K$
is $\sum_{g,l}m_{g,l}X_v(g,l+s)=0$. This is the reason for
including all time translates in $\mathcal L$.
Thus $Z_s$ belongs to $\mathcal T_0$ and is fixed by all
$T_i$, $i\in I$. On the other hand, as a sequence in $s$,
$Z_s$ is killed by $\prod_{i\in I}(E-T_i^*)^{d_i+1}$,
where $T_i^*$ is composition with $T_i$. This follows term
by term from the displayed formula for $W$ and invariance
of $B_m$ under those shifts. On $Z$ this operator equals
$(E-1)^M$. Evaluating at $s=0$ now shows that the
prescriptions satisfy the chosen character relation
on $B_m$. All relations are covered simultaneously by
countability. On each finite set of prescribed coordinates,
characters separate points modulo the compact image of
$\mathcal L$ in that finite torus, so a matching element
exists. Compactness gives a completion on all prescribed rows.

Adjoin $X$ with uniform probability on the coset of
completions. These conditional laws are measurable.
Indeed condition first on the prescribed entries among a
fixed finite list. For each pattern of present entries the
Haar coset law varies continuously with the admissible values,
by translation on the compact group modulo the fixed kernel.
Along increasing lists the laws converge weakly to the
required law. Any limit is supported on the intersection
and invariant under its stabilizer, which characterizes the
uniform law there. These laws transport under each $T_j$,
$j\in J\setminus\{0\}$, by the corresponding shifts of $X$,
since the prescription at $T_j u$ is the shifted prescription
at $u$. This gives commuting probability lifts of the remaining
maps. No lift of a removed map is needed.

\paragraph{Recovering the remaining endpoints.}
Choose a sequence $Y_l$ of circle functions on this extension
with $(E-1)^M Y_l=X(0,l)$, matching $W_0,\ldots,W_{M-1}$
as initial conditions. This monic recurrence defines $Y_l$
for $l\ge0$. On $B_*$ it equals $W_l$ there at every time.
Since $\mathcal R X=0$ and spatial shifts at row zero
are implemented by the lifted remaining maps, $Y$ is
annihilated by $(E-1)^M\prod_{j\in J}(E-T_j^*)^{d_j+1}$
using the lifts. Apply the same formal partial fraction
argument as for Theorem~\ref{wf:thm:simplexweights} to this
recurrence. Its generating series has numerator of degree
strictly below the order, and clearing denominators and
solving on a further free lattice extension gives a polynomial
at the starting point and polynomials of degrees at most
$d_j$ at the remaining moving endpoints. If there are no
remaining shifts, ordinary binomial summation alone suffices.

Combine with the original remaining factors on the progression.
The scalar mixtures $c_{i,l}$ and the initial polynomial
give only polynomial phase weights at each start, and
restriction of a nilsequence to a progression is a nilsequence.
Thus on a single conull set the assumed simultaneous
convergence applies to every parameter of the scalar mixtures.
Bounded convergence in those parameters and taking sections
over the extensions give convergence on $B_*$.
Intersect the conull sets for countably many progressions
and reassemble the finitely many needed at each point.
This proves the assertion.
\end{proof}

\subsubsection{Simultaneous projection onto intersections of pasts}
\label{pf:sec:tailintersection}

Use the moving endpoint notation from the start of Appendix~\ref{app:past} with $|f_i|\le1$,
$p_i=(p_{i,l})_{l=1}^{d_i}$, and the following setup.
An increasing filtration $\mathcal F_{i,s}$ indexed by real
$s$ is carried by composition with $S^g$ to
$\mathcal F_{i,s+\ell_i(g)}$, with additive height $\ell_i$
separating position $i$ from all the other vertices including
zero. Its remote past is $\mathcal T_i=\bigcap_{m\ge1}
\mathcal F_{i,-m}$. The conditional atom sum for a given past
is the conditional expectation of $F_{i,n}$ restricted inside
the expectation to the event that $p_i$ is an atom of its
conditional law given that past. The prescribed lists are
nonempty finite sets of deterministic words of length $N$
in the closed unit disk with logarithmic cardinality $o(N)$.
For a word indexed from zero to $N-1$, omit the term at
zero and pad the word by zero at $N$ to use the convention
in Theorem~\ref{wf:thm:atomendpoint}. This changes the mean by at most
$1/N$ with unit bounds.

At each moving position $i$ of Theorem~\ref{wf:thm:atomendpoint}
allow any nonempty collection of the filtrations in that
theorem, with a separate height for each filtration. We also
allow negative $\ell_i(e_i)$ with the same separation, as
in the proof of Theorem~\ref{pf:thm:isolatedvertices}. The
original pair $(p_i,f_i)$ must be measurable at level zero
of each of its filtrations. An arbitrary fixed shift of the
filtration levels is allowed. Let $\mathcal D_i$ be the
intersection of the corresponding completed remote pasts.
Every $\mathcal D_i$ is invariant under the whole lattice.

\begin{theorem}\label{pf:thm:tailintersection}
Replacing each endpoint input by its conditional atom sum
before evaluating at the moving point changes the averages by
a quantity tending to zero almost surely, uniformly over the
prescribed lists of weights. This holds with
$\mathcal D_i$ in place of $\mathcal T_i$ at every position.
One may also use the full conditional expectation
$\mathbb E(F_{i,n}\mid\mathcal D_i)$ there. Both versions
hold for the prescribed lists and, on a common conull set,
against all nilsequences.
\end{theorem}

\begin{proof}
We use the single-position replacement by a full conditional
expectation proved for one past above, including the
simultaneous weights from Theorem~\ref{pf:thm:isolatedvertices}.
An issue in iterating it is that the new coefficients need
not be measurable through any bounded level of the next
filtration. We keep the original coefficients on a second copy.

\paragraph{Finite products by a joining.}
Write $P$ for conditional expectation onto any one of the
remote pasts at a fixed position $i$. Its probability kernel
commutes with the lattice action. Indeed its algebra is
invariant in both directions and uniqueness of conditional
expectations gives the assertion on a countable determining
class of functions and all lattice shifts. Work on standard
Borel models with completions throughout.
Any finite product $L=P_1\cdots P_r$ is thus a probability
kernel with the same equivariance and invariant marginal
$\mu$. The empty product is the identity kernel.

Choose independently for each position such a product $L_j$.
Given $x$ draw $x_j$ independently with laws $L_j(x,\cdot)$.
The diagonal lattice shifts preserve this joint law by
equivariance. At position $j$ use the original $F_{j,n}$ on
$x_j$. At position $i$ apply one more single-past projection
$P$ using the filtration pulled back from $x_i$ alone. Its
input is adapted by assumption, and the other positions
are allowed to use their own copies without conditioning
the distinguished filtration on those copies. The full
conditional expectation at $i$ is precisely $P F_{i,n}$
on $x_i$ by the marginal law.

Now integrate the differences given $x$. Conditional
independence and equivariance give, before the extra step,
\[
                   \prod_j (L_j F_{j,n})(S_j^n x)
\]
and after it the same expression with $L_i P$ at position
$i$. These identities hold at all times on a common conull
set. For the lists, bound the maximum after integration by
the integral of the maximum and apply bounded convergence.
For nilsequences, almost every conditional law gives full
measure to the simultaneous conull set, and bounded
convergence applies there for each weight. Thus one can
append $P$ to any finite product. This proves replacement
by arbitrary finite products by telescoping.

\paragraph{Approximating the intersection.}
For each $i$ there are finite products $L_{i,m}$ converging
strongly on $L^2$ to conditional expectation onto
$\mathcal D_i$. We recall the projection argument of
\cite[Theorem~27]{PS}. Separability reduces the intersection
to a countable one by taking the closed span of the orthogonal
complements. For a finite list of orthogonal projections
with product $Q$, the sum of squared changes in the cycle
on $Q^n f$ is $\|Q^n f\|_2^2-\|Q^{n+1}f\|_2^2$.
Thus $Q^n(1-Q)f$ tends to zero. The orthogonal complement
of the range of $1-Q$ is the common fixed space, by the
equality case for contraction by the projections in reverse
order. This proves strong convergence of the powers by
density. Increase the finite list, use reverse martingale
convergence and diagonalize on a dense sequence of tests.

\paragraph{Passing to the limit for moving phases.}
Suppress $i$ and write $L_m=L_{i,m}$, $S=S_i$,
$\mathcal D=\mathcal D_i$. Set
\[
 \mathbf v(n)=\left(\binom nh\right)_{h=1}^{d_i},\qquad
 W(u)=\lim_{N\to\infty}\frac1N\sum_{n=1}^N e(u\cdot\mathbf v(n))
                   \quad(u\in\mathbb T^{d_i}).
\]
The proof of Theorem~\ref{wf:thm:atomendpoint} gives existence and finiteness
of $\{u:|W(u)|\ge\epsilon\}$ for each $\epsilon>0$.
For degree zero the domain is a singleton and $W=1$.
Each $L_m$ fixes and commutes
with multiplication by bounded $\mathcal D$-measurable
functions. We prove
\[
 \int\limsup_N\frac1N\sum_{n=1}^N
       |(L_m F_n-G_n)(S^n x)|\,d\mu(x)
                                      \longrightarrow0
                     \qquad(m\to\infty),
\]
where $G_n$ is the conditional atom sum for $\mathcal D$.

First let $U_n=\mathbf1_E f e(p\cdot \mathbf v(n))$, where $E$ is
the event that $p$ is outside the atoms of its law given
$\mathcal D$. Take two independent draws given $x$ with
law $L_m(x,\cdot)$ and record $(\mathbf1_E,f,p)$ on each.
The resulting pair law after averaging $x$ converges weakly
to the corresponding pair law over $\mathcal D$: on products
of continuous functions of the two triples this is precisely
strong convergence of $L_m$ on the individual tests followed
by Cauchy--Schwarz. For each $m$, the means of
$|(L_m U_n)(S^n x)|^2$ converge almost surely by the
auxiliary uniform variable argument with
Theorem~\ref{mp:thm:movingpoly} in Theorem~\ref{wf:thm:atomendpoint}.
In that argument only the existence of a measurable
probability kernel is needed. The integral of the limit is
the pair integral with the scalar polynomial mean $W(p-p')$,
multiplied by the two marked amplitudes, one conjugated.
It tends to zero since every positive absolute superlevel
of $W$ is finite, and the limiting pair law with both flags
one assigns zero mass to each specified coefficient difference.
This is exactly the closed-set bound in the nonatomic part
of that theorem. Cauchy--Schwarz gives the required absolute
error estimate for $U_n$.

For a conditional atom $v(x)$ take
$f_v=f\mathbf1_{\{p=v(x)\}}$ on its domain and zero elsewhere.
Then
\[
    L_m(f_v e(v\cdot \mathbf v(n)))=(L_m f_v)e(v\cdot \mathbf v(n)).
\]
Birkhoff bounds the integrated limiting error for this
atom by $\|L_m f_v-\mathbb E(f_v\mid\mathcal D)\|_1$,
which tends to zero. After truncating the enumeration,
the unused atomic terms on both sides are bounded by
$L_m$ and the final conditional expectation applied to
the unused indicator. Their integrated limiting costs are
bounded by twice the mass of that indicator, uniformly in
$m$, by preservation of $\mu$. This proves the estimate.
The nonatomic argument with the limiting kernel itself
also permits the full conditional expectation.

Finally all factors have modulus at most one, so sum these
bounds over positions. Take a subsequence with summable
integrated limiting errors and use the replacement already
proved for each finite product. The limiting errors control
all disk weights, giving both assertions after rescaling.
\end{proof}

\subsubsection{A common action on the original tail}
\label{pf:sec:commonaction}

\begin{theorem}\label{pf:thm:commonaction}
Suppose the $k+1$ heights in Theorem~\ref{pf:thm:isolatedvertices}
are all distinct. Instead of periodicity suppose merely that
the restrictions of $S_1^b,\ldots,S_k^b$ to the original
tail $\mathcal B$ coincide for some integer $b\ge1$.
Then for every fixed integer-valued site polynomial $C$,
the averages of $e(L_n^C(w))$ converge almost surely
simultaneously with every nilsequence weight.
\end{theorem}

For instance the field may be generated by reading a measurable
function of $R^{\sum_i g_i}x$ and an independent site variable
at $g$, where $R$ is any probability automorphism and the
site variables form an iid field independent of $x$. Indeed
the original tail pulls back inside the algebra of $x$ by
independence of the site variables. This follows by testing
against products of functions of $x$ and centered cylinder
functions of the independent variables. Every coordinate
shift acts by $R$ on that algebra.

\begin{proof}
We may assume $C\ne0$. Use the lift, the group $K$,
the original and lifted tails $\mathcal B,\mathcal T$,
and the supports $B_\gamma$ and subgroups $\Lambda(u)$
from Theorem~\ref{pf:thm:isolatedvertices}. Put $U=S_1$ and
$V_j=S_j U^{-1}$ for every $0\le j\le k$, in particular
$V_0=U^{-1}$. The maps $V_j^b$ for $j>0$ fix $\mathcal B$.
Project all moving factors onto $\mathcal T$ as in that
proof. This step uses only the distinct heights. Ignore
the original fixed initial factor until the end.
Write $F_{j,n}=\mathbb E(\chi_{P_j(n,A)}\mid\mathcal T)$.
We must handle
\[
                 \prod_{j=1}^k F_{j,n}(V_j^n y),
                           \qquad y=U^n u.
\]

\paragraph{Supports at a moving point.}
Apply the progression argument at $y$ with relative shifts
$V_j$ in place of $S_j$. In detail, on $n=bt+r$ test
membership in $\Lambda(y)$ of the characters on $K$ of
$\chi_{P_j(bt+r,A)}\circ V_j^r$, $j>0$. These are
polynomials in $t$ of degree at most $d_j$.
The membership tests are necessary for a nonzero product
at $y$ by invariance of each support under $V_j^b$.
As before, the tests at a fixed $y$ hold together either
at only finitely many $t$ or on a periodic set of $t$.
Use a countable $\mathcal B$-measurable partition recording
the finite exceptions or the periods and allowed residues.

It is legitimate to work one piece at a time even though
$y$ moves. The cost of omitting all but finitely many pieces
is bounded by an ordinary $U$ average of the omitted indicator.
The limiting cost tends to zero almost surely by Birkhoff
and monotone convergence as the finite list increases.
On a piece with only a fixed finite list of exceptional
times there are at most those terms. On any other piece
we need only finitely many progressions $n=ql+a$, $b\mid q$.
We fix one such progression and one piece $B_*$, inserting
its indicator at $y$. As before, the additional initial
translate from $r$ to $a$ does not change availability.
The piece is invariant under $V_j^q$ for all $j>0$.

Use the unit representatives of the binomial coefficients
of the admitted characters at $j>0$, now for
$\chi_{P_j(ql+a,A)}\circ V_j^a$. The same calculation gives
on $B_*$
\[
 \prod_{j=1}^k F_{j,ql+a}(V_j^{ql+a}y)
      =e(W_l(y))\prod_{j=1}^k c_{j,l}(y),\qquad
 W_l=\sum_{j=1}^k H_{j,l}\circ V_j^{ql}.
\]
Here $H_{j,l}$ has tail-measurable coefficients and degree
at most $d_j$ in $l$, and $c_{j,l}$ is a mixture of scalar
polynomial phases of that degree, with the mixing law
measurable on $\mathcal B$. In fact it is the conditional
expectation over $\mathcal B$ of
$(\chi_{P_j(ql+a,A)}\circ V_j^a)e(-H_{j,l})$.
These mixtures are evaluated at the moving point $y$.

\paragraph{Restoring the initial character.}
Let $\gamma_0=\chi_{P_0}|_K$, independent of time.
By \eqref{pf:eq:isolatedpartial} and composition with $U^{-n}$,
the character of $e(W_l)$ on $B_*$ is
$-\gamma_0\circ U^{-ql-a}$ in additive notation.
Consequently $U^{-ql-a}y\in B_{\gamma_0}$ almost surely
on $B_*$ for every $l\ge0$. Indeed the conjugate unit
representative supported on $B_*$ transported to this
image has character $\gamma_0$. Choose a circle function
$G$ with $e(G)$ representing $\gamma_0$ on $B_{\gamma_0}$,
putting $G=0$ off that support. On $B_*$ the functions
\[
                      Y_l=W_l+G\circ U^{-ql-a}
\]
are thus $\mathcal B$-measurable by $K$-invariance.
Use zero extensions of $H_{j,l}$ off $B_*$.

Write $T=U^q$, $T^*$ for composition with $T$ and $D_j$
for composition with $V_j^q$. Set
$M=\sum_{j=1}^k(d_j+1)$.
The product of $(E-D_j)^{d_j+1}$ over $j>0$, with $E$
advancing $l$, kills $W_l$ and acts as $(E-1)^M$ on $Y_l$
on $B_*$. This last statement uses only invariance of the
piece under the relative shifts, not under $T$.
Consequently on the piece
\[
      (E-1)^M Y_l=J\circ T^{-l},\qquad
      J=\prod_{j=1}^k\big((T^*)^{-1}-D_j\big)^{d_j+1}
                                                 (G\circ U^{-a}).
\]
This identity requires no invariance of $J$.

On an extension of $T$ alone solve
$((T^*)^{-1}-1)^M H=J$ for a circle function $H$, using
the one-dimensional lattice equation after clearing the
negative powers. With the same notation for the lift and
pullbacks, it follows that
\[
                   Y_l=H\circ T^{-l}+P_y(l)\quad\text{on }B_*,
\]
where $P_y$ is a polynomial of degree below $M$ with
measurable coefficients on the extension. Indeed at each
point of this piece the difference has vanishing $M$th
time difference. Take coefficients by differencing at zero
and extend by zero elsewhere.

\paragraph{One moving map.}
Use $y=T^l y_0$ on the extension, with $y_0$ lying above
$U^a u$. The two terms $H(T^{-l}y)$ and $G(U^{-ql-a}y)$
(the latter read downstairs) now have fixed initial values.
The remaining term, with the indicator, is
\[
       \mathbf1_{B_*}(T^l y_0)e(P_{T^l y_0}(l))
                                  \prod_{j=1}^k c_{j,l}(T^l y_0).
\]
Realize each mixing law by a measurable function of the
point and a fresh uniform parameter, using independent
parameters between positions. Keep the parameters fixed
under $T$. Before averaging them out, this gives a single
moving polynomial phase with a bounded observation on a
standard probability system. Apply Theorem~\ref{mp:thm:movingpoly} combined with Theorem~\ref{pg:thm:allupgrade}
with equal maps as in Theorem~\ref{pf:thm:isolatedvertices}.
Almost every starting point upstairs gives a full-measure
set of parameters on which convergence holds simultaneously
for all nilsequences. Integrating at each such point by
bounded convergence retains this conclusion. Taking sections
over the lift, then undoing $U^a$, gives it at almost every
original point, since restriction of a nilsequence to the
progression is a nilsequence. The countable partition and
the tail estimate above finish the proof.
\end{proof}

\subsection{Combining vertices with common motion}\label{pf:sec:collapsed}

Fix a nonempty $I\subseteq\{1,\ldots,k\}$ and put
$J=\{0,\ldots,k\}\setminus I$, $d_0=0$. Assume a nonempty
collection of additive heights, each isolating every vertex
in $I$ as in Theorem~\ref{pf:thm:isolatedvertices}. The
remaining heights need not be distinct. Use the intersection
\[
       \mathcal B_*=\bigcap_\ell\bigcap_{m\ge1}
                         \sigma(w(g):\ell(g)\le-m)
\]
of the completed pasts. Write $M=\sum_{i\in I}(d_i+1)$.

\begin{theorem}\label{pf:thm:collapsed}
If all $S_i^b$ for $i\in I$ agree on $\mathcal B_*$
for some integer $b\ge1$, the following implication holds.
Suppose the moving endpoint assertion on standard probability
spaces, simultaneously with all nilsequence weights, holds for
\[
    \text{one position of degree at most }M-1
         \quad\text{and the positions }j\in J\setminus\{0\}
         \text{ of degrees at most }d_j .
\]
Then the simplex averages for this field and $C$ converge
almost surely simultaneously with all nilsequence weights.
If the common action on $\mathcal B_*$ is the identity, the
position of degree at most $M-1$ may be dropped entirely.
\end{theorem}

For example, for constant site weight one, two coinciding
actions on the common past replace two isolated moving vertices
by one vertex with a moving linear phase. This implication
still has an endpoint hypothesis. If all moving vertices are
combined, no further assumption is needed by Theorem~\ref{mp:thm:movingpoly} combined with Theorem~\ref{pg:thm:allupgrade}
with equal maps.

\begin{proof}
Use the lift of \eqref{pf:eq:isolatedpartial}. Write
$\mathcal T_*$ for the corresponding intersection of pasts
of $u$. Its $K$-invariant part is exactly the pullback of
$\mathcal B_*$ by the individual height argument and the
fact that pullback by a probability factor preserves these
intersections modulo null sets. Indeed a function belonging
to all the pullbacks has representatives downstairs which
are all equal as elements of $L^2$ for a bounded function.
Theorem~\ref{pf:thm:tailintersection} replaces the factors at
positions in $I$ by
$F_{i,n}=\mathbb E(\chi_{P_i(n,A)}\mid\mathcal T_*)$
before evaluation at $S_i^n u$. At each height the finite
coefficient supports permit a fixed shift of the levels.
Use the full filtration for the unchanged moving positions.
These are precisely the properties of the lifted past used
in Theorem~\ref{pf:thm:tailcompletion}, proving the identity
case of the present theorem.

\paragraph{Changing the reference point.}
Choose $r\in I$, put $U=S_r$ and $V_j=S_j U^{-1}$
for $0\le j\le k$. As in Theorem~\ref{pf:thm:commonaction},
put $y=U^n u$. Now only the maps $V_i^b$ for $i\in I$ need
fix $\mathcal B_*$. Use its countable partition argument
for those $i$ alone. Thus on each of countably many pieces
$B_*\in\mathcal B_*$ we have only finitely many progressions
$n=ql+a$ to consider, with $b\mid q$ and $0\le a<q$.
The exceptional finite time lists on other pieces and the
tails of the partition are handled by Birkhoff along $U$,
exactly as for the full set of moving vertices.
Each piece used on a progression is fixed by every
$T_i=V_i^q$ for $i\in I$. On this piece,
\[
      \prod_{i\in I} F_{i,ql+a}(V_i^{ql+a} y)
             =e(W_l(y))\prod_{i\in I}c_{i,l}(y),\qquad
            W_l=\sum_{i\in I} H_{i,l}\circ T_i^l .
\]
Here $H_{i,l}$ and the mixtures $c_{i,l}$ come from
the admitted characters on the piece as before, with
polynomial degrees at most $d_i$. Use all integer $l$
for the character identities. Neither $B_*$ nor the
mixtures need be invariant under $U$.

\paragraph{Completion including the initial vertex.}
This time $T_j=V_j^q$ for $j\in J$ includes $T_0=U^{-q}$.
Give it its own row coordinate, so
$\Gamma=\mathbb Z^J$ and $T^g=\prod_{j\in J}T_j^{g_j}$.
On arrays in $\mathbb T^{\Gamma\times\mathbb Z}$ let $D_j$
shift the corresponding coordinate and $E$ shift time.
For $v\in K$ put
\[
 X_v(g,l)=\sum_{i\in I}
   (P_i(ql+a,A)V_i^{ql+a}T^g v)(0).
\]
These arrays are killed by $\prod_{j\in J}(E-D_j)^{d_j+1}$.
Indeed apply \eqref{pf:eq:isolatedpartial} on $K$ to
$U^{-ql-a}T^g v$, using its extension to negative times
by the invertible constant coefficient of the recurrence.
Thus $X_v$ is minus the analogous sum over $J$. Each
forward time shift in the $j$th summand advances its point
by $T_j$, so each difference lowers its degree.

As in Theorem~\ref{pf:thm:tailcompletion}, use the closed
subgroup generated by these arrays and all their time
translates. Prescribe $((E-1)^M W)_l(T^g y)$ on rows
with $T^g y\in B_*$. To check the argument still applies,
a character relation $m$ supported on prescribed rows gives
\[
 Z_s(y)=\mathbf1_{B_m}(y)\sum_{g,l} m_{g,l}W_{l+s}(T^g y),
 \quad B_m=\{y:T^g y\in B_*\text{ if some }m_{g,l}\ne0\}.
\]
The event $B_m$ is fixed by all $T_i$ for $i\in I$,
including after the changes of row coordinates. The change
in the sum under $v\in K$ is its pairing with a time translate
of $X_v$, hence zero. Thus $Z_s$ belongs to $\mathcal B_*$
and the recurrence $\prod_{i\in I}(E-T_i^*)^{d_i+1}$,
where the star denotes composition, acts on it by $(E-1)^M$.
It kills $Z$ by the formula for $W$. This proves compatibility.
The same compactness and conditional Haar construction now
gives commuting lifts $\widehat T_j$, $j\in J$, and the
completed sequence $Y_l$ agreeing with $W_l$ on $B_*$,
annihilated by
\[
            (E-1)^M \prod_{j\in J}(E-\widehat T_j^*)^{d_j+1}.
\]
Matching the initial conditions on a further extension
as in Theorem~\ref{pf:thm:isolatedvertices} gives
\[
       Y_l=P_y(l)+\sum_{j\in J} P'_{j,\widehat T_j^l y}(l)
\]
where now $y$ denotes a point on this extension. The
degree of $P$ is at most $M-1$ and that of $P'_j$ at
most $d_j$. In the formal determinant the root $1$
is separate from the indeterminate at index zero.

\paragraph{Returning to the given averages.}
Take the starting point $y_0$ above $U^a u$ and evaluate at
$y=\widehat T_0^{-l}y_0$ above $U^{ql+a}u$. The $j=0$
term in $Y_l$ is fixed at $y_0$ and has degree zero.
Each other $j\in J$ now reads at
$(\widehat T_j\widehat T_0^{-1})^l y_0$, above
$S_j^{ql}U^a u$. Its original unprojected phase combines
at this same position by precomposing the original
coefficients downstairs with $V_j^a$ and using time $ql+a$.
The total degree there is at most $d_j$.
At the new position $\widehat T_0^{-1}$ use the piece
indicator and $P_y(l)$. Also sample each $c_{i,l}(y)$
with an independent uniform parameter fixed under all
the maps. These extra polynomial phases at this position
have degrees $d_i\le M-1$. All maps being used commute.
Apply the asserted endpoint result and then integrate
the parameters by bounded convergence on almost every
section, simultaneously for nilsequences as above.
The fixed initial factor can be restored. Taking sections
over $U^a u$, undoing this translation and reassembling
the partition proves the theorem.
\end{proof}

\subsubsection{A converse by counting the fibers}
\label{pf:sec:collapseconverse}

Fix nonnegative integers $d_i$ and take the site polynomial
\[
                  C(g)=\prod_{i=1}^k\binom{g_i+d_i}{d_i}.
\]
This includes $C=1$ when all $d_i=0$. For any nonempty
$I\subseteq\{1,\ldots,k\}$ let $M=\sum_{i\in I}(d_i+1)$.

\begin{theorem}\label{pf:thm:collapseconverse}
For this $C$, the following three assertions are equivalent.
In each assertion convergence is almost sure, simultaneously
against all nilsequences for each fixed choice of data.
\begin{enumerate}
\item The moving endpoint assertion holds on standard probability
spaces with one position of degree at most $M-1$ and the
other positions $j\notin I$ of degrees at most $d_j$.
\item The simplex averages converge for every stationary
circle field satisfying the common-motion hypothesis of
Theorem~\ref{pf:thm:collapsed} for $I$.
\item The simplex averages converge for every stationary
circle field on which the shifts $S_i$ for $i\in I$ agree
on the entire system.
\end{enumerate}
The first assertion can equivalently allow measurable
probability mixtures of the amplitude and polynomial at
each endpoint, with a common bound on the amplitudes.
\end{theorem}

In particular the ordinary site weight on triples with
two coinciding coordinate shifts on the field tests exactly
one moving linear phase in a pair of commuting maps.
The shifts on the free lattice extension used to read the
simplex need not coincide.

\begin{proof}
Theorem~\ref{pf:thm:collapsed} gives the first implication.
Agreement everywhere implies the common-motion hypothesis
with power one and any height separating all vertices, so
the second assertion implies the third.

More generally partition the coordinates into nonempty
classes $I_1,\ldots,I_s$ and set
\[
    (\pi g)_j=\sum_{i\in I_j}g_i,\qquad
    m_j=\sum_{i\in I_j}(d_i+1).
\]
For any stationary circle field $x$ on $\mathbb Z^s$,
the pullback $w(g)=x(\pi g)$ is stationary on $\mathbb Z^k$
with identical shifts inside each class. At every radius
the simplex reading of $w$ is exactly that of $x$ with
weight
\[
                C'(h)=\prod_{j=1}^s\binom{h_j+m_j-1}{m_j-1}.
\]
Indeed $\pi$ preserves the coordinate sum on the nonnegative
orthant. The sum of the weights on each fiber is the stated
integer, since in class $I_j$ the product of the series
$(1-z)^{-d_i-1}$ is $(1-z)^{-m_j}$.
Use $I$ as one class and separate singletons elsewhere.
The third assertion therefore gives simultaneous convergence
for the weighted simplex test in the lower dimension.
For $s=1$ the desired endpoint assertion already holds
by Theorem~\ref{mp:thm:movingpoly} combined with Theorem~\ref{pg:thm:allupgrade} (for a single moving position).

For $s\ge2$ use the construction of Theorem~\ref{wf:thm:simplexweights}
for $C'$, through the interpolation of pole coefficients.
We detail the passage to simultaneous weights. For fixed
endpoint phases let $F_n$ be their sum evaluated at time
$n$ at their respective moving points. On the constructed
extension with counters of some modulus $m\ge2$, at zero
initial counters the simplex reading at radius $mn+a$ is
$F_n$, $a=m/2$, simultaneously for every $n\ge0$. Only
this progression is needed, so the additional random fields
for the other radii may be omitted.

For any basic nilsequence $b_n$ take a nilsequence $B_t$
equal to $b_n$ at $t=mn+a$ and zero elsewhere.
Indeed by \cite[\S16.3, (37), and proof of Corollary~55]{PS}
a continuous pulse supported in $(0,1)$ applied to $\{t/m\}$
can multiply $b_{\lfloor t/m\rfloor}$, including for
disconnected nilmanifolds. Choose the pulse to be one at
$1/m$ and zero at all other grid values and shift the result
by $1-a$. The weighted average over radii $0\le t<mN$ is
then exactly
\[
                       \frac1{mN}\sum_{n=0}^{N-1} b_n e(F_n).
\]
Use the common conull set for the simplex test and take
sections at the zero counters, an event of positive probability.
The recovered averages converge for every basic weight
on the same set and hence for uniform limits. As in the
cited proof, signs can be absorbed into the constant phases,
and simple approximation recovers arbitrary bounded
amplitudes by taking countably many common conull sets.
This gives the first assertion.

Finally, a mixture at a position of degree bound $d$
has the form
\[
     \int z\,e\left(\sum_{h=0}^d p_h\binom nh\right)
                              d\kappa_y(z,p)
\]
with a probability kernel evaluated at the moving point
$y$. Realize these draws by independent uniform parameters
on an extension, one per position, kept fixed under all
maps. Apply the first assertion to the resulting fixed
measurable functions. Almost every conditional parameter
law given the original point gives full mass to the common
conull set for all weights. Bounded convergence for each
weight there proves the mixture assertion, and point masses
give its converse.
\end{proof}

\subsubsection{When no finite collection of pasts suffices}
\label{pf:sec:manydirections}

For a nonempty family of heights, each separating every
position in $I$ from all the other vertices, the conclusion
of Theorem~\ref{pf:thm:tailcompletion} holds with the intersection
of their original tails in place of the single tail.
Indeed use Theorem~\ref{pf:thm:tailintersection} for the
lifted endpoint projections, taking at each height its own
fixed level offset to cover the finite coefficient supports.
The intersection of the lifted tails is invariant under
the shifts and the kernel translations. Its kernel-invariant
part is precisely the pullback of the intersection of the
original tails, since this holds for each height and
pullback preserves intersections of completed factor
algebras modulo null sets. Thus the argument for supports
and completion applies unchanged. The same observation
applies to Theorem~\ref{pf:thm:commonaction} for a family of
heights separating all vertices.

For each $k\ge2$ there is a stationary field with uniform
circle marginal and with every individual nonzero lattice
shift mixing, such that a countable collection of separating
heights has trivial tail intersection but no finite collection
of nonzero heights has this property. In fact on any finite
intersection no two distinct lattice translations agree,
even after a common positive power. Thus the periodicity
and common-action tests can genuinely need infinitely many
directions.

Choose pairwise nonproportional real linear forms $\ell_j$
on $\mathbb R^k$, $j\ge1$, each with rationally independent
coefficients. On the lattice each is injective and separates
all the vertices. Take independent real stationary Gaussian
processes $X_j$ with covariance
\[
                  \mathbb E X_j(s)X_j(t)=(1-|s-t|)_+ .
\]
Take them centered, for example using unit increments of
independent two-sided Brownian motions. Only countably many
readings are needed. A site $g$ records
$(X_j(\ell_j(g)))_{j\ge1}$ in one circle variable by a
measurable code invertible almost surely. For example apply
the normal distribution function and interlace all binary
digits using a bijection of pairs of positive integers
with positive integers. The independent fair digits give
a uniform marginal and the null ambiguities can be removed
simultaneously at every lattice site. Stationarity follows
from the covariance and independence. In any fixed nonzero
direction, two fixed cylinder tests using finitely many
components and sites become independent under sufficiently
large translations in that direction, since the corresponding
time separations tend to infinity. Approximation gives mixing.

Write $\mathcal X_j$ for all lattice readings of component
$j$. The tail for $\ell_j$ is contained in the join of the
$\mathcal X_i$ for $i\ne j$. In fact a centered cylinder of
component $j$ is independent of its own sufficiently remote
past by the covariance, and the other components are
independent of this whole process. Test against such centered
cylinders times arbitrary bounded functions of the other
components. It follows by independence and approximation
that the intersection of the tails for all $\ell_j$ is trivial.

On the other hand, if a nonzero height $h$ is not proportional
to $\ell_j$, its tail contains $\mathcal X_j$. Choose a real
vector $v$ with $\ell_j(v)=0$ and $h(v)<0$.
There are integers $n_s\to\infty$ and lattice points $u_s$
with $u_s-n_s v\to0$, by taking far apart terms in a
convergent subsequence of the positive multiples of $v$
modulo the lattice and subtracting them. Thus
$h(u_s)\to-\infty$ and $\ell_j(u_s)\to0$.
At each fixed site $g$ the $j$th reading at $g+u_s$
converges in $L^2$ to that at $g$, by the covariance.
The latter is therefore in every past for $h$. Any finite
list of nonzero heights misses infinitely many directions
up to proportionality, so its tail intersection contains
a nontrivial component. No nonzero translation acts trivially
on it by mixing.

In particular for this field all the polynomial simplex
averages converge almost surely simultaneously with all
nilsequences for each fixed site polynomial, by taking all
moving positions in $I$. The countable reduction of the
intersection may also depend on the law. Given a prescribed
countable list of nonzero heights, just one component with
a form chosen outside their directions has trivial tail for
its own height and full tail for every height on the list.

\section{Coincident motions and polynomial degrees in pointwise simplex averages}\label{app:class}

Throughout this appendix, keep the notation of Appendix~\ref{app:past}: fix $k\ge2$ and a nonzero integer-valued polynomial $C$ on $\mathbb Z^k$, write $S_1,\ldots,S_k$ for the coordinate shifts on a stationary circle field $w\in\mathbb T^{\mathbb Z^k}$ (with $e_0=0$ and $S_0=1$), and call $\{1,\ldots,k\}$ the moving indices. The \emph{simplex assertion for $C$} and the \emph{moving endpoint assertion} refer respectively to the weighted simplex averages of $e(L_n^C(w))$ and the moving-phase endpoint averages defined in Appendix~\ref{app:weighted} (Theorem~\ref{wf:thm:simplexweights}) and Appendix~\ref{app:past} (simultaneously against all nilsequences when stated).

\subsection{Counting within classes}
Partition the moving indices into $I_1,\ldots,I_s$ and put
$(\pi g)_j=\sum_{i\in I_j}g_i$.

\subsubsection{Arbitrary polynomials and agreement after powers}
\label{cf:sec:poweredfibers}

For symbolic $m,r=(r_1,\ldots,r_k)$, define
\[
   B(h;m,r)=
       \sum_{\substack{g\in\mathbb Z_{\ge0}^k\\\pi g=h}}
                                  C(r+mg)
       \qquad(h\in\mathbb Z_{\ge0}^s).
\]
This is a polynomial in $h,m,r$. Indeed write
\[
 C(r+mg)=\sum_{\nu}a_\nu(m,r)\prod_i\binom{g_i}{\nu_i},
 \qquad n_j=|I_j|,\quad t_j(\nu)=\sum_{i\in I_j}\nu_i .
\]
Multiplying the one-variable generating series within each
class gives
\begin{equation}\label{cf:eq:fibersum}
 B(h;m,r)=\sum_{\nu} a_\nu(m,r)
            \prod_{j=1}^s
            \binom{h_j+n_j-1}{t_j(\nu)+n_j-1}.
\end{equation}
The right side is integer-valued also at negative integer
arguments by finite differences. Since $B(0;m,r)=C(r)$,
it is nonzero. Put $D_j=\deg_{h_j} B$ with $m,r$ still
symbolic.

\begin{theorem}\label{cf:thm:poweredfibers}
The following assertions are equivalent, both for ordinary
averages and for convergence simultaneously against all
nilsequences.
\begin{enumerate}
\item The simplex assertion for $C$ holds on every stationary
circle field for which, for some positive integer $m$, the
maps $S_i^m$ coincide modulo null sets within each class.
\item The moving endpoint assertion on standard probability
spaces holds for $s$ positions of degrees at most $D_j$.
\end{enumerate}
The first assertion can even be tested at any single
sufficiently large prescribed common power $m$.
\end{theorem}

\begin{proof}
Suppose first that the endpoint assertion holds. On a field
as in the first assertion let $T_j$ be the common powered
map in class $j$. At radius $ml+a$, $0\le a<m$, split
the sites as $r+mg$ with $0\le r_i<m$. For each $r$ put
$f_r(w)=w(r)$ and $c_r=\lceil(|r|_1-a)/m\rceil\ge0$.
The contribution to the additive phase is
\[
       \sum_{\substack{h\ge0\\ |h|_1\le l-c_r}}
                      B(h;m,r)\,f_r(T^h w).
\]
It is enough to handle all sufficiently large $l$.
Use the forward partial fraction construction of
Theorem~\ref{wf:thm:simplexweights} on the $s$ remaining directions.
For each nonzero weight this represents the contribution
as an initial term and polynomial readings at $T_j^{l-c_r}$
on an extension, of degrees at most $D_j$ in $l$.
The construction also works for $s=1$, since the two formal
poles are then $1$ and the reciprocal of the one indeterminate.
Use the same free lattice extension for the finitely many
equations, taking the product of the conditional Haar kernels
over the base. Precompose the coefficient functions by the
corresponding inverse powers of the lifts to read them at
time $l$. Addition of all phases preserves the degree bounds.
Apply the hypothesis, restrict any extra nilsequence to
the progression, take sections and sum over residues.

Conversely, for every sufficiently large $m$ one can choose
a single $r\in\{0,\ldots,m-1\}^k$ attaining all the symbolic
degrees. Pick one coefficient of an $h$-monomial attaining
each $D_j$ and multiply those nonzero polynomials in $m,r$.
The result is nonzero as a polynomial in $r$ for all but
finitely many $m$ and hence is nonzero somewhere on the
residue grid once the side exceeds its degree. Fix such
$m,r$ and take any stationary field $x$ on $\mathbb Z^s$.
Adjoin $k$ independent uniform counters modulo $m$.
The map at index $i\in I_j$ advances counter $i$ and
shifts $x$ by $e_j$ precisely on wraparound. The maps
commute and their $m$th powers agree within each class.
Use the orbit field of the observation equal to $x(0)$ at
counter vector $r$ and zero elsewhere. This is stationary
and inherits those agreements.

At zero initial counters the simplex reading at radius
$ml+|r|_1$ is exactly $L_l^{B(\cdot;m,r)}(x)$ and is
repeated through radius $ml+|r|_1+m-1$. Hence ordinary
convergence transfers directly. For simultaneous weights
extend a basic nilsequence by zero to the first radius
of each block, as in Theorem~\ref{pf:thm:collapseconverse},
allowing a further fixed shift if $|r|_1\ge m$.
A finite initial segment is harmless. The zero initial
counter event has positive probability, so we recover
the lower-dimensional test on one conull set and pass to
uniform limits. For $s\ge2$ the reverse implication of
Theorem~\ref{wf:thm:simplexweights}, using the same zero extension in
the simultaneous case, gives the endpoint assertion.
For $s=1$ use Theorem~\ref{mp:thm:movingpoly} combined with Theorem~\ref{pg:thm:allupgrade} (for a single moving position).
\end{proof}

\paragraph{When the original merged bound is attained.}
For each $j$ one has
\[
 D_j\le n_j-1+\sum_{i\in I_j}d_i .
\]
Equality holds exactly when $C$ has a monomial attaining
all the degrees $d_i$ in this class at once. Indeed the
top total $\sum_{i\in I_j}d_i$ can only come from that
single multi-index within the class. Its coefficient in the
binomial expansion of $C(r+mg)$ is nonzero as a polynomial
in the other variables precisely under the stated condition.
Aggregating the other classes cannot remove it identically,
since we can put all the other $h$ coordinates equal to zero,
leaving the other $r$ coordinates free.

Suppose one merged class satisfies this monomial condition
and all other classes are singletons. Then the equivalence
in Theorem~\ref{pf:thm:collapseconverse} holds for this $C$
with agreement after a common positive power in its third
assertion. Here all three assertions concern convergence
simultaneously against all nilsequence weights. Indeed
Theorem~\ref{pf:thm:collapsed} gives the first implication.
Agreement after powers on the entire field implies common
motion on any intersection of pasts, and the degree
calculation above gives the reverse implication by
Theorem~\ref{cf:thm:poweredfibers}.

For example take $C(g)=g_1-g_2$ and merge the first two
directions. Equal shifts give zero simplex readings, whereas
for powered coincidence the summed weight is
$(r_1-r_2)(h_1+1)$, with the other classes singletons.
This gives degree one. For $C(g)=g_1g_2+g_1-g_2$
the full merged bound of three holds. We make no claim
that smaller degrees for powered coincidence automatically
suffice for the larger class defined by common motion only
on an intersection of pasts.

\subsection{Information from the directional pasts}
We recall the setup of Theorems~\ref{pf:thm:isolatedvertices}--\ref{pf:thm:tailintersection} and~\ref{pf:thm:collapsed}.
Use a nonempty family of additive real heights $\ell$ on
$\mathbb Z^k$ separating the $k+1$ vertices $e_i$, including
$e_0$. On the original space put
\[
 \mathcal B_*=\bigcap_{\ell}\bigcap_{m\ge1}
                 \sigma(w(g):\ell(g)\le-m)
\]
with completion throughout. Write $A_i$ for shift operators,
$A_0=1$, and $A^g=\prod_i A_i^{g_i}$.
Take a nonzero integer polynomial $B$ and Laurent polynomials
$P_i(n,A)$ with integer Laurent coefficients in the binomial
basis in $n$ of degrees at most $d_i$ such that
\begin{equation}\label{cf:eq:isolatedpartial}
 B(A)\sum_{g\ge0,\ \sum g_l\le n} C(g)A^g
           =\sum_{i=0}^k A_i^n P_i(n,A).
\end{equation}
These exist by partial fractions, as in Theorem~\ref{wf:thm:simplexweights}.
Lift the law by Haar probability on solutions $B(A)u=w$.
Write $K=\ker B(A)$ on the full array group,
$\chi_P(u)=e((P(A)u)(0))$, and use the same notation for
shifts on the lift. Write $\mathcal T_*$ for the intersection
of the corresponding pasts of $u$. Its invariant part for
translations by $K$ is precisely the pullback of $\mathcal B_*$
by the proofs of Theorems~\ref{pf:thm:isolatedvertices} and~\ref{pf:thm:collapsed}.

For each character $\gamma$ of $K$ write $B_\gamma$ for the
essential union of nonzero supports of $\mathcal T_*$-measurable
eigenfunctions transforming by $\gamma$ under translations
by $K$. A character is available where this event holds.
The set $\Lambda(u)$ of available characters forms a
subgroup almost surely. The events $B_\gamma$ lie in
$\mathcal B_*$ and admit unit eigenfunctions on them by
countable patching. Composition by a shift transports
both the character and its support. The projected character
$\mathbb E[\chi_P\mid\mathcal T_*]$ vanishes off
$B_{\chi_P|_K}$. The projection theorem
Theorem~\ref{pf:thm:tailintersection} allows these conditional expectations
at all moving vertices before evaluation at $S_i^n u$,
with vanishing error simultaneously for all nilsequences.
The factor at index zero is fixed in time.

\subsubsection{Several classes with separately periodic supports}
\label{cf:sec:periodsupports}

Partition the moving positions into classes $I_1,\ldots,I_s$.
Write $m_j=\sum_{i\in I_j}(d_i+1)$.
Use any nonempty collection of heights each separating all
vertices, with the corresponding original and lifted tail
intersections $\mathcal B_*,\mathcal T_*$ of
Theorem~\ref{pf:thm:collapsed}. Fix the lift in
\eqref{cf:eq:isolatedpartial}. Use the character supports
$B_\gamma$ of Theorem~\ref{pf:thm:isolatedvertices} on
$\mathcal T_*$. These belong to $\mathcal B_*$ as before.
A periodic event is fixed modulo null sets by all shifts
of some scalar sublattice of finite index.

\begin{theorem}\label{cf:thm:periodsupports}
Suppose that for some $b\ge1$ the $S_i^b$ within each class
agree on $\mathcal B_*$. Suppose also that each event
\[
         A_{i,n}= B_{\chi_{P_i(n,A)}|_K},\qquad i>0,\ n\ge0,
\]
is periodic, allowing a different period for each event.
If the moving endpoint assertion with simultaneous nilsequence
weights holds for the $s$ positions of degrees at most
$m_j-1$, the same convergence holds for the simplex field
with weight $C$. This includes the case of a constant subgroup
of available characters, provided the class and endpoint
hypotheses hold.
\end{theorem}

\begin{proof}
Project each moving endpoint onto $\mathcal T_*$ by
Theorem~\ref{pf:thm:tailintersection}. Its value vanishes off
$A_{i,n}$ before evaluation at $S_i^n u$. As usual ignore
the initial factor until the end.

\paragraph{Finite tests for whole progressions.}
For $q\ge1$ and $0\le a<q$ put
\[
     H_{i,q,a}=\bigcap_{l=0}^{d_i}A_{i,ql+a}.
\]
On this event the character belongs to the available subgroup
at all $ql+a$, $l\ge0$, by finite differences. For each point
the set of $n$ with membership is either finite or periodic
by the binomial interpolation argument in
Theorem~\ref{pf:thm:isolatedvertices}, now applied before any
initial shift. Thus the events
\[
   D_{i,h}=\bigcup_{n\ge h}
       \big(A_{i,n}\setminus H_{i,h!,\, n\bmod h!}\big)
\]
decrease to a null set. Indeed the progression through $n$
only shrinks as $h$ increases. In the finite case eventually
no hits remain, and in the periodic case the period divides
$h!$ eventually.

Insert the indicators of $H_{i,h!,\,n\bmod h!}$ at the moving
points. For unit disk weights the error has limiting upper
modulus bounded by the sum of the Birkhoff limits of
$\mathbf1_{D_{i,h}}$ under $S_i$, tending almost surely
to zero as $h$ increases. Fix $h$ and choose a common
multiple $q$ of $h!$, $b$ and periods of the finitely many
events $H_{i,h!,a'}$. At $n=ql+a$ the product of the
indicators is the indicator of the fixed piece
\[
       B_*=\bigcap_{i>0} S_i^{-a} H_{i,h!,\,a\bmod h!}.
\]
This piece belongs to $\mathcal B_*$ and is invariant under
all $q$th powers. Work there with normalized probability
if it has positive measure.

\paragraph{A recurrence on the original intersection.}
Put $T_i=S_i^q$ and write $D_i$ for composition with $T_i$.
All the characters of $\chi_{P_i(ql+a,A)}\circ S_i^a$ on
$K$ are available on $B_*$ by transport of supports, hence
so are their binomial coefficients in $l$.
Choose tail unit representatives exactly as in
Theorem~\ref{pf:thm:isolatedvertices}. The projected product
on this piece becomes
\[
       e(W_l)\prod_{i>0} c_{i,l}\circ T_i^l,\qquad
       W_l=\sum_{i>0} D_i^l H_{i,l}.
\]
Here $H_{i,l}$ is a circle polynomial of degree at most $d_i$
with $\mathcal T_*$-measurable coefficients. Each $c_{i,l}$
is a mixture of polynomial phases of degree at most $d_i$
with law measurable on $\mathcal B_*$. Indeed it is the
conditional expectation of
$(\chi_{P_i(ql+a,A)}\circ S_i^a)e(-H_{i,l})$ given
$\mathcal B_*$. We keep the moving evaluations of these
mixtures.

By \eqref{cf:eq:isolatedpartial} the character of $e(W_l)$
on $K$ is the negative of the time-independent initial
character. Thus $Y_l=W_l-W_0$ is $\mathcal B_*$-measurable.
Writing $E$ for the forward shift in $l$,
\[
        (E-1)\prod_{i>0}(E-D_i)^{d_i+1}Y=0
\]
by differencing the individual terms. On this sequence the
operators $D_i$ agree within each class. Take one map $R_j$
from the $T_i$ in each class. The recurrence therefore has
one fixed root with multiplicity one and formal moving roots
$R_j^*$ of multiplicities $m_j$, where the star denotes
composition. The lattice construction and initial-value
argument of Theorem~\ref{pf:thm:isolatedvertices} give on a
commuting extension of the $R_j$ a representation of $Y_l$
as an initial term plus moving polynomials at these $s$
positions of degrees at most $m_j-1$.

The mixture at $T_i^l$ can also be read at $R_j^l$ when
$i\in I_j$, since its law belongs to $\mathcal B_*$.
Use independent uniform parameters fixed by all maps as
in Theorem~\ref{pf:thm:collapseconverse}. Adding these phases
preserves each degree bound. Apply the assumed endpoint
assertion, integrate out the parameters, take sections
and restore the initial factors including $e(W_0)$.
Combining the residues and then using the vanishing
Birkhoff errors proves simultaneous convergence.
\end{proof}

\paragraph{Periodic subsets suffice.}
The theorem still holds if each $A_{i,n}$ can be approximated
in measure from inside by periodic events in $\mathcal B_*$.
Indeed finite intersections have the same property. For each
$h$ use such subsets of the finitely many $H_{i,h!,a'}$
with total omitted measure below $2^{-h}$. This retains
availability throughout each chosen progression. The additional
error in the limiting averages is bounded by the sum of the
Birkhoff limits of the omitted indicators over $i,a'$.
Their integrated cost is summable in $h$, as required.

For instance, for each tested character $\gamma$ suppose
its lattice orbit generates a group $L$ such that
$\Lambda(u)\cap L$ takes at most countably many values
almost surely. This holds in particular if $L$ is finitely
generated as an abelian group, since each of its subgroups
is then finitely generated. The law of this intersection is
invariant under the induced lattice action on subgroups of
$L$ by transport of the supports. Each value of positive
probability therefore has finite orbit. The event of taking
that value belongs to $\mathcal B_*$ and is fixed by a
finite-index sublattice, hence by a scalar sublattice of
finite index. Thus $B_\gamma$ is a countable union of
periodic events modulo null sets, giving the stated inner
approximation.

\subsubsection{Testing the character of a whole class}
\label{cf:sec:aggregatesupports}

Use the setting of Theorem~\ref{cf:thm:periodsupports}, with all
heights in the collection separating the vertices.
We allow a partition of $\{0,\ldots,k\}$, writing $d_0=0$,
$S_0=1$. Denote the classes by $c$, the class containing
zero by $c_0$, and put $m_c=\sum_{i\in c}(d_i+1)$.
Choose a representative map $U_c=S_j$ in each class, using
$U_{c_0}=1$. Assume $S_i^b=U_c^b$ on the original tail
intersection $\mathcal B_*$ whenever $i\in c$.
Put $V_i=S_i U_c^{-1}$ for $i\in c$ on the lifted system.
Use the characters in the relative coordinates
\[
    \eta_i(n)=(\chi_{P_i(n,A)}\circ V_i^n)|_K,\qquad
    \eta_c(n)=\sum_{i\in c}\eta_i(n),
\]
with the character group written additively.

\begin{theorem}\label{cf:thm:aggregatesupports}
Exempt any one class. For every other class $c$ and
$n\ge0$ suppose there is a countable union $D_{c,n}$
of periodic events in $\mathcal B_*$ satisfying modulo null sets
\[
           \bigcap_{i\in c} B_{\eta_i(n)}
                   \ \subseteq\ D_{c,n}\ \subseteq\
                                   B_{\eta_c(n)} .
\]
Assume the moving endpoint assertion with simultaneous
nilsequence weights for one position of degree at most
$m_c-1$ per class $c\ne c_0$. Then the simplex averages
converge almost surely simultaneously against all nilsequences.
\end{theorem}

It suffices that the supports of the class characters
$\eta_c(n)$ be countable unions of periodic events for
all but one class. Alternatively require the individual
supports $B_{\eta_i(n)}$ in each nonexempt class to be
periodic, including index zero if its class is nonexempt.
Indeed finite intersections and fixed translations preserve
periodicity. For instance one can exempt $c_0$ and test
only the other classes.

\begin{proof}
Project the moving factors onto $\mathcal T_*$ as in
Theorem~\ref{cf:thm:periodsupports}. Keep the original initial
factor aside. Whenever the projected product is nonzero,
at $y=U_c^n u$ all the characters $\eta_i(n)$ in $c$
are available. This holds also for $i=0$, since on $K$
the initial character is the negative sum of the moving
characters in the original coordinates, and availability
is closed under addition and negation.

\paragraph{Retaining all individually active terms up to small error.}
For $p=bh!$ and $0\le a<p$ put
\[
         G_{c,a}=\bigcap_{l\ge0}\bigcap_{i\in c}
                              B_{\eta_i(pl+a)} .
\]
The variable $h$ is suppressed. We may insert these indicators
at $U_c^n u$ with $a=n\bmod p$, at a cost tending to zero
in limiting upper modulus as $h\to\infty$, uniformly in disk
weights. Indeed for a fixed point, membership of $\eta_i(n)$
in its available subgroup on each residue $n=bt+r$ is the
test for the polynomial character
$(\chi_{P_i(bt+r,A)}\circ V_i^r)|_K$ there, since
$V_i^b$ fixes $\mathcal B_*$. Such membership occurs at
finitely many times or periodically on that residue.
Consequently the event that for some $n\ge h$ all
$\eta_i(n)$ in the class are available but $G_{c,n\bmod p}$
fails decreases to a null set. This is the factorial
progression argument of Theorem~\ref{cf:thm:periodsupports}.
Use Birkhoff along $U_c$ for each class, including the
identity for $c_0$.

For a nonexempt class choose a periodic event
\[
       L_{c,a}\subseteq\bigcap_{l=0}^{m_c-1} D_{c,pl+a}
\]
so that the measures of $G_{c,a}\setminus L_{c,a}$ sum
to less than $2^{-h}$ over these classes and residues.
This is possible by finite unions and intersections.
Insert also the indicators of $L_{c,a}$ at the class points.
The additional Birkhoff bounds have summable integrals.
On $L_{c,a}$ the entire list $\eta_c(pl+a)$, $l\ge0$,
is available. Indeed this list satisfies the monic recurrence
\[
      \prod_{i\in c}(E-(V_i^p)^*)^{d_i+1},
\]
where $E$ advances $l$ and the star means composition on
characters. Each $(V_i^p)^*$ preserves the available subgroup
at the point, by transport and invariance of $\mathcal B_*$
under these powers pointwise. Thus the first $m_c$ values
suffice.

\paragraph{Availability of every class character.}
Fix $h$, take $q$ a common multiple of $p$ and all the
finite periods of the $L_{c,a}$, and fix $n=ql+r$,
$0\le r<q$, $a=r\bmod p$. The product of the periodic
indicators selects a piece
\[
        P=\bigcap_{c\ {\rm nonexempt}} U_c^{-r} L_{c,a}
\]
invariant under every $S_j^q$. On this piece, for every
$l\ge0$, all nonexempt class characters in the original
coordinates are available. Indeed transport back from
$U_c^n u$ gives the character $\eta_c(n)\circ U_c^n$.
Their sum together with the exempt one is zero on $K$
by \eqref{cf:eq:isolatedpartial}. Hence the exempt one is
available too. Equivalently, on $P_c=U_c^r P$ all
$\eta_c(ql+r)$ are available for each $c$, since
$U_c^{ql+r}P=P_c$. No individual availability is asserted
on the whole piece.

\paragraph{Completion within a class.}
Fix $c$ and use the relative operators $T_i=V_i^q$ for
$i\in c$. On $P_c\cap G_{c,a}$ write the projected product
of the moving entries of this class, in the relative
coordinates at $y=U_c^n u$, in the usual form
\[
              e(W_l(y))\prod_{i\in c,\ i>0} c_{i,l}(y).
\]
If $0\in c$, first multiply by a fixed unit tail
representative of $\eta_0$ on this event and cancel it
outside the average. This is possible because $U_{c_0}=1$.
Here $W_l=\sum_{i\in c} H_{i,l}\circ T_i^l$ as in
Theorem~\ref{pf:thm:collapsed}, using the binomial coefficients
of the admitted characters. The $c_{i,l}$ are mixtures
of polynomial phases of degrees at most $d_i$ with
$\mathcal B_*$-measurable laws. In particular $W_l$ is
annihilated there by
\[
                 \mathcal R_c=\prod_{i\in c}
                                      (E-T_i^*)^{d_i+1}
\]
where now the star acts on circle functions. Both $P_c$
and $G_{c,a}$ are fixed by all $T_i$ in this product.

On the rest of $P_c$ take for $e(W_l)$ any unit tail
representative of $\eta_c(ql+r)$, separately for each $l$.
Then $(\mathcal R_c W)_l$ belongs to $\mathcal B_*$
on $P_c$. Its character vanishes by the same recurrence
for the sum of the characters, now at step $q$. It is zero
on the good part $P_c\cap G_{c,a}$. Solve
\[
                (E-1)^{m_c} Z=\mathcal R_c W
\]
with the first $m_c$ values zero, by ordinary recursion.
All $Z_l$ belong to $\mathcal B_*$ on $P_c$, hence
$\mathcal R_c Z=(E-1)^{m_c} Z$. Thus replacing $W$ by
$W-Z$ preserves its character, changes nothing on the
good part and makes $\mathcal R_c W=0$ everywhere on
$P_c$. Write $W^c$ for this completed sequence.

\paragraph{Return to the original coordinates.}
On $P$ the sum $Y_l=\sum_c W_l^c\circ U_c^{ql+r}$ has
trivial character, so belongs to $\mathcal B_*$ there.
The recurrence for each class gives
\[
       \prod_{i=0}^k(E-(S_i^q)^*)^{d_i+1}Y=0.
\]
Indeed in each class a time step after composition
produces the common extra translation $U_c^q$, and
$U_c^q T_i=S_i^q$. Since each $Y_l$ lies on the original
intersection, the operator on this sequence is
$\prod_c(E-(U_c^q)^*)^{m_c}$.
On each positive-measure piece $P$ use normalized probability
and the recurrence solution of Theorem~\ref{pf:thm:isolatedvertices}
for the representatives. This gives a starting polynomial of
degree at most $m_{c_0}-1$ and one moving polynomial at
each other representative of degree at most $m_c-1$ on
a commuting extension.

At the representative position use the indicator of
$G_{c,a}$ precomposed with $U_c^r$ and the mixtures with
the same initial shift, extended arbitrarily off the good
part. The initial class contributes only a fixed indicator
and scalar polynomial phase mixtures at each start. The
indicators ensure that the completed sequences are used
only where they agree with the required ones. Apply the
endpoint hypothesis, integrate independent uniform mixture
parameters as in Theorem~\ref{pf:thm:collapseconverse} and
take sections. Restore the fixed initial factors and
reassemble the progressions. The Birkhoff errors permit
$h\to\infty$ on the same conull set for all nilsequences.
\end{proof}

\subsubsection{Character supports from invariant sets of ratios}
\label{cf:sec:corners}

Keep the partition, lift, heights and agreement on $\mathcal B_*$
of Theorem~\ref{cf:thm:aggregatesupports}. For each class $c$,
positive multiple $p$ of $b$ and $0\le a<p$, put
\[
    E_{c,p,a}=\bigcap_{l\ge0} B_{\eta_c(a+pl)}.
\]
Write $\mathcal D_{c,p,a}$ for the completed algebra generated
by this event and all its lattice translates. This is a
subalgebra of $\mathcal B_*$. For classes $j\ne c$ write
$R_{jc}=U_j U_c^{-1}$.

\begin{theorem}\label{cf:thm:corners}
Exempt any one class. For each other $c$ and each $p,a$ as above
assume that for every $j\ne c$ the $R_{jc}$-invariant algebra
in $\mathcal D_{c,p,a}$ is fixed pointwise modulo null sets by
some scalar sublattice of finite index. Then the conclusion of
Theorem~\ref{cf:thm:aggregatesupports} holds under its endpoint
hypothesis, without its support hypothesis.

In particular it suffices that each ratio have finitely many
ergodic components on the indicated factor. It also suffices
that on $\mathcal B_*$ the invariant algebras of the ratios
$R_{jc}$ for fixed $c$ all coincide.
\end{theorem}

In the finite case lattice shifts permute the finitely many
invariant atoms by commutation. In the common-algebra case,
the ratios and their inverses generate all representative maps
since $U_{c_0}=1$. Hence the common algebra is fixed by the
representatives and so by all $S_i^b$. The condition on the
smaller algebra follows by restriction.

\begin{proof}
We prove that $E=E_{c,p,a}$ is a countable union of periodic
events modulo null sets. This is enough in the proof of
Theorem~\ref{cf:thm:aggregatesupports}. Indeed $G_{c,a}\subseteq E$
for the progression with step $p=bh!$. Thus the periodic
subsets $L_{c,a}$ there may be taken directly inside $E$,
with the same summable errors. They already ensure availability
of the aggregate throughout the progression.

\paragraph{A missing corner.}
Write $V_i=S_i U_c^{-1}$ for \emph{all} indices here, using
the same $c$. Form a list $i_1,\ldots,i_d$ of the indices
outside $c$, repeating $i$ exactly $d_i+1$ times. As some
class is exempt, $d\ge1$ for the classes being tested.
Put $T_r=V_{i_r}^p$ and $\alpha_l=\eta_c(a+pl)$.
On $K$ the character $\alpha_l$ is minus the sum of the terms
outside $c$ in \eqref{cf:eq:isolatedpartial}, read in this same
frame. With $F$ advancing $l$ and the star denoting
composition on characters, this gives
\[
      \prod_{r=1}^d(F-T_r^*)\alpha=0,\qquad
      \prod_{r=1}^d(1-F^{-h_r}(T_r^*)^{h_r})\alpha=0
                         \quad(h_r\in\mathbb Z).
\]
The first identity follows by differencing. We use the
extension to integer times of Theorem~\ref{pf:thm:tailcompletion}.
Each factor of the second product is a Laurent multiple of
the corresponding factor in the first. Membership in $E$
ensures availability of $\alpha_l$ also for negative $l$.
Indeed the class recurrence of Theorem~\ref{cf:thm:aggregatesupports}
has invertible constant operator preserving $\Lambda$ in both
directions, since the relative powers inside $c$ fix
$\mathcal B_*$ pointwise.

For each choice of integers $h_r$, almost surely
\[
 \left(\prod_{r\in J}T_r^{h_r}\right)y\in E
       \quad\text{for every nonempty }J\subseteq\{1,\ldots,d\}
        \quad\Longrightarrow\quad y\in E .
\]
In fact expansion of the second identity expresses each
$\alpha_l$ through translated characters at the other corners.
Transport of availability and closure of $\Lambda(y)$ under
addition and negation give the implication. On $\mathcal D_{c,p,a}$
the map $T_r$ acts as $R_{jc}^p$ if $i_r\in j$.

\paragraph{Changing one direction.}
The invariant algebra of each $T_r$ on $\mathcal D_{c,p,a}$
is fixed pointwise by a common scalar sublattice $q\mathbb Z^k$.
To see the passage to powers, let $R=R_{jc}$ and let $W$
be a lattice shift fixing its invariant algebra pointwise.
Each $R^p$-invariant bounded function splits by the finite
Fourier formula into functions $f$ with $f\circ R=\zeta f$,
$\zeta^p=1$. Both $|f|$ and $f^p$ are $R$-invariant.
On the nonzero support the ratio $(f\circ W)/f$ is
$R$-invariant with $p$th power one, so is fixed by $W$.
It follows that $f\circ W^p=f$. Take a common multiple of
the resulting periods.

Fix all steps of the box except the $r$th. Let $H$ require
membership in $E$ at every nonempty corner using only the
fixed steps, taking $H$ to be the full space for $d=1$.
The implication says that no iterate of $T_r$ takes a set
of positive measure from $H\setminus E$ into $H\cap E$.
Thus $H\setminus E$ is disjoint modulo null sets from
\[
                     \bigcup_{n\in\mathbb Z}T_r^{-n}(H\cap E).
\]
This union is $T_r$-invariant and belongs to $\mathcal D_{c,p,a}$.
Every shift in $q\mathbb Z^k$ preserves it. Consequently
any such shift can replace the $r$th step in the implication.
Repeat one direction at a time, retaining countably many choices.
We now have the missing-corner implication for arbitrary steps
in $q\mathbb Z^k$, including repeated steps.

\paragraph{Filling a grid.}
Almost every $y\in E$ has some $n\ge1$ such that
\[
             S^{qn g}y\in E\qquad(g\in\{0,\ldots,d\}^k).
\]
Otherwise apply Furstenberg and Katznelson
\cite[Theorem~A]{FKcorners} to the positive-measure exceptional
set and the commuting maps $S^{qg}$ for all grid
offsets $g\in\{0,\ldots,d\}^k$, including $g=0$. Taking all $d$ steps equal to $qn e_i$ or all
equal to $-qn e_i$ shows that $d$ consecutive points of
any such coordinate line in $E$ force both neighboring points.
Apply the implication at every translate on one conull set.
Extending successively in the $k$ directions gives
$S^{qn g}y\in E$ for every $g\in\mathbb Z^k$. Thus
\[
                 E=\bigcup_{n\ge1}\bigcap_{g\in\mathbb Z^k}
                                 S^{-qn g}E
                     \quad\text{modulo null sets}.
\]
Each inner intersection is periodic, as required.
\end{proof}

\subsubsection{A condition giving the maximum degree in each class}
\label{cf:sec:matching}

We give an alternative to the support tests. The condition
is stronger in the information it uses, since it compares
the actual values of projected characters. Its advantage is
that the degree in a class is now the maximum of the original
degrees, with no increment for the size of the class.

Use the notation of Theorem~\ref{cf:thm:aggregatesupports},
with a partition including vertex zero and $U_{c_0}=1$.
We keep the separating heights and lift, but do not require
agreement on the original intersection in this test.
Write
\[
  \gamma_{i,n}=\chi_{P_i(n,A)}|_K,\qquad
  F_{i,n}=\mathbb E[\chi_{P_i(n,A)}\mid\mathcal T_*],
       \qquad H_{i,n}(u,v)=F_{i,n}(u)\gamma_{i,n}(v),\quad v\in K.
\]
Take Borel versions simultaneously for these countably
many expectations. On pairs use the same letters for
diagonal lattice shifts. Fix $b\ge1$ and
$R_i=(S_i U_c^{-1})^b$ for $i\in c$.
Let $\mathcal V(u)$ be the set of $v\in K$ such that
\begin{equation}\label{cf:eq:matching}
       H_{i,n}(S^g R_i(u,v))=H_{i,n}(S^g(u,v))
        \qquad(i>0,\ n\ge0,\ g\in\mathbb Z^k).
\end{equation}
In particular no value of a conditional expectation has
to be assigned at a possibly exceptional translated point
$u+v$. The condition is independent of versions almost
surely by countability and invariance of the law of $u$.

\begin{theorem}\label{cf:thm:matching}
Suppose $\mathcal V(u)$ is nonempty almost surely.
Then the simplex assertion with simultaneous nilsequence
weights follows from the moving endpoint assertion with
the same weights for one position of degree at most
$\max_{i\in c} d_i$ per class $c\ne c_0$.
In particular for site weight one the conclusion holds
without an additional hypothesis if there are at most two
classes besides $c_0$. With at most one such class it
holds for every fixed site weight satisfying the test.
\end{theorem}

Here is a finite-relation test for the premise. In each
equation in \eqref{cf:eq:matching} check equality of the two
moduli of $F_{i,n}$ at the indicated points. Skip a common
zero. For every remaining index $\alpha=(i,n,g)$ set
\[
 \xi_\alpha=(\gamma_{i,n}\circ S^g R_i)
                       -(\gamma_{i,n}\circ S^g),\qquad
 z_\alpha=\frac{F_{i,n}(S^g u)}{F_{i,n}(S^g R_i u)}.
\]
The characters are written additively. Require
$\prod_\alpha z_\alpha^{a_\alpha}=1$ whenever
$\sum_\alpha a_\alpha\xi_\alpha=0$ with finitely supported
integer coefficients. These tests are necessary and
sufficient. Indeed for each finite list this is exactly
membership in the image of $K$ under its character tuple,
by character separation on the quotient torus modulo this
compact image. Intersect the resulting closed sets by
compactness. If the original powered maps agree within each
class on $\mathcal B_*$ then the modulus tests are automatic,
since $|F_{i,n}|$ belongs to $\mathcal B_*$.

\begin{proof}
For almost every $u$ the solution set is a coset of a closed
subgroup of $K$. Take conditional Haar probability on it.
This is measurable by passing from finite lists to the full
list as in Theorem~\ref{pf:thm:tailcompletion}. On each finite
list first separate the zero patterns and use the quotient
map for the remaining characters. The resulting measures
on decreasing cosets converge to the uniform probability
on their intersection. The presence of all $g$ gives
$\mathcal V(S^h u)=S^h\mathcal V(u)$, so the joint law of
$(u,v)$ is stationary.

Project the original moving inputs to $\mathcal T_*$
by Theorem~\ref{pf:thm:tailintersection} and pull back to
this extension. We may replace $F_{i,n}$ by $H_{i,n}$
at every moving position together, at the cost of one
fixed unit factor. Indeed the ratio supplied by the new
characters is
\[
     \prod_{i=1}^k\gamma_{i,n}(S_i^n v)=
                          \overline{\chi_{P_0}(v)}
\]
by \eqref{cf:eq:isolatedpartial}, since $v\in K$ and $P_0$
is independent of time. This identity works also when
some projected entries vanish, by multiplying the original
product by the displayed unit.

On $n=bl+a$ with $0\le a<b$, the matching equations give
\[
 H_{i,n}(S_i^n(u,v))=
 H_{i,n}(S_i^a U_c^{bl}(u,v))\qquad (i\in c,\ i>0).
\]
For each fixed $a$ the function $H_{i,bl+a}\circ S_i^a$
is a probability mixture of polynomial phases in $l$ of
degree at most $d_i$ with a single measurable mixing law
at each point. Indeed take the conditional law of the
coefficient vector of $(P_i(n,A)u)(0)$ given $\mathcal T_*$
and add the known coefficients from $v$, using the initial
translate and substituting $bl+a$.
The product for a class is therefore a mixture of phases
of degree at most the maximum, sampled at $(U_c^b)^l$.
Use independent uniform parameters fixed under all these
commuting maps. In the initial class these give a scalar
polynomial weight for each point and parameter. Apply the
endpoint hypothesis with the restricted nilsequence times
that weight. Integrate over the parameters by bounded
convergence on sections of the common conull set.
After restoring the fixed factors, passing to the original
field and combining residues, this proves the claim.
The cases with at most two degree-zero positions or one moving
polynomial position follow as in
Theorem~\ref{pf:thm:isolatedvertices}.
\end{proof}

\paragraph{A sufficient condition on one stationary solution.}
Suppose there exists a stationary solution $x$ of
$B(A)x=w$ for which the shifts $S_i^b$ in each class agree
on the intersection of the indicated remote pasts of $x$,
including agreement with the identity for the initial class.
Then \eqref{cf:eq:matching} is solvable almost surely.
Indeed let $h$ be independent Haar on $K$ and put $u=x+h$.
This has exactly the specified lifted law since translation
of Haar probability on a solution coset is independent of
the choice of representative.
For each fixed $i,n$ the function
\[
                  F_{i,n}(x+h)\overline{\gamma_{i,n}(h)}
\]
is invariant in $L^2$ under all translations of $h$ by $K$,
by the eigencharacter identity on the lift. Thus it depends
only on $x$ almost surely. For every indicated half space
the same function is measurable in the readings of $x$
there and the whole of $h$, up to null sets. Integrating
out $h$ shows it lies on the intersection of the pasts
of $x$. It is fixed by $R_i$. Taking countably many shifts
gives all the matching equations with $v=-h$. This check
uses no conditional laws at exceptional solutions.

\paragraph{The class condition can be strictly weaker.}
Here is an example for the specified lattice lift. Take
$k=4$, $C=1$ and the three classes $\{0\},\{1,2\},\{3,4\}$.
Use any nonempty family of heights separating all the
vertices. Every class character in
Theorem~\ref{cf:thm:aggregatesupports} will be available almost
surely at every time. In both moving classes the individual
supports will have probabilities strictly between zero and
one and contain no periodic event of positive measure.

Take
\[
 D=\prod_{0\le i<j\le4}(A_i-A_j),\qquad
 D_i=\prod_{\substack{0\le l<h\le4\\l,h\ne i}}(A_l-A_h),
 \qquad P_i=(-1)^i A_i^4 D_i ,
\]
where $A_0=1$. These are the denominator and vertex
polynomials in \eqref{cf:eq:isolatedpartial} by ordinary
partial fractions. Write
$\tau(g)=g_1+g_2+2g_3+2g_4$.
Let $J$ be the finite set of $\tau$-values of the exponents
in $D$, and let $L=1+\max J-\min J$. On $\mathbb Z$ take
independent fair candidate flags. Set $M_t=1$ if $t$ is
a candidate and no other candidate lies within $4L$ of $t$,
and zero otherwise. Call levels with $M_t=1$ marked.

Let $x(g)$ be independent Haar circles on the marked levels
$\tau(g)$ and zero elsewhere, conditional on the flags.
Set $w=D x$. For the lift take $u=x+v$ with $v$ independent
Haar on $K=\ker D$. This gives the required conditional
Haar law over $w$, since translation by any one solution
carries the uniform kernel law to the uniform solution law.

\emph{The original tail.}
Almost surely $w(g)\ne0$ exactly when $\tau(g)+J$ meets
the marked levels. Indeed in that case some nonzero integer
multiple of an independent Haar input occurs. For each
separating height $\ell$, every level is represented
arbitrarily far in the negative half space by moving parallel
to $e_2-e_1$. It follows that the union of the sets $t-J$
over marked $t$ is measurable on the remote past.
These sets are recovered individually by grouping at gaps
at most $L$, since the marks are separated by more than
$4L$. Each set identifies its mark by its maximum.
Thus the mask $M$ belongs to the original tail. Conversely
each past arbitrarily far back uses only $M$ and independent
circles arbitrarily far back, since $D$ has finite support.
Testing against functions of $M$ times centered cylinders
of the independent circles proves that the tail is exactly
$\sigma(M)$ modulo null sets. The same is true for the
intersection. Shifts within each class agree on it, and
any periodic event in it is trivial because the shift by
$e_1$ acts as a factor of a mixing shift.

\emph{What the lifted tail sees.}
For each separating $\ell$, orient each edge direction
$d=e_i-e_j$ so that $\ell(d)<0$. The two internal directions
are those with $\tau(d)=0$. Write $D_{\rm in}$ for the
product of their two first differences $1-A^d$.
We claim that the lifted tail sees $v(g)$ whenever
$\tau(g)$ is unmarked, and sees $(D_{\rm in}v)(g)$
at every site. The latter claim is independent of the
orientation since changing an orientation just translates
the difference up to sign.

For each noninternal edge choose a positive integer $b_d$
so all nonempty subset sums of $b_d\tau(d)$ are nonzero,
by taking the absolute values successively larger than
the sums of all preceding absolute values.
For fixed $g$ there are almost surely arbitrarily large
integers $N$ for which the levels
\[
      \tau(g)+N\sum_{d\in H} b_d\tau(d)
\]
are all unmarked for nonempty subsets $H$ of the noninternal
directions. Indeed one can choose an infinite subsequence
with the finite sets of levels disjoint across choices of
$N$. On each, absence of all candidate flags has probability
bounded below by a positive constant. Successful $N$ for
the unmarked condition can then be selected using $M$ alone.

The product of $1-A^{Nb_d d}$ over the noninternal directions,
times $D_{\rm in}$, annihilates $v$ by divisibility by $D$
in the Laurent ring. Expand at $g$, leaving the internal
differences intact. Every term except $(D_{\rm in}v)(g)$
can be read from $u$ on the indicated unmarked levels
arbitrarily far in the past. This proves the second claim.
When $\tau(g)$ itself is unmarked, instead use the long
steps $Nd$ also in both internal directions. Every nonempty
subset of steps lands arbitrarily far back at an unmarked
level, so expansion recovers $v(g)$ itself. These recoveries
hold for each height as identities of measurable functions
modulo null sets, hence belong to the intersection.

\emph{Class and individual supports.}
In each class $c$ the polynomial $\sum_{i\in c}A_i^n P_i$
is divisible by both internal differences. Indeed on
identifying the variables of either internal pair, all
terms outside the pair vanish, and the two terms within it
cancel when present. The two differences are nonassociate
prime elements of the Laurent ring. Translating to the
relative frame multiplies by a monomial and preserves the
divisibility. Thus the corresponding character of $v$ is
readable on the lifted tail. This gives a unit eigenfunction
for the class character since translating $u$ by any fixed
element of $K$ is realized by translating $v$ by that element.

For $i>0$, on the positive probability event that all levels
of the stencil $P_i$ are unmarked, $\chi_{P_i}(v)$ itself
is readable on the lifted tail and gives the individual
eigenfunction there after multiplication by the event
indicator. On the other hand, identify the variables of the
internal pair containing $i$. The polynomial $P_i$ remains
nonzero. Thus on some line parallel to that pair's edge
the coefficients of $P_i$ have nonzero sum. There is an
element $v_0\in K$ constant on this line and zero elsewhere
with $\chi_{P_i}(v_0)\ne1$. On the positive probability
event that this line's level is marked, any tail function
is unchanged almost surely by translating $u$ by $v_0$.
Indeed the lifted tail pulls back inside $\sigma(M,v)$ by
the same centered cylinder test as before, and conditional
on $M,v$ the two arrays $u,u+v_0$ have the same law on this
event. Hence every tail eigenfunction for this character
vanishes there. The conclusions persist for all translates
of the character by stationarity. This gives the claimed
strict separation of the support hypotheses.

\emph{Convergence in the example.}
The field $x$ itself is a stationary solution of $D x=w$.
Its tail in every separating height is contained in
$\sigma(M)$ by the same independence argument. Hence the
two pairs of shifts agree within their classes on the
intersection for this solution. The sufficient condition
after Theorem~\ref{cf:thm:matching} applies. There are two
moving classes and all the degrees are zero, so the simplex
averages converge almost surely simultaneously against all
nilsequences.

On the full field no nonzero shift is the identity modulo
null sets. Indeed for $g\ne0$ the Laurent polynomial
$(1-A^g)D$ is nonzero. With positive probability the level
of a site in its support is marked. Conditional on such
a mask, the difference $w(0)-w(g)$ is Haar since the
corresponding input is independent and its coefficient
is a nonzero integer. In particular, equality after powers
on the full field cannot give this conclusion.

\section{Interpolation on partial grids and moving polynomial phases}\label{app:grids}

\subsection{Decreasing one degree on an empirical array}\label{pg:sec:allupgrade}

Use commuting invertible probability-preserving maps with
measurable inverses on standard probability spaces. For a list
$d_1,\ldots,d_k$ of nonnegative integers consider averages
\[
    \frac1N\sum_{n=1}^N b_n\prod_{i=1}^k f_i(S_i^n x)
                                  e(P_{i,S_i^n x}(n)).
\]
Here $e(t)=\exp(2\pi\mathrm i t)$ for $t\in\mathbb T=\mathbb R/\mathbb Z$,
the observations are bounded and measurable, and $P_{i,x}$
is a circle polynomial of degree at most $d_i$ with measurable
coefficients in the integer binomial basis. The ordinary moving endpoint
assertion is almost sure convergence for all such data when
$b_n=1$. The simultaneous assertion asks for convergence for all
nilsequences $b$ on one conull set per fixed choice of the other
data. Take the union over steps of uniform limits of basic
nilsequences of that step, which are continuous readings on
translation orbits on compact nilmanifolds.

\begin{theorem}\label{pg:thm:allupgrade}
For every list the ordinary assertion implies the simultaneous
assertion. In particular the universal assertions with and
without simultaneous nilsequence weights are equivalent at
each arity for degree-zero commuting averages.
\end{theorem}

For degree zero see \cite[Theorem~1.5]{EZK} at length
one. At greater lengths \cite[Theorem~30]{PS} already
gives this conclusion under the universal ordinary assertion
at the preceding length and ordinary convergence for all
bounded observations on a fixed tuple. Our extension to
moving coefficients uses the adjoint method of
\cite[Theorems~29--30 and \S18]{PS}, recording coefficient arrays along all lattice shifts. The point is to
record all lattice shifts of the coefficient arrays at
\emph{every} position. This permits comparison on the
diagonal actions with one less degree at a chosen position.

\begin{proof}
Induct on $\sum_i(d_i+1)$, with the empty list covered by
existence of nilsequence means. For nonempty lists absorb
the constant coefficients into the observations and put
$S^h=\prod_i S_i^{h_i}$. At time $m$ form
\[
 \xi_m(x)=\big((S_i^m x)_i,(W^i_h(t))_{i,h}\big),
 \qquad W^i_h(t)=P_{i,S^h S_i^m x}(m+t),
\]
where the array indices are $1\le i\le k$, $h\in\mathbb Z^k$.
Each entry records its whole coefficient vector in $t$.
For $\xi=((x_i)_i,W)$ define commuting actions $U$ and $D_j$
by
\[
 \begin{array}{c|cc}
      &x_i&W^i_h(t)\\ \hline
 U    &S_i x_i&W^i_{h+e_i}(t+1)\\
 D_j  &S_j x_i&W^i_{h+e_j}(t).
 \end{array}
\]
Thus $\xi_{m+1}=U\xi_m$ and $\xi_m(S_jx)=D_j\xi_m(x)$.

Call finite sums of products of bounded measurable tests on
the separate points and continuous tests on the array
\emph{rectangles}.
Their averages along $\xi_m$ have almost sure limits for
each fixed rectangle. Indeed each array character is an integer
combination in the phase of terms $P_{i,S^h S_i^m x}(m+a)$ for
fixed integer offsets $a$, by differencing. This uses the
ordinary assertion at just the given degrees. Approximate
continuous array tests uniformly by character sums. The same
argument gives limits for absolute values of rectangles by
uniform approximation, and products of fixed $U$-translates
are again rectangles.

The integrated limits are the integrals against a probability
$\tau$ invariant under $U$ and all $D_j$. Embedding the point space as a
Borel subset of a compact metric space and use a weak limit
of averaged distributions. Each point marginal retains its
original law, so approximation in those marginals gives
the claimed integrals for measurable point tests. The two
identities for $\xi_m$ give invariance by testing rectangles.
In particular, for every $i$ the coefficient of
$\binom t{d_i}$ in $W^i_0$ agrees $\tau$-almost surely with
that in $P_{i,x_i}$. Translation of a polynomial preserves
that coefficient, and the squared distance between the two
corresponding unit complex numbers is a rectangle.

\paragraph{The adjoint terms.}
Fix a step $s\ge1$ and let $\Pi$ be conditional expectation
onto the Host--Kra factor $Z_s$ of $(\tau,U)$. Put
\[
    F(\xi)=\prod_{i>1}f_i(x_i)\cdot e\left(\sum_i W^i_0(0)\right).
\]
Use $La=\Pi(a(x_1)F)$ from the original $L^2$ to
$L^2(Z_s)$, so $L^*K=\mathbb E_\tau(K\overline F\mid x_1)$.
For bounded $K$ on $Z_s$, the desired average with $L^*K$
in place of $f_1$ is the conditional integral given $x_1=x$ of
\[
  \frac1N\sum_{n=1}^N b_n K(U^n\xi)
                     \overline{F(U^n\xi)} F(\xi_n(x_1)).
\]
This follows term by term from $U$-invariance and invertibility
of $S_1$, before inserting the weights. Write
\[
     Q_{i,\xi}(t)=P_{i,x_1}(t)-W^i_0(t).
\]
The two $F$ factors together equal
\[
  \prod_{i>1}\left(\overline{f_i(S_i^n x_i)}f_i(S_i^n x_1)\right)
      e\left(\sum_i Q_{i,D_i^n\xi}(n)\right).
\]
The observation in parentheses is read at $D_i^n\xi$.
At $i=1$ the highest coefficient of $Q_{1,\xi}$ vanishes
almost surely, by the leading coefficient identity above.
When $d_1=0$ the entire first phase vanishes and we drop
this position. Otherwise decrease $d_1$ by one.

The ordinary assertion for the shorter or reduced list follows
universally from the hypothesis by padding with a trivial
position or a zero leading coefficient. Thus induction gives
simultaneous convergence on $(\tau,(D_i)_i)$ for these two
$F$ factors. By \cite[Proposition~3.1]{CFH} and Birkhoff with
summable $L^1$ errors, $K(U^n\xi)$ is approximable almost
surely in upper Ces\`aro mean absolute error by nilsequences.
Products of nilsequences are nilsequences, so the conditional
integrand averages converge on one conull set for all $b$.
Almost every conditional measure gives that set full mass.
Bounded convergence there proves the simultaneous claim for
$L^*K$.

\paragraph{Approximation of the remaining terms.}
For clarity, we give the local cube approximation at arbitrary arity. Choose
bounded factor functions $K_l$ with
$\|L(f_1-L^*K_l)\|_2\le2^{-l}$ by equality of the closures
of the ranges of $L$ and $LL^*$ and truncation.
Put $A_l=(f_1-L^*K_l)(x_1)F$. For each $l$ approximate
$\Pi A_l$ in $L^1(\tau)$ by rectangles $B_j$ with a common
bound for that $l$, using finite partitions of the point
coordinates and continuous approximation on the array.
With $r=s+1$, the order $r$ uniformity seminorms of
$A_l-B_j$ tend to zero by the factor property and the
cube marginals. Use the complex convention of conjugating
odd vertices.

All cube correlations of $(A_l-B_j)(\xi_n(x))$ have time
means almost surely since the inputs are rectangles.
By \cite[Proposition~2.2]{HK}, bounded convergence and the
ordinary cube formula of \cite[Theorem~13.1(1)]{HK1}
on ergodic components as in \cite[(8)--(10)]{CFH}, the local order
$r$ seminorm to the power $2^r$ integrates to the same
power of the system seminorm. Along a subsequence these
local seminorms therefore tend to zero almost surely.
By \cite[Corollary~2.14]{HK} the upper limiting moduli of
the corresponding weighted means tend to zero along this
subsequence simultaneously for every step $s$ nilsequence.
Indeed the bound is a weight-dependent constant times the
local seminorm plus an arbitrary tolerance times the common
supremum bound for fixed $l$. No further conull set depends
on the weight. The upper limiting modulus of the weighted
mean of $A_l(\xi_n(x))$ is thus bounded by $\|b\|_\infty$
times
\[
       \liminf_j\lim_N \frac1N\sum_{n=1}^N |B_j(\xi_n(x))|
\]
along the subsequence. By Fatou this quantity without
$\|b\|_\infty$ has integral at most $\|\Pi A_l\|_1\le2^{-l}$.
It tends to zero almost surely with $l$. The already convergent
adjoint terms give the Cauchy criterion. Intersect over the steps.
\end{proof}

\subsection{Interpolation on part of a product orbit}
\label{pg:sec:partialgrids}

Let $U_0=1,U_1,\ldots,U_s$ be commuting probability
automorphisms of a standard probability space $(X,\mu)$.
For $j=0,\ldots,s$ fix an integer $m_j\ge1$.
On $X\times\mathbb Z$ use the commuting maps
\[
       T_j(x,n)=(U_jx,n-1).
\]
We also write $T_j$ for composition on functions.
Take measurable sets $A_j\subseteq X$ and put
\[
  D(x,n)=\prod_{j=0}^s\mathbf1_{A_j}(U_j^n x).
\]
Write $Y(x,n)$ for a measurable circle function specified
where $D=1$, extended by zero elsewhere.

Let $\lambda_{m,h}(z)$, $0\le h<m$, be the Lagrange
coefficients for evaluation at $z$ from the nodes
$0,\ldots,m-1$. These are integers at every integer $z$,
by Newton interpolation with binomial coefficients.
For $a\in\mathbb Z$ and $d\ge1$ define
\[
  L_j(a,d)=1-\sum_{h=0}^{m_j-1}
                  \lambda_{m_j,h}(-a)\,T_j^{d(a+h)}.
\]
For a subset $I\subseteq\{0,\ldots,s\}$ assume the identity
\begin{equation}\label{pg:eq:partialgrid}
            \left(\prod_{j\in I} L_j(a_j,d_j)\right)Y=0
\end{equation}
at every $(x,n)$ where $D=1$ at the entire grid.
This means all points obtained by choosing in each direction
$j\in I$ either displacement zero or any of
$d_j(a_j+h)$, $0\le h<m_j$, including terms with zero
coefficient. We require this for all choices of $a_j,d_j$
and all integer times, almost surely. For $I=\varnothing$
this says $Y=0$ on the indicated set.

\begin{theorem}\label{pg:thm:partialgrids}
Assume the universal moving endpoint assertion with simultaneous
nilsequence weights for the $s$ moving positions of degrees
$m_j-1$, $j>0$. Then under \eqref{pg:eq:partialgrid} the averages
\[
 \frac1N\sum_{n=0}^{N-1} b_n D(x,n)e(Y(x,n))
       \prod_{j=0}^s f_j(U_j^n x)e(Q_{j,U_j^n x}(n))
\]
converge almost surely simultaneously for all nilsequences
$b$. Here the $f_j$ are bounded measurable functions and the
$Q_{j,x}$ are measurable circle polynomials of degrees at
most $m_j-1$. By Theorem~\ref{pg:thm:allupgrade} it suffices to
assume the ordinary assertion at the indicated moving degrees,
even for the simultaneous conclusion.
\end{theorem}

\begin{proof}
Induct on $|I|$ for all systems with the specified list
of degrees. If $I$ is empty, absorb the indicators in
the observations and the initial phase in the weight at
each start. For $I\ne\varnothing$ choose $j\in I$ moving
if possible. Write $m=m_j$.

\paragraph{Finding blocks in the frame of $j$.}
At $y=U_j^n x$ the indicator is
\[
  c_n(y)=D(U_j^{-n}y,n)=
            \prod_{i=0}^s\mathbf1_{A_i}((U_i U_j^{-1})^n y).
\]
For $d\ge1$ and $0\le r<d$ form
\[
 p_{d,r}(y)=\lim_{M\to\infty}\frac1M
               \sum_{v=1}^{M}\prod_{h=0}^{m-1}
                               c_{r+d(v-h)}(y).
\]
These limits exist almost surely. For each $i\ne j$
the $m$ factors with that index give a single bounded
observation at the $v$th iterate of $(U_iU_j^{-1})^d$.
The $j$th input is fixed. Thus the assumed assertion at
degree zero suffices, with exactly $s$ moving slots.

For an integer $H\ge1$ discard terms where $D=1$ and
\[
       p_{d,n\bmod d}(U_j^n x)<1/H
                         \qquad\text{for every }1\le d\le H .
\]
Their frequency has an almost sure limit $\rho_H(x)$ by
splitting into residues modulo $H!$ and including the tests
in the observation at $j$. These limits decrease to zero
almost surely. To see this, let $z_n^H(y)$ be $c_n(y)$
times the indicator of the same tests at $y$.
By invariance, $\int\rho_H\,d\mu$ is the limit of the
averaged probabilities that $z_n^H=1$. On the compact
binary sequence space take a weak limit of the laws of
$(z_{n+t}^H(y))_{t\in\mathbb Z}$ averaged over $0\le n<N$
as $N\to\infty$. This is shift invariant with probability
$\int\rho_H\,d\mu$ of a one at zero. For every $d\le H$
the probability of ones at $-dh$, $0\le h<m$, is at most
\[
       \frac1d\sum_{r=0}^{d-1}\int
                \mathbf1_{\{p_{d,r}<1/H\}}p_{d,r}\,d\mu
                 \ \le\ 1/H .
\]
Indeed keep only the tests at the last term and use bounded
convergence in the definition of $p_{d,r}$. Any limit as
$H\to\infty$ therefore gives zero probability to these
progressions for every positive $d$. By multiple recurrence
\cite[Theorem~A]{FKcorners} for the identity map together
with the first $m-1$ positive powers of the inverse shift,
the probability of a one at zero is zero
as well (immediate for $m=1$). This proves the claim.
The discarded terms thus have vanishing upper cost as
$H\to\infty$ for every bounded weight.

\paragraph{One retained progression.}
For fixed $H$ split modulo $H!$ and assign the first
successful $d$ at the $j$th position. Equivalently, for
each $d\le H$ on $n=dl+r$ keep the successful test at $j$
and impose the failures of all smaller tests. To avoid
restricting the interpolation nodes by those smaller tests,
we will include them only in the final observation, on
further residues as needed.

In fact any restriction $n=dl+r$ of the data retains
\eqref{pg:eq:partialgrid} with the maps $V_i=U_i^d$, by
multiplying the grid steps by $d$. Translate the observations
and sets by $U_i^r$ and substitute $dl+r$ in the polynomials.
Nilsequences restrict to nilsequences. In particular whenever
we invoke the induction hypothesis we can first pass to
any further residue and include a bounded factor at any
endpoint. Use the notation
\[
 Y'(x,l)=Y(x,dl+r),\quad D'(x,l)=D(x,dl+r),\quad
 T'_i(x,l)=(V_i x,l-1),\quad p(x)=p_{d,r}(U_j^r x).
\]
The successful test is $p(V_j^l x)\ge1/H$.

If $j=0$ then $I=\{0\}$. On $p(x)\ge1/H$ choose measurably
a $v$ for which $D'(x,v-h)=1$ for $0\le h<m$.
At each $l$ with $D'(x,l)=1$, use the grid with $a=l-v$
and step one. It gives
\[
        Y'(x,l)=\sum_{h=0}^{m-1}
                        \lambda_{m,h}(v-l)\,Y'(x,v-h).
\]
Thus one polynomial at the initial position suffices on
the retained terms. This gives the empty-set case after
absorbing the tests, extending the polynomial by zero where
no choice was needed.

\paragraph{A moving position.}
Now $j>0$. For $a\in\mathbb Z$ define
\[
 B_a=\prod_{h=0}^{m-1}(T'_j)^{a+h}D',\qquad
 P_a=\sum_{h=0}^{m-1}\lambda_{m,h}(-a)(T'_j)^{a+h}Y'.
\]
At each fixed $l$, averaging $B_a(x,l)$ over
$a=-1,\ldots,-M$ gives in the limit $p(V_j^l x)$
almost surely. Indeed the block in the $j$th frame has
indices $r+d(l-a-h)$, a fixed translate of the averaging
range defining $p$.

We construct a commuting extension with functions $B,P$
of the extended point and $l$ such that
\begin{enumerate}
\item $B$ is an indicator with conditional expectation
$p(V_j^l x)$ over $X$ at each time.
\item $B$ is fixed along $T'_j$ and $P$ is polynomial
of degree at most $m-1$ along $T'_j$, now using the lifted maps.
\item $Y'-P$ satisfies the grid identity for $I\setminus\{j\}$
where $D'B=1$.
\end{enumerate}

For the construction we can first code $X$ by the countable
list of its observations, coefficients, indicators, $Y$ at
all times and all their translates under the original maps.
Use compact ranges, including discrete binary coordinates
for the indicators. The resulting compact metric shift
space with its image law suffices since the conclusion
pulls back. All maps used as shifts are continuous there,
as are $D',Y'$ at fixed times. The limits defining $p$
need only be measurable.

Write $V^g=\prod_{i=1}^s V_i^{g_i}$ for $g\in\mathbb Z^s$.
Adjoin to $x$ the array
\[
    \left(B_{a-g_j}(V^g x,l), P_{a-g_j}(V^g x,l)\right)
                         _{g\in\mathbb Z^s,\ l\in\mathbb Z}.
\]
Average these laws over $a=-1,\ldots,-M$ and take a weak
limit. The maps $\widehat V_i$ act by $V_i$ below and by
shifting $g$ by $e_i$ on the array, for $i>0$, with
$\widehat V_0=1$. They preserve the limit law since the
corresponding change of $(x,a)$ is
$(V_i x,a-\mathbf1_{\{i=j\}})$, losing at most two boundary
terms. At row zero read $B,P$. Testing against continuous
functions of $x$ proves the first property by the block
limit above.

At the $t$th iterate of $(x,l)\mapsto(\widehat V_j x,l-1)$
on the extension, the block in a sampled array reads the
same nodes as before, since
\[
          (T'_j)^{a-t+h}(V_j^t x,l-t)=(T'_j)^{a+h}(x,l).
\]
The coefficients become $\lambda_{m,h}(t-a)$, polynomial
in $t$ of degree at most $m-1$. Thus the identities for
invariance of $B$ and vanishing of the $m$th difference
of $P$ pass to the limit as closed conditions.

For the third property consider any grid for the remaining
indices with $D'B=1$ at all its points. In the sampled
arrays the displacements in those directions do not change
$a$. The condition therefore supplies precisely the original
grid enlarged by the block $a+h$ in direction $j$ with step
one. Applying \eqref{pg:eq:partialgrid} gives the required
identity for $Y'-P$, since the $j$th factor applied to $Y'$
is $Y'-P_a$. This implication also passes to the limit.
Indeed the indicators are discrete and each fixed identity
uses finitely many continuous coordinates. Take the countable
intersection over all grids and times.

\paragraph{Returning to the base.}
At an extended point $\hat x$ and time $l$, $B$ is an
indicator evaluated at $\widehat V_j^l\hat x$ and $P$ is a
polynomial in $l$ with coefficients at that same point.
For the latter, start the $T'_j$-line at
$(\widehat V_j^l\hat x,0)$ and use parameter $-l$, taking
binomial coefficients by finite differences on the line.
The indicator $D'B$ is therefore still a product of the
required kind. Apply induction to $Y'-P$ on this domain,
adding $P$ to the phase at $j$ and including the bounded
factor
\[
          \frac{\mathbf1_{\{p\ge1/H\}}}{p}
\]
at $j$, defined to be zero at $p=0$. Include also the
smaller failed tests there on further residues as described
above. The phase in the resulting summand is the original
one since $P$ cancels. The only new multiplier on the
retained terms is $B/p(V_j^l x)$. Its conditional mean is
one there. Integrate over the conditional law above almost
every $x$. By bounded convergence on the sections of one
conull set this gives convergence downstairs simultaneously
for all the weights. Combining the finitely many restrictions
and letting $H$ increase proves the theorem.
\end{proof}

\subsubsection{Exact representation without a pointwise hypothesis}
\label{pg:sec:exactcover}

The grid identity alone has a structural consequence. A piece
means a progression $n=q l+r$, $0\le r<q$, restricted by
\[
                \prod_{i=0}^s\mathbf1_{E_i}(U_i^n x)=1 .
\]
On an extension we use this definition with the lifted maps.

\begin{theorem}\label{pg:thm:exactcover}
Under \eqref{pg:eq:partialgrid}, on a single standard commuting
probability extension the set $D=1$ is a disjoint union of
countably many pieces, almost surely for \emph{all} integer times.
On each piece there are measurable circle polynomials
$P_{i,x}$ of degrees at most $m_i-1$ such that
\[
                  Y(x,n)=\sum_{i\in I}P_{i,U_i^n x}(l).
\]
Here $x$ denotes the extended point and the left side uses
its image below. If $D_M$ denotes the indicator of the
portion left after the first $M$ pieces then
\[
          \lim_{M\to\infty}\limsup_{N\to\infty}
          \frac1N\sum_{n=0}^{N-1}\int D_M(x,n)\,d\mu(x)=0 ,
\]
using the extended measure. No endpoint convergence hypothesis
is needed. If all $m_i=1$ we may take $q=1$ throughout.
\end{theorem}

\begin{proof}
Use the notation and the order of elimination in the proof
of Theorem~\ref{pg:thm:partialgrids}. Define $p_{d,r}$ by the
same averages, now taking the $L^2$ limit by
\cite[Theorem~1.1]{Tao}. The construction of $B,P$ for a
moving $j$ goes through unchanged. Testing against continuous
functions of $x$ needs only weak convergence of these block
averages, and the two grid properties are closed conditions.
If compact coding has passed to a factor, join the resulting
extension relatively independently with the original system
over that factor. This preserves the actions, the grid
identities and the conditional probabilities given $x$.

\paragraph{Coverage at each time.}
Almost surely in $y$, for every $n$ with $c_n(y)=1$ there is
some $d\ge1$ with $p_{d,n\bmod d}(y)>0$. First fix $n$.
On the event $c_n=1$ almost every point belongs to
\[
             F_{n,d}=\{c_{n-dh}=1,\ 0\le h<m\}
\]
for some $d$. Otherwise apply multiple recurrence to the
positive-measure exceptional set, using the identity and
$(U_iU_j^{-1})^{-h}$ for all $i$ and $1\le h<m$.
A common return gives precisely the required activations.
For $m=1$ take $d=1$.

Next, for any fixed $d$, $p_{d,n\bmod d}$ is positive
almost everywhere on $F_{n,d}$. If its zero set meets this
event in a set $E$ of positive measure, apply the positive
lower average in \cite[Theorem~A]{FKcorners} to $E$ using
the identity and all $(U_iU_j^{-1})^d$. On a common return
at time $v$ each factor at index $i$ of all the indicators
$c_{n+d(v-h)}$ is one. Thus the integrals over $E$ of
their product have positive lower average. Yet their
average tends to the integral of $p_{d,n\bmod d}$ over
$E$, since a fixed shift of the averaging interval is
harmless. This is a contradiction. Take countable intersections.

We also need a statement about high times. As $H$ increases,
the upper limiting mean of the probabilities of $c_n=1$
with $p_{d,n\bmod d}<1/H$ for all $1\le d\le H$ tends to zero.
Use exactly the binary shift argument above, choosing the
first weak limit along a subsequence attaining the limsup
for fixed $H$. The bound $1/H$ on progressions still holds
by testing the $L^2$ block limit against the fixed indicator
of $p_{d,r}<1/H$. When $m=1$ the same conclusion with
$d=1$ alone follows directly by that bound.

\paragraph{Lifting the powers.}
An extension for $V_i=U_i^d$ can be used on an extension
for the original $U_i$. For each $g\in\{0,\ldots,d-1\}^s$
adjoin a point $z_g$ of the power extension over $U^g x$,
independently given $x$ with the respective conditional laws.
The new $i$th map advances $x$ by $U_i$ and places in
coordinate $g$ the old $z_{g+e_i}$ when there is no wrap.
On wrap use $\widehat V_i z_{g+e_i-de_i}$, with
$\widehat V_i$ the power extension map. These maps commute,
are invertible and preserve the law by equivariance of the
conditional laws. Their $d$th powers act on coordinate zero
by the required $\widehat V_i$. A set or coefficient there
read at time $l$ under $\widehat V_i$ is thus read at
$n=dl+r$ under the new $i$th map after precomposition by
its inverse $r$th power. The initial map stays the identity.
Successive progression restrictions simply compose, with
affine substitutions in the integer polynomial arguments.

\paragraph{Partition and induction.}
Induct on $|I|$, using $Y=0$ on $D=1$ at the empty set.
For moving $j$ take countably many independent copies over
the base of each lifted block construction, for every
$d,r$ (only $d=1$ when $m=1$). Their joint law is preserved
by the coordinatewise maps by conditional equivariance.
At time $n$ a trial for $d,r$ applies only on that residue.
On it, success $B=1$ is an event at the $j$th endpoint,
of conditional probability $p_{d,r}(U_j^n x)$.
Enumerate the trials. At every active time almost surely
some trial succeeds, by coverage and conditional independence.
Disjointize by first success. Each earlier failure on its
applicable residue is another restriction at the same
endpoint. Finitely many such tests can be handled by
splitting into finer progressions.

The upper limiting mean probability of remaining uncovered
tends to zero. Indeed include for every $d\le H$ (only $d=1$ if $m=1$) and every
residue at least $H^2$ trials. Except for the small set of
high times just estimated in mean, a suitable block has
conditional success probability at least $1/H$, and the
conditional failure probability is at most $\exp(-H)$.

On each success use the grid property of $Y'-P$ on $D'B=1$
and apply induction there for the remaining indices. Impose
the earlier failures only after this step. The removed $P$
is a polynomial at $j$ of the asserted degree. Lift each
further extension by the power construction and join the
countably many extensions independently over the current
system. For $I=\{0\}$ no random trials are necessary. For
each $d,r$ use the event at the start that some block exists
on this residue, using just $d=1$ for $m=1$. Use the first
successful residue test in a fixed order, disjointizing
by refinement as above. Choose the first block in a fixed
enumeration of the integers, and interpolate as in the
initial case above. The coverage argument applies at every
time. The high-time bound applies too, since $p_{d,r}>0$
implies existence of such a block almost surely by the
$L^2$ limit.

For the remainder estimate first retain finitely many
first successes, then finitely many induction pieces for
each. Restricting by further indicators can only decrease
the remainder. The mean estimate in $l$ transfers to
$n=dl+r$ by the fixed density factor $1/d$. Thus finite
subcollections have arbitrarily small upper limiting
mean remainder, proving the assertion for any enumeration.
\end{proof}

Under just the ordinary degree-zero assertion at length $s$
the remainder also has vanishing upper density as $M\to\infty$
almost surely. For fixed $M$ its averages converge by
subtracting finitely many piece indicators from $D$, using
powers on each progression. The decreasing limits have
integrals tending to zero. Hence the theorem gives another
proof of Theorem~\ref{pg:thm:partialgrids} by summing finitely
many pieces, then using this density estimate.

\subsection{Combining classes of shifts on a stationary field}
Fix $k\ge2$. On $\mathbb T^{\mathbb Z^k}$ write
$(S^g w)(h)=w(g+h)$, $S_i=S^{e_i}$ for the standard basis
and $e_0=0$, $S_0=1$. Use a stationary Borel probability,
invariant under the lattice shifts. Let $C$ be a nonzero
integer-valued polynomial on $\mathbb Z^k$ of separate
degrees $d_i$ and put $d_0=0$. The simplex assertion asks
for almost sure convergence of
\[
 \frac1N\sum_{n=0}^{N-1} b_n e(L_n^C(w)),\qquad
 L_n^C(w)=\sum_{g\ge0,\ \sum_i g_i\le n} C(g)w(g),
\]
with the same ordinary and simultaneous conventions.

The reduction in Theorem~\ref{pf:thm:collapsed} combines one class
on a factor. In Theorems~\ref{cf:thm:periodsupports}--\ref{cf:thm:corners} the several-class
argument uses additional assumptions on character supports.
We remove those assumptions at the same summed multiplicities.
The value test of Theorem~\ref{cf:thm:matching} has different hypotheses
and can give smaller degrees. We reproduce the setup of
Appendix~\ref{app:class} to specify the application of the grid theorem.

Use a nonempty family of additive real heights $\ell$ on
$\mathbb Z^k$. Require \emph{each} height separately to
take $k+1$ distinct values on $e_0,\ldots,e_k$. On the original space put
\[
 \mathcal B_*=\bigcap_{\ell}\bigcap_{m\ge1}
                 \sigma(w(g):\ell(g)\le-m)
\]
with completion throughout. Write $A_i$ for shift operators,
$A_0=1$, and $A^g=\prod_i A_i^{g_i}$.
Take a nonzero integer polynomial $B$ and Laurent polynomials
$P_i(n,A)$ with integer Laurent coefficients in the binomial
basis in $n$ of degrees at most $d_i$ such that for $n\ge0$
\begin{equation}\label{pg:eq:isolatedpartial}
 B(A)\sum_{g\ge0,\ \sum g_l\le n} C(g)A^g
           =\sum_{i=0}^k A_i^n P_i(n,A).
\end{equation}
These exist by partial fractions, as in Theorem~\ref{wf:thm:simplexweights}.
Lift the law by Haar probability on solutions $B(A)u=w$.
Write $K=\ker B(A)$ on the full array group,
$\chi_P(u)=e((P(A)u)(0))$, and use the same notation for
shifts on the lift. Write $\mathcal T_*$ for the intersection
of the corresponding pasts of $u$. Its invariant part for
translations by $K$ is precisely the pullback of $\mathcal B_*$
by the proofs of Theorems~\ref{pf:thm:isolatedvertices} and~\ref{pf:thm:collapsed}.

For each character $\gamma$ of $K$ write $B_\gamma$ for the
essential union of nonzero supports of $\mathcal T_*$-measurable
eigenfunctions transforming by $\gamma$ under translations
by $K$. A character is available where this event holds.
The set $\Lambda(u)$ of available characters forms a
subgroup almost surely. The events $B_\gamma$ lie in
$\mathcal B_*$ and admit unit eigenfunctions on them by
countable patching. Composition by a shift transports
both the character and its support. The projected character
$\mathbb E[\chi_P\mid\mathcal T_*]$ vanishes off
$B_{\chi_P|_K}$. The projection theorem
Theorem~\ref{pf:thm:tailintersection} allows these conditional expectations
at all moving vertices before evaluation at $S_i^n u$,
with vanishing error simultaneously for all nilsequences.
The factor at index zero is fixed in time.

Partition the vertices into classes indexed by $0,\ldots,s$
with vertex zero in class zero. Let $U_j$ be a representative
shift in class $j$, taking $U_0=1$. Assume that for some
$b\ge1$, $S_i^b$ and $U_j^b$ agree on $\mathcal B_*$
whenever $i$ belongs to class $j$. Put
$m_j=\sum_{i\text{ in class }j}(d_i+1)$.
\label{pg:sec:allclasses}

\begin{theorem}\label{pg:thm:allclasses}
Assume that each height separates all vertices as above.
No condition on character
supports or invariant algebras of ratios is required.
The universal ordinary moving endpoint assertion for one position
of degree $m_j-1$ per class $j>0$ implies the simultaneous
simplex assertion.
\end{theorem}

\begin{proof}
Index the classes by $j=0,\ldots,s$, using zero for the
class containing the initial vertex. Write $I_j$ for its
indices, $U_j$ for the representative, $U_0=1$, and
$m_j=\sum_{i\in I_j}(d_i+1)$. Use the lift and projection
of Theorem~\ref{cf:thm:aggregatesupports}. Keep the initial
factor apart. Use just the first restriction in that proof,
namely the individual good sets $G_{j,r}$ on
$n=ql+r$ with $q=bh!$, $0\le r<q$, evaluated at $U_j^n u$.
Explicitly, put $V_i=S_i U_j^{-1}$ for $i\in I_j$. Then
\[
 G_{j,r}=\bigcap_{i\in I_j}\bigcap_{l\ge0} B_{\eta_i(ql+r)},
 \quad \eta_i(n)=(\chi_{P_i(n,A)}\circ V_i^n)|_K .
\]
The Birkhoff errors for these restrictions vanish as $h\to\infty$. In particular
the initial index is included, since availability of all
the projected moving characters implies its availability
by the identity on $K$. The character identity on $K$
continues to all negative times by the recurrence with
invertible constant term in the proof of Theorem~\ref{pf:thm:tailcompletion}.
Membership holds also at negative
times along the progression by binomial differencing in
the class frame, since the internal relative powers fix
$\mathcal B_*$.

Write $D_j(u,l)=\mathbf1_{G_{j,r}}(U_j^{ql+r}u)$,
$D=\prod_j D_j$. On $D_j=1$ form the genuine phase $W_j$
of the class from unit representatives for the individual
binomial characters as in Theorem~\ref{cf:thm:aggregatesupports},
now read in the original frame. At zero insert the unit
representative for the initial index and cancel it outside
the average on its support. Extend each $W_j$ by zero off
its own set. The remaining amplitudes on $D=1$ are mixtures
of polynomial phases of degree at most $m_j-1$ evaluated
at $(U_j^q)^l u$, with the shift $U_j^r$ absorbed. The sum
\[
                 Y=\sum_{j=0}^s W_j\qquad (D=1)
\]
is $\mathcal B_*$-measurable at every time, since it is
measurable on the lifted tail intersection and its character
on $K$ vanishes. Set $Y=0$ off $D=1$.

Use the maps on space and time
\[
   T_j(u,l)=(U_j^q u,l-1),\qquad
   R_i(u,l)=((S_i U_j^{-1})^q u,l)\quad(i\in I_j).
\]
The $R_i$ fix $D_j$, $D$ and $Y$ by agreement on $\mathcal B_*$.
For every positive integer $d$ we have globally
\[
          \prod_{i\in I_j}
             \big(1-R_i^d T_j^d\big)^{d_i+1} W_j=0 .
\]
Indeed the individual summand for $i$ on $D_j=1$ is a
polynomial of degree at most $d_i$ in $l$ whose coefficients
are evaluated at $(S_i^q)^l u$, with fixed translates
absorbed. This follows directly from the unit representatives
in the relative frame, where the evaluation is at
$(S_iU_j^{-1})^{ql} U_j^{ql+r}u$. The set $D_j=1$ is fixed
by $T_j$ and all internal $R_i$, so zero extension works.

For each chosen grid step $d$ in direction $j$ the sequence
$Z_t=T_j^{dt} W_j$ thus satisfies the recurrence with
shift polynomial
\[
              \prod_{i\in I_j}(1-R_i^d z)^{d_i+1}.
\]
Both extreme coefficients are invertible. Hence for any
integer $a$ we can recover $Z_0$ from $Z_{a+h}$,
$0\le h<m_j$, by Laurent polynomial operators in the
commuting $R_i$ with integer coefficients. Upon setting
the $R_i$ equal to one these operators are precisely
$\lambda_{m_j,h}(-a)$, since the recurrence then gives
ordinary polynomial interpolation from consecutive nodes.
Subtract this recovery formula from $Z_0$ to get an
operator killing $W_j$. Take the product of these operators
over all classes with independent grid choices. By commutation
it kills $\sum_j W_j$ everywhere.

At a point with the entire grid in $D=1$, every term of
the expansion reads the sum on that grid, possibly with
additional internal shifts. Those shifts preserve $D$ and
act trivially on $Y$ there. We can therefore replace the
sum by $Y$ and set all the $R_i$ equal to one in the
operators. This proves \eqref{pg:eq:partialgrid} for the full
index set and the maps $U_j^q$.

Apply Theorem~\ref{pg:thm:partialgrids} with the indicated
masks and independent uniform parameters for the mixtures,
fixed by all maps. The degree bounds are unchanged.
Integrate over the parameters on sections of the common
conull set, restore the fixed factors, combine residues
and let $h$ increase. The original readings are functions
of the field, so taking sections over the field gives the
conclusion.
\end{proof}

\subsubsection{The converse with a nontrivial initial class}
\label{pg:sec:initialconverse}

Allow arbitrary classes including the initial one.
Let $J_j=I_j\setminus\{0\}$ and $n_j=|J_j|$. Here $I_j$
denotes the vertex set of class $j$. For $j>0$ set
\[
 D_j=\deg_H\sum_{\substack{a\ge0,\ \operatorname{supp}a\subseteq J_j\\
                                      |a|_1=H}} C(r+ma),
\]
with $m,r$ symbolic. The sum is a polynomial by binomial
summation, as in Theorem~\ref{cf:thm:poweredfibers}. These degrees agree
with those computed by simultaneously grouping all classes,
since summation over other fibers acts linearly on the
coefficients in the other residues without raising this
degree, while setting every other total to zero preserves
the whole display. In particular
\[
             n_j-1\le D_j\le m_j-1 .
\]
For the lower bound specialize the symbolic parameter $m$
to zero, obtaining $\binom{H+n_j-1}{n_j-1}C(r)$.
The upper bound is attained if some monomial attains all
the individual degrees in the class at once. Indeed in
the binomial basis that unique top multi-index within the
class has nonzero coefficient polynomial in the remaining
residues, and lower totals contribute smaller degrees.

\begin{theorem}\label{pg:thm:initialconverse}
The ordinary moving endpoint assertion at degrees
$(D_j)_{j>0}$ is equivalent to the ordinary simplex assertion
for all stationary fields with agreement after powers within
each class on the entire field, including the initial class.
Both are also equivalent to their simultaneous versions.
For the field assertion it suffices to test any one
sufficiently large prescribed common power.
\end{theorem}

For a singleton initial class the full-field equivalence
comes from Theorem~\ref{cf:thm:poweredfibers}. Here a power of each
shift in $J_0$ is the identity. The extra summation in
these coordinates can give a pole of high order at one.
We account for it even when only ordinary convergence is
assumed. The case $s=0$ needs no converse, and the forward
implication then follows from Theorem~\ref{pg:thm:allclasses}.

\begin{proof}
Suppose $s\ge1$. Use Theorem~\ref{pg:thm:allupgrade} for the
endpoint upgrade. Given simultaneous endpoint convergence,
split the sites as $r+ma$, $0\le r_i<m$, where $m$ is a
common power witnessing the full-field agreement. At radius
$ml+b$, $0\le b<m$, the cutoff for $|a|_1$ is
$l-\lceil(|r|_1-b)/m\rceil$. The formal series in the cutoff,
for each residue, is
\[
     \frac1{1-z}\sum_{a\ge0} C(r+ma)
           \prod_{j=0}^s (zA_j)^{\sum_{i\in J_j}a_i}.
\]
In this proof $A_1,\ldots,A_s$ are free shift indeterminates
for the powered representatives, with $A_0=1$. Grouping
by the total in $J_j$ shows a pole of order at most $D_j+1$
at $1/A_j$ for $j>0$. The series is proper by expansion in
binomial monomials. The partial fraction and lattice argument
of Theorem~\ref{wf:thm:simplexweights} therefore gives endpoint degrees at
most $D_j$ plus a scalar polynomial at the start from the
pole at one. In detail, clear the shift denominators,
solve the resulting lattice equation on a commuting extension,
and compare coefficients, taking the product of the Haar
solution kernels over the base for the finitely many residues.
The fixed cutoff offsets are absorbed by translating each
reading and its polynomial argument. The scalar phase is a
nilsequence at each start. Apply simultaneous convergence,
take sections and combine the finitely many progressions.

\paragraph{Prescribing one progression.}
Conversely assume ordinary simplex convergence for the
specified powered fields. Use the counters and auxiliary
fields of the proof of Theorem~\ref{wf:thm:simplexweights}, with the following
changes for the repeated poles. Fix a sufficiently large
integer $m$ and put $b=\lfloor m/2\rfloor$. Take arbitrary
commuting maps at the $s$ moving positions. We can first
work with polynomial phases alone, absorbing unit-valued
observations in the constant terms and using uniform
approximation by linear combinations of signs for general
bounded observations. Let $F_l$ be the desired additive
sum at time $l$. Its series has denominator
$\prod_{j>0}(1-zA_j)^{D_j+1}$ and numerator of degree less
than the denominator degree, with circle function coefficients.

Adjoin independent uniform counters modulo $m$, one per
coordinate $1,\ldots,k$. Each action advances its counter
and on wrap applies the map of its class, using the identity
for class zero. We use commuting extensions of the class maps
before adding counters. At zero initial counters the reading
at site $r+ma$ is $c_r$ translated by the class totals of
$a$ for a freely chosen family of circle functions $c_r$.
Thus the series at radii $ml+b$ has columns
\[
 \frac{z^{l(r)}\, W_{C_r}(z)}
 {(1-z)\prod_{j=0}^s(1-zA_j)^{n_j}},\qquad
 l(r)=\left\lceil\frac{|r|_1-b}{m}\right\rceil,\quad
 C_r(a)=C(r+ma),
\]
where for a rational polynomial $P$ we write
\[
 W_P(z)=\prod_{j=0}^s(1-zA_j)^{n_j}
           \sum_{a\ge0} P(a)\prod_{j=0}^s
                                      (zA_j)^{\sum_{i\in J_j}a_i}.
\]
It is bounded at infinity by binomial expansion.

\paragraph{The span with repeated poles.}
Work over $\mathbb Q(A_1,\ldots,A_s)$.
For each $l=0,\ldots,k$, the residues with $l(r)=l$
contain a Cartesian block of side $\deg C+1$ for large $m$,
since the open unit cube meets
$l-1/2<\sum_i x_i<l+1/2$. By interpolation in $r$,
the span of the numerators contains $z^l W_P$ for each
derivative $P(a)=(\partial^\nu C)(ma)$ including order zero.
Conversely these derivatives span all $C_r$.

For each moving class the maximum pole order of these $W_P$
at $1/A_j$ is $H_j=D_j+1-n_j$, counting regularity as
order zero. Indeed for large $m$ some residue attains $D_j$
by polynomial interpolation, since a nonzero symbolic
coefficient remains nonzero for all but finitely many $m$
and cannot vanish on the whole residue grid. In the sum
before multiplication by the prefactor, the generating
series of its leading coefficient in the other class totals
is nonzero. This follows by setting those totals to zero.
It remains nonzero at $z=1/A_j$ because the arguments
$A_t/A_j$ for $t\ne j$ with $n_t>0$ are algebraically
independent, including $1/A_j$ if $n_0>0$. Thus the pole
there really has order $D_j+1$ before multiplication.
At one simply let $H_0$ be the maximum pole order of
the $W_P$ there, or zero when regular.

The numerators span every rational function with those
pole bounds, no other finite poles and polynomial part of
degree at most $k$. Process the nonzero derivatives
in increasing total degree of $P$, starting with constants
which give all polynomials through degree $k$. For each
new $P$, the increase in maximum pole order at $1/A_j$
is at most $n_j$. To see this, put $X=zA_j$ and let
$\Delta_i P(a)=P(a+e_i)-P(a)$. The series for
\[
          \prod_{i\in J_j}\big((1-X)-X\Delta_i\big)P
\]
under the same summation defining $W$ is the series
restricted to $a_i=0$ for every $i\in J_j$, with the
same prefactor. This follows by telescoping, one index
at a time. The result is regular at $1/A_j$. The term
without differences is $(1-X)^{n_j} W_P$. All other terms
involve earlier derivatives by Taylor expansion. This
proves the claimed increase, also for the pole at one.

The increases sum to at most $\sum_j n_j=k$. Multiplication
of $W_P$ by a polynomial of degree at most $k-1$ prescribes
all the new principal coefficients simultaneously. Indeed
at a pole increasing by $a$ the leading coefficient is nonzero,
so we may prescribe the multiplier modulo the $a$th power
of its linear factor. Use the Chinese remainder theorem
for these distinct factors. The remainder has the previous
bounds, proving the spanning assertion by induction.

Clear the common denominator
\[
          Q=(1-z)\prod_{j=0}^s(1-zA_j)^{n_j+H_j}.
\]
Thus the columns after clearing span every polynomial
through degree $\deg Q-1=k+\sum_j H_j$. Their coefficients
are integer shift polynomials. Indeed the rational
expressions become polynomials after clearing, and the
original power series of each column and $Q$ have integral
polynomial coefficients. The series of $F_l$ multiplied by
$Q$ is also a polynomial in this range. Use a full rank
square minor and solve the coefficient system on a commuting
extension by the determinant and adjugate construction of
Theorem~\ref{wf:thm:simplexweights}. Rational scalars were used only for
rank. This realizes $F_l$ at all $ml+b$.

\paragraph{Eliminating other radii.}
For each other residue $u$ take its representative
$h\in(b,b+m)$. Use a separate independent Haar circle
array on $\mathbb Z^s$ shifted by the moving class maps.
Choose $d_1+2$ consecutive vectors in direction $e_1$
in the residue cube with sums
$h,\ldots,h+d_1+1$ or $h-d_1,\ldots,h+1$, using the
option fitting inside $(b,b+m]$. At least one fits for
large $m$. Choose the singleton side of this cut at $h$
to have vector $r_*$ with $C(r_*)\ne0$. This is possible
uniformly for large $m$. The desired sum $h$ or $h+1$
lies between $m/2-O(1)$ and $3m/2+O(1)$. As $k\ge2$,
distribute the sum nearly equally over the $k$ coordinates,
leaving room for a fixed grid in the first $k-1$
coordinates and the bounded steps in direction $e_1$.
The last coordinate is determined by the sum. Only finitely
many sum hyperplanes can annihilate $C$ identically, by
the distinct linear factors. On the others a grid of
side $\deg C+1$ suffices.

At these consecutive residues add the array reading at
zero times $(-1)^t\binom{d_1+1}{t}$ in order,
$0\le t\le d_1+1$. Whole blocks cancel by differencing,
and at the prescribed radii every block is whole or absent.
At radius $ml+u$ the partial blocks occur just on the shell
$|a|_1=l+(u-h)/m$. Their coefficients are
$\pm C(r_*+ma)$, all with the same sign convention.
To check cancellation after integration, consider the array
entry whose first moving class total is the entire shell
size $H$, all other moving totals zero. This forces every
initial coordinate to be zero too. Its coefficient up to
sign is the fiber polynomial obtained by summing
$C(r_*+ma)$ over $a$ supported on $J_1$ of total $H$.
It is nonzero at $H=0$ and hence nonzero for all sufficiently
large $H$. Integration over that Haar entry gives zero
for the exponential. This works even if coordinate one
itself belongs to the initial class.

All additions use a single observable. The powered
agreements still hold including at the initial class.
The zero-counter event has positive measure. Integrating
the convergent averages through radius $mN-1$ over the
auxiliary arrays on almost every remaining section gives
$m^{-1}$ times the desired ordinary means, up to a vanishing
error. Taking sections back through the commuting extension
proves the converse.
\end{proof}

\paragraph{An equivalence for directional pasts.}
Suppose that in each moving class some monomial of $C$
attains the individual degrees of all its variables at once.
This includes weight one for every partition, even with
additional indices in the initial class. Then the following
assertions are equivalent.
\begin{enumerate}
\item Ordinary moving endpoint convergence for the list
$(m_j-1)_{j>0}$.
\item Simultaneous simplex convergence on every field with
the powered agreement on an intersection as above.
\item Ordinary simplex convergence on every field with the
powered agreement on the entire field.
\end{enumerate}
Indeed Theorem~\ref{pg:thm:allclasses} gives the first implication.
The second follows by restriction, since separating heights
exist. For the last implication use
Theorem~\ref{pg:thm:initialconverse}, with $D_j=m_j-1$ for
every $j>0$. A class of size two for weight one thus leads to
a moving linear phase. We do not prove the unrestricted
endpoint theorem.

\subsubsection{The exact degree for a pair}
\label{pg:sec:pairdegree}

In Theorem~\ref{pg:thm:allclasses} suppose one moving class $c$
has exactly two members, relabelled $1,2$, with $U_c=S_1$.
Use the symbolic degree
\[
       D_c=\deg_H\sum_{a=0}^H
             C(r_1+ma,r_2+m(H-a),r_3,\ldots,r_k),
\]
with $m,r_1,\ldots,r_k$ indeterminates. This is the degree
of Theorem~\ref{pg:thm:initialconverse} for this pair, independently
of other groupings. Indeed summing also over fibers of other
moving classes cannot raise this degree, and taking the other
totals zero retains it.

\begin{theorem}\label{pg:thm:pairdegree}
Theorem~\ref{pg:thm:allclasses} holds with the degree at the
chosen class $c$ reduced from $d_1+d_2+1$ to $D_c$ and
all other degrees unchanged. In particular, if the other
classes are singletons, the following are equivalent, both
for ordinary convergence and for simultaneous convergence
against nilsequences.
\begin{enumerate}
\item The moving endpoint assertion holds with degrees
$D_c,d_3,\ldots,d_k$.
\item The simplex assertion holds whenever $S_1,S_2$ agree
after a common positive power on an intersection of remote
pasts for a nonempty family of heights, \emph{each} taking
$k+1$ distinct values on $e_0,\ldots,e_k$.
\item The simplex assertion holds whenever $S_1,S_2$ agree
after a common positive power on the whole field.
\end{enumerate}
\end{theorem}

As in the remark following Theorem~\ref{cf:thm:poweredfibers}, $C(g)=g_1-g_2$ gives $D_c=1$, while the sum
of the separate orders would give degree three. The polynomial
$C(g)=g_1+g_2$ gives $D_c=2$.

\begin{proof}
Write $B_H(r)$ for the sum defining $D_c$, suppressing $m$.
Then
\[
       B_{H+1}(r)-B_H(r+me_1)=C(r+m(H+1)e_2).
\]
Interchanging the indices gives the other boundary.
Thus $D_c\ge\max(d_1,d_2)$. In particular the mixture phases
in Theorem~\ref{pg:thm:allclasses} fit the new degree. We prove
its grid identity using only $D_c+1$ interpolation nodes at $c$.

Keep the notation of that proof on the progression $n=ql+r$,
where $r$ now denotes the time residue. Take any grid.
For all classes other than $c$, take the operators with
internal shifts obtained by recovery from consecutive
nodes in that proof. Denote their product by $\mathcal J$.
At class $c$ use the scalar operator
\[
   L(T_c)=\sum_v b_v T_c^v,\qquad
   L(z)=1-\sum_{h=0}^{D_c}\lambda_{D_c+1,h}(-a)z^{d(a+h)}
\]
for the chosen offset $a$ and step $d$. Its coefficients
have zero moments through degree $D_c$. Of the terms in
$\sum_j W_j$, all except the two at $c$ are killed by
$\mathcal J$. Split $W_c=W^{(1)}+W^{(2)}$, with both terms
extended by zero off the class event of the preceding proof,
whose indicator we now denote by $D^{\rm act}_c$.
The first term is killed by $L(T_c)$.

\paragraph{One internal difference.}
Put $R=(S_2 S_1^{-1})^q$ acting by composition with
time unchanged. Then $(RT_c)^v W^{(2)}$ is polynomial in
$v$ of degree at most $d_2$ on the whole space since
$D^{\rm act}_c$ is fixed along this line. Consequently
\[
 \mathcal J L(T_c)\sum_j W_j=(R-1) Z,\qquad
 Z=\mathcal J\sum_v b_v
             \frac{R^{-v}-1}{R-1}(RT_c)^v W^{(2)} .
\]
Indeed the subtracted sum with $R^{-v}$ replaced by one
vanishes. The quotient is an integer Laurent polynomial
even for negative $v$. Every term on the right is read
at a grid point up to internal shifts, which preserve all
class indicators. The event that the grid is active lies
in $\mathcal B_*$ at each time and is also preserved by $R$.
We show that $Z$ there is invariant under $K$.

\paragraph{Divisibility before restriction.}
Work over the integral domain
$\mathcal A=\mathbb Z[A_1^{\pm1},\ldots,A_k^{\pm1}]$,
with $A_0=1$. Use the same letters for the formal operators,
replacing composition by $S_i$ with multiplication by $A_i$
and keeping time translations. In particular now
$R=A_2^q A_1^{-q}$. Put
\[
     F_{i,l}=A_i^{ql+r}P_i(ql+r,A),\qquad
     \sum_{i=0}^k F_{i,l}=B(A) M_l.
\]
Here $B$ is the clearing polynomial in
\eqref{pg:eq:isolatedpartial}, and for $l\ge0$
\[
              M_l=\sum_{g\ge0,\ |g|_1\le ql+r} C(g) A^g .
\]
The equality extends with $M_l\in\mathcal A$ to all integers
$l$ by the recurrence with forward shift polynomial
$\prod_i(z-A_i^q)^{d_i+1}$, since its constant coefficient
is a unit. Indeed the recurrence holds on the $F_{i,l}$
in their sum, hence on $M_l$ for nonnegative times by
cancelling $B$, and determines the negative times.

We claim that $\mathcal J L(T_c) M$ is componentwise zero in
$\mathcal A/(R-1)$. In this quotient $A_1^q=A_2^q$.
For large $l$ separate the sites by residues $g=t+qg'$,
$0\le t_i<q$. Grouping the first two entries of $g'$ by
their sum gives a simplex with weight of degree at most
$D_c$ in this sum and at most $d_i$ in each remaining variable.
Its radius is $l-\lceil(|t|_1-r)/q\rceil$. By binomial
summation its series in the radius has denominator dividing
\[
       (1-z)(1-zA_1^q)^{D_c+1}
                       \prod_{i=3}^k(1-zA_i^q)^{d_i+1}.
\]
This just means that multiplication by the displayed product
gives a polynomial, valid also over this quotient ring.
Thus, writing $F$ for forward time shift, the product
\[
       (1-F^{-1})(1-T_c)^{D_c+1}
                       \prod_{i=3}^k(1-A_i^q F^{-1})^{d_i+1}
\]
kills $M$ for large $l$ there. Here $T_c=A_1^q F^{-1}$.
The operator $\mathcal J L(T_c)$ is a Laurent multiple of
this product. Indeed $L(z)$ is divisible by $(1-z)^{D_c+1}$
by its moments. Each other recovery operator in the variable
$T_j$ is divisible by
$\prod_{i\in I_j}(1-R_i^d T_j^d)^{d_i+1}$ with its own
grid step $d$, since recovery is precisely reduction of
the constant monomial modulo the recurrence polynomial
using the consecutive powers with exponents $a,\ldots,a+m_j-1$
in the variable $T_j^d$. Each factor contains
$1-R_i T_j=1-A_i^q F^{-1}$. This proves the claim at large
times, and the original recurrence for $M$ propagates it
backwards, as all operators commute.

Construct $Z_l^{\rm form}$ from the formula for $Z$ replacing
$W^{(2)}$ by $F_{2,l}$. The very same operator calculation
in $\mathcal A$ gives
\[
    (R-1) Z^{\rm form}
       =\mathcal J L(T_c)\sum_i F_i
       =B(A)\mathcal J L(T_c)M .
\]
By the claim the last sequence is a multiple of $B(A)(R-1)$.
Cancel $R-1$ in $\mathcal A$ to conclude that
$Z_l^{\rm form}$ is a multiple of $B(A)$ for every $l$.

\paragraph{Returning to the grid.}
On the event that the grid is active, the character on $K$
of $e(Z)$ is exactly the restriction of
$\chi_{Z_l^{\rm form}}$, by the construction of the unit
representatives at the nodes and transport by the internal
shifts. Thus the character is trivial. The function $Z$ on
that event, extended by zero, belongs to $\mathcal B_*$
by the invariant part of the lifted tail intersection.
In particular it is fixed by $R$. Since the event itself
is fixed, $(R-1)Z$ vanishes on the active grid.
Specializing the remaining internal shifts to one there,
as in Theorem~\ref{pg:thm:allclasses}, gives the desired grid
identity. The rest of that proof is unchanged. When all
other classes are singletons the reverse implication follows
from Theorem~\ref{pg:thm:initialconverse}, proving the equivalence.
\end{proof}

\subsubsection{A pair inside a larger class}\label{pg:sec:insidepair}
Keep the assumptions of Theorem~\ref{pg:thm:allclasses}. Let
$1,2$ now be any two indices of a single moving class $c$.
Take $U_c=S_1$, which preserves the powered agreement.
Let $D_{12}$ be the degree defined just before
Theorem~\ref{pg:thm:pairdegree} by summing only over this pair.

\begin{theorem}\label{pg:thm:insidepair}
In Theorem~\ref{pg:thm:allclasses} the degree at $c$ may be
replaced by
\[
       M-1=D_{12}+\sum_{i\in I_c\setminus\{1,2\}}(d_i+1)
\]
with the other degrees unchanged. In particular one may
use the largest saving $d_1+d_2+1-D_{12}$ among pairs
inside the chosen class.
\end{theorem}

\begin{proof}
Use the notation of Theorem~\ref{pg:thm:pairdegree}, retaining
$\mathcal J$ for the operators outside $c$. At $c$ use $M$
nodes. Instead of scalar interpolation take the recovery
operator $L(T_c)=\sum_v b_v T_c^v$ for the polynomial
\[
       (1-z)^{D_{12}+1}
          \prod_{i\in I_c\setminus\{1,2\}}
                         (1-R_i^d z)^{d_i+1},
                \qquad z=T_c^d .
\]
That is, subtract from one its representative with exponents
$a,\ldots,a+M-1$ modulo this polynomial in the Laurent ring.
Existence and uniqueness follow by monic division after
multiplying by $z^{-a}$, since both extreme coefficients
are units. Thus $b_v$ are integer Laurent polynomials in
the other internal shifts of $c$, with
$v\in\{0\}\cup\{d(a+h):0\le h<M\}$. The moments
$\sum_v b_v\binom vt$ vanish through $t=D_{12}$ by
divisibility by $(1-T_c)^{D_{12}+1}$.

All class terms other than the pair are killed by the
corresponding factors. The first member is killed by the
moments. Since $D_{12}\ge d_2$, the same moments give
\[
 \mathcal J L(T_c)\sum_j W_j=(R_2-1)\mathcal J\sum_v b_v
           \frac{R_2^{-v}-1}{R_2-1}(R_2T_c)^v W^{(2)} .
\]
Everything on the right is still read on the grid up to
internal shifts. Formally $\mathcal J L(T_c)$ contains
every factor used in the divisibility argument of
Theorem~\ref{pg:thm:pairdegree}. Indeed the extra members of
$c$ each supply $(1-A_i^q F^{-1})^{d_i+1}$ through their
own factor here. Thus modulo $A_2^q=A_1^q$ the operator
kills the formal simplex sequence by grouping just the
pair. Cancellation before restriction to $K$ gives the same
vanishing on the active grid. Setting all the internal
shifts to one gives interpolation at $M$ nodes as required.
The mixture degrees also fit, since $M-1$ dominates every
individual degree in the class.
\end{proof}

For instance let $C(g)=g_1-g_2$ and combine any number
$p\ge2$ of coordinates including $1,2$ in a moving class,
with all other classes singletons. The bound becomes $p-1$
since $D_{12}=1$. This gives precisely the equivalence with
the endpoint assertion of that degree and degree zero
elsewhere. Indeed for agreement on the entire field the
fiber sum at total $H$ is
$(r_1-r_2)\binom{H+p-1}{p-1}$ by symmetry, so
Theorem~\ref{pg:thm:initialconverse} gives the reverse implication.
The proof uses one pair and does not add savings from
different pairs.

The degrees in these equivalences specify universal tests.
We do not assert a strict hierarchy among the convergence
statements for different degree lists.

\section{Uniform cancellation and sparse prediction for multiple ergodic averages}\label{app:sparse}

\subsection{One sequence of differences and arbitrary commuting orbits}
\label{gr:sec:grid}

Let $T_1,\ldots,T_d$ be commuting probability automorphisms
on $(X,\mu)$, $d\ge1$. For an algebra $\mathcal F$ write
$T\mathcal F$ for composition of its functions with $T$.
The $T_i$ can be lifted to arbitrary commuting probability
automorphisms $R_i$ on $(Y,\nu)$ with
$p:Y\to X$, $p_*\nu=\mu$ and $pR_i=T_i p$.
For each $N$ let $\Lambda_N$ be a nonempty finite index set.
Take complex functions $z_{N,a,n}$ on $X$, $a\in\Lambda_N$,
$1\le n\le N$, and $f_i$ on $Y$, all measurable of modulus at
most one. Put
\[
 A_{N,a}(y)=\frac1N\sum_{n=1}^N z_{N,a,n}(p(y))
                         \prod_{i=1}^d f_i(R_i^n y).
\]
The functions $f_i$ are unrestricted. Only the distinguished
sequence $z$ will have a filtration hypothesis.

\begin{theorem}\label{gr:thm:grid}
Let $(\mathcal F_s)_{s\in\mathbb R}$ be increasing and let
$D\ge 1/2$. Assume
\begin{equation}\label{gr:eq:gridlag}
 z_{N,a,n}\in L^\infty(\mathcal F_{n+D}),\qquad
 \mathbb E(z_{N,a,n}\mid\mathcal F_{n-D})=0.
\end{equation}
For each $i$ suppose there are a nonzero integer $k_i$ and a
real $\delta_i>0$ such that
\begin{equation}\label{gr:eq:gridinc}
         T_i^{k_i}\mathcal F_s\subseteq
                \mathcal F_{s+k_i-\delta_i}\qquad(s\in\mathbb R).
\end{equation}
For each $0<\epsilon<1$ there are $r,\theta>0$ and $C<\infty$
depending only on $\epsilon,d,D,(k_i),(\delta_i)$ such that
\begin{equation}\label{gr:eq:gridmax}
 \nu\left\{\max_{\substack{L\le N\le2L\\a\in\Lambda_N}}
                 |A_{N,a}|\ge\epsilon\right\}\le C L^{-\theta}
 \quad\text{if}\quad \max_{L\le N\le2L}\log|\Lambda_N|\le r L .
\end{equation}
For $d=1$ one can take $\theta=1$.
In particular if $\log|\Lambda_N|=o(N)$ then
\begin{equation}\label{gr:eq:gridtail}
 \lim_{M\to\infty}\sup_{Y,R_i,p,f_i}
       \int\sup_{\substack{N\ge M\\a\in\Lambda_N}}
                 |A_{N,a}|\,d\nu=0 .
\end{equation}
\end{theorem}

For example, if $T_i\mathcal F_s=\mathcal F_{s+c_i}$,
it suffices that each $c_i\ne1$. Use $k_i=1$ for $c_i<1$
and $k_i=-1$ for $c_i>1$. The $c_i$ can coincide with one
another or vanish. The proof uses martingale cancellation as
in \cite[\S9]{PS}. To allow the other observations to lie
outside the filtration, we first eliminate them by averaging
over a grid of starting points.

\subsubsection{A finite estimate}

Write $T^h=\prod_i T_i^{h_i}$ and $R^h=\prod_i R_i^{h_i}$.
For positive integers $K_i$ use the row sets
$E_i=[1,L]\cap K_i\mathbb Z$, with $H=\min_i|E_i|\ge1$.
Set $V=(d+2)L$. For each row $h\in\prod_i E_i$ and choice
$L\le N_h\le2L$, $a_h\in\Lambda_{N_h}$, use the array
\[
 B(h,v,x)=
 \begin{cases}
 z_{N_h,a_h,n}(T^h x), & n=v-\sum_i h_i\in[1,N_h],\\
 0,&\text{otherwise},
 \end{cases}
 \qquad 1\le v\le V .
\]
Choose two row labels $h_i^0,h_i^1$ in each coordinate.
For $\omega\in\{0,1\}^d$ write
$h^\omega=(h_i^{\omega_i})_{i=1}^d$ and put
\begin{equation}\label{gr:eq:gridcube}
        P_v(x)=\prod_{\omega\in\{0,1\}^d}
                      \mathcal C^{|\omega|}B(h^\omega,v,x),
\end{equation}
where $\mathcal C$ denotes conjugation. Call this cube
nondegenerate if $h_i^0\ne h_i^1$ at every $i$.

\begin{lemma}\label{gr:lem:gridcube}
Put $\eta=(\epsilon/(d+2))^{2^d}/4$ and
$t=\lceil d/\eta\rceil$. Suppose for every nondegenerate
cube and every fixed list of choices on its $2^d$ rows,
\[
       \mu\left\{\left|V^{-1}\sum_{v=1}^V P_v\right|>\eta\right\}
                                \le B_0 .
\]
Then the probability in \eqref{gr:eq:gridmax} is bounded by
\begin{equation}\label{gr:eq:gridcount}
 L^{2d}\left((L+1)\max_{L\le N\le2L}|\Lambda_N|\right)^{2^d} B_0
 +\left(\frac{(d-1)\binom t2+t-1}{H}\right)^{1/t^{d-1}} .
\end{equation}
\end{lemma}
\begin{proof}
The first term is a union bound over cubes and the choices
on their vertices. Work at any $y$ whose image $x=p(y)$
is outside this exception. Call $h$ good if $R^h y$ belongs
to the event in \eqref{gr:eq:gridmax}. Suppose there were a
product of $t$-element sets consisting entirely of good rows.
Use the uniform product measure on those sets. For each such
row take a successful choice and a phase $\alpha_h$ of
modulus one making the corresponding average nonnegative real.
Since $N_h\ge L$, the absolute value of
\[
 \mathbb E_{h,v}\,\alpha_h B(h,v,x)
    \prod_{i=1}^d f_i\left(
       R_i^{v-\sum_{j\ne i}h_j}\prod_{j\ne i}R_j^{h_j}y\right)
\]
is at least $\epsilon/(d+2)$, where $v$ is uniform in $[1,V]$.

The $i$th observation omits $h_i$. Successively for
$i=1,\ldots,d$, average first in $h_i$, remove the factors
of that observation at cost one, apply Cauchy--Schwarz in
all remaining variables and expand the square with two
independent copies of $h_i$. In particular $v$ is never
duplicated. Taking the absolute value of the inner average
in $v$ removes the phases and gives
\[
   \left(\frac{\epsilon}{d+2}\right)^{2^d}
       \le \mathbb E_{h^0,h^1}\left|V^{-1}\sum_v P_v(x)\right|
       \le \eta+d/t ,
\]
a contradiction. The last term $d/t$ bounds the probability
of any repeated coordinate label.

Let $q_y$ be the fraction of good rows in the entire grid.
Draw $t$ independent labels with replacement separately on
each of the first $d-1$ axes. The expected fraction of final
labels completing a product of good rows is at least
$q_y^{t^{d-1}}$. Indeed, when replacing a single random
coordinate by $t$ copies, condition on all the other samples.
The conditional probability of success is raised to the
power $t$. Apply Jensen and iterate. The probability of a
collision is at most $(d-1)\binom t2/H$. Without collisions
there are at most $t-1$ completing labels. This gives the
second term in \eqref{gr:eq:gridcount} as an upper bound on
$q_y$, also for $d=1$. Integration of $q_y$ gives the
desired probability by invariance under $R^h$.
\end{proof}

\subsubsection{A distinguished corner}

\begin{proof}[Proof of Theorem~\ref{gr:thm:grid}]
Take $K_i=|k_i|\lceil 2D/\delta_i\rceil$ and consider a
nondegenerate cube. Choose its corner $h^*$ so that every
vertex is of the form $h_i=h_i^*+m_i k_i$ for nonnegative
integers $m_i$. At every other vertex
$\sum_i m_i\delta_i\ge2D$. Put $n_*=v-\sum_i h_i^*$.
By iterating \eqref{gr:eq:gridinc}, the factor from row $h$
in \eqref{gr:eq:gridcube} is measurable on
\[
 T^h\mathcal F_{v-\sum_i h_i+D}
   \subseteq T^{h^*}\mathcal F_{n_*+D-\sum_i m_i\delta_i}.
\]
Thus $P_v$ is measurable on $T^{h^*}\mathcal F_{n_*+D}$
and has conditional mean zero on
$T^{h^*}\mathcal F_{n_*-D}$ by \eqref{gr:eq:gridlag} at $h^*$.
This also holds when any mask vanishes.

In each residue class of $v$ modulo $m=\lceil 2D\rceil$,
the $P_v$ in increasing order are therefore bounded martingale
differences. For a real centered difference in $[-1,1]$ the
conditional exponential moment at $s>0$ is at most
$\cosh(s)\le e^{s^2/2}$ by convexity. Iterate this estimate
on each class for both signs of the real and imaginary parts,
using threshold $\eta V/(2m)$ and $s=\eta/(2m)$.
The hypothesis of Lemma~\ref{gr:lem:gridcube} holds with
\begin{equation}\label{gr:eq:gridB}
                  B_0=4m\exp(-\eta^2 V/(8m^2)).
\end{equation}
Choose $r>0$ with $2^d r<\eta^2/(16m^2)$. The first term
of \eqref{gr:eq:gridcount} then decreases exponentially for large
$L$. Since $H$ grows linearly, this proves \eqref{gr:eq:gridmax}
with $\theta=1/t^{d-1}$, enlarging $C$ for small $L$.
For lists of subexponential size the bounds are summable over
dyadic $L$ at each fixed tolerance. The uniform boundedness of
the averages now gives \eqref{gr:eq:gridtail}.
\end{proof}

For $d=1$ the order $1/L$ in \eqref{gr:eq:gridmax} is sharp.
Take independent fair signs $(x_n)_{n\in\mathbb Z}$ with their
usual past filtration at $\lfloor s\rfloor$, $T_1$ the identity
and $z_n=x_n$, using a singleton list and $D=1$. Adjoin
an independent uniform residue modulo $L$, advanced by one
under $R_1$. Let $f_1$ read the sign at the index in $[1,L]$
congruent to the current residue. When the initial residue is
zero the average at $N=L$ equals one.

\subsubsection{A projection at a single slot}

Suppose a probability automorphism $Q$ of $X$ satisfies
$Q\mathcal F_s=\mathcal F_{s+1}$. Write
\[
        \mathcal M=\bigvee_s\mathcal F_s,\qquad
        \mathcal R=\bigcap_s\mathcal F_s .
\]
For bounded $\mathcal M$-measurable $b$ replace $b(Q^n p(y))$
in our averages by $\mathbb E(b\mid\mathcal R)(Q^n p(y))$.
Under \eqref{gr:eq:gridinc} the error has vanishing integrated
maximal tails as in \eqref{gr:eq:gridtail}, even allowing the
following two additional multipliers:
\begin{itemize}
\item any entry $w_n$ of a word from prescribed lists
$\mathcal W_N$ in the unit polydisc with
$\log|\mathcal W_N|=o(N)$, maximizing over the list at each length,
\item a disk-valued sequence $u_n(p(y))$ where $u_n$ is
$\mathcal F_{n-D}$-measurable for all sufficiently large $n$
for each fixed $D$.
\end{itemize}
Indeed approximate the difference at the origin by
$\mathbb E(b\mid\mathcal F_D)-\mathbb E(b\mid\mathcal F_{-D})$
using forward and reverse martingale convergence. At $Q^n$
this satisfies \eqref{gr:eq:gridlag} after rescaling, also after
both multipliers and omission of an initial segment. The
approximation costs at most the ordinary $Q$-average of the
single absolute error. By Birkhoff and bounded convergence its
integrated tail supremum tends to the $L^1$ error, independently
of the extension. Let $D$ tend to infinity.

For example let $Q$ commute with the $T_i$ and assign the formal
integer lattice of these maps a real homomorphism with value
one at $Q$ and values different from one at all $T_i$. Take
$\mathcal F_s$ generated by all translates of $b$ at lattice
sites of height at most $s$. The projection applies to this
one observable even if its translates generate only a small
factor. Compare \cite[Theorem~27]{PS}, using a finite generator
and a homomorphism separating all paths from each other and
from the constant path. Here only the distinguished direction
must be separated. For example all $T_i$ may equal $Q^2$ on
the base of independent fair signs with shift $Q$, and act by
arbitrary commuting lifts above this base. Every bounded
centered $b$ on the base gives vanishing tails by the trivial
remote past of independent signs, using their usual filtration.
On the other hand when $T_1=Q$, taking the same sign in the
first two factors and ones elsewhere gives averages identically
one.

\subsubsection{The conditional law after choosing the length}
\label{gr:sec:gridselect}

Take a fixed sequence $z_n$ of modulus at most one, adapted
to $\mathcal F_n$ with mean zero given $\mathcal F_{n-1}$,
and assume \eqref{gr:eq:gridinc}. At stage $j$ take any of the
extensions above, with an observation at each slot in a fixed
compact metric alphabet. Choose a measurable length at least
$j$ and a mark in a fixed compact metric space. Average the law
of the following data over times from one to the chosen length
separately at each starting point:
\begin{itemize}
\item the sequence $z$ at $p(y)$ shifted to the current time,
using zero at nonpositive indices,
\item the entire observation paths of the $d$ lifts at $y$,
each shifted to the current time, and the initial mark, held fixed.
\end{itemize}
Use starting law $\nu$ or any probability of uniformly bounded
density against it. The observations and extensions can change
with $j$. Any weak subsequential limit is stationary by the
time boundary estimate. Write $Z$ for its first process and
$\mathcal B$ for the algebra generated by the other paths and
the mark. Then
\begin{equation}\label{gr:eq:gridmd}
      \mathbb E(Z_0\mid\mathcal B\vee\sigma(Z_i:i<0))=0 .
\end{equation}
In fact multiplying $z_n$ by a bounded continuous function of
finitely many preceding letters preserves the difference
property. Use Theorem~\ref{gr:thm:grid} with $D=1$ and a singleton
list, taking a continuous path test at each other slot.
A bounded test of the mark can multiply the average on the
outside. By \eqref{gr:eq:gridtail} the resulting integral vanishes
in the limit. Density proves \eqref{gr:eq:gridmd}.

In any stationary extension of this limiting law, for any
invariant algebra $\mathcal L\supseteq\mathcal B$ and
$\mathcal L$-measurable $U$ of modulus at most one,
\[
 \big|\mathbb E Z_0 U\big|
     \le \inf_{s>0}
         \frac{h(\mathcal L\mid\mathcal B)+\log\cosh(s)}s .
\]
Thus adding observations of zero relative entropy preserves
cancellation. To prove the inequality, use natural logarithms
and first take finite-valued $U$ with orbit $U_i$. Rotate by
a constant phase to make the reward real and nonnegative.
Compare the joint law of the two blocks $Z_{[0,k)}$ and
$U_{[0,k)}$ given $\mathcal B$ with the product of the two
conditional laws. Under the latter, by \eqref{gr:eq:gridmd} and
successive conditioning the exponential moment of
$s\operatorname{Re}\sum_{i=0}^{k-1} Z_iU_i$ is at most
$\cosh(s)^k$. Jensen's inequality applied to the exponential
divided by the likelihood ratio bounds the actual expected
score by $k\log\cosh(s)$ plus the conditional mutual information,
at most $H(U_{[0,k)}\mid\mathcal B)$. Divide by $sk$, let
$k$ tend to infinity and then use uniform quantization for
general $U$.

\subsection{Prediction in every remote orthant}\label{gr:sec:orthant}

Keep the setting of Section~\ref{gr:sec:grid} and suppose $Q$ commutes
with $T_1,\ldots,T_d$ on $X$. Put
\[
 V_0=Q,\qquad V_i=T_iQ^{-1}\ (1\le i\le d),\qquad
 U_j=V_j^{s_j}\ (0\le j\le d),
\]
where the $s_j$ are arbitrary nonzero integers, with signs
chosen separately. For a completed sigma algebra $\mathcal B$
such that $U_j\mathcal B\subseteq\mathcal B$ for every $j$, put
\[
 \mathcal B_l=\bigvee_{\substack{a\in\mathbb Z_{\ge0}^{d+1}\\
                                 |a|_1=l}}U^a\mathcal B,\qquad
 \mathcal R_\mathcal B=\bigcap_{l\ge0}\mathcal B_l .
\]
This family decreases and $U_j\mathcal B_l\subseteq\mathcal B_{l+1}$.
All algebras are taken modulo null sets.

\begin{theorem}\label{gr:thm:orthant}
For each bounded $\mathcal B$-measurable $b$ and each prescribed
sequence of nonempty finite lists of disk weights $w_{N,a,n}$
with $\log|\Lambda_N|=o(N)$, the uniform conclusion
\eqref{gr:eq:gridtail} holds for
\[
 z_{N,a,n}(x)= w_{N,a,n}
       \big(b-\mathbb E[b\mid\mathcal R_\mathcal B]\big)(Q^n x).
\]
In particular the error tends to zero almost surely, uniformly
over the lists, in each fixed extension with fixed observations.
\end{theorem}
\begin{proof}
First replace the centered function by
$z=\mathbb E[b\mid\mathcal B_l]-\mathbb E[b\mid\mathcal B_{l+1}]$
with fixed $l$, rescaled to modulus at most one.
Apply Lemma~\ref{gr:lem:gridcube} with $K_i=|s_i|$.
For any nondegenerate cube choose the corner $h^*$ such that
each $h_i-h_i^*$ is a nonnegative multiple of $s_i$.
At a row $h$ the unweighted factor with mask one is
\[
                 z\circ Q^v\prod_{i=1}^d V_i^{h_i}.
\]
Write $W(v)=Q^v\prod_{i=1}^d V_i^{h_i^*}$.
All vertices other than $h^*$ use nonempty positive words
in the $U_i$ relative to this corner. Thus their factors are
measurable on $W(v)\mathcal B_{l+1}$. The product $P_v$ in
\eqref{gr:eq:gridcube} is measurable on $W(v)\mathcal B_l$ and
centered on $W(v)\mathcal B_{l+1}$ by the factor at $h^*$.
The weights and masks are fixed for this cube.

Order $v$ in each residue class modulo $m=|s_0|$ decreasingly
if $s_0>0$ and increasingly otherwise. For every earlier $v'$
the difference $v'-v$ is a positive multiple of $s_0$. Hence
\[
       W(v')\mathcal B_l\subseteq W(v)\mathcal B_{l+1}
                    \subseteq W(v)\mathcal B_l .
\]
The same martingale bound \eqref{gr:eq:gridB} holds in this order.
The conclusion for one difference follows from \eqref{gr:eq:gridcount}
and summation over dyadic $L$ as before. To telescope up to
depth $r$, bound the remaining error by ordinary $Q$ averages of
$|\mathbb E[b\mid\mathcal B_r]-\mathbb E[b\mid\mathcal R_\mathcal B]|$.
By Birkhoff and bounded convergence their integrated tail supremum
tends to the $L^1$ norm of this function, independently of the lifts.
That norm tends to zero by reverse martingale convergence.
\end{proof}

For example, let $\lambda$ be a limit on bounded product tests of
the laws of $(Q^n x,T_1^n x,\ldots,T_d^n x)$ averaged for
$1\le n\le N_j(x)$ and integrated in $x$, where the measurable
lengths satisfy $N_j\ge j$. In particular the first marginal is
$\mu$ by Birkhoff. Let $h$ be the conditional mean of a bounded
product of the other slots given the first slot, or any finite
linear combination of such means, allowing different selections
on the same system. Then for every signed stride vector,
\[
 h\in L^2\left(\bigcap_{l\ge0}
     \sigma\{U^a h:a\in\mathbb Z_{\ge0}^{d+1},\ |a|_1\ge l\}\right).
\]
Indeed take $b=\overline h$ and $\mathcal B$ generated by all
nonnegative translates $U^a h$. Theorem~\ref{gr:thm:orthant} applies
at the selected lengths with unit weights. Passing to each limit
and taking the linear combination gives
$\|h-\mathbb E[h\mid\mathcal R_\mathcal B]\|_2^2=0$.

\subsubsection{A Gaussian example with full half-space tails}

On the circle with normalized Lebesgue measure put
\[
 \phi_0(z)=z,\qquad \phi_i(z)=z\frac{z-a_i}{1-a_i z}
           \quad(1\le i\le d),
\]
where the $a_i$ are distinct in $(0,1)$. In the real Hilbert space
of square-integrable functions with real Fourier coefficients,
multiplication by each $\phi_i$ is orthogonal. Send the orthonormal
basis $z^j$, $j\in\mathbb Z$, to independent standard real Gaussians
$X_j$ on their product space and extend by real linear isometry,
writing $G(F)$ for the image of $F$. Define
$G(F)\circ V_i=G(\phi_i F)$. Indeed assigning the right sides
for the basis as the new coordinates gives the product law by
orthogonality and joint Gaussianity. The identity extends by
isometry, so the maps commute and multiplication by the reciprocals
gives their inverses. If necessary restrict to a common invariant
conull set for these countably many group identities.
Use $Q=V_0$ and $T_i=QV_i$.

Take all $s_j=1$ and $\mathcal B=\sigma(X_j:j\ge0)$.
Each $\phi_i$ has a power series with zero constant term,
so $U_i\mathcal B\subseteq\sigma(X_j:j\ge1)$.
In fact $\mathcal B_l=\sigma(X_j:j\ge l)$ by using also $U_0$.
Independence makes $\mathcal R_\mathcal B$ trivial.
The same holds starting at any fixed negative index. Approximation
by conditioning on these increasing algebras and the same Birkhoff
bound show that \eqref{gr:eq:gridtail} holds with
$z_{N,a,n}=w_{N,a,n} b\circ Q^n$ for every bounded centered $b$.

Yet for $b_0=\tanh X_0$, every nonzero homomorphism
$\chi:\mathbb Z^{d+1}\to\mathbb R$ and every $M\in\mathbb R$,
the algebra generated by $b_0\circ V^g$ with $\chi(g)\ge M$
is the entire algebra. The change of generators to $Q,T_i$ is
unimodular. Since $\tanh$ has a measurable inverse on its range,
it suffices to approximate $1$ in real Hilbert norm by linear
combinations of $\phi^g=\prod_i\phi_i^{g_i}$ for $\chi(g)\ge M$.
This recovers $X_0$, and translating with a changed threshold
recovers every $X_j$.

If $\chi$ is injective use
$\phi_1-a_1\phi_0\phi_1-\phi_0^2+a_1\phi_0=0$.
Divide by the unique monomial of least height and solve for $1$.
All remaining monomials have positive height. Raise the resulting
identity to a sufficiently large positive integer power.

Otherwise take $0\ne h\in\ker\chi$ and $\chi(k)>0$. The rational
function $\phi^h$ is nonconstant, by its orders at the $a_i$
and then at zero. Its fibers on the circle are finite.
In complex $L^2$, the closed span of
$(\phi^h)^j(\phi^k)^n$ for $j\in\mathbb Z$ and $n\ge N$ contains
$1$ for each positive integer $N$. Indeed any vector orthogonal
to this family has conditional inner product zero with every
$(\phi^k)^n$, $n\ge N$, given $\phi^h$, by density of trigonometric
polynomials for the image law. On almost every finite fiber those
powers span the constant by the Vandermonde matrix on the distinct
nonzero values of $\phi^k$. The vector is thus orthogonal to $1$.
Take $N\chi(k)\ge M$ and symmetrize the approximation by
$F(z)\mapsto\overline{F(\overline z)}$ to get real coefficients.
This proves the claim for every half-space of this generator.

\subsubsection{Prediction on sparse sets of sums}\label{gr:sec:binaryorthant}

Keep $V_i,U_i,s_i$, $0\le i\le d$, from
Section~\ref{gr:sec:orthant}. Work on standard probability spaces.
Choose positive integers $a_j$, $j\ge1$, such that
\begin{equation}\label{gr:eq:binarygrowth}
       a_{j+1}>3\sum_{l\le j}a_l,\qquad
       \log\log a_j=o(j)\quad(j\to\infty).
\end{equation}
Let $r=(r_{ij})_{0\le i\le d,\ j\ge1}$ have the law $\kappa$
of independent fair bits. Put
\[
 \begin{split}
 E_k&=\left\{\sum_{j=1}^k e_j a_j:e_j\in\{0,1\}\right\},\\
 P_i(r)&=\left\{\sum_{j\ge1}(e_j-r_{ij})a_j:
       e_j\in\{0,1\},\ e_j=r_{ij}\text{ eventually}\right\},\\
 D_l(r)&=\left\{m\in\mathbb Z_{\ge0}^{d+1}:
                 m_i\in P_i(r)\ (0\le i\le d),\quad |m|_1\ge l\right\}.
 \end{split}
\]
For instance take $a_j=\lceil\exp(\exp(\sqrt j))\rceil$ for all
sufficiently large $j$, using $4^j$ before that. Each $P_i(r)$ then
has at most $\exp(O((\log\log L)^2))$ elements of absolute value
at most $L$. Indeed the last changed digit must satisfy $a_j\le2L$.
The same estimate with a constant depending on $d$ holds in a
whole box of side $L$ based at zero.

For bounded measurable $b$ on $X$, write
\[
 \mathcal B_l(r)=\sigma\{b\circ U^m:m\in D_l(r)\},\qquad
 \mathcal R(r)=\bigcap_{l\ge0}\mathcal B_l(r),\qquad
 b_*=\int\mathbb E(b\mid\mathcal R(r))\,d\kappa(r).
\]
Use completed algebras. The projections have jointly measurable
versions. Indeed first bound the positions of the changed digits,
giving finite lists constant as lists of translates on finitely
many cells of the bit space. Increase this bound using martingale
convergence in the fibers, then take the decreasing limit in $l$.
All required versions can be used simultaneously after any finite
changes to the bits, since those countably many flips preserve
$\kappa$.

\begin{theorem}\label{gr:thm:binaryorthant}
The uniform conclusion \eqref{gr:eq:gridtail} holds with a singleton
list and distinguished sequence $(b-b_*)\circ Q^n$.
\end{theorem}

\begin{proof}
Since $\mathcal B_0(r)$ contains $b$, telescope the conditional
expectations as in Theorem~\ref{gr:thm:orthant}. The remaining
$L^1$ error after integrating in $r$ tends to zero by bounded
convergence and is handled by the same Birkhoff estimate.
Thus it suffices to take the distinguished observable
$z=\int z_r\,d\kappa(r)$, where, after scaling $b$ if necessary,
\[
 z_r=\mathbb E(b\mid\mathcal B_l(r))
                -\mathbb E(b\mid\mathcal B_{l+1}(r)),\qquad |z_r|\le1
\]
for a fixed $l\ge0$. Write $A_N$ for the average with this $z$,
the lifts $R_i$ and the observations $f_i$ of Section~\ref{gr:sec:grid}.

For a large dyadic $L$, let $k$ be maximal with
$\max_i |s_i|\sum_{j\le k}a_j\le L$. Put $M=2^k$. By
\eqref{gr:eq:binarygrowth}, $k/\log\log L\to\infty$.
Choose $h_i$ independently and uniformly in $s_i E_k$
for $0\le i\le d$, writing $h=(h_1,\ldots,h_d)$.
Each set has $M$ elements by uniqueness of the sums.
Given the bits beyond $k$, called the tail, let $r(h_0,h)$
use the first $k$ digits representing $h_i/s_i$ on each axis,
with the given tail.

Fix $0<\epsilon<1$ and put $\psi_\epsilon(t)=(t-\epsilon)_+$.
All maxima below are over $L\le N\le2L$. First average over
the tail and $h$, leaving the $h_0$ average inside each sum.
By convexity and then invariance of $\nu$ under $R^h$,
\[
 \int \psi_\epsilon(\max_N|A_N|)\,d\nu
 \le \mathbb E_{\mathrm{tail}}\int
          \mathbb E_h\psi_\epsilon(\max_N|A'_N(h,y)|)\,d\nu(y),
\]
where $x=p(y)$ and
\[
 A'_N(h,y)=\frac1N\sum_{n=1}^N
   \mathbb E_{h_0}\left[z_{r(h_0,h)}(Q^n T^h x)\right]
                              \prod_i f_i(R_i^n R^h y).
\]
Here and below products over the horizontal coordinates use
$i=1,\ldots,d$. Substitute $u=n+\sum_{i=1}^d h_i-h_0$, so $u$
belongs to the integer interval $I=[-(d+1)L,(d+3)L]\cap\mathbb Z$.
Set
\[
 \begin{split}
 W(h_0,h)&=Q^{u+h_0}\prod_i V_i^{h_i},\\
 B_N(h_0,h,x;u)&=1_{\{1\le u+h_0-\sum_i h_i\le N\}}\,
                    z_{r(h_0,h)}(W(h_0,h)x),\\
 G_N(h,y;u)&=\mathbb E_{h_0}\left[
        B_N(h_0,h,x;u)\prod_i
       f_i\left(R_i^{u+h_0-\sum_{j\ne i} h_j}
                       \prod_{j\ne i}R_j^{h_j}y\right)\right].
 \end{split}
\]
In the sums and products excluding $i$, the index $j$ is horizontal.
Then $A'_N=N^{-1}\sum_{u\in I}G_N$. With $C=2d+5\ge |I|/L$,
\[
 \psi_\epsilon(\max_N|A'_N(h,y)|)
 \le C\mathbb E_{u\in I}\psi_{\epsilon/C}(\max_N|G_N(h,y;u)|).
\]
Using the positive part here avoids paying an additive tolerance
on every dyadic band.

Fix the tail, $u$, and a nondegenerate horizontal cube in
$\prod_{i=1}^d s_i E_k$. Choose a length for each row of the
cube. Form the alternating products of its $B$ entries as
in \eqref{gr:eq:gridcube}, now indexed by $h_0$. Order them by
decreasing $h_0/s_0$.
For two choices $a=(h_0,h)$ and $a'=(h'_0,h')$, put
$m_i=(a'_i-a_i)/s_i$. We have
\[
 W(a')=W(a)U^m,\qquad P_i(r(a'))=P_i(r(a))-m_i .
\]
Indeed the sequences differing finitely from either of the two
bit sequences are identical as a set. Hence whenever all
$m_i\ge0$ and at least one is positive,
\begin{equation}\label{gr:eq:binaryinc}
             W(a')\mathcal B_l(r(a'))
                \subseteq W(a)\mathcal B_{l+1}(r(a)).
\end{equation}
A generating site at $a'$ translates to a nonnegative site
at $a$ with total degree increased by $|m|_1$.

At the current $h_0$ choose $h^*$ of least $h_i/s_i$ on
each horizontal axis. With $a=(h_0,h^*)$, inclusion
\eqref{gr:eq:binaryinc} applies to every other corner and every
corner at an earlier vertical label. Thus the product is
measurable on $W(a)\mathcal B_l(r(a))$ and centered on
$W(a)\mathcal B_{l+1}(r(a))$, which contains the earlier
product algebras. The products are bounded martingale differences
on $X$. By \eqref{gr:eq:gridB} with one class and $M$ terms the
probability that their average has modulus larger than $\eta$
is at most $4\exp(-\eta^2M/8)$.

There are at most $M^{2d}$ cubes. For each row there are at
most $M+1$ possible masks since the length cuts an ordered
list of $M$ values. Take $\eta=(\epsilon/C)^{2^d}/4$ and
$t=\lceil d/\eta\rceil$. Outside an exceptional set on $X$ of
measure at most
\[
              4M^{2d}(M+1)^{2^d}\exp(-\eta^2M/8)
\]
all cube estimates hold simultaneously. The fraction of rows
at which $\max_N|G_N|\ge\epsilon/C$ is then
$O_{d,\epsilon}(M^{-\theta})$, $\theta=1/t^{d-1}$.
Indeed the $i$th observation omits $h_i$ at fixed $u,h_0$,
so the Cauchy--Schwarz argument of Lemma~\ref{gr:lem:gridcube}
on any complete grid of $t$ good labels per axis would give
$(\epsilon/C)^{2^d}\le\eta+d/t$. The same final-axis count
applies. Since $|G_N|\le1$ we conclude after all integrations
that
\[
             \int\psi_\epsilon(\max_N |A_N|)\,d\nu
                              \le C_{d,\epsilon} 2^{-k\theta}.
\]
This is summable over dyadic $L$ by $k/\log\log L\to\infty$.
The full tail supremum is at most $\epsilon$ plus the sum of
the positive parts on covering bands. Send the lower cutoff
to infinity and then $\epsilon$ to zero.
\end{proof}

\subsubsection{Prediction from noisy signs}

Write $\mathcal H$ for the closed complex linear span in
$L^2(\mu)$ of conditional means of bounded products of the other
slots given the $Q$ slot under actual selected laws, as in
Section~\ref{gr:sec:orthant}. Allow all such selections and inputs
on this system. This space is closed under conjugation.

Use the formal lattice of the $V_i$. Write $s m=(s_i m_i)_{i=0}^d$
and $C_l=\{s m:m\in\mathbb Z_{\ge0}^{d+1},\ |m|_1\ge l\}$.
Let $(M_g)_{g\in\mathbb Z^{d+1}}$ be a stationary binary field
independent of $x$ and $r$. Assume
\begin{equation}\label{gr:eq:binarymask}
 \mathbb E\left(M_0\,\middle|\,
                   \bigcap_{l\ge1}\sigma(M_g:g\in C_l)\right)>0
                         \quad\text{almost surely}.
\end{equation}
This includes the constant one field and independent retention
with any fixed positive probability.

\begin{corollary}\label{gr:cor:noisyorthant}
Let $h\in\mathcal H$ be real and $0<c<1$. Given $x$, draw
independent signs $Y_g$ with conditional means
$c\tanh(h(V^g x))$, using randomness independent of the masks
and bits $r$. For almost every $r$ and mask, simultaneously
for every $l\ge1$, one has
\[
      h(x)\ \text{measurable on}\
        \sigma\{Y_{s m}:m\in D_l(r),\ M_{s m}=1\}
\]
modulo the law of the point and the sign experiment. For
$|h|\le1$ one may use $ch$ in place of $c\tanh h$.
\end{corollary}

\begin{proof}
Lift each $V_i$ by the corresponding coordinate shift on the
mask field and on a separate field of independent uniform
variables from which we draw the signs by thresholding.
The lifted maps commute. Every original member of $\mathcal H$
pulls back to a member of the corresponding closed span.
Indeed take the same lengths depending only on the original
point and ignore the fields at the other slots. For every time,
averaging an enlarged anchor test over the independent fields
replaces it by its field integral by stationarity. This gives
the same conditional mean in any further selected limit and
then the assertion by closure.

On this enlargement take $b=M_0Y_0$ and use
Theorem~\ref{gr:thm:binaryorthant} at each selection. Its conclusion
gives orthogonality of $b-b_*$ to the enlarged span, by passage
to the selected laws on product tests. Thus
\[
        0=\int\mathbb E\big[(h-P_r)M_0Y_0\big]\,d\kappa(r),
        \qquad P_r=\mathbb E[h\mid\mathcal R(r)] .
\]
Here $\mathcal R(r)$ is formed from the masked signs only.
In particular the noise at zero is absent from this algebra.
Revealing all the masks in addition to $\mathcal R(r)$ does
not change $P_r$. Indeed for each $l\ge1$ the algebra
$\mathcal B_l(r)$ reveals the masks it uses, since $Y_g$ is a
sign. Given these masks all other masks convey no further
information about $x$ and the independent uniforms. Hence
$\mathbb E[h\mid\mathcal B_l(r)]$ is unchanged by revealing all
masks. Passing to the decreasing limit gives the same assertion
for $\mathcal R(r)$ by conditioning back from the intersection
of the enlarged algebras.

Write $\varphi=\tanh$ or, in the bounded case, the identity.
Integrating the origin noise and subtracting the zero contribution
with $\varphi(P_r)$, the integrand above becomes
\[
        c\,\mathbb E\big[M_0(h-P_r)
                      (\varphi(h)-\varphi(P_r))\big]\ge0 .
\]
By strict monotonicity $h=P_r$ on $\{M_0=1\}$ for almost every
$r$. Fix such an $r$. For every $l$, the discrepancy is
measurable using $x$, the uniform variables and masks on $C_l$.
Thus it vanishes almost surely wherever
$\mathbb E[M_0\mid\sigma(M_g:g\in C_l)]>0$, by independence
of the mask field from $x$ and the uniforms. Reverse martingale
convergence and \eqref{gr:eq:binarymask} give $h=P_r$ almost surely.
Take sections for the countably many $l$ by Fubini.
\end{proof}

\subsubsection{Entropy on grids of finite sums}\label{gr:sec:gridentropy}

Let $\mathcal D$ be the completed algebra generated by all
translates of the functions in $\mathcal H$ under the $V_i$.
For a finite partition $\alpha$ write
$\alpha^F=\bigvee_{m\in F}U^m\alpha$, using the fixed signed
strides in $U$.

\begin{corollary}\label{gr:cor:gridentropy}
For every sequence satisfying \eqref{gr:eq:binarygrowth}, put
$F_k=E_k^{d+1}$. Then each finite partition $\alpha$ in
$\mathcal D$ satisfies
\[
               \lim_{k\to\infty}\frac{H_\mu(\alpha^{F_k})}{|F_k|}=0 .
\]
\end{corollary}
\begin{proof}
First let $\alpha$ be a finite quantization of a real
$h\in\mathcal H$. Use Corollary~\ref{gr:cor:noisyorthant} with
no erasures. Write $Y(F_k)=(Y_{s m})_{m\in F_k}$.
For each bit sequence $r$ let $p_k(r)$ be the point of $F_k$
represented by its first $k$ digits on each axis. The conditional
entropy of $\alpha$ given the signs at sites $s m$ with
$m\in D_1(r)\cap(F_k-p_k(r))$ tends to zero for almost every $r$.
Indeed the sets increase to $D_1(r)$ and prediction gives the
assertion by martingale convergence. By translation invariance,
the entropy at this finite stage bounds from above
$H(U^{p_k(r)}\alpha\mid Y(F_k))$.
The point $p_k(r)$ is uniform. Integrating in $r$ and using
conditional subadditivity therefore gives
$H(\alpha^{F_k}\mid Y(F_k))=o(|F_k|)$.

On the other hand, by conditional independence of the signs and
the bound $c$ on their biases,
\[
 I(\alpha^{F_k};Y(F_k))\le I(x;Y(F_k))
 \le |F_k|\big(\log 2-H_2((1+c)/2)\big),
\]
where $H_2$ denotes binary entropy in nats. Add the conditional
entropy, divide by $|F_k|$, and send first $k$ to infinity and
then $c$ to zero. The conclusion is unchanged by translation or
finite joins, by invariance and subadditivity. Finally approximate
an arbitrary $\alpha$ in $\mathcal D$ by such a join $\beta$ with
$H(\alpha\mid\beta)$ arbitrarily small. The cost is at most
$|F_k|H(\alpha\mid\beta)$. This is sufficient since $\mathcal H$
is closed under conjugation.
\end{proof}

\subsubsection{Full orthants can predict when the sparse grids are independent}
\label{gr:sec:gridsigns}

Consider the following algebraic sign field. In the rational
function field $\mathbb F_2(z)$ set
\[
         A=1+z+z^2,\qquad B=1+z^2,\qquad w=B/A .
\]
Let $L$ be the binary linear span of $z^i w^j$ for $i,j\in\mathbb Z$.
For each $t\in\mathbb Z^{d-1}$ independently take a uniform random
linear functional $\ell_t:L\to\mathbb F_2$, assigning independent
fair bits to a basis. Use one copy when $d=1$. The field is
\[
          X_{i,j,t}=(-1)^{\ell_t(z^i w^j)}.
\]
Its law is stationary since multiplication by $z$ or $w$ is a
linear automorphism of $L$. Let $V_0,\ldots,V_d$ be the shifts in
order, $Q=V_0$ and $T_i=QV_i$ for $i\ge1$. The field has zero
entropy per lattice site. Indeed for $0\le i,j<N$ the monomials
multiplied by $A^{N-1}$ are polynomials of degree at most $3N$,
giving $O(N^d)$ bits in the whole $(d+1)$-dimensional box.
The coordinate partition generates.

Every finite product $b$ of the coordinate signs is determined
by its readings in every remote full orthant, for all signed
strides. To see this use the relation
\[
          F(z,w)=(1+z+z^2)w+(1+z^2)=0 .
\]
Its support includes all four corners of its bounding rectangle.
For stride magnitudes $|s_0|,|s_1|$, take the product of
$F(\alpha z,\beta w)$ over all pairs of roots of unity of orders
dividing the respective odd parts in an algebraic closure of
$\mathbb F_2$. Here the product is formed in two indeterminates
before evaluation. Frobenius permutes the pairs, so the coefficients
are binary. Invariance under the two groups of roots forces the
exponents to be divisible by their respective odd parts. The four
corners persist by uniqueness in the product. Raise to a large
power of two to ensure divisibility by the full strides. The
resulting relation still vanishes at $(z,w)$ because it contains
the original factor.

Divide by the corner monomial making every other exponent
nonnegative in the chosen signed coordinates. This expresses
$1$ as a sum of nonorigin monomials in that orthant. Multiplying
by any $z^iw^j$ and applying $\ell_t$ gives the corresponding
product identity for a single sign, hence also for $b$. Further
powers of two give copies of the identity arbitrarily far out,
with pairwise disjoint sets of sites by taking a subsequence.
Even if sites are independently retained with fixed probability
$p>0$ and the readings are replaced by conditionally independent
signs of means $c\,b\circ U^m$, $0<c<1$, the full orthant recovers
$b$. Count erased readings as zero. Conditional on the field, the
products on those disjoint sets are independent with common mean
$(pc)^a b$, where $a$ is the number of nonorigin terms. Use the
strong law.

In contrast take all strides one and $a_j=4^{j-1}$. The signs
on $F_k$ are independent. For the first two axes it suffices to
check linear independence of $z^i w^j$ for $i,j\in E_k$. Multiply
all by $A^{\max E_k}$. By Frobenius the resulting polynomials are
all products of one choice from
\[
                      A,\ zA,\ B,\ zB
\]
at each digit, with $z$ replaced by $z^{4^l}$ at digit
$l=0,\ldots,k-1$. These four polynomials form a basis in degrees
zero to three. Indeed a relation $P A+R B=0$ with $P,R$ of
degree at most one is trivial by coprimality. Uniqueness of
base four expansion identifies multiplication across digits
with the tensor product of these bases. The remaining axes use
independent copies.

In fact any fixed finite coordinate window has independent
translates on all $D F_k$ if $D$ is a sufficiently large power
of four. Choose $D$ larger than the span of the window on each
remaining axis. In a given $t$-layer multiply all the rational
functions of the window by one common nonzero denominator so
their span consists of polynomials of degree less than $D$,
enlarging $D$ first if needed. The translated spans are now in
direct sum. Indeed, after also clearing the grid denominators,
their multipliers are the preceding independent polynomials in
$z^D$. A relation among the translates separates by degrees
modulo $D$, giving only zero coefficients. This proves independence
of the windows by the uniform linear functionals.

Consequently $\mathcal D$ is trivial here. Otherwise take
$\alpha$ of positive entropy in it and a finite window partition
$\beta$ approximating $\alpha$ with
$H(\beta)-H(\beta\mid\alpha)>0$. On the grids $D F_k$ the
entropy per site of $\alpha$ is at least this positive number,
contrary to Corollary~\ref{gr:cor:gridentropy} with weights
$D4^{j-1}$. We also have the uniform conclusion \eqref{gr:eq:gridtail}
for every bounded centered $b$ with distinguished sequence
$b\circ Q^n$ and singleton lists. For a centered cylinder use
Theorem~\ref{gr:thm:binaryorthant} with those weights. Every finite
collection of addresses in $\prod_i P_i(r)$ lies in a translate
of one such grid, by taking all the changed digits into account.
Thus the origin cylinder is independent of all other readings
there, so $b_*=0$. Approximate a general centered function by
centered cylinders and use the ordinary $Q$ maximal tail bound.

\subsubsection{Sparse prediction alone does not identify the selected law}
\label{gr:sec:skewgrid}

In fact zero entropy per site on just one axis can already force
the entire noisy prediction property. Suppose that for every finite
quantization $P$ of a real $h$ one has
\begin{equation}\label{gr:eq:axisgrid}
         H\left(\bigvee_{m\in E_k} U_0^m P\right)=o(2^k).
\end{equation}
Then the conclusion of Corollary~\ref{gr:cor:noisyorthant} holds using
only the readings on axis zero. No assumption $h\in\mathcal H$
is needed here.

To see this, use its sign and mask notation and write $e_0$ for the
first unit vector. Set $A_m=M_{s_0 m e_0}Y_{s_0 m e_0}$ and condition
on the entire mask field $M$. Then
\[
                  I(x;(A_m)_{m\in E_k}\mid M)=o(2^k).
\]
Indeed first reveal the translates of a finite quantization of
$\varphi(h)$ to precision $\epsilon$, with $\varphi=\tanh$ or
the identity for bounded $|h|\le1$. This costs $o(2^k)$.
Conditional subadditivity and independence of the noise given
$x,M$ bound the remaining cost per site by the modulus of continuity
of binary entropy at $\epsilon$, since in each cell the conditional
probabilities differ by at most $\epsilon$. Send $\epsilon$ to zero.

Fix $l\ge1$. Split $E_k$ by residues modulo $l$. On each part the
information is at most the same bound. Apply the chain rule in
decreasing numerical order on that part. Each term is the mean
relative entropy between the bit law given $x,M$ and that given
$M$ and the earlier revealed bits in this part. Thus at a uniformly
random site the mean square error of predicting its conditional
mean $M_{s_0 m e_0}c\varphi(h\circ U_0^m)$ from the latter data
tends to zero by Pinsker's inequality. Translating this site to
the origin uses precisely the distribution of the first $k$
digits $r_{0j}$ at a uniform root. Every revealed offset then
belongs to $P_0(r)\cap[l,\infty)$. Hence the mean squared error
of the best prediction of $M_0 c\varphi(h)$ from $r,M$ and
\emph{all} readings at these offsets is zero, since it is bounded
by the preceding errors for every $k$.

Consequently on $\{M_0=1\}$ the conditional mean of $\varphi(h)$
given $r,M$ and those readings equals $\varphi(h)$ itself. In this
conditional mean only the masks at the allowed offsets are needed,
by independence of the mask field from all the other data.
As in Corollary~\ref{gr:cor:noisyorthant}, almost surely the conditional
probability of retention given the masks on $C_l$ is positive for
all sufficiently large $l$. This gives recovery there, hence at
every depth by nesting. Take sections in $r,M$ and use injectivity
of $\varphi$.

Here is an example with all pair laws correct at almost every start.
Take Haar measure on the two-torus, an irrational $\alpha$, and
\[
             Q(x,y)=(x+\alpha,y+x),\qquad T_1=Q^2,\quad T_2=Q^3 .
\]
Every finite partition satisfies \eqref{gr:eq:axisgrid} for every
choice of the signed strides and digits in \eqref{gr:eq:binarygrowth}.
Indeed a fixed rectangular grid partition observed at $Q^n$ for
$|n|\le L$ has joint entropy $O(\log(L+2))$. In the unit square
its boundaries lie in $O((L+1)^2)$ straight lines, since
$Q^n(x,y)=(x+n\alpha,y+nx+\binom n2\alpha)$ modulo one.
These lines cut out only polynomially many cells. Take
$L=|s_0|\sum_{j\le k}a_j$ and note that $\log(L+2)=o(2^k)$.
Approximate any finite partition in conditional entropy by
rectangular grids, paying at most $2^k$ times the one-site error.

For a fixed start $(x,y)$ draw independent uniform circles $u,v,w$
and form the three points
\[
    (x_a,y_a)=\left(x+a u,\ y+a v+a^2 w+\tbinom a2 u\right),
                         \qquad a=1,2,3.
\]
This is the empirical limit almost surely. Indeed
$(n\alpha,nx,\binom n2\alpha)$ is equidistributed for almost every
$x$ by the linear and quadratic exponential sum criterion. For a
nonzero integer frequency in the last coordinate each fixed positive
lag gives an irrational linear phase after differencing, so van der
Corput applies. Otherwise use geometric sums, excluding countably
many $x$ for the linear frequencies.

Now replace $y_3$ by $y_3-y$. This second law is still stationary:
both constructions intertwine the action on the three points
with the Haar-preserving map
$(u,v,w)\mapsto(u+\alpha,v+x,w+u)$ at the given start.
Every pair marginal is unchanged, since given $u$ any two last
coordinates have the joint uniform law by the nonzero determinant
of the corresponding two rows $(a,a^2)$. But $3y_1-3y_2+y_3$
equals $y$ in the genuine law and zero after the replacement.
On integrating over the start, the conditional mean of
$\exp(2\pi i(-3y_2+y_3))$ given the first point changes from
zero to $\exp(-6\pi i y_1)$. Indeed in the genuine law $y$ is
independent of the first point because of the fresh $v$.
The $Q$ translates of this discrepancy are orthonormal by
integration in the first torus coordinate. Thus even a discrepancy
with Lebesgue spectral measure is compatible with all these
prediction tests and the pair laws. The second law cannot be
selected at actual lengths, by the equidistribution just proved.

\subsection{A character criterion on compact groups}\label{gr:sec:chargrid}

Let $X$ be a compact metrizable group with Haar probability.
Let $Q,T_1,\ldots,T_d$ be commuting affine automorphisms, where an
affine map has the form $x\mapsto aL(x)$ with $L$ a continuous
group automorphism. Write $V_0=Q$ and $V_i=T_iQ^{-1}$ as before,
and let $L_i$ be their linear parts. For $b\in L^\infty(X)$ put
\[
 M_J(b)=\sup_{Y,p,R_i,f_i,w}
 \int\sup_{N\ge J}\left|\frac1N\sum_{n=1}^N
        w_n b(Q^n p(y))\prod_{i=1}^d f_i(R_i^n y)\right|\,d\nu(y).
\]
Use the commuting lifts of Section~\ref{gr:sec:grid} and disk-valued
$f_i$. The deterministic disk sequence $w$ is common to all
lengths and points in the integral. In particular the lifts need
not be affine. Compare \cite[Theorem~1]{PS} on convergence for
affine actions themselves. We combine successive Cauchy--Schwarz and representation counting with an interval maximal bound.

\begin{theorem}\label{gr:thm:chargrid}
If every $L_i$ for $0\le i\le d$ is ergodic then $M_J(b)\to0$
for every centered bounded $b$.

For abelian $X$ without ergodicity assumptions let $L_i^*$ act
on the additively written character group by composition. Then
$M_J(b)\to0$ if and only if $\widehat b(\chi)=0$ for every
character $\chi$ satisfying
\begin{equation}\label{gr:eq:charobs}
       \prod_{i=0}^d\big((L_i^*)^m-1\big)\chi=0
                         \quad\text{for some integer }m\ge1 .
\end{equation}
If vanishing fails, one fixed extension, fixed observations and
$w_n=\exp(2\pi\mathrm i\beta n^{d+1})$ suffice to witness failure.
For group automorphisms one may take $\beta=0$, so the same
criterion characterizes vanishing with just the constant weight one.
\end{theorem}

\subsubsection{Maximal bound on an interval}

For a matrix coefficient $b$ of a nontrivial irreducible unitary
representation of dimension $q$, with unit coefficient vectors,
assume either the ergodicity hypotheses or that $b$ is an abelian
character failing \eqref{gr:eq:charobs}. We claim
\begin{equation}\label{gr:eq:charbound}
              M_J(b)\le C_{d,q}
             \left(\frac{\log(2J)}{\sqrt J}\right)^{1/2^d}.
\end{equation}
Restrict first to $L\le N\le2L$. Use the full grid
$h\in[1,L]^d$ of Section~\ref{gr:sec:grid}, with $v=n+\sum_i h_i$
and $V=(d+2)L$. For each $y,h$ choose a maximizing length at
$R^h y$ and a phase making the average nonnegative real.
Denote the average over $h$ of these maxima by $A(y)$.
Replacing the normalization $1/N$ by $1/V$ after alignment
gives at least $A(y)/(d+2)$. The same successive Cauchy--Schwarz
steps as in Lemma~\ref{gr:lem:gridcube} yield
\[
 \left(\frac{A(y)}{d+2}\right)^{2^d}
 \le \mathbb E_{h^0,h^1}\sup_{I\subseteq[1,V]}
      \left|\frac1V\sum_{v\in I} c_h(v) B_h(Q^v p(y))\right|,
\]
where $I$ ranges over integer intervals, $h^0,h^1$ are independent
grid points, and
\[
 B_h=\prod_{\omega\in\{0,1\}^d}\mathcal C^{|\omega|}
       \left(b\circ\prod_{i=1}^d V_i^{h_i^{\omega_i}}\right),
 \qquad c_h(v)=\prod_{\omega\in\{0,1\}^d}
           \mathcal C^{|\omega|} w_{v-\sum_i h_i^{\omega_i}}.
\]
Extend $w$ by zero at nonpositive indices. Indeed the chosen
lengths enter only through the masks, whose product is one
interval indicator. The phases disappear in the modulus.

In the abelian case $B_h$ is a constant of modulus one times the
character
\[
       \prod_{i=1}^d
       \big((L_i^*)^{h_i^0}-(L_i^*)^{h_i^1}\big)\chi .
\]
Off the coincidences $h_i^0=h_i^1$, of total probability at
most $d/L$, this character has infinite orbit under $L_0^*$.
Otherwise take a common multiple of its period and all the absolute
differences. Factoring differences of powers and using commutation
would give \eqref{gr:eq:charobs}. Thus $B_h\circ Q^v$ are orthogonal.

For the ergodic case, an ergodic automorphism has no finite orbit
on nontrivial irreducible classes, since the sum of their characters
over such an orbit would be nonconstant and invariant.
Build $B_h$ successively from $b$ by replacing $u$ at stage $i$ by
$(u\circ V_i^{h_i^0})\overline{(u\circ V_i^{h_i^1})}$.
A unitary representation supplying this coefficient has dimension
at most the square of the previous dimension. Translations change
only the coefficient vectors. If there was no trivial constituent,
the new representation can have one only if two prior irreducible
classes coincide after the two indicated linear transports,
by Schur's lemma. Each pair permits at most one difference
$h_i^0-h_i^1$ by the infinite orbit property for $L_i$.
Conditioning on earlier choices gives a total exception of
probability $O_{d,q}(1/L)$. Outside it, applying the same argument
with $L_0$ and Haar orthogonality shows that
$B_h\circ Q^v$ and $B_h\circ Q^{v'}$ are orthogonal except for
$O_{d,q}(1)$ possible differences $v-v'$.

In either case, off the exception the squared $L^2$ norm of a
weighted sum over any interval $I$ is $O_{d,q}(|I|)$ by expansion.
Pad to the next power of two with zero terms. Any interval is a
union of at most two dyadic intervals at each scale. At each
scale the $L^2$ norm of the maximum over its dyadic sums is
$O_{d,q}(\sqrt V)$ by summing the squares. The integrated
normalized maximum is thus $O_{d,q}(\log(2V)/\sqrt V)$.
Use the trivial bound on the exception and integrate the grid
inequality by Jensen. The integral of $A$ is the original integral
over the band by invariance. Summing over dyadic bands proves
\eqref{gr:eq:charbound}. For general $b$ use Peter--Weyl approximation
in $L^2$ on the indicated classes. The cost of a bounded error $f$
in the limiting supremum is at most $\|f\|_1$ by Birkhoff for $Q$
and bounded convergence.

\subsubsection{Splitting a mixed difference on an extension}

We prove the converse. The following construction works on any
standard probability space with commuting automorphisms. For a
circle-valued function $\chi$ let
$\partial_i\chi=(\chi\circ V_i^m)\overline\chi$.
Suppose that
\[
             \partial_0\partial_1\cdots\partial_d\chi
                          =\exp(2\pi\mathrm i\alpha)
\]
is constant, for some $m\ge1$. In particular this holds for an
abelian character satisfying \eqref{gr:eq:charobs}, with $\alpha=0$
for group automorphisms. Choose a real $\beta$ with
$\alpha+(-1)^d m^{d+1}(d+1)!\beta=0$, choosing zero if the
constant is one.

On the auxiliary space $X\times\mathbb Z$ let $Q$ advance the
integer $k$ by one and let each $T_i$ leave $k$ fixed, in addition
to the given actions on $X$. Then
\[
             F(x,k)=\chi(x)\exp(2\pi\mathrm i\beta k^{d+1})
             \quad\text{satisfies}\quad
             \partial_0\cdots\partial_d F=1 .
\]
Indeed the successive steps in the integer variable are $m$
and $d$ copies of $-m$. No probability on this auxiliary
integer is required.

Write $R=\mathbb Z[t_0^{\pm1},\ldots,t_d^{\pm1}]$ with $t_i$
acting by composition with the auxiliary $V_i$. Use additive
notation for the countable module $C$ of circle-valued functions
generated by $F$ under $R$, modulo equality almost everywhere at
every $k$. Put $p_i=t_i^m-1$ and $P=\prod_i p_i$.
The diagonal map
\[
       \iota:R/(P)\longrightarrow \bigoplus_{i=0}^d R/(p_i)=D
\]
is injective, since the $p_i$ have no common irreducible factor
in pairs in the Laurent polynomial unique factorization domain.
There is also a map $\pi:R/(P)\to C$ sending $1$ to $F$.
Use the countable module
\[
      C'=(C\oplus D)/\{(\pi(u),-\iota(u)):u\in R/(P)\}.
\]
Injectivity of $\iota$ embeds $C$ in $C'$. In $C'$ we have
$F=\sum_{i=0}^d F_i$ with $p_i F_i=0$, using the images $F_i$
of the separate unit elements in $D$.

Evaluation at $(x,0)$ gives a measurable point of the compact
dual $\widehat C$ for almost every $x$. Indeed there are just
countably many identities to impose simultaneously. Under $T_i$
this point transforms by the dual of multiplication by $t_0t_i$,
since the auxiliary $T_i$ preserves $k=0$. Sample a point of
$\widehat {C'}$ extending that evaluation by Haar probability on
the fiber of restriction. Restriction is a continuous surjection
by duality for discrete abelian groups. The fiber probabilities
are a measurable kernel since integrating a continuous test
over translates of the kernel subgroup gives a continuous
function on the quotient. The resulting extension over $X$
has commuting lifts $R_i$ acting by $T_i$ on $X$ and by the
duals of $t_0t_i$ on the new point, preserving its law by
equivariance of fiber Haar probability.

Let $a_i$ denote evaluation of this new point at $F_i$. For
$n$ divisible by $m$ the identity
$t_0^nF=F_0+\sum_{i=1}^d(t_0t_i)^n F_i$ gives
\[
       w_n\chi(Q^n x)=a_0(y)\prod_{i=1}^d a_i(R_i^n y),
       \qquad w_n=\exp(2\pi\mathrm i\beta n^{d+1}).
\]
Adjoin also an independent uniform residue modulo $m$, advanced
by $R_1$ and fixed by the other lifts. Use $f_i=\overline{a_i}$,
multiplying $f_1$ by the indicator of residue zero.
Conditional on initial residue zero, multiply the average for
$b$ by $\overline{a_0(y)}$ and integrate. The answer is
\[
              \frac{\lfloor N/m\rfloor}{N}\int b\bar\chi\,d\mu .
\]
Thus the integrated absolute averages stay bounded away from
zero when this coefficient is nonzero. This proves the converse
and completes Theorem~\ref{gr:thm:chargrid}.

\subsection{The past of the exterior product}\label{gr:sec:productpast}

Fix commuting probability automorphisms $Q,T_1,\ldots,T_d$ on a
standard probability space $(X,\mu)$, with $d\ge1$. Fix measurable
functions $f_i$ into the closed unit disk and put
\[
 g_n(x)=\prod_{i=1}^d f_i(T_i^n x),\qquad
 W_h(x_0,\ldots,x_d)=\prod_{i=1}^d f_i(T_i^h x_i)
 \qquad(n,h\in\mathbb Z).
\]
At the tuple $(Q^n x,T_1^n x,\ldots,T_d^n x)$ the letter $W_h$
is exactly $g_{n+h}(x)$. Write $W$ for the two-sided word, $S$ for
the left shift and $U=Q\times T_1\times\cdots\times T_d$ for the
transformation of the tuple, so $W\circ U=SW$.

We use the first argument of Paik and Shmalo \cite[Lemma~33]{PS}.
A \emph{selected law} $\lambda$ is a subsequential limit, against
all bounded measurable product tests, of the laws of the tuple
averaged over $1\le n\le N_j(x)$ and integrated in $x$, where
$N_j(x)\ge j$ are measurable integer lengths. Indeed take a weak
limit in a compact metric model containing $X$ as a Borel subset.
Birkhoff's theorem at the indicated lengths and bounded convergence
give the marginal $\mu$ on each slot and control the error of
bounded continuous approximations in $L^1(\mu)$ on each slot.
This proves the assertion about tests. A shift of the interval
by one shows $U$-invariance. For deterministic lengths the limit
$\rho$ exists by norm convergence \cite{Tao}. Commutation implies
that $\rho$ is invariant also under each diagonal map $\Delta T_i$.
We use no such assertion for $\lambda$.

\subsubsection{Conditional independence}

Fix a cutoff $r\ge1$ and an integer sequence $e_n\to+\infty$.
For $m\in\mathbb Z$ let
\[
 \mathcal F_m(e,r)=
 \sigma\{g_n\circ Q^j:n\ge r,\ j\le m-n+e_n\},\qquad
 \mathcal M_r=\bigvee_m\mathcal F_m(e,r),\qquad
 \mathcal R_r=\bigcap_e\bigcap_m\mathcal F_m(e,r).
\]
Use completed algebras modulo $\mu$. The algebra $\mathcal M_r$
is independent of $e$ and is generated by all $Q$-translates of
the $g_n$ for $n\ge r$. Composition by $Q$ sends $\mathcal F_m$
onto $\mathcal F_{m+1}$ and preserves $\mathcal M_r,\mathcal R_r$
in both directions. Both of the latter decrease with $r$.

\begin{lemma}\label{gr:lem:productpast}
For every selected law, including $\rho$, and every bounded
$\mathcal M_r$-measurable $u$,
\[
 \mathbb E_\lambda[u(x_0)\mid\mathcal R_r(x_0)\vee\sigma(W)]
                =\mathbb E_\mu[u\mid\mathcal R_r](x_0).
\]
One nondecreasing $e$ with increments zero or one realizes
$\mathcal R_r=\bigcap_m\mathcal F_m(e,r)$ simultaneously at every
$r$. Under $\rho$ the conditional law of $W$ given the full
$x_0$ is measurable on $\bigcap_r\mathcal R_r$.
\end{lemma}

\begin{proof}
Fix $e,r,m$ and first take $u$ bounded in $\mathcal F_m$
and centered over $\mathcal F_{m-1}$. Let $\Phi$ be a monomial
of finitely many letters and their conjugates, allowing the
constant. For every sufficiently large $n$ each $g_{n+h}$
appearing in $\Phi((g_{n+h})_h)$ lies in $\mathcal F_{m+n-1}$
since $e_{n+h}\ge h-m+1$. Thus
\[
             (u\circ Q^n)\Phi((g_{n+h})_h)
\]
is a bounded martingale difference at level $m+n$. Its averages
converge to zero almost surely by square summability after
division by $n$ and Kronecker's lemma. This is the martingale
argument of \cite[\S9, Theorem~27]{PS} applied to the actual
product, without a generator or a separating homomorphism.
Pass to the selected lengths by bounded convergence and use
product tests to get $\int u(x_0)\Phi(W)\,d\lambda=0$.

Forward and reverse martingale convergence now give
\[
 \mathbb E_\lambda[\Phi(W)\mid\mathcal M_r(x_0)]
             \in L^2\big((\bigcap_m\mathcal F_m(e,r))(x_0)\big).
\]
Indeed the successive differences of the projections onto the
$\mathcal F_m$ all vanish. The left side is independent of $e$
and the $x_0$ marginal is fixed. Thus it is measurable on
$\mathcal R_r(x_0)$. By density the same holds for every bounded
Borel $\Phi$. Testing also with bounded $\mathcal R_r$ multipliers
gives the displayed conditional independence.

For each $r$, separability of $L^2(\mu)$ reduces the intersection
over $e$ to a countable one. The orthogonal complement of the
intersection is the closed span of the individual complements,
so it suffices to approximate a countable dense family there by
finite sums. Pool these sequences over $r$ and enumerate them as
$e^{(i)}$, $i\ge1$. Choose strictly increasing $L_j$ with
$e_n^{(i)}\ge j$ whenever $n\ge L_j$ and $i\le j$.
Set $e_n=j$ for $L_j\le n<L_{j+1}$ and zero before $L_1$.
For every $i$ we have $e_n\le e_n^{(i)}+C_i$ with $C_i$ finite.
Hence $\mathcal F_m(e,r)\subseteq\mathcal F_{m+C_i}(e^{(i)},r)$.
Intersecting first in $m$ and then in $i$ proves the claim.

Finally, under $\rho$, changing variables by $Q^n$ at each
deterministic time gives $\mathbb E_\rho[\Phi(W)\mid x_0]$ as
the weak $L^2(\mu)$ limit of the averages of
$\Phi((g_{n+h}\circ Q^{-n})_h)$ for every monomial $\Phi$.
For every $r,e,m$ the terms eventually belong to $\mathcal F_m(e,r)$.
The subspace is weakly closed. The monomials determine the word
law, proving the last assertion.
\end{proof}

\subsubsection{One invariant event for every cutoff}

Assume now that the pointwise theorem holds for $d$ commuting
maps on every standard probability space. This ensures in
particular that the word law is the same under $\lambda$ and
$\rho$, by testing monomials at the selected lengths.
Write
\[
 h_{\lambda,\Phi}=\mathbb E_\lambda[\Phi(W)\mid x_0],
 \qquad b_{\lambda,\Phi}=h_{\lambda,\Phi}-h_{\rho,\Phi}
\]
as functions on $X$. Let $K\subseteq L^2(\mu)$ be the closed
linear span of $b_{\lambda,\Phi}$ for all selections and all
monomials. A bounded $a$ belongs to $K^\perp$ precisely when
\begin{equation}\label{gr:eq:pastaverage}
 \frac1N\sum_{n=1}^N \overline{a(Q^n x)}\,\Psi((g_{n+h}(x))_h)
\end{equation}
converges almost surely for every monomial $\Psi$. Indeed convergence
implies equality of all selected and deterministic integrals.
Conversely, choose measurable lengths at least $j$ within $1/j$
of the supremum of the real parts over those lengths, and then do
the same for the infimum. Equality of the limiting integrals
forces the real tail diameter to vanish almost surely. Repeat for
imaginary parts.

\begin{theorem}\label{gr:thm:pastsingular}
For every selected law $\lambda$ there is a $U$-invariant event
$A$ with
\[
 \rho(A)=0,\qquad
 A\in\bigcap_{r\ge1}\big(\mathcal R_r(x_0)\vee\sigma(W)\big)
                 \quad\bmod (\lambda+\rho).
\]
For every monomial $\Phi$ one has
\begin{align}
 b_{\lambda,\Phi}
   &=P_K\mathbb E_\lambda[1_A\Phi(W)\mid x_0],
                    \label{gr:eq:pastprojection}\\
 \left(\mathbb E_\mu[|b_{\lambda,\Phi}|^2\mid\mathcal I_Q]\right)^{1/2}
   &\le \mathbb E_\lambda[1_A\mid x_0],
                    \label{gr:eq:pastlocal}
\end{align}
where $P_K$ is orthogonal projection and $\mathcal I_Q$ is the
$Q$-invariant algebra. In particular, for $|a|\le1$,
\[
 \left|\int a(x_0)\Phi(W)\,d(\lambda-\rho)\right|
       \le\|b_{\lambda,\Phi}\|_1\le\lambda(A).
\]
\end{theorem}

\begin{proof}
We apply the selected-law conditioning argument simultaneously for all pairs of monomials $\Phi,\Psi$.
Form the comparisons
\[
 D_N^{\Phi,\Psi}=
 \frac1N\sum_{n=1}^N
      \overline{\Phi(S^n W)}\,\Psi((g_{n+h}(x_0))_h).
\]
All converge almost surely under $\rho$. Indeed they are product
averages for the $d$ commuting diagonal maps $\Delta T_i$ on
$(X^{d+1},\rho)$, grouping together the readings on $x_i$ and
$x_0$ belonging to $T_i$. Let $B$ be the event that some comparison
diverges. It belongs to $\mathcal M_r(x_0)\vee\sigma(W)$ for
every $r$, since each comparison can omit finitely many terms.

For each $r$ let $A_r$ be the positive set of the conditional
expectation of $1_B$ given $\mathcal R_r(x_0)\vee\sigma(W)$
under $(\lambda+\rho)/2$. This conditional expectation is also
a version under each separate law. In fact on tests $u(x_0)H(W)$
with bounded $u$ in $\mathcal M_r$ and bounded Borel $H$, all three
conditional expectations are given by the same function
$\mathbb E_\mu[u\mid\mathcal R_r](x_0)H(W)$ by
Lemma~\ref{gr:lem:productpast}. Pass to $1_B$ by approximation in
$L^1(\lambda+\rho)$. Consequently $\rho(A_r)=0$ and $A_r$ contains
$B$ modulo $\lambda+\rho$. Take $A$ to be the union of all integer
$U$-translates of $\liminf_r A_r$. The joined algebras decrease
and are $U$-invariant, so $A$ has the asserted measurability.
It is $\rho$-null, and all comparisons converge almost surely
on $A^c$ under $\lambda$.

Let $\nu$ be either $\rho$ or the invariant submeasure
$1_{A^c}\lambda$, and define $a_\nu$ by
\[
 \int u\,a_\nu\,d\mu=\int u(x_0)\Phi(W)\,d\nu
\]
for bounded measurable $u$. For any bounded $Q$-invariant $c$,
$ca_\nu$ belongs to $K^\perp$. To see this, disintegrate $\nu$
over $\mu$ at $x_0$, using kernels of mass at most one.
The conditional integral of $D_N^{\Phi,\Psi}$ in this kernel
equals \eqref{gr:eq:pastaverage} with $a=a_\nu$.
Indeed the conditional integral of $\Phi(S^n W)$ equals
$a_\nu(Q^n x_0)$ by $U$-invariance and invertibility.
Bounded convergence in the kernels gives pointwise convergence,
and the multiplier $\bar c$ is constant along almost every
$Q$-orbit. The characterization of $K^\perp$ applies.

Put $b=b_{\lambda,\Phi}$, $v=\mathbb E_\lambda[1_A\Phi(W)\mid x_0]$
and $p=\mathbb E_\lambda[1_A\mid x_0]$. Thus $b\in K$ and
$c(b-v)\in K^\perp$ for every such $c$, giving
\eqref{gr:eq:pastprojection} and
\[
 \mathbb E_\mu[|b|^2\mid\mathcal I_Q]
 =\mathbb E_\mu[b\bar v\mid\mathcal I_Q]
 \le p\,\mathbb E_\mu[|b|^2\mid\mathcal I_Q]^{1/2}.
\]
Here $|v|\le p$ and $p$ is $Q$-invariant by invariance of $1_A\lambda$.
This proves \eqref{gr:eq:pastlocal}. Conditional Cauchy--Schwarz
and integration finish the proof.
\end{proof}

Hence absolute continuity of $\lambda$ with respect to $\rho$
on just one of the joined algebras in Theorem~\ref{gr:thm:pastsingular}
implies $b_{\lambda,\Phi}=0$ for every $\Phi$. If this holds for
each selection, the original averages converge for every bounded
input at $Q$. A trivial $\mathcal R_r$ for some $r$ suffices.
If only $\bigcap_r\mathcal R_r$ is trivial, the canonical law
on every such pair is a product by Lemma~\ref{gr:lem:productpast}.
Any nonzero discrepancy then forces infinite mutual information
between $W$ and $\mathcal R_r(x_0)$ at every $r$ under $\lambda$,
since their joint law charges a null set of the product of its
marginals. We have kept the intersection \emph{outside} the joins
with the word throughout. No interchange is asserted.

\subsubsection{Sparse binary observations of the product}\label{gr:sec:pastbits}

The obstruction survives even if only a sparse random set of
indices is used and each retained product window is reduced to
one bit before taking its $Q$-translates. Keep the shorter
pointwise hypothesis. Fix $\lambda$ and the selectors realizing it
before any of the random choices below.

Enumerate by $H_i$, $i\ge1$, the real and imaginary parts of
all the monomials of $W$. Write
$H_{i,n}(x)=H_i((g_{n+h}(x))_h)$. Fix positive probabilities $q_i$
summing to one. In each interval $2^j\le n<2^{j+1}$, $j\ge0$,
put
\[
        m_j=\log^2(j+2),\qquad p_n=\min(1,m_j/2^j).
\]
Independently at each $n$, retain it with probability $p_n$,
draw a label $I_n$ of law $(q_i)$ and a threshold $t_n$ uniform
on $[-1,1]$, all independently. At a retained $n$ keep just
\[
                  Y_n(x)=2\,1_{\{H_{I_n,n}(x)\ge t_n\}}-1 .
\]
The mask, labels and thresholds are fixed when taking algebras
on $X$. Form $\mathcal F'_m(e,r),\mathcal M'_r,\mathcal R'_r$
by exactly the previous definitions with $Y_n$ in place of $g_n$,
omitting unretained indices.

\begin{theorem}\label{gr:thm:pastbits}
Almost surely there are $O(m_j)$ retained indices in the $j$th
interval. Lemma~\ref{gr:lem:productpast} holds with the primed
algebras for the specified $\lambda$ and $\rho$.
Theorem~\ref{gr:thm:pastsingular} holds with the same $K$ and
the primed algebras. Moreover, one fixed invariant restriction
of $\lambda$, independent of all the draws, has mass at least
$\sup_\Phi\|b_{\lambda,\Phi}\|_1$ and projects singularly relative
to $\rho$ on each $\mathcal R'_r(x_0)\vee\sigma(W)$ almost surely.
\end{theorem}

\begin{proof}
Write $J_{i,n}$ for the indicator that $n$ is retained with label
$i$, and put $Z_{i,n}=J_{i,n}Y_n/(p_n q_i)$, understood as zero
off this event. Its expectation over the draws at fixed $x$ is
$H_{i,n}(x)$. We use two bounds on the sampling error.

First, for any fixed probability space of data independent of
the draws, for any measurable $x'$ of these data in $X$ and
multipliers $|c_n|\le1$ depending on the data,
\begin{equation}\label{gr:eq:pastbitsmax}
 \frac1N\sum_{n=1}^N c_n\big(Z_{i,n}(x')-H_{i,n}(x')\big)
                                  \longrightarrow 0
\end{equation}
almost surely jointly. Indeed on a large dyadic interval of length
$L=2^j$, at fixed data, the summands are independent centered,
bounded by $2L/(q_i m_j)$ with total variance at most
$L^2/(q_i m_j)$. The probability that a partial sum there exceeds
$\epsilon L$ in modulus is at most $4\exp(-c_{i,\epsilon}m_j)$.
For clarity, for a real centered summand $D$ bounded by $b$ in
modulus, $\mathbb E\exp(sD)\le\exp(2s^2\mathbb E D^2)$ if
$|s|b\le1$. Stop the resulting exponential supermartingale at
first crossing, using $s$ a sufficiently small positive multiple
of $m_j/L$, for both signs of both parts. The same estimate
applied to the retention indicators gives the asserted count.
These bounds are summable in $j$. Summing the intervals
geometrically proves \eqref{gr:eq:pastbitsmax}.

Second, we need to test a function $u$ which can depend on the
draws. For a selector $N(x)\ge l$ define the density $F_{i,N}$
over $\mu$ by
\[
 \int u F_{i,N}\,d\mu =
 \int\frac1{N(x)}\sum_{n\le N(x)} u(Q^n x)
                 \big(Z_{i,n}(x)-H_{i,n}(x)\big)\,d\mu(x).
\]
After the change of variable $y=Q^n x$ the summands of the
density at $y$ are independent and centered over the draws,
the selector in the $n$th summand being $N(Q^{-n}y)$. Thus
\[
 \mathbb E_{\rm draws}\|F_{i,N}\|_2^2
 \le \int\frac1{N(x)^2}\sum_{n\le N(x)}\frac1{p_n q_i}\,d\mu(x)
 \le \sup_{k\ge l}\frac1{k^2}\sum_{n\le k}\frac1{p_n q_i}
 \longrightarrow 0 .
\]
Indeed $1/p_n=o(n)$. The density series converges absolutely
in joint $L^1$ by the expected absolute bound $2$ after integration
and summation, and the variance estimate follows first on finite
sums. Take a further subsequence of the realizing selectors,
and of deterministic lengths for $\rho$, so these squared errors
are summable for every fixed $i$. This gives convergence of the
densities to zero in $L^2(\mu)$ almost surely, hence passage from
$H_{i,n}$ to $Z_{i,n}$ at those actual lengths for all bounded $u$
simultaneously.

Fix draws satisfying the count and density conclusions. For a
bounded difference $u$ at level $m$ of $\mathcal F'(e,r)$,
$(u\circ Q^n)Z_{i,n}$ is a martingale difference at level
$m+n$ for all sufficiently large $n$, since then $e_n\ge1-m$.
On each large dyadic interval it is supported on at most $C m_j$
deterministic indices, with bound $\|u\|_\infty L/(q_i m_j)$.
The same stopped exponential estimate, now using conditional
second moments bounded by the squared bound on those indices,
gives almost sure convergence of its averages to zero.
Moreover the averages are uniformly bounded by the count and
geometric summation. The density conclusion and bounded convergence
therefore give zero pairing with $H_i(W)$ under both laws.
This proves the conditional independence just as before. The
same density conclusion at deterministic lengths gives the weak
limit assertion for $\rho$, since $Z_{i,n}\circ Q^{-n}$ is
eventually in each $\mathcal F'_m(e,r)$. The diagonal choice of
$e$ is unchanged.

Apply \eqref{gr:eq:pastbitsmax} with data law $(\lambda+\rho)/2$,
$x'=x_0$ and $c_n=\overline{\Phi(S^n W)}$ simultaneously for
all $i,\Phi$. For almost every draw, replacing the real and
imaginary parts of the second factor in every comparison by
the corresponding $Z_{i,n}(x_0)$ changes the averages by
$o(1)$ almost everywhere for this data law. Thus the original
divergence event $B$ belongs modulo $\lambda+\rho$ to every
$\mathcal M'_r(x_0)\vee\sigma(W)$. The proof of
Theorem~\ref{gr:thm:pastsingular} now applies verbatim, including
the use of the original comparisons on the complement of the
new event $A$.

Finally put $B^*=\bigcup_{k\in\mathbb Z}U^k B$, independently
of the draws. It lies in $A$ modulo $\lambda+\rho$, so
$1_{B^*}\lambda$ has the stated singular projections. The
projection and mass arguments of Theorem~\ref{gr:thm:pastsingular}
apply directly with $B^*$ in place of $A$, since all original
comparisons converge on its invariant complement. This proves
the bound for this fixed restriction.
\end{proof}

\section{Uniform maximal tails for bilinear ergodic averages over all stationary couplings}\label{app:uniform}

\subsection{A uniform question for commuting pairs}

Let $S,T$ be commuting invertible measure-preserving maps with
measurable inverses on a standard probability space $(X,\mu)$.
Put $R=TS^{-1}$. Write $\mathbb D$ for the closed unit disk
and $\sigma$ for the left shift on $\mathbb D^\Z$.
A stationary coupling is a $(T,\sigma)$-invariant probability
$\kappa$ on $X\times\mathbb D^\Z$ with first marginal $\mu$.
For measurable $b:X\to\mathbb D$ put
\[
 M_N(h,x,w)=\frac1N\sum_{n=1}^N w(h+n)b(S^n T^h x),\qquad
 \mathcal M(b)=\lim_{M\to\infty}\sup_\kappa
           \int\sup_{N\ge M}|M_N(0,x,w)|\,d\kappa .
\]
For example $w(n)=a(T^n x)$ with any measurable disk-valued
$a$ gives such a coupling. More generally one may generate the
word on any extension of the single map $T$.

The pointwise theorem for commuting pairs was established by
van Doorn, Durcik, Roos, Slav\'ikov\'a and Thiele \cite{Pair}
and by Guo, Xiao and Zhang \cite{GXZ}. For fixed observations
it gives almost sure convergence. The question here permits a
different extension and observation at each lower cutoff $M$.
The length can depend on both $x$ and the entire word.
\begin{itemize}
\item We characterize uniform disappearance of the maximal tail
by the two-direction box seminorm. We also give a finite estimate
allowing the word to be chosen after the point.
\item With a supremum over weights from each fixed nilsequence
class, we give a characterization on every initial measurable
set, detected by one coupling (Theorem~\ref{um:thm:nilword}).
\item We compute the exact extremum over an additional
observation of zero entropy relative to the moving $T$ point
(Theorem~\ref{um:thm:entropyV}).
\item We extend the upper bound to additional observations on
separate towers (Theorem~\ref{um:thm:boxV}) and to products with
a common time offset averaged over an interval
(Theorem~\ref{um:thm:offset}).
\end{itemize}
The last two results retain restrictions. We do not obtain
pointwise convergence for three arbitrary commuting maps.

For a list of commuting maps we use the box measure formed
by starting with $\mu$ and for each new map taking the relatively
independent square over its diagonal invariants on the preceding
space. The $2^r$-th power of the seminorm for $r$ directions
is the integral of the product of the $2^r$ copies of the input,
conjugating at vertices of odd parity. The box factor
$\mathcal Z$ for the list is characterized by the equivalence
of zero seminorm and zero conditional expectation on the factor.
We use the zero-face actions, direction symmetries and dual
function description in \cite[\S2 and Lemma~4]{Host},
\cite[\S2]{Z} and \cite[\S10.1]{PS}. In particular for $R,S$ put
$q(b)=\|b\|_{R,S}$.

For integers $H\ge L\ge M\ge1$ write
\[
 Z(H,M,L,x)=\sup_{w\in\mathbb D^\Z}
  \frac1H\sum_{h=0}^{H-1}\max_{M\le N\le L}|M_N(h,x,w)|,
\]
\[
 \qquad
 \mathcal B(b)=\lim_{M\to\infty}\sup_{H\ge L\ge M}
                    \int Z(H,M,L,x)\,d\mu(x).
\]
The supremum over finitely many word entries can be taken over a countable
dense family by continuity. The limits in the definitions exist by
monotonicity.

\begin{theorem}\label{um:thm:uniform}
There is a universal nondecreasing function $\omega$ on $[0,1]$
with $\omega(u)\to0$ as $u\downarrow0$ and $\omega(0)=0$ such that
\[
 q(b)^4\le\mathcal M(b)\le\mathcal B(b)\le\omega(q(b)).
\]
In particular, $\mathcal M(b)=0$ if and only if $q(b)=0$.
In that case almost surely
\begin{equation}\label{um:eq:order}
 \lim_{M\to\infty}\sup_{L\ge M}\limsup_{H\to\infty}
 Z(H,M,L,x)=0 .
\end{equation}
\end{theorem}

The fixed finite horizon during the innermost limit matters.
For example let $S,T$ be the two coordinate shifts on independent
fair signs indexed by $\Z^2$, and $b$ the sign at the origin.
Here $q(b)=0$ since the four signs in a rectangle in directions
$S,R$ are independent for both differences nonzero.
For any fixed $H,M,x$, if each row may maximize over all
$N\ge M$, one word makes every row supremum one.
Indeed visit the finitely many rows in rotation, filling
successive disjoint blocks of the word to match the signs of
the current row. Take each block length so large compared with
all preceding lengths and $H$ that the relative error at its
end tends to zero. Thus a pointwise choice of a word with
unrestricted horizon differs from the stationary coupling test.

\subsection{The triangular estimate with a small fixed edge}

Write $k_N(n)=N^{-1}1_{1\le n\le N}$ on the integers.
The three coarse indices $u,z,p$ each range over an interval
of at most $10D$ integers, for $D\ge1$. Give each occurrence
of $z$ a further index $i$ and each $p$ a further index $j$,
using uniform probability on two finite nonempty sets. Use
counting measure on the coarse indices. The matrices below
act between the probability $L^2$ spaces in $j$ and $i$ by
averaging in $j$.

\begin{lemma}\label{um:lem:triangle}
Let $A(u,z,i)$, $B(z,p,i,j)$ and $C(p,u,j)$ be arrays with entries of modulus at most one.
Put $\eta=D^{-2}\sum_{z,p}\|B(z,p,\cdot,\cdot)\|_{\op}$.
For every $\epsilon>0$ and all positive integer choices
$K=K(u,z,i)$,
\begin{equation}\label{um:eq:triangle}
 D^{-2}\left|\sum_{u,z,p}\E_{i,j}
 A(u,z,i) B(z,p,i,j) C(p,u,j) k_K(u+z+p)\right|
 \le \epsilon+C_\epsilon\eta^{1/6}.
\end{equation}
The constants are independent of the fine sets.
\end{lemma}

\begin{proof}
Real and imaginary parts suffice, adjusting constants. For a
complex block the operator norm of either real matrix on real
vectors is bounded by that of the complex matrix. We use the
heat calculation of Guo, Xiao and Zhang \cite[Proposition~4.1,
pp.~9--12]{GXZ}. We detail the changes to the calculation since
the gain in \eqref{um:eq:triangle} requires different amplitudes
on the three edges.

Write $g_s$ for the centered Gaussian density of variance $s$
and $\psi_r(t)=\psi(t/r)/r$ for dilation when $\psi$ denotes
a fixed function. First replace $k_K$ by
\[
 \int_{\ell^2}^{m^2}\psi_{\sqrt s}(u+z+p)\frac{ds}{s},
 \qquad \psi=g_3^{(a)},\quad a=3,4,5 ,
\]
where each entry of $A$ has one interval $4\le\ell\le m$
depending on $(u,z,i)$. Here the displayed expression denotes
the replacement of the sampled kernel including its argument.
Use the varying edge
$\alpha A1_{\ell^2<s<m^2}$ and the fixed edges $\beta B,C$,
where $\beta\ge1$ and $\alpha=\beta^{-1/2}$.

We recall the parts of the heat argument used with these arrays.
At each vertex use Gaussian weights centered at a real variable
$c_v$ with variance $\sigma_v$, evaluated at its integer location
and divided equally among its fine labels. Equivalently these
are weights $w_v$ on finite vertex sets with repeated locations.
Multiply each matrix entry by the square roots of its two endpoint
weights to form $W_v$ on the edge from $v$ to $v+1$ (cyclically,
in the order $A,B,C$). Form $R_v=[W_v,W_{v-1}^*]$. The energy
for one choice of distinguished vertex is
\[
 J(s)=\int_{\mathbb R^3}g_{s/4}(c_0+c_1+c_2)
                   \sum_v \operatorname{tr}((R_v^*R_v)^{3/2})\,dc,
\]
with variance $7s/8$ at that vertex and $9s/8$ elsewhere.

For clarity, the proof of \cite[(4.2)--(4.3) and p.~12]{GXZ}
bounds the absolute value of the unnormalized integrated form
with these rescaled arrays by a universal constant times
\begin{equation}\label{um:eq:energy}
               \sum_{\rm choices}
               \left(J(2)+\sum_\tau |\Delta J(\tau)|\right),
\end{equation}
where $\tau$ runs over the jumps of the varying array.
In detail, between jumps (4.2) pays $1/32$ times the sum of the
integrated row Hessians. This inequality uses the order and
pinching inequalities of their Lemmas~3.1--3.2, which hold for
arbitrary real matrices. Integrating up to a scale past the last
jump and discarding the nonnegative final energy gives the
first inequality of (4.3). Their recovery on p.~12 uses the
trace inequality of Lemma~3.3 and the Gaussian convolution
identities to bound the integral of the trace by these Hessians.
The factor $s$ in the comparison there offsets $ds/s$.
All these steps precede division by the amplitude of the
changing edge. They apply verbatim to the repeated locations:
a constant label mass cancels in every logarithmic derivative
and every ratio of a differentiated weight to a Gaussian.
The centers are still real integration variables.
Between jumps each second derivative uses a Gram matrix
with fixed support as in \cite[p.~10]{GXZ}. For row derivatives,
vary only the row weights and use $R_v^*R_v$. For column
derivatives, including the mixed derivative, keep the row
weights fixed and use $R_v R_v^*$. In either case the varying
weights amount to invertible diagonal scaling on the other side
of the matrix, so the relevant kernel is unchanged.
Simultaneous variation of all weights in the scale derivative
uses only first differentiability. The same Gaussian majorants
apply to the finite arrays.
In the trace expansion each fine mass occurs exactly once.
Thus the recovered integral has the probabilities in
\eqref{um:eq:triangle} and the additional multiplier $\alpha\beta$.

We estimate \eqref{um:eq:energy} before dividing by this multiplier.
At scale two the changing edge is zero. By the triangle
inequality for the Schatten $3$-norm on the two padded blocks
it suffices to bound the individual cubed norms, up to a
constant. The Gaussian grid sums are at most two for all the
variances used. The weighted $C$ block contributes $O(D^2)$
since its operator norm is bounded and its squared
Hilbert--Schmidt norm integrates to at most the number of
coarse entries. Indeed integration in the unused center
removes the sum-coordinate density. For the weighted $B$ block
before multiplication by $\beta$, the squared Hilbert--Schmidt
norm is at most four. Its operator norm is at most
\[
 \sum_{z,p}\sqrt{g_{\sigma_1}(z-c_1)g_{\sigma_2}(p-c_2)}
             \,\|B(z,p,\cdot,\cdot)\|_{\op}.
\]
At this fixed initial scale the two square roots have bounded
integrals. Since the cubed Schatten norm is at most the product
of the operator norm and the squared Hilbert--Schmidt norm,
\[
                     J(2)\le C D^2(1+\beta^3\eta).
\]

At a jump use the segment bound of \cite[Lemma~3.1]{GXZ}
on the two affected horizontal concatenations. In each one, one of the
row and column of a changing entry sees only the changing
edge, hence has norm at most $C\alpha$ times the square root
of its vertex weight. The other has norm at most
$C(1+\beta+\alpha)$ times its corresponding square root.
This follows from the grid sums also along the entire segment.
The entry change itself is bounded by $\alpha$ times the two
square roots. Thus each changed entry costs at most
\[
 C\alpha^2(1+\beta+\alpha) w_0(u)w_1(z,i).
\]
After integration in the three centers the product of weights
gives just the probability of $i$. Each entry changes at most
twice, so the total is $O(D^2)$.

Divide by $D^2\alpha\beta$ to obtain
$C\beta^{-1/2}(1+\beta^3\eta)$.
For $0<\eta\le1$ take $\beta=\eta^{-1/3}$. The zero case is
immediate, and for $\eta>1$ the final sharp-kernel assertion
is trivial by summing first in $p$.

Finally use \cite[Lemmas~5.2 and 6.1]{GXZ}. For any prescribed
accuracy choose a smooth kernel $P$ in their span and a fixed
integer $N_0$ so that $P_N$ and $k_N$ differ by at most that
accuracy in counting $\ell^1$ for every $N\ge N_0$, with
$N_0\ge R_P$ in their notation. For $K\ge N_0$ apply the
preceding bound to $P_K-P_{N_0}$ by the finite expansion of
Lemma~5.2, using empty intervals elsewhere. The reference
$P_{N_0}$ costs $O_P(\eta)$ by pairing in the fine indices and
summing its absolute values over $u$. Its mask is part of $A$.
For $K<N_0$ separate the finitely many kernels in the same way.
The sampling error is at most $100$ times the chosen accuracy
by summing first in $p$. Choosing the accuracy sufficiently
small proves \eqref{um:eq:triangle}.
\end{proof}

\subsection{Transference and the converse}

We use one finite estimate also for the result on common offsets.
Given a disk-valued array $F(h,v)$ on the integer plane, put
\[
 \mathcal A_{H,M}(F)=\frac1H\sum_{t=0}^{H-1}\sup_w
 \frac1H\sum_{h=0}^{H-1}\max_{M\le N\le H}
 \left|\frac1N\sum_{n=1}^N w(h+n)F(h,h+t+n)\right|.
\]
Here each $t$ has its own word. For $U\ge1$ let $d_U(h,v)$
be the operator norm of the matrix $(F(h+i,v+j))_{0\le i,j<U}$
on probability $L^2$. For $H\ge M\ge4U$ set
\[
 \delta_U(H)=H^{-2}
 \sum_{-U\le h<H,\,-U\le v<3H} d_U(h,v).
\]
Then
\begin{equation}\label{um:eq:round}
 \mathcal A_{H,M}(F)\le
        \epsilon+C_\epsilon\delta_U(H)^{1/6}+C U/M .
\end{equation}

Indeed choose a separate word $w_t$ for each $t$, and a length
$N(t,h)$ and a phase for each $(t,h)$, linearizing the absolute
values. With $v=n+h+t$ the fixed edges are $w_t(v-t)$ and
$F(h,v)$. Only $0\le v<3H$ is needed. Split the $h,v$ axes into
blocks of length $U$ with arbitrary offsets $a,c\in[0,U)$ in
the integers. Use all blocks meeting the requisite ranges.
Write
\[
    t=Uq+r,\qquad h=a+Uz+i,\qquad v=c+Up+j
              \qquad(0\le r,i,j<U).
\]
Extend the phase by zero outside the allowed $t,h$, and the
word edge by zero off the allowed $v$. At each $(t,h)$ replace
$k_N(v-h-t)$ by
\[
              U^{-1}k_{\lfloor N/U\rfloor}(p-z-q).
\]
This costs $O(U/M)$ in $\ell^1$ in $v$: the endpoints move by
at most $5U$ and the effective length changes by less than $U$.
For each fixed $r$ this is Lemma~\ref{um:lem:triangle} with coarse
variables $-q,-z,p$, fine variables $i,j$, and $D=\lceil H/U\rceil$.
Indeed the phase and length may use $q,z,i$, while $w_t(v-t)$
uses just $q,p,j$. After averaging in $r$, converting the two
other remainder sums to probability and including $U^{-1}$,
the prefactor relative to \eqref{um:eq:triangle} is $(DU/H)^2\le4$.
The average of $\eta$ over $a,c$ is at most $\delta_U(H)$,
since each possible block origin occurs once and $DU\ge H$.
Average the bound over the offsets and use concavity, adjusting
the initial accuracy. This proves \eqref{um:eq:round}.

\begin{proof}[Proof of Theorem~\ref{um:thm:uniform}]
Take $F(h,v)=b(S^vR^h x)$. For $t$ fixed the summands defining
$\mathcal A_{H,M}$ use $b(S^n T^h S^t x)$.
Thus by invariance, for all $M\le L\le H$,
\[
 \int Z(H,M,L,x)\,d\mu(x)\le\int\mathcal A_{H,M}(F)\,d\mu(x)
                          =\int Z(H,M,H,x)\,d\mu(x).
\]
Every $d_U(h,v)$ has the same integral, say $\eta_U$,
and $\int\delta_U(H)\,d\mu\le 8\eta_U$.

We have $\limsup_U\eta_U\le q(b)$. For a fixed rectangular
tile of sides $d,e$ let $B$ have entries $b(S^j R^i x)$
for $0\le i<d,0\le j<e$. Its integrated fourth Schatten moment
in probability normalization is
\[
 \E_{i,i',j,j'}\int b(S^j R^i x)\overline{b(S^{j'}R^i x)}
       \overline{b(S^j R^{i'}x)}b(S^{j'}R^{i'}x)\,d\mu(x).
\]
By the mean ergodic theorem first in the two $i$ indices at
fixed $j,j'$, then in $j,j'$ on the relative square over
$\mathcal I(R)$, this tends to $q(b)^4$ in iterated limits.
Indeed the first step gives the squared norm of the invariant
projection of the product at $j,j'$, and the second projects
$b\otimes\bar b$ onto the diagonal $S$ invariants.

Tile the $U$-square by such rectangles and the leftover boundary
rectangles in a product partition. Its squared operator norm is
at most the area-weighted mean of the squared tile operator
norms, always with probability normalization. To see this, test
the matrix against two unit vectors. On a tile bound by the tile
norm times the two restricted vector norms. Apply Cauchy--Schwarz
in the tiles, using that the area-weighted mean of the products
of the two squared restricted norms is one. Boundary tiles have
norm at most one and vanishing area fraction for fixed $d,e$.
By invariance and Cauchy--Schwarz, $\limsup_U\eta_U$ is bounded
by the fourth root of the integrated fourth Schatten moment
on the fixed tile. This proves the claim.

Apply \eqref{um:eq:round}, integrate and use Jensen. Send $M$ to
infinity first for fixed $U$, then let $U$ grow. We obtain
$\mathcal B(b)\le\epsilon+C'_\epsilon q(b)^{1/6}$, giving the
asserted modulus by taking an infimum over $\epsilon>0$.
For each $\kappa$, the integral of the maximum from $M$ to $L$
at $h=0$ equals the integral of the mean of these maxima over
$h<H$ by stationarity. It is bounded by $\int Z(H,M,L,x)\,d\mu(x)$.
Let $L$ increase by monotone convergence, using the bound uniform
over $H\ge L\ge M$. This gives $\mathcal M(b)\le\mathcal B(b)$.

For the pointwise assertion, divide the rows into blocks of
length $L$ with a fresh word allowed in each. By Birkhoff
for $T^L$,
\[
   \limsup_H Z(H,M,L,x)
       \le\E_\mu[Z(L,M,L,\cdot)\mid\mathcal I(T^L)](x).
\]
The incomplete block costs at most $L/H$.
The left side increases with $L$, so the integral of its
supremum is bounded by $\sup_{H\ge L\ge M}\int Z(H,M,L,x)\,d\mu$.
Use monotonicity in $M$ to obtain \eqref{um:eq:order}.

Finally, on the box joining for $R,S$, with vertices $x_{ij}$
indexed by two bits in this order, take $x=x_{00}$ and
$w(n)=\overline{b(S^n x_{10})}$. The product of the two
zero-face transformations moves $x_{00}$ by $T$ and $x_{10}$
by $S$, giving a stationary coupling. Integrating $M_N(0,x,w)$
times $\overline{b(x_{01})}b(x_{11})$ on the cube gives exactly
$q(b)^4$ at every $N$ by $S$ zero-face invariance. This proves
the lower bound.
\end{proof}

\subsection{Nilsequence weights and a single stationary test}\label{um:sec:nilword}

Keep $S,T$ on $(X,\mu)$ and $R=TS^{-1}$. All spaces here are standard.
For $d\geq 0$ put
\[
 \mathcal B_d=\mathcal Z(R,\underbrace{S,\ldots,S}_{d+1}),
 \qquad
 q_d(b)=\|b\|_{R,\underbrace{\scriptstyle S,\ldots,S}_{d+1}} .
\]
Here $\mathcal Z$ denotes the Host box factor, so $q_d(b)=0$ precisely
when $\E(b\mid\mathcal B_d)=0$.
A class $\mathcal N$ of weights of degree at most $d$ fixes a nilmanifold
$G/\Gamma$ with a $\Gamma$-rational filtration of length at most $d$
as in \cite[\S2]{EZK}, with $G_0=G_1=G$ for positive length
and with simply connected identity component.
Use all sequences
\[
             \alpha_n=F(g(n)\Gamma)
\]
with $g$ polynomial for the filtration and $F$ in a fixed compact set
of continuous functions into the closed unit disk, in the uniform norm.
We allow finite unions. Degree zero means constant weights.
Examples include the lower central filtration with arbitrary
translations and starting points and one fixed Lipschitz bound,
and $\mathbb R/\Z$ with $\mathbb R$ repeated $d$ times for polynomial
phases of degree at most $d$ when $d\geq 1$.
Suprema of finite averages over weights are measurable by separability
in the product topology.

\begin{lemma}\label{um:lemma:niluniform}
For fixed $\mathcal N$ of degree at most $d$, put
\[
 B_{\mathcal N}(b)=
 \lim_{M\to\infty}\sup_{H\ge L\ge M}
 \int \sup_{|w|\le 1}\frac1H\sum_{h=0}^{H-1}
 \sup_{\substack{M\le N\le L\\\alpha\in\mathcal N}}
 \left|\frac1N\sum_{n=1}^N
 w(h+n)b(S^n T^h x)\alpha_n\right|\,d\mu(x).
\]
For $|b|\le1$, this tends to zero uniformly as $q_d(b)$ tends to zero,
including vanishing when $q_d(b)=0$. The word $w$ is shared by all
rows. Both the weight and the length may be chosen separately in
each row.
\end{lemma}

\begin{proof}
Inside this induction we prove the upper bound for a slightly
larger auxiliary class. Keep the filtration and polynomial
definitions but require of its terms only that $G_i$ be closed
and $\Gamma_i=\Gamma\cap G_i$ be cocompact in $G_i$.
We impose no simple connectivity or coordinate condition in
this argument. A central quotient can have a nonsimply
connected identity component.
At degree zero apply the matrix estimate in the proof of
Theorem~\ref{um:thm:uniform}. In its tiling step the upper limit of the
integrated operator norm on squares is at most $q_0(b)$.
Indeed with fixed rectangular tiles it is at most the square root
of the integrated squared tile norm by the product partition and
Cauchy--Schwarz, ignoring a boundary of vanishing proportion.
This is bounded by the fourth root of the integrated fourth Schatten
moment, which tends in iterated tile limits to $q_0(b)$ by the
triangular cube formula. Thus the small-norm version applies.

For the induction we recall the vertical difference construction of
Eisner and Zorin-Kranich \cite[(2.14), Lemma 2.18 and \S3 before
Lemma 3.2]{EZK}. It suffices to work with one filtration of length
$d\geq 1$, since a shorter filtration can be padded with
trivial groups. Approximate the fixed compact family to any prescribed
accuracy by a finite list of finite sums of smooth vertical
characters, meaning functions transforming by a character of the
last central group modulo its lattice. Indeed take a finite net,
approximate by smooth functions and convolve in the compact abelian
vertical group with finite Fourier approximate identities.
Rescale each summand to have modulus at most one, keeping its
fixed scalar outside the average. The error in $B_{\mathcal N}$
from uniform approximation is at most the prescribed accuracy.
By the triangle inequality it therefore suffices to handle one
fixed vertical character $F$ at a time.

Here are details showing that the auxiliary class is closed
under the required construction. For $1\le i\le d$ put
\[
 H_i=\{(u,v)\in G_i^2:u^{-1}v\in G_{i+1}\},\qquad
 \Lambda=H_1\cap\Gamma^2.
\]
Use $H_1$ also at level zero and the trivial group after $d$.
The filtration identities and the normalized polynomial pair
in \cite[Definition 2.12 through (2.14)]{EZK} are algebraic.
In detail, commutators of pairs at levels $i,j$ agree in both
coordinates modulo $G_{i+j+1}$ by the filtration commutator
inclusions. The successive differences of order $i\ge1$ of
$(g(n+r),g(n))$ take values in $H_i$, since the two entries
are translates of the same order-$i$ difference and differ
by one further difference. Normalize this pair by multiplying
on the right by the inverse of its value at zero, then conjugate
by a fixed pair of representatives as in (2.14). These operations
preserve the difference conditions because conjugation by
$G^2$ preserves each $H_i$. The result is the identity at zero
and hence takes values in $H_1$.

Each $H_i$ is closed. To see cocompactness of its intersection
with $\Lambda$, multiply $(u,v)$ on the right by a diagonal
element of $\Gamma_i$ reducing $u$ to a compact set. This
conjugates $u^{-1}v$ within $G_{i+1}$. Next multiply just
the second coordinate on the right by a member of $\Gamma_{i+1}$
reducing the new difference to a compact set.
The last term $H_d$ is the central diagonal copy of $G_d$.
In $H_1/H_d$ the images of the $H_i$ are closed and the image
of $\Lambda$ is discrete. Indeed for lattice images approaching
the identity lift them locally to points approaching the identity,
and adjust the original lattice elements by $\Lambda\cap H_d$
to keep them in a compact set, using cocompactness there.
Only finitely many lattice elements then occur. Cocompactness
at each level passes to the quotient. The resulting filtration
has length at most $d-1$.

For this $F$, all the sequences $\alpha_{n+r}\overline{\alpha_n}$,
simultaneously over $r$ and $g$, belong to a single class
$\mathcal N'$ of degree at most $d-1$. In the cited construction
the functions on the cube group are restrictions of
\[
 (z_1,z_0)\longmapsto
 F(c_1z_1\Gamma)\overline{F(c_0z_0\Gamma)},
\]
where $c_1,c_0$ represent $g(r),g(0)$ modulo the lattice in a
fixed relatively compact set. The functions descend through the
diagonal last group by cancellation of the characters. They form
a relatively compact family in the uniform norm by continuity on
compact sets. Take its closure on the fixed quotient. This explains
why no bound on the coefficients of $g$ enters here.

Write $\Delta_r b=(b\circ S^r)\overline b$ and
$\Delta_r w(v)=w(v+r)\overline{w(v)}$. Van der Corput at any
fixed integer $P\geq2$ gives for this single-character class
\[
 B_{\mathcal N}(b)^2\leq
 \frac{C}{P}+\frac{C}{P}\sum_{r=1}^{P-1}B_{\mathcal N'}(\Delta_r b).
\]
Indeed apply the inequality to each prefix with error $O(P/M)$
from its ends. At fixed lag the new word is $\Delta_r w$, still
shared by the rows. Take the supremum in the row, average in $h$,
then take the word supremum and integrate, using Jensen. Finally
let $M$ tend to infinity. The box recursion gives
\[
 \lim_{P\to\infty}\frac1P\sum_{r=1}^{P-1}
 q_{d-1}(\Delta_r b)^{2^{d+1}}=q_d(b)^{2^{d+2}}.
\]
For a fixed small threshold use induction below it and the bound
one above it. The upper density of the latter lags tends to zero
with $q_d(b)$ by this identity. This proves the assertion after
letting the approximation error tend to zero.
\end{proof}

Here is an operator description of the factor in this bound.
Let $\mu_x^R$ be the conditional law given the $R$-invariant
algebra $\mathcal I(R)$ and put
\[
 Q(dx,dx')=\mu(dx)\mu_x^R(dx'),\qquad D=S\times S,\qquad
 \mathcal H_d=Z_d(X^2,Q,D).
\]
We use the ordinary Host--Kra factor of order $d$ for $D$, with
$Z_0=\mathcal I(D)$. For a bounded kernel $K$ on this pair define
\[
             P_K f(x)=\int K(x,x') f(x')\,d\mu_x^R(x').
\]

\begin{lemma}\label{um:lemma:nilkernel}
For every $f\in L^2(\mu)$,
\[
 \E(f\mid\mathcal B_d)\in
 \overline{\{P_K f: K\in L^\infty(\mathcal H_d)\}}^{\,L^2(\mu)} .
\]
\end{lemma}
\begin{proof}
The indicated operators form a self-adjoint algebra. They are bounded
by the kernel supremum norm, and adjunction conjugates and interchanges
the arguments. For composition, take three conditionally independent
points $x,z,x'$ over $\mathcal I(R)$. The kernel is the conditional
expectation of $K(x,z)L(z,x')$ given $x,x'$. Both factors belong
to the order $d$ factor for diagonal $S$ on the triple. Their
product projects into $\mathcal H_d$. Indeed for any factor map
the Host--Kra seminorms are unchanged by pullback, by the cube
recursion and the mean ergodic theorem. Thus functions perpendicular
to the order $d$ factor downstairs lift to functions perpendicular
to that factor upstairs, proving the projection assertion. Conversely
order $d$ functions lift to order $d$ functions by pulling back
the dual products generating that factor. To see this last step,
the conditional expectation of a product on the nonroot vertices
given the root commutes with pullback. At each relative square the
two copies project to the base square, and a conditional expectation
onto diagonal invariants of a pulled-back function is the pullback
of its invariant projection. Integrating out the face opposite
the root first and repeating gives the assertion.

The closed span of the ranges is $L^2(\mathcal B_d)$. Indeed take
the box with $R$ first. This is the ordinary $(d+1)$-cube for
$(X^2,Q,D)$ with each vertex now a pair. The dual products
generating $\mathcal B_d$ have the form $P_K f$, with $f$ at
the partner of the root and $K$ a dual product on the pair.
Conversely such pair dual products span densely in
$L^2(\mathcal H_d)$ by the box factor description
\cite[Lemma 4]{Host}. A product at each nonroot pair vertex can
be approximated using rectangles within that vertex, with bounded
approximants, by taking conditional expectations on finite product
partitions. The error passes through the cube by the vertex
marginals. Hence $P_K f$ belongs to $L^2(\mathcal B_d)$ also
for every bounded $\mathcal H_d$ kernel and bounded $f$, since
$\|P_K f\|_2\leq\|K\|_{L^2(Q)}\|f\|_\infty$. Truncation treats
general $f$.

Finally the closed space generated by the $P_K f$ for one fixed
$f$ reduces the algebra, by multiplication and adjunction. The
component of $f$ perpendicular to this space is therefore killed
by the algebra. By self-adjointness it is perpendicular to all
the ranges. This proves the claim.
\end{proof}

Let $(Y,\nu,U)$ be a probability system with $U$ invertible and let
$p:Y\to X$ satisfy $pU=Tp$ and $p_*\nu\leq B\mu$ for some $B<\infty$.
Take disk-valued $a$ on $Y$ and $b$ on $X$. Write $b_d=\E(b\mid
\mathcal B_d)$. For a word $w$ define
\[
 A_N(y,w,\alpha)=\frac1N\sum_{n=1}^N
    w(n)a(U^n y)b(S^n p(y))\alpha_n .
\]
Let $\kappa$ range over all stationary extensions of $\nu$ by a disk
word, with transformation $(U,\mathrm{shift})$. For a measurable
starting set $C\subset Y$ put
\[
 \mathcal M_{\mathcal N}(C)=
 \lim_{M\to\infty}\sup_\kappa
 \int_{y\in C}\sup_{N\ge M,\ \alpha\in\mathcal N}|A_N(y,w,\alpha)|
 \,d\kappa(y,w).
\]
There is one particular extension independent of $d$ and $C$. Draw
$y$ with law $\nu$ and $x'$ with law $\mu^R_{p(y)}$, and use
\[
           w_*(n)=\overline{a(U^n y)b(S^n x')},\qquad n\in\Z .
\]
This is stationary under $(U,S)$ since $S_*\mu_x^R=\mu_{Tx}^R$
almost everywhere, by commutation and $R$-invariance.
Write $\mathcal M_{\mathcal N}^*(C)$ for the same tail using only
this extension.

\begin{theorem}\label{um:thm:nilword}
For every $d\geq 0$ the following are equivalent.
\begin{enumerate}
\item $\mathcal M_{\mathcal N}(C)=0$ for every class of degree at most $d$.
\item $\mathcal M_{\mathcal N}^*(C)=0$ for every such class.
\item Almost everywhere on $C$,
\[
    \Phi_d(y)=\lim_{N\to\infty}\frac1N\sum_{n=1}^N
       |a(U^n y)|^2 |b_d(S^n p(y))|^2=0.
\]
\end{enumerate}
In particular with $(Y,\nu)=(X,\mu)$, $U=T$, $p$ the identity, $a=1$ and
$C=X$, the exact condition is $q_d(b)=0$. In the second assertion
it suffices to use linear translations on nilmanifolds of step
at most $d$, with one continuous disk-valued function per class.
\end{theorem}

\begin{proof}
The limit defining $\Phi_d$ exists by the commuting pair theorem
\cite{GXZ}. To give the reduction, the density of $p_*\nu$ against
$\mu$ is $T$-invariant. Over its positive support keep the conditional
laws of $y$ given $x$, and elsewhere put a dummy point, to obtain
an extension over $\mu$ with the original law dominated by $B$
times the new one. Conditional laws are equivariant for the lift of
$T$. Given $x$, draw independent copies above $S^t x$, $t\in\Z$.
Move all copies by their lifted $T$ simultaneously and move $x$
by $T$. The other map moves $x$ by $S$ and shifts addresses
by one. These preserve probability and commute. Reading $a$
on the zero copy and $b_d$ on $x$ gives the desired limit.

Lemma~\ref{um:lemma:niluniform} makes the contribution of $b-b_d$
vanish uniformly, after scaling. Indeed $w(n)a(U^n y)$ is itself
a stationary word over $p(y)$. Complete its conditional law by
the zero word off the positive support as above. For each finite
upper horizon $L$ use stationarity to insert the mean in $h$ of
Lemma~\ref{um:lemma:niluniform} for any $H\ge L$, then increase $L$
by monotone convergence. For the $b_d$ term use Cauchy--Schwarz
at each length and bounded convergence of the decreasing tail
suprema. Thus
\[
       \mathcal M_{\mathcal N}^*(C)\leq \mathcal M_{\mathcal N}(C)
                         \leq\int_C \sqrt{\Phi_d}\,d\nu .
\]

Assume the second assertion, even just for the stated linear
classes. In this assertion replace the observed $b$ by $b_d$,
keeping the original $b$ in $w_*$. This is justified by the same
uniform estimate. We claim for every bounded $\mathcal H_d$ kernel
$K$ that
\begin{equation}\label{um:eq:nilpair}
 \lim_N\int_C\frac1N\sum_{n=1}^N |a(U^n y)|^2
 b_d(S^n p(y))\overline{P_K b(S^n p(y))}\,d\nu(y)=0 .
\end{equation}
Here $P_K b(S^n p(y))$ means $(P_K b)(S^n p(y))$.
By equivariance under $S$ the integrand before averaging is
the conditional mean given $y$ of
\[
   w_*(n)a(U^n y)b_d(S^n p(y))\overline{K(D^n(p(y),x'))}.
\]
The initial law of $(p(y),x')$ on $C$ is bounded by $BQ$ and $D$
preserves $Q$. Hence replacing $K$ by $K'$ costs at most
$B\|K-K'\|_{L^1(Q)}$ uniformly in $N$.

For $d=0$ the kernel is invariant, so constant weights suffice.
For $d\geq1$ use the nonergodic structure theorem
\cite[Theorem 1.2 and Definition 2.2]{JM} for the single map $D$.
Approximate $K$ in $L^1(Q)$ first on a bundle of nilsystems and
then by finite sums supported on individual bundle pieces,
each term a bounded function of the invariant parameter times
a continuous function on one fixed nilmanifold. This is possible
by the inverse limit assertion, the countable partition in the
bundle and density of rectangles. Along $D^n$ each continuous
factor is a linear nilsequence with translation and starting
point depending on the pair. After scaling and conjugation it is
an allowed weight, and the parameter multiplier is constant in
time. The second assertion therefore gives \eqref{um:eq:nilpair}
by the uniform approximation bound.

We spell out the group convention here and for the same use of
\cite{JM} in Section~\ref{um:sec:boxV}. In a bundle of single
translations, subdivide each piece according to the component
of its translating element in the nilpotent Lie group $N$.
There are only countably many components. For a representative
$u$ of such a component, $H=\langle N^\circ,u\rangle$ acts
transitively on the nilmanifold $N/\Lambda$. Indeed its orbits
are open and invariant under the ergodic translation on the
fiber, and every nonempty open set has positive Haar measure.
We discard null parameter sets throughout.
Let $P$ be the simply connected cover of $N^\circ$ with
covering map $\pi$. Use the semidirect product $P\rtimes\Z$
with the action lifting conjugation by $u$. The homomorphism
$(z,n)\mapsto\pi(z)u^n$ onto $H$ is a local isomorphism.
The preimage of $\Lambda\cap H$ is discrete and gives the
same compact quotient. The group still has step at most $d$:
each iterated commutator of length $d+1$ takes values in the
discrete kernel. At fixed integer coordinates it is constant
by connectedness, hence trivial by setting every $P$ coordinate
to the identity. This fixed presentation on each piece allows
the lower central filtration of \cite[after Definition~2.16]{EZK}.
Lifts of the translations can be chosen measurably using a
countable cover by local sections. Only finitely many pieces
are needed for any fixed approximation accuracy.

Finally choose $K$ so that $P_K b$ approximates $b_d$ in $L^2(\mu)$
by Lemma~\ref{um:lemma:nilkernel}. The cost in \eqref{um:eq:nilpair} is
at most $\sqrt{B\nu(C)}\|P_K b-b_d\|_2$ at every length by
Cauchy--Schwarz. This proves $\int_C\Phi_d\,d\nu=0$. In the
special case of the theorem this integral is $\|b_d\|_2^2$.
\end{proof}

\subsection{An exact maximal tail with an additional observation of zero relative entropy}
\label{um:sec:entropyV}

Retain $X,\mu,S,T,R$ and $Y,\nu,U,p,a,b,C$ from
Theorem~\ref{um:thm:nilword}. Put
\[
 \mathcal I=\mathcal I(R),\qquad
 \mathcal P=\Pi_S(\mathcal I),\qquad b_{\mathcal P}=\E_\mu(b\mid\mathcal P).
\]
Here $\Pi_S$ denotes the relative Pinsker operation, so $\mathcal P$
is the largest factor of zero entropy for $S$ relative to $\mathcal I$.

Write $\sigma$ for the left shift on two-sided disk words. Call
a measurable word $c(x)$ admissible if the averages
\begin{equation}\label{um:eq:Vaux}
 \frac1N\sum_{n=1}^N f(T^n x)F(\sigma^n c(x))
\end{equation}
converge almost surely for each bounded measurable $f$ and each
continuous $F$, and the stationary law $\lambda$ given by integrating
their limits has zero entropy relative to its $T$ coordinate.
This law exists by compact coding and the boundary estimate. Its
first marginal is $\mu$. One may equivalently take a fixed compact
metric model with $T$ continuous and require weak convergence of
the empirical measures almost surely, by separability and Birkhoff
approximation of $f$.

Fix also a compact shift-invariant set $\mathcal V$ of disk words,
containing the constant one, on which every invariant probability
has entropy zero. The singleton consisting of the constant one
is allowed. For each fixed admissible $c$ put
\[
 \mathcal L_c(C)=\lim_{M\to\infty}\sup_\kappa
 \int_{y\in C}\sup_{\substack{N\ge M\\v\in\mathcal V}}
 \left|\frac1N\sum_{n=1}^N w(n)v(n)c_n(p(y))a(U^n y)b(S^n p(y))
 \right|\,d\kappa(y,w)
\]
with the same stationary extensions as before. Here $c_n(x)$
is the entry at $n$ of $c(x)$. No relation of equivariance is
required between $c$ and $T$.

\begin{theorem}\label{um:thm:entropyV}
One has
\[
 \sup_{c\ \mathrm{admissible}} \mathcal L_c(C)=
 \int_C\lim_{N\to\infty}\frac1N\sum_{n=1}^N
          |a(U^n y)|\, |b_{\mathcal P}(S^n p(y))|\,d\nu(y).
\]
The supremum on the left is attained. In particular with $(Y,\nu)=(X,\mu)$,
$p$ the identity, $a=1$ and $C=X$, the value is
$\|b_{\mathcal P}\|_1$. The extra observation $c$ is held
fixed before the maximal tail limit. The stationary joining may
vary with the cutoff, and the choice of $v$ may depend on the
point, the word and the length.
\end{theorem}

For instance, let $Q_1,\ldots,Q_s$ commute with $T$ and one
another, and suppose the ordinary pointwise theorem holds on
$X$ for $(T,Q_1,\ldots,Q_s)$. For disk-valued $g_j$,
$c_n(x)=\prod_j g_j(Q_j^n x)$ is admissible if this product
observation on the canonical law generates an extension of zero
entropy over the $T$ point. Indeed \eqref{um:eq:Vaux} follows by
uniform approximation on the word space by polynomials in entries
and their conjugates. The integrated law is the corresponding
factor of the canonical law. The entropy condition concerns the
product, so the separate input processes can have positive rates.
Compare the reduction of \cite[\S9]{PS} for low complexity lists
and products. Here the word $w$ has no entropy restriction.

\subsubsection{Two entropy facts}

First, $\mathcal B_0\subset\mathcal P$. By
Lemma~\ref{um:lemma:nilkernel} and its proof, $L^2(\mathcal B_0)$ is
spanned in closure by ranges of bounded kernels on the relative
square over $\mathcal I$ invariant under $S\times S$. Such a
kernel is a field of Hilbert--Schmidt operators intertwining
the fiber unitaries. For a field $P_K$ take the spectral
projections of $P_K P_K^*$ on $[1/m,\infty)$. These are
equivariant, have rank at most $m\|K\|_\infty^2$, and exhaust
the closed range. Measurability follows by functional calculus
in measurable frames. On each invariant rank piece choose a
measurable orthonormal frame for the projection by Gram--Schmidt.
The column of frame functions transforms by a unitary matrix known
from $\mathcal I$. These functions generate zero entropy over
$\mathcal I$. Indeed on the invariant set where the column norm
is at most $L$, knowing a finite quantization of the initial
column and the base predicts its entire forward orbit to the
same accuracy. For any finite partition of the column values,
choose disjoint compact subsets of its atoms losing arbitrarily
small mass and use accuracy below half their minimum separation.
The probability of a wrong prediction at each time is at most
that loss plus the mass above $L$, by stationarity. The conditional
entropy per symbol is thus at most the binary entropy of this
small error plus the error times the log alphabet size, as the
initial finite quantization costs zero per symbol in the limit.
Send the error to zero. This proves the inclusion by closure.

Second, in any invertible joining let invariant algebras
$\mathcal A,\mathcal D$ be relatively independent over
$\mathcal P_0$ contained in both, with
$\Pi_{\mathcal A}(\mathcal P_0)=\mathcal P_0$.
If $\mathcal L\supset\mathcal D$ has zero entropy over
$\mathcal D$, then
\begin{equation}\label{um:eq:Ventropy}
 \E(f\mid\mathcal L)=\E(f\mid\mathcal P_0)
                   \qquad(f\in L^\infty(\mathcal A)).
\end{equation}
We give the argument to keep track of the base. For any finite
partition $P$ in $\mathcal A$,
\[
 h(P\mid\mathcal P_0)=h(P\mid\mathcal D)=h(P\mid\mathcal L).
\]
The first equality is independence. For a finite partition $E$
in $\mathcal L$, entropy addition in both orders
\cite[\S9, (14)]{PS} gives
$h(P\mid\mathcal D\vee E_{\Z})=h(P\mid\mathcal D)$, where
subscripts denote time shifts or their joins. Exhaust
$\mathcal L$ and use the strict past formula. For either
$\mathcal F=\mathcal P_0$ or $\mathcal F=\mathcal L$,
\[
 H(P_{[-m,0]}\mid\mathcal F\vee P_{<-m})=(m+1)h(P\mid\mathcal F).
\]
Thus the conditional laws of this block on the nested algebras
agree by strict concavity. The decreasing intersection
$\mathcal T=\bigcap_m(\mathcal P_0\vee P_{<-m})$ is invariant,
lies in $\mathcal P_0\vee P_{\Z}$ and satisfies
$h(P\mid\mathcal T)=h(P\mid\mathcal P_0)$ by the past formula.
Adding any finite partition in $\mathcal T$ to $P$ in both
orders over $\mathcal P_0$ gives zero relative entropy for that
partition. Hence $\mathcal T=\mathcal P_0$.
Condition the block identity back on $\mathcal L$ for functions
of $P_0$ at time zero and take reverse martingale limits.
Varying $P$ proves \eqref{um:eq:Ventropy}.

\subsubsection{Selection with a varying stationary joining}

\begin{proof}[Proof of Theorem~\ref{um:thm:entropyV}]
We first show that the contribution of $b-b_{\mathcal P}$ is
zero for each fixed admissible $c$. Absorb $a(U^n y)$ in the
word and discard the restriction to $C$ in this upper bound.
As in Theorem~\ref{um:thm:nilword}, the law of the new word and
$p(y)$ is dominated by $B$ times a stationary joining with
first marginal $\mu$. Thus take $(Y,\nu)=(X,\mu)$, $U=T$, $p$ the identity
and $a=1$, and write $f=b-b_{\mathcal P}$.

Otherwise there are stationary joinings $\kappa_j$ on $x,w$ with
$x$ marginal $\mu$, measurable lengths $N_j(x,w)\ge j$, choices
$v_j(x,w)\in\mathcal V$ and unit phases $\zeta_j(x,w)$, giving a
fixed positive lower bound for the integrated real part of
\[
 \frac{\zeta_j}{N_j}\sum_{n=1}^{N_j}
       w(n)v_j(n)c_n(x)f(S^n x).
\]
Use a countable dense choice in $\mathcal V$ and the unit circle
and approximate the supremum. Average to this same length the
law of
\[
 (S^n x,T^n x,\sigma^n w,\sigma^n c(x),\sigma^n v_j,\zeta_j),
\]
integrating against $\kappa_j$ after averaging. Pass to a stationary
limit, denoting its variables by $(s,t,W,c',v',\zeta)$. The last
coordinate stays fixed. One may take a compact metric coding
by the translates of a countable separating family of bounded
tests. Birkhoff at both first coordinates, whose initial law is
fixed, gives the two marginals $\mu$ and allows passage to all
bounded measurable tests of these coordinates by continuous
approximation. The boundary error tends to zero since $N_j\ge j$.

The law of $(t,c')$ is precisely $\lambda$ by \eqref{um:eq:Vaux}.
Indeed the integral of the supremum of the tail errors of each
such test tends to zero against the fixed $x$ marginal. We need
no identification of the joint law of $(t,W)$. Write
$\mathcal A$ for the full algebra of $s$, $\mathcal P_0$ for its
copy of $\mathcal P$, and
$\mathcal D=\mathcal P_0\vee\sigma(t,W,\zeta)$, where $\sigma$
here denotes the generated algebra.
Then $\mathcal A$ and $\mathcal D$ are relatively independent
over $\mathcal P_0$. Indeed for every bounded $u(s)$ centered
over $\mathcal P_0$ and every bounded multiplier in $\mathcal P_0$
their product is centered over $\mathcal B_0$ by the first
entropy fact. For a continuous test $H(t,W)$ the word
\[
                         H(T^n x,\sigma^n w),\quad n\in\Z,
\]
is stationary over $T$ under each \emph{original} $\kappa_j$.
Apply Theorem~\ref{um:thm:uniform} after rescaling. The integral of
the absolute selected average of the product with this word
tends to zero uniformly in the joinings. One may multiply by
any bounded continuous function of $\zeta_j$ outside the average.
Pass to the limit and use density to obtain the independence.

The relative Pinsker operation on $\mathcal A$ is idempotent
\cite[\S9 following (14)]{PS}. The larger algebra
$\mathcal L=\mathcal D\vee\sigma(c',v')$ has zero entropy over
$\mathcal D$. Indeed $c'$ has zero entropy over $t$ by the
fixed marginal $\lambda$, and $v'$ has zero entropy by the
assumption on $\mathcal V$. Increasing the base preserves
these bounds and entropy is subadditive. Equation~\eqref{um:eq:Ventropy}
now gives $\E(f(s)\mid\mathcal L)=0$. This contradicts the
positive real part of the integral of
$\zeta W(0)v'(0)c'(0)f(s)$.

Return to general $Y$. In the remaining term replace all
multipliers except $a$ by their modulus bound one. The ordinary
averages of $|a(U^n y)|\,|b_{\mathcal P}(S^n p(y))|$ converge
almost surely by the pair reduction in Theorem~\ref{um:thm:nilword}.
Bounded convergence of their decreasing tail suprema gives the
claimed upper bound.

For equality put $\chi(z)=\overline z/|z|$ for $z\ne0$ and
$\chi(0)=0$. Use $v=1$, $w(n)=\chi(a(U^n y))$ and
$c_n(x)=\chi(b_{\mathcal P}(S^n x))$. This $c$ is admissible.
Indeed the pair theorem \cite{GXZ} and uniform approximation
by cylinder polynomials give \eqref{um:eq:Vaux}. The integrated
pair law of the $T,S$ points is the relatively independent
square over $\mathcal I$, by changing variables at each time
and applying the mean ergodic theorem to $R$. Thus the $T$
point carries the $\mathcal I$ factor of the $S$ point.
The process generated by $\chi(b_{\mathcal P})$ has zero
entropy over this factor and hence over the $T$ point.
These choices attain the bound for the projected term.
The residual has already been shown negligible.
\end{proof}

\subsection{Additional observations on separate factors}\label{um:sec:boxV}

Keep $S,T$ and $R=TS^{-1}$ on $(X,\mu)$. Let
$Q_1,\ldots,Q_s$ be further probability automorphisms, all
maps commuting. We allow repetitions. Write $\mathcal Z(\mathcal L)$
for the box factor of a list of directions $\mathcal L$, and write
$S^{[m]}$ for $m$ copies of $S$ in a list. For $d\ge0$ put
\[
 \begin{split}
  A_l &= TQ_l^{-1},\qquad B_l=SQ_l^{-1},\\
  \mathcal C_l &= \mathcal Z(A_l,B_l,Q_l^{[d+1]}),\\
  \mathcal B &= \mathcal Z(R,S^{[d+1]},B_1,\ldots,B_s).
 \end{split}
\]
These factors depend on $d$. In particular $\mathcal C_l$ does
not involve any other $Q_j$.

For a $P$-invariant factor $\mathcal F$ write
$\mathcal K_P^0(\mathcal F)=\mathcal F$. For countable ordinals
$\alpha$ define $\mathcal K_P^\alpha(\mathcal F)$ by taking the
maximal relatively compact extension inside $X$ for $P$ at each
successor and the join of preceding stages at limits.
Write $\mathcal D_P(\mathcal F)$ for the resulting maximal
relatively distal extension.

\begin{theorem}\label{um:thm:boxV}
Fix a class $\mathcal N$ of nilsequences of degree at most $d$
as in Lemma~\ref{um:lemma:niluniform}, allowing just the constant
weight one. Let $\kappa$ range over all stationary joinings of
$x$ moving by $T$, with marginal $\mu$, and a two-sided unit-disk
word $w$ moving by the left shift. For fixed bounded observations
$b,g_1,\ldots,g_s$ one has
\begin{equation}\label{um:eq:boxVtail}
 \lim_{M\to\infty}\sup_\kappa
 \int \sup_{\substack{N\ge M\\ v\in\mathcal N}}
 \left|\frac1N\sum_{n=1}^N
    v_n w(n)b(S^n x)\prod_{l=1}^s g_l(Q_l^n x)\right|d\kappa=0
\end{equation}
in each of the following cases.
\begin{enumerate}
\item Each $g_l$ is $\mathcal C_l$-measurable and
$\mathbb E[b\mid\mathcal B]=0$.
\item For a countable ordinal $\alpha$, each $g_l$ is measurable on
$\mathcal K_{Q_l}^{\alpha}(\mathcal C_l)$ and $b$ is centered over
$\mathcal K_S^{\alpha}(\mathcal B)$. Thus one can take the maximum
of the individual heights of the additional observations.
\item Each $g_l$ is measurable on $\mathcal D_{Q_l}(\mathcal C_l)$
and $b$ is centered over $\mathcal D_S(\mathcal B)$.
\end{enumerate}
All assertions also hold with the initial factors replaced
simultaneously by their increasing joins over all $d$, for any
fixed class of finite degree.
\end{theorem}

Paik and Shmalo \cite[Theorem~31]{PS} prove simultaneous
pointwise convergence with two unrestricted slots and separate
distal towers over the indicated joins. Here we impose centering
at the $S$ slot to bound maximal tails uniformly over all joinings
of the word, with a supremum over the weight class inside the
integral. We adapt their cube and matrix constructions
\cite[\S\S10.1, 10.3, 10.5--10.6]{PS}.

\subsubsection{Eliminating all the box observations together}

We recall the box facts used below
\cite[\S2, Lemma~4 and Corollary~3]{Host},
\cite[\S2]{Z}, \cite[\S10.1]{PS}.
The cube measure starts at $\mu$ and appending a direction
forms the relative square over its diagonal invariants.
Applying each direction on its zero face preserves the measure.
The seminorm vanishes precisely on functions centered over the
box factor. Permuting or inverting directions does not change
it, and adjoining directions cannot decrease it, by the
relative square formula. Consequently the box factor contains
the invariants of each listed direction. A lifted function has
unchanged seminorm under a factor map intertwining the listed
directions, since invariant projections of lifted functions
lift by the mean ergodic theorem at each squaring.

It suffices to prove the first assertion for $g_l$ equal to box
dual functions, conditional expectations given the root of
products of bounded inputs at all other vertices. Their span
is dense in $L^2(\mathcal C_l)$ by the representation of the
root factor on the other vertices \cite[Lemma~4]{Host}.
Throughout the proof we may approximate a single input in $L^2$
with the others fixed and bounded. Indeed the cost in
\eqref{um:eq:boxVtail} is at most a constant times the $L^2$ error
by the ordinary maximal ergodic inequality on that input, using
the fixed marginal. Use this one coordinate at a time. By
rescaling, the data in each product may be bounded by one.

For each $l$ use the two-direction cube of $(A_l,B_l)$, with
law $\lambda_l$ and coordinates $z_{l,\epsilon}$ for
$\epsilon\in\{0,1\}^2$, root $x=z_{l,00}$. Write $\lambda_{l,x}$
for its kernel over $x$, and $D_l$ for diagonal $Q_l$ on this
cube. By \cite[(17)--(18)]{PS},
\begin{equation}\label{um:eq:boxVdual}
 g_l(Q_l^n x)=\int K_l(D_l^n z_l)
        \prod_{\epsilon\ne00} h_{l,\epsilon}(Q_l^n z_{l,\epsilon})
                           \,d\lambda_{l,x}(z_l),
\end{equation}
where $K_l$ belongs to the ordinary Host--Kra factor of order
$d$ for $D_l$, the invariant factor for $d=0$. Indeed appending
$d+1$ copies of $Q_l$ gives the ordinary $(d+1)$-cube of
$(\lambda_l,D_l)$. Conditioning on its zero vertex, itself
the two-direction cube, gives the ordinary dual function $K_l$.
The law $\lambda_{l,x}$ moves equivariantly under $D_l$.

Draw all $z_l$ independently given the common $x$, with the
respective kernels. On this space lift $T$ by applying $T$
where $\epsilon_1=0$ and $Q_l$ where $\epsilon_1=1$ in cube $l$.
Lift $S$ using the second digit in the same way. These
lifts $\widetilde T,\widetilde S$ preserve the law by the zero
faces followed by $D_l$ in each cube, and equivariance over the
common root. Also lift $B_l$ by its zero face on cube $l$ and
diagonally on all other cubes. Each $\widetilde B_l$ preserves
the law by the same reasoning. All these operations commute.
Join the word $w$ independently of the cubes given $x$.
This preserves stationarity for $\widetilde T$ and the shift.

Assign $10,11$ to $T$ and $01$ to $S$ in every cube. In
\eqref{um:eq:boxVdual} the first two assigned observations at
time $n$ can thus be included in the word, replacing $w(n)$ by
\[
 w(n)\prod_l h_{l,10}(Q_l^n z_{l,10})h_{l,11}(Q_l^n z_{l,11}).
\]
The resulting word still gives a stationary joining over the
lifted system. The observation at $\widetilde S$ becomes
\[
             \widetilde b=b(x)\prod_l h_{l,01}(z_{l,01}).
\]
It is centered on the box of $\widetilde T\widetilde S^{-1}$
and $d+1$ copies of $\widetilde S$. Indeed the root function
is centered with the additional directions $\widetilde B_l$
also listed. The $l$th multiplier is invariant under
$\widetilde B_l$. While that direction is still present the
multiplier belongs to the current box factor, so multiplication
preserves centering. Delete that direction by monotonicity and
repeat for the next multiplier.

For $d=0$ each $K_l$ is invariant and can be taken outside the
averages. In general approximate each $K_l$ in $L^2(\lambda_l)$
by a unit-disk function whose $D_l$-orbits are in a single
fixed class of degree at most $d$. For $d\ge1$ use
\cite[Theorem~1.2 and Definition~2.2]{JM}. Pass first to one
factor in the inverse system, then to finitely many pieces of
its countable bundle partition, using zero elsewhere. On each
piece approximate in the product of the invariant parameter
measure and Haar probability by continuous functions of the
nilmanifold point chosen from a finite list according to a
measurable partition of the parameter. This follows by density
of rectangles and continuous functions, with radial clipping.
The parameter stays fixed under $D_l$ and the fiber moves by a
translation. The resulting sequences are therefore in finitely
many classes as asserted. Products of these classes with
$\mathcal N$ are still in a fixed class of degree at most $d$
by direct products and finite unions.

Insert \eqref{um:eq:boxVdual} into the averages and take the absolute
value and supremum inside the conditional integral. Replacing
the $K_l$ costs at most a constant times the sum of their $L^2$
errors by the maximal ergodic inequality for each $D_l$ on its
own cube. This uses only the fixed individual marginals. The
$D_l$ need not act on the common space of cubes. For the
approximations apply Lemma~\ref{um:lemma:niluniform} to
$\widetilde b$ and the enlarged weight class, or
Theorem~\ref{um:thm:uniform} when $d=0$. The bound
tends to zero uniformly in the original joining. Letting the
errors tend to zero proves the first assertion.

\subsubsection{Compact steps and the centering needed for them}

For a factor $\mathcal A$ invariant under a probability
automorphism $P$, the compact step is generated by invariant
modules of finite rank over $\mathcal A$, as in
\cite[\S10.3]{PS}, \cite[\S2 and Appendix~A]{Z}.
We need the implication
\begin{equation}\label{um:eq:boxVcorr}
 f\perp L^2(\mathcal K_P^1(\mathcal A))
 \quad\Longrightarrow\quad
 \lim_{H\to\infty}\frac1H\sum_{h=1}^H
 \big\|\mathbb E[(f\circ P^h)\bar f\mid\mathcal A]\big\|_2^2=0
\end{equation}
for bounded $f$. Indeed in the relative square over $\mathcal A$
the Ces\`aro averages of correlations of $f\otimes\bar f$
with itself give the limit on the right. Every invariant square
kernel is a measurable field of Hilbert--Schmidt operators on
the conditional $L^2$ spaces, intertwined by the fiber unitaries.
Such a field $K$ annihilates $f$ fiberwise. To see this, the
spectral projections of $K^*K$ on $[1/m,\infty)$ have finite
rank and are equivariant. On the invariant pieces where the
rank is at most $r$ their ranges yield finite-rank modules.
The projections are measurable by functional calculus, and
one may form frames by Gram--Schmidt on the projections of
a countable fundamental family. Orthogonality applies fiberwise
by testing against base multipliers. Exhaust $r,m$ to get
$Kf=0$. Hence $f\otimes\bar f$ is orthogonal to all invariant
kernels, proving \eqref{um:eq:boxVcorr} by the mean ergodic theorem.
In particular it applies with $\mathcal A$ a maximal relatively
distal factor, which equals its own next compact step.

We prove the second assertion by induction on $\alpha$ for
every fixed weight class of the indicated degree. The first
assertion is the initial stage. At a limit, approximate the
finitely many additional inputs at one common earlier stage.
The $S$ centering holds there as well. The third assertion follows
at a common stabilization stage, which is countable by
separability since each strict step supplies an orthogonal unit
vector. Commuting maps preserve the factors by transporting
modules.

At a successor $\alpha=\beta+1$ put
$\mathcal F_l=\mathcal K_{Q_l}^\beta(\mathcal C_l)$ and
$\mathcal A=\mathcal K_S^\beta(\mathcal B)$.
By the module description it suffices to take each $g_l$ to
be a bounded $\mathcal F_l$-measurable coefficient $c_l$
times one component of a conditionally orthonormal column
$F_l$ on a piece of rank $r_l>0$, extended by zero elsewhere.
The piece is $Q_l$-invariant and $\mathcal F_l$-measurable.
We have
\[
 F_l\circ Q_l^n=A_{l,n} F_l,\qquad
 A_{l,n+h}=(A_{l,h}\circ Q_l^n)A_{l,n}
\]
with unitary $\mathcal F_l$-measurable matrices extended by the
identity off the piece. The norm squared of $F_l$ is invariant
and hence $\mathcal F_l$-measurable because $\mathcal C_l$
contains the $Q_l$-invariants. It therefore equals $r_l$ on the
piece by conditional orthonormality. This also justifies the
bounded frame approximation with truncated coefficients.

Normalize $b$ and the $c_l$ to modulus at most one. Apply the
matrix argument of \cite[\S10.3]{PS} to all slots together,
using
\[
 M_n=v_n w(n)b(S^n x)
           \bigotimes_{l=1}^s \big(c_l(Q_l^n x)A_{l,n}(x)\big).
\]
Use the Hilbert--Schmidt inner product normalized by the matrix
size $\prod_l r_l$. It suffices to prove \eqref{um:eq:boxVtail}
for the norm of the matrix average since the original average
is recovered by multiplying by the fixed bounded column
$\bigotimes_l F_l(x)$ and taking an entry. In the correlation
$\langle M_{n+h},M_n\rangle$ the normalized trace factors.
The new observation at every $Q_l$ is
\[
         (c_l\circ Q_l^h)\overline{c_l}\,
                       \operatorname{tr}(A_{l,h})/r_l
\]
evaluated at $Q_l^n x$, hence lies on $\mathcal F_l$.
The derived word $w(n+h)\overline{w(n)}$ remains
stationary over $T$, and $v_{n+h}\bar v_n$ belongs to a fixed
class of degree at most $d$ by taking products of translated
polynomial sequences.

For fixed $h$ split the new $S$ observation
$b_h=(b\circ S^h)\bar b$ into its conditional mean $p_h$ on
$\mathcal A$ and the centered remainder. By the preceding stage
the latter contributes zero in the limit of the integrated
maximal tail, uniformly in the joining. The former costs at
most $C\|p_h\|_2$ by the ordinary maximal inequality. In the
Hilbert space van der Corput bound, average $H$ consecutive
translates of the summands before squaring, at boundary cost
$O(H/N)$. Cauchy--Schwarz and expansion thus give
\[
 \limsup_{M\to\infty}\sup_\kappa\int
    \sup_{N\ge M,\,v\in\mathcal N}
    \left\|\frac1N\sum_{n=1}^N M_n\right\|^2 d\kappa
 \le \frac1H+\frac{2C}{H}\sum_{h=1}^{H-1}\|p_h\|_2 .
\]
Here $H$ is fixed until after the maximal limit, so no uniform
rate in the new base observations is needed. The right side
tends to zero by \eqref{um:eq:boxVcorr} and the centering of $b$.
This proves the compact step.

For the version with all repetitions, the initial step follows
by approximating the finitely many inputs on their increasing
box factors with a common $d$ at least the requested degree.
The $S$ centering holds for every such $d$. The same compact
step applies above these joins. This completes the proof of
Theorem~\ref{um:thm:boxV}.

\subsection{An average over common time offsets}

In the finite estimate the extra parameter $t$ can also be
used when the input is a product. Let $S_1,\ldots,S_m,T$ be
commuting probability automorphisms of $(X,\mu)$, $m\ge1$.
For disk-valued $b_j$ define
\[
 \begin{split}
 \mathcal O_{H,M}(x)
  &=\frac1H\sum_{t=0}^{H-1}\sup_{w\in\mathbb D^\Z}
       \frac1H\sum_{h=0}^{H-1}\max_{M\le N\le H}
       \left|\frac1N\sum_{n=1}^N w(h+n)
                   \prod_{j=1}^m b_j(S_j^{n+t}T^h x)\right|.
 \end{split}
\]
The word may depend on $x,t,H,M$. It is shared by all $h$ for
that offset. There is no fixed upper bound on $H/M$.

\begin{theorem}\label{um:thm:offset}
Assume
\[
           \|b_1\|_{(S_j/S_1)_{2\le j\le m},\,S_1,\,T/S_1}=0.
\]
Then $\mathcal O_{H,M}\to0$ in $L^1$ as $H\ge M\to\infty$.
The convergence also holds almost surely if the ordinary
pointwise theorem for bounded inputs holds for the tuple
$(S_1,\ldots,S_m)$.
In particular this is unconditional for $m=1,2$.
\end{theorem}

\begin{proof}
Write $\rho$ for the canonical law on $X^m$, the limit on
bounded product tests of the distributions of $(S_j^r x)_j$
averaged over $1\le r\le N$. It exists by norm convergence
\cite[Theorem~1]{Host}, using the compact model and marginal
argument in the first paragraph of the proof of
\cite[Lemma~33]{PS}. The map $D$ acting by $S_j$
in coordinate $j$ and the diagonal $V$ acting by $T$ in
every coordinate preserve $\rho$ by a boundary estimate and
commutation respectively. Put $G(z)=\prod_j b_j(z_j)$.

We claim that $\|G\|_{D,V/D}=0$ on this system. For $m=1$
this is the hypothesis itself, since $\rho=\mu$, $D=S_1$,
$V=T$ and $G=b_1$. For the proof of this claim when $m\ge2$,
take the nonempty list of ratios $(S_j/S_1)_{j=2}^m$. For any map $P$
write $\Delta_{P,r} f=(f\circ P^r)\bar f$. For each $r,s$,
\[
 \left|\int\Delta_{V/D,s}\Delta_{D,r}G\,d\rho\right|
 \le
 \|\Delta_{T/S_1,s}\Delta_{S_1,r} b_1\|_{(S_j/S_1)_{2\le j\le m}}.
\]
Indeed expand the left side by the time averages defining
$\rho$ and change variables by the iterate of $S_1$.
Apply \cite[(19)]{PS} to the other $m-1$ ratios with the
first function stationary. The integrated inequality (19)
uses only norm estimates. Average in $r$ first and then $s$.
The iterated average of the $2^{m-1}$-st power of the
right side is zero by the box recursion, since appending
$S_1$ and $T/S_1$ gives the assumed seminorm. Thus the
right side has vanishing iterated average by H\"older. The signed double average on
the left before taking absolute values yields the fourth
power of the claimed seminorm.

For all $m\ge1$ use \eqref{um:eq:round} with
\[
       F(h,v)=1_{\{v>h\}}\prod_j b_j(S_j^{v-h} T^h x).
\]
Every sampled entry has $v-h=n+t>0$, so this has no effect
on $\mathcal O_{H,M}$.
For $z\in X^m$ let $f_U(z)$ be the probability operator norm
of the $U$-square of $G(D^j(V/D)^i z)$ with row and column
indices $0\le i,j<U$. For $v-h\ge U$ we have
\[
       d_U(h,v)=f_U\big((S_l^{v-h}T^h x)_{l=1}^m\big),
       \qquad \lim_U\int f_U\,d\rho=0
\]
by the tiling argument above. For fixed $U$, the function
$f_U$ is uniformly approximable by finite sums of bounded
product tests, by polynomial approximation in the finitely
many complex observations and their conjugates.

Blocks with $v-h\le -U$ have norm zero. Those with
$|v-h|<U$ cost $O(U/H)$ in total in $\delta_U(H)$.
For $H\ge4U$, positivity therefore gives
\[
 \delta_U(H)\le O(U/H)+ H^{-2}\sum_{h=-U}^{H-1}
                    \sum_{r=1}^{4H} f_U((S_l^r T^h x)_l).
\]
The integral of the right side tends to $4\int f_U\,d\rho$
by invariance and the canonical limit. This proves the
$L^1$ assertion by \eqref{um:eq:round}, first taking $M$ large
at fixed $U$, then $U$ large, and finally $\epsilon$ small.

Under the pointwise hypothesis the inner average, normalized
by $4H$ and taken at $h=0$, converges almost surely to a
bounded function $g_U$ with integral $\int f_U\,d\rho$.
This follows from the uniform product approximations.
The right side of the last display therefore converges almost
surely to $4\E[g_U\mid\mathcal I(T)]$. Indeed for $H\ge J$
bound the difference in the inner averages from $g_U$
by the supremum of all their errors from $J$ onwards, at
$T^h x$. Apply Birkhoff to this fixed bound, then let $J$
increase and use conditional dominated convergence.
The finitely many negative $h$ cost $o(1)$.
Take the joint upper limit in \eqref{um:eq:round} almost surely,
then integrate and use Jensen. The result is bounded by
$\epsilon+C_\epsilon(4\int f_U\,d\rho)^{1/6}$ for every
$U$, proving the assertion.
\end{proof}

At $t=0$ the choice $w(n)=a(T^n x)$ gives the ordinary
multiple averages at the translated starts. The theorem
uses all offsets $0\le t<H$ and gives no bound of this
kind at that individual offset when $m\ge2$.

\section{Conditional entropy and the limits of pair laws for pointwise ergodic averages}\label{app:entropy}

\subsection{A factor formula for one automorphism}\label{ce:sec:factorprice}

Let $S$ be an invertible probability-preserving transformation on
a standard probability space $(X,\mu)$ with measurable inverse.
Let $\mathcal I$ be any factor preserved in both directions by $S$.
Fix a measurable function $b$ into the closed unit disk $\mathbb D$.
The factor $\mathcal I$ is available as side information throughout.
All rates use natural logarithms. We complete conditioning
algebras modulo null sets, also before taking intersections.

Consider any stationary coupling $\gamma$ of a point $s$ of law
$\mu$ moving by $S$ and a two-sided word $z$ moving by the left
shift. Allow any finite alphabet in $\mathbb D$. Write $\mathcal A$
for the full $s$ coordinate and $Z$ for the partition by $z(0)$.
The conditional information rate is
\[
 i_{\mathcal I}(\gamma)
  =\lim_{k\to\infty}\frac1k I_\gamma(s\,;\,z[0,k)\mid\mathcal I)
  =h_\gamma(Z\mid\mathcal I)-h_\gamma(Z\mid\mathcal A).
\]
Indeed the block information is the difference of the two conditional
block entropies. We write $P_J$ for the join of the translates of
a partition $P$ at times in $J\subset\mathbb Z$, using observations
along the forward orbit for positive indices. For a finite-valued
function we also use its name for the partition by its values.

\begin{theorem}\label{ce:thm:factorprice}
For every finite $r\ge0$ the following three suprema are equal.
\begin{align*}
 V_b(r)&=\sup_{\gamma:\,i_{\mathcal I}(\gamma)\le r}
                \operatorname{Re}\int b(s)z(0)\,d\gamma\\
       &=\sup_{g:\,h_\mu(g\mid\mathcal I)\le r}
                \operatorname{Re}\int b g\,d\mu\\
       &=\sup_{\mathcal F:\,h_\mu(\mathcal F\mid\mathcal I)\le r}
                \|\mathbb E_\mu(b\mid\mathcal F)\|_1 .
\end{align*}
Here $g$ ranges over finite-valued measurable functions into $\mathbb D$
and $\mathcal F$ over invariant factors containing $\mathcal I$.
For $r>0$ one may use strict inequalities in all three suprema.
At zero the common value is
$\|\mathbb E_\mu(b\mid\Pi_S(\mathcal I))\|_1$, where $\Pi_S(\mathcal I)$
is the largest invariant factor of zero entropy over $\mathcal I$.
The function $V_b$ is nondecreasing, concave and continuous on
$[0,\infty)$.
\end{theorem}

The last two suprema are equal. In one direction use the factor
generated by $\mathcal I$ and the orbit of $g$, whose relative
entropy is $h_\mu(g\mid\mathcal I)$. In the other use finite
quantizations of the conjugate phase of
$\mathbb E_\mu(b\mid\mathcal F)$, taking zero at zero. Also
$z(n)=g(S^n s)$ realizes the second reward in the first supremum,
with $i_{\mathcal I}(\gamma)=h_\mu(g\mid\mathcal I)$.
It remains to bound the first supremum from above.

\subsubsection{The limit at zero}

Monotonicity is immediate. Mixing two couplings by an independent
invariant bit preserves the mean reward and costs at most the
corresponding mean information rate, by revealing the bit in each
block. This proves concavity and continuity on the positive half-line.
It also gives strict slack for $r>0$ at arbitrarily small cost in
reward by mixing with the constant zero output.

For the remote past estimate below we follow Pouly
\cite[\S12.2, (12.4)]{PoulyBohr}, who bounds the correlation
using the partner's entropy rate without side information.
See also \cite[(12.3)]{PoulyBohr} for the zero-rate identity
and continuity for real generic inputs. Here we condition on
$\mathcal I$ and charge the conditional information rate.

For any finite partition $P$ on $X$, entropy addition in both orders
\cite[\S9, (14)]{PS} gives
\[
 h(P\mid\mathcal I)-h(P\mid\mathcal I\vee Z_{\mathbb Z})
   =h(Z\mid\mathcal I)-h(Z\mid\mathcal I\vee P_{\mathbb Z})
   \le i_{\mathcal I}(\gamma).
\]
For an invariant algebra $\mathcal D$ the chain rule and the strict
past formula give
\[
 H(P_{[-m,0]}\mid\mathcal D\vee P_{<-m})=(m+1)h(P\mid\mathcal D).
\]
Consequently for $i_{\mathcal I}(\gamma)\le r$ the mean relative
entropy of the conditional block law given
$\mathcal I\vee Z_{\mathbb Z}\vee P_{<-m}$ from that given
$\mathcal I\vee P_{<-m}$ is at most $(m+1)r$. For a disk-valued
function $f$ of $P$, condition its pairing with $z(0)$ on the first
algebra and apply Pinsker's inequality and Jensen. This yields
\begin{equation}\label{ce:eq:factorpast}
 V_b(r)\le\|b-f\|_1+
 \|\mathbb E_\mu(f\mid\mathcal I\vee P_{<-m})\|_1+\sqrt{2(m+1)r}.
\end{equation}
The intersection $\mathcal T$ of the decreasing conditioning
algebras on $X$ is contained in $\Pi_S(\mathcal I)$. Indeed
$\mathcal T$ is invariant and contained in
$\mathcal I\vee P_{<0}$, hence $h(P\mid\mathcal T)=h(P\mid\mathcal I)$.
For a finite partition $J$ in $\mathcal T$, entropy addition in both
orders for $P,J$ over $\mathcal I$ gives $h(J\mid\mathcal I)=0$,
since $J$ is measurable on $\mathcal I\vee P_{\mathbb Z}$ and
$\mathcal I\vee J_{\mathbb Z}\subset\mathcal T$.
In \eqref{ce:eq:factorpast} let $r$ decrease to zero, then let $m$
increase to infinity by reverse martingale convergence, and finally
approximate $b$ by simple functions. The resulting upper bound
$\|\mathbb E_\mu(b\mid\Pi_S(\mathcal I))\|_1$ proves both the zero
rate identity and continuity there.

\subsubsection{A finite conditional code}

Here is a finite-output version of the functional representation
argument of Li and El Gamal \cite{LEG}, conditional on the side
information.
\begin{lemma}\label{ce:lem:ratecode}
Suppose a sample $s$ has law $\mu$, $\mathcal I$ is a factor of $s$,
and $Y$ has a prescribed finite-output conditional law given $s$.
Put $I=I(s\,;\,Y\mid\mathcal I)$. There is a seed $e$ independent
of $s$ and a measurable function $F_e(s)$ generating this conditional
law, with
\[
             \mathbb E_e H_\mu(F_e\mid\mathcal I)
               \le I+O(1+\log(1+I)).
\]
The constant is absolute.
\end{lemma}
\begin{proof}
Write $p_j$ for the output probabilities given $s$ and $q_j$ for
those given $\mathcal I$. Use independent standard exponential
variables $e_j$. Take the winning index $j$ of the smallest
$e_j/p_j$, with infinite times at zero probabilities. This has
the required law, and the winning time has mean one even given
$s$ and the winner. Let $J$ be the rank of this winner in the
increasing order of $e_i/q_i$, resolving any ties by index.
The winning $q_j$ is positive almost surely. Conditional on
$s$, winner $j$ and time $t$, the other exponentials have the
law of $tp_i$ plus fresh standard exponentials by memorylessness.
Thus the conditional expected rank is at most
$1+\sum_{i\ne j}t p_j q_i/q_j\le 1+t p_j/q_j$.
Consequently
\[
 \mathbb E\log J\le \mathbb E\sum_{p_j>0}p_j\log(1+p_j/q_j)
              \le I+\log 2 ,
\]
using Jensen on $\sum p_j\log(1+q_j/p_j)$.
Given the seed and $\mathcal I$ the rank identifies the output.
Hence the left side in the lemma is at most $H(J)$.
Compare the rank distribution with the probability proportional
to $1/[j(1+\log j)^2]$ on the positive integers. Nonnegativity
of relative entropy and Jensen give
\[
 H(J)\le\mathbb E\log J+2\log(1+\mathbb E\log J)+O(1),
\]
as required.
\end{proof}

\subsubsection{One deterministic observation at positive rate}

Fix $r>0$ and a coupling of rate strictly below $r$. For any
$\varepsilon>0$ we construct a finite-valued $g$ with
$h_\mu(g\mid\mathcal I)<r$ and real reward at least the coupling
reward minus $\varepsilon$. Use Lemma~\ref{ce:lem:ratecode} with
$Y=z[0,k)$. As $k$ grows, $I/k\to i_{\mathcal I}(\gamma)$ and the
overhead divided by $k$ tends to zero. For sufficiently large $k$
the expected conditional block entropy per letter is therefore
strictly below $r$. The expected reward per letter is
\[
 \mathbb E_e\,\frac1k\sum_{i=0}^{k-1}
  \operatorname{Re}\int b(S^i s) F_e(s)_i\,d\mu(s)
       =\operatorname{Re}\int b(s)z(0)\,d\gamma
\]
by stationarity. Fix a finite list of equally weighted seeds
preserving the strict cost bound and approximating the reward
within $\varepsilon/3$. This follows by the law of large numbers
for the two bounded quantities at fixed $k$.

Let $m$ be $k$ times the number of seeds. Index their block maps
by $F_j$ for $j=0,k,\ldots,m-k$. Define a periodic list of letter
functions $f_0,\ldots,f_{m-1}$ by
\[
 f_{j+i}(S^i s)=F_j(s)_i \quad(0\le i<k).
\]
Write $q_{j,u}(s)=\Pr_\mu(F_j=u\mid\mathcal I)(s)$ for each code
word $u$ of length $k$ and $\ell_j(s)=-\log q_{j,F_j(s)}(s)$,
using zero on exceptional null sets. These nonnegative functions
are integrable, and
\[
       \frac1m\sum_{k\mid j}\int\ell_j\,d\mu
       =\frac1m\sum_{k\mid j}H_\mu(F_j\mid\mathcal I)<r.
\]
Here and below $j$ ranges from $0$ to $m-1$. The mean reward of
the schedule is $m^{-1}\sum_j\operatorname{Re}\int b f_j\,d\mu$.

On the aperiodic part $E$ of $S$, choose a phase
$p:E\to\mathbb Z/m\mathbb Z$ with arbitrarily small probability
of $p(Ss)\ne p(s)+1$, and with
\begin{equation}\label{ce:eq:phasetower}
  \int_E 1_{\{p=j\}} u\,d\mu
                \ \text{arbitrarily close to}\ \frac1m\int_E u\,d\mu
\end{equation}
simultaneously for all $j$ and the finitely many functions
$\ell_j$ and $\operatorname{Re}(b f_j)$ above. Indeed by the
Rokhlin tower lemma take a sufficiently high tower covering
all but arbitrarily small mass of $E$. On its nonatomic base
approximate the translates of these functions from every level
by simple functions in $L^1$. Divide each cell of their common
partition equally among the $m$ starting phases, and advance the
phase by one per level. Use phase zero off the tower in $E$.
The top level and the omitted set control the transition error.
Absolute continuity of the integrals controls the loss in
\eqref{ce:eq:phasetower}. If $E$ is null omit this step.

Take $g(s)=f_{p(s)}(s)$ on $E$. Use a finite quantization of the
conjugate phase of $b$ on its complement. The periodic part then
contributes at least its scheduled reward up to an arbitrarily
small quantization error, while the reward on $E$ approaches
the scheduled average by \eqref{ce:eq:phasetower}.

We check that
\[
 h_\mu(g\mid\mathcal I)\le
       \sum_{k\mid j}\int_E 1_{\{p=j\}}\ell_j\,d\mu+o(1)
\]
as the phase transition error tends to zero at fixed $m,k$
and fixed alphabet. First reveal membership in $E$, an invariant
bit costing zero rate. On the periodic part every finite
observation has zero rate by first bounding the periods and
then exhausting them. On $E$ reveal the phase sequence. Its
rate tends to zero by predicting the preceding phase plus one,
recording the binary error pattern and spending at most $\log m$
more per error.

Given the phase string of length $N$, split it into runs advancing
by one. In each run, complete aligned blocks starting at a phase
$j$ divisible by $k$ have output $F_j$ of the point at the start
of that block. At most $2k$ letters per run remain. The expected
number of runs on $E$ is bounded by one plus $N$ times the
transition error probability there, so the cost per site of these
remaining letters vanishes in the stated limits, taking $N$ to
infinity first. For each complete block, given the phase string
and $\mathcal I$, use as reference probabilities the distribution
$(q_{j,u})_u$ at its start. This distribution is known from
$\mathcal I$ by invariance of that factor. Its expected negative
log probability bounds the conditional entropy even if conditioning
on the phase has changed the actual law. Add the bounds by
subadditivity and charge every occurrence of $p=j$ with $k\mid j$,
including incomplete blocks, using nonnegativity. Stationarity
now gives the claimed bound.

By \eqref{ce:eq:phasetower} that bound is at most the original
scheduled cost plus an arbitrarily small error. The strict slack
therefore gives the required $g$. This proves
Theorem~\ref{ce:thm:factorprice}.

In fact one may restrict the last two suprema to the factor
generated by $\mathcal I$ and the entire $b$ process. Indeed
projecting $s$ onto that system in any comparison coupling
preserves the reward and cannot increase any conditional block
information. Apply the theorem on that system and pull back the
resulting observations.

\subsection{Selections at one starting point}\label{ce:sec:select}

Let $S,T$ be commuting probability automorphisms of $(X,\mu)$,
and $U$ a probability automorphism of $(Y,\nu)$. Take a measurable
$p:Y\to X$ with $pU=Tp$ and $p_*\nu\le B\mu$ for some finite $B$.
All spaces are standard. Fix a measurable set $C\subset Y$ with
$\alpha=\nu(C)>0$. Use
\[
 s_n=S^n p(y),\qquad t_n=U^n y,\qquad
 \mathcal I=\mathcal I(TS^{-1}),\qquad \mathcal P=\Pi_S(\mathcal I).
\]
Write $\rho_C$ for the limit of the laws of $(s_n,t_n)$
averaged over $1\le n\le N$, starting with $1_C\nu/\alpha$.
This is a probability on $X\times Y$, invariant under $S\times U$.
Here and below a rectangle function is a finite sum of products
of bounded measurable functions of the two separate points,
with specified representatives.

We use two facts from Theorem~\ref{um:thm:uniform}, the proof of Theorem~\ref{um:thm:nilword}, and Subsection~\ref{um:sec:entropyV}.
First, averages of every fixed rectangle function on $(s_n,t_n)$
converge almost surely. Indeed one may complete the law on $Y$
over $\mu$ and adjoin independent copies along $S$-addresses
as in the proof of Theorem~5 there. The two commuting lifts
give precisely the required averages by \cite[Theorem~1.1]{GXZ}.
This also gives $\rho_C$ by compact coding, with the individual
marginals dominated by $(B/\alpha)\mu$ and $\nu/\alpha$.
Second, if $u$ on $X$ is bounded and centered over $\mathcal P$,
then
\begin{equation}\label{ce:eq:recode}
 \lim_{M\to\infty}\sup_\kappa
 \int\sup_{N\ge M}\left|\frac1N\sum_{n=1}^N u(s_n)
                       H(t_n,\sigma^n w)\right|\,d\kappa(y,w)=0 .
\end{equation}
Here $\kappa$ is any stationary coupling over $Y$ with a word
$w$ on a fixed compact metric alphabet, and $H$ is any fixed
bounded measurable function. Indeed the word with entries
$H(t_n,\sigma^n w)$ is stationary over $T$ after projection to
$p(y)$. Its law with $p(y)$ is dominated by $B$ times a stationary
coupling over $\mu$, by retaining the conditional kernel on the
positive invariant density set and using zero letters elsewhere.
The box of $TS^{-1},S$ lies in $\mathcal P$ by the finite-rank
kernel argument of Subsection~\ref{um:sec:entropyV}. Apply its uniform theorem
after rescaling. An extra multiplier measurable on $\mathcal P$
may be included in $u$.

\subsubsection{Entropy of the selected process}

We adapt the selection and conditional independence argument
of Subsection~\ref{um:sec:entropyV}. At stage $j$ take a stationary coupling
$\kappa_j$ as above.
Restrict it to $y\in C$ and divide by $\alpha$. Choose measurably
an integer $N_j\ge j$, an initial mark $\zeta_j$ in a fixed compact
metric space, and an arbitrary two-sided disk word $c_j$.
All choices may depend on $y,w$ and independent randomness.
Average over $1\le n\le N_j$ separately at each sample the laws of
\begin{equation}\label{ce:eq:experiment}
        (s_n,t_n,\sigma^n w,\zeta_j,\sigma^n c_j).
\end{equation}
Denote any subsequential limit by $(s,t,W,\zeta,c')$.
The transformation on $\zeta$ is the identity.
The tests defining convergence are products of bounded measurable
tests on each point and continuous tests of the remaining variables.
Indeed one may code the points into compact metric models by
countably many translates of separating tests and take a weak
limit. Birkhoff's theorem for the individual points at all
sufficiently late lengths and the fixed starting marginal give
the stated marginal domination and allow passage to these tests
by continuous approximation. Each limit is stationary by the
time boundary estimate. For the pair marginal, the integrated
supremum over $N\ge j$ of the absolute error in each fixed
rectangle average tends to zero by bounded convergence. Thus
the marginal is always $\rho_C$.

Identify variables with their generated algebras when conditioning.
In a limit of \eqref{ce:eq:experiment} put
\[
 \mathcal A=\sigma(s),\qquad
 \mathcal D_0=\sigma(t,W,\zeta),\qquad
 \mathcal D=\mathcal D_0\vee\mathcal P(s).
\]
Here $\sigma(\cdot)$ denotes the generated algebra, as distinct
from the word shift. Let $q=h(c'\mid\mathcal D_0)$ be the
entropy of the added process over the entire stationary word,
moving point and mark, in this limiting law.

\begin{lemma}\label{ce:lem:selected}
The conditional law of $s$ given $\mathcal D$ is its original
conditional law under $\mu$ given $\mathcal P$. For every finite
partition $Z$ of $\mathcal D\vee\sigma(c')$,
\[
          h(Z\mid t)-h(Z\mid s,t)\le h(Z\mid\mathcal D)\le q .
\]
\end{lemma}
\begin{proof}
For $u$ centered over $\mathcal P$ apply \eqref{ce:eq:recode}
with a continuous $H$ in compact coordinates and multiply the
average on the outside by $1_C/\alpha$ and a bounded continuous
test of $\zeta_j$. The uniform bound applies because these
multipliers are bounded independently of $j$. Include any fixed
$\mathcal P$ multiplier in $u$. In the limit, product testing
and density prove the conditional law claim. In particular
the selected law of $(t,W)$ need not be identified.

The $\mathcal I$ value at $s$ is readable on $t$, since at
each time it agrees with that at $p(t_n)$, and equality on a
countable generating algebra passes to the limit. The $s$ marginal
$\mu'$ is $S$-invariant with bounded density against $\mu$.
In particular its density is $\mathcal P$-measurable.
Every finite $\mathcal P$ partition still has zero entropy over
$\mathcal I$ under $\mu'$. Indeed $\mu$ is an invariant mixture
with a positive component equal to $\mu'$, and conditioning
a whole block also on the invariant mixture bit changes entropy
by at most $\log 2$.

For every finite partition $F$ in $\mathcal D$ this gives
\[
 h(F\mid t)=h(F\mid t,\mathcal P(s))=h(F\mid s,t).
\]
The first equality is entropy addition and exhaustion of the
zero-rate factor. The second uses the conditional law claim,
so given $t,\mathcal P(s)$ further knowledge of $s$ does
not affect the process of $F$. By entropy addition in the two
orders,
\begin{align*}
 h(Z\mid t)-h(Z\mid s,t)
 &\le h(Z\vee F\mid t)-h(Z\vee F\mid s,t)\\
 &\le h(Z\mid t\vee F_{\mathbb Z}).
\end{align*}
Exhaust $\mathcal D$ with increasing finite $F$ and use
continuity by the strict past formula. The last bound by $q$
is immediate by inclusion and enlarging the conditioning
algebra. No subtraction of possibly infinite word entropies
is needed.
\end{proof}

\begin{theorem}\label{ce:thm:price}
For a disk-valued rectangle function $f(s,t)$ let
$V_{f,C}(r)$ be the value in Theorem~\ref{ce:thm:factorprice}
for the system $(X\times Y,\rho_C,S\times U)$ with side
factor $t$ and observation $f$. For $0\le r<\infty$,
\[
 \sup_{q\le r}\ \sup_{|z|\le1}
       \operatorname{Re}\mathbb E[f(s,t)z]=V_{f,C}(r),
\]
where the first supremum ranges over all limits of
\eqref{ce:eq:experiment} with the specified cost. The second
ranges over variables measurable on $\mathcal D\vee\sigma(c')$.
For this supremum it suffices to take constant $w$ and $\zeta$,
deterministic lengths, $z=c'(0)$ and the same letter rule
$c_j(n)=g(s_n,t_n)$ at every stage, for a finite-valued
rectangle function $g$ into $\mathbb D$.
\end{theorem}
\begin{proof}
Quantize $z$ in the disk to arbitrary uniform accuracy.
Take the orbit of this finite letter in the selected law.
Lemma~\ref{ce:lem:selected} bounds its information rate about the
pair given $t$ by $q$, proving the upper bound.

For $r>0$ Theorem~\ref{ce:thm:factorprice} gives a finite letter
of rate strictly less than $r$ over $t$, with reward as close
to the optimum as desired. Approximate by a letter on finite
product partitions with the same alphabet. If the error
probability is $\delta$, the reward changes by at most $2\delta$
and the rate increases by at most
$H_2(\delta)+\delta\log|\text{alphabet}|$, by recording the
error indicator and the corrected letter on errors.
Here $H_2$ is binary entropy in nats.
Thus we retain the strict inequality.

At zero rate we need a rectangular approximation preserving
zero rate. On the pair the relative Pinsker factor above $t$
is exactly $\mathcal P(s)\vee t$. One inclusion follows from
the mixture argument above. For the reverse, the extension
by $s$ over $\mathcal P(s)$ under its marginal $\mu'$ has
trivial relative Pinsker factor. Indeed any partition of zero
rate there over $\mathcal P$ can be extended by a constant
outside each invariant set where $d\mu'/d\mu\ge1/l$.
On that set the reverse density is bounded. The same mixture
argument, using the invariant bit of the set, proves zero
rate of the extension over $\mathcal P$ under $\mu$. By
idempotence it lies in $\mathcal P$. Exhaust the positive
density set. Now $s$ and $\mathcal P(s)\vee t$ are relatively
independent over $\mathcal P(s)$ by Lemma~\ref{ce:lem:selected}
using constant words. Apply Subsection~\ref{um:sec:entropyV} and~\eqref{um:eq:Ventropy} to the relative
Pinsker extension over $t$, which also has zero rate over
$\mathcal P(s)\vee t$. Every bounded test on $s$ projects onto
$\mathcal P(s)$ there. Multiplying by $t$ tests and using
density proves the remaining inclusion. Thus at zero use finite
partition approximations to the optimizing conjugate phase
on rectangles in $\mathcal P(s)$ and $t$.

In either case the resulting $g$ is evaluated only as a fixed
rectangle function. Its entire shifted word at time $n$ is the
$g$ process of the moving pair. Each cylinder polynomial times
a rectangle reduces to another rectangle. Thus the integrated
limit has exactly this process over $\rho_C$ with the stated
cost and reward. This step avoids evaluating arbitrary functions
defined only modulo $\rho_C$ at the original orbit points.
\end{proof}

\subsubsection{The exact maximal tail}

Fix a compact shift-invariant set $\mathcal V$ of two-sided
disk words containing the constant one and carrying only
invariant probabilities of zero entropy. The singleton
consisting of the constant one suffices for all lower bounds.
Let $c:Y\to\mathbb D^\mathbb Z$ be measurable. Suppose
\begin{equation}\label{ce:eq:rateemp}
 \frac1N\sum_{n=1}^N u(U^n y)F(\sigma^n c(y))
\end{equation}
converges almost surely for each bounded measurable $u$ and
continuous $F$. As above let $\lambda_c$ be the stationary
law of $(t,c')$ obtained by integrating these limits over
all of $\nu$, and $h_c$ its entropy over $t$. For example
$c_n(y)=g(s_n,t_n)$ for a finite-valued rectangular letter
satisfies this condition, by the pair theorem. Given the same
$f$ as in Theorem~\ref{ce:thm:price}, put
\[
 L_{f,C}(c)=\lim_{M\to\infty}\sup_\kappa
 \int_{y\in C}\sup_{\substack{N\ge M\\v\in\mathcal V}}
 \left|\frac1N\sum_{n=1}^N w(n)v(n)c_n(y)f(s_n,t_n)\right|
                 d\kappa(y,w),
\]
with disk words in the stationary coupling.
\begin{theorem}\label{ce:thm:rate}
For $r\ge0$ finite,
\[
 \sup_{c\ {\rm satisfying}\ \eqref{ce:eq:rateemp},\,h_c\le r}
 L_{f,C}(c)=\alpha V_{f,C}(r/\alpha).
\]
The supremum is unchanged if $w=v=1$ and
$c_n(y)=1_C(y)g(s_n,t_n)$ with one finite-valued disk letter
$g$ constant on the cells of a finite product partition.
\end{theorem}
\begin{proof}
For a fixed $c$ take couplings at cutoffs $j$ approaching the
limit and choose lengths $N_j\ge j$, weights $v_j\in\mathcal V$
and phases $\zeta_j$ approaching the pointwise supremum in
real part within $1/j$. Countable dense choices suffice.
Use \eqref{ce:eq:experiment}, retaining both the shifted $c(y)$
and the shifted $v_j$ in the limit. The same proof of
Lemma~\ref{ce:lem:selected} applies to these two processes together.
Call the limit $(s,t,W,\zeta,c',v')$. The integrated real part of
$f(s,t)\zeta W(0)c'(0)v'(0)$ equals $L_{f,C}(c)/\alpha$.

By \eqref{ce:eq:rateemp} and the fixed initial marginal on $C$,
the $(t,c')$ marginal is the law obtained from the normalized
restriction to $C$. Indeed the supremum of the absolute error
over the whole tail has integral tending to zero for each
test. Hence $h(c'\mid t)\le h_c/\alpha$ by revealing the
invariant bit of the mixture of this law and its complement in
$\lambda_c$. For $\alpha=1$ there is just one law.
The $v'$ process has zero entropy. Thus
$h(c',v'\mid\mathcal D_0)\le r/\alpha$ by subadditivity,
and the proof of Theorem~\ref{ce:thm:price} with the joint word
$(c',v')$ gives the upper bound.

For the lower bound take the letters of Theorem~\ref{ce:thm:price}
at budget $r/\alpha$, switching them off outside $C$ at the
initial point. This is allowed in \eqref{ce:eq:rateemp}, by the
rectangle and cylinder argument there and Birkhoff outside $C$.
The resulting global rate over $t$ is at most $r$, by the same
mixture calculation. Deterministic averages on $C$ already
give the required lower bound in real part.
\end{proof}

\subsubsection{The original pair and a third commuting transformation}

In the case $Y=X$, $\nu=\mu$, $U=T$, $p=\mathrm{id}$,
$C=X$ and $f(s,t)=b(s)$, abbreviate $L_{f,C}$ to $L_b$.
Here $\rho_C$ is the relatively independent square over
$\mathcal I$, by changing variables at each time and applying
the mean ergodic theorem. The answer is exactly $V_b(r)$
in Theorem~\ref{ce:thm:factorprice} for $S$ with side factor
$\mathcal I$. Indeed for any stationary comparison output
$Z$ on the pair, conditional independence gives
$h(F\mid\mathcal I)=h(F\mid s)$ for every finite partition
$F$ of $t$. Entropy addition as in Lemma~\ref{ce:lem:selected}
and exhaustion of $t$ then give
\[
 h(Z\mid\mathcal I)-h(Z\mid s)
           \le h(Z\mid t)-h(Z\mid s,t).
\]
This proves the upper bound by projecting to $s$ and the output.
In the reverse direction take a single finite-valued letter
$g(s)$ from Theorem~\ref{ce:thm:factorprice}. Its process has
the same rate over $t$ as over $\mathcal I$ by conditional
independence. Thus $c_n(x)=g(S^n x)$ suffices in this case.

For another probability automorphism $Q_0$ commuting with
$T$ and a disk-valued $g$, take $c_n(x)=g(Q_0^n x)$.
The pair theorem gives \eqref{ce:eq:rateemp} and
\[
             h_c=h_{Q_0}(g\mid\mathcal I(TQ_0^{-1}))
\]
by the corresponding relative product law. This statement uses
the entropy of the whole observation process, defined by
exhaustion with finite partitions. There is a further equality
in every limit used in the upper bound:
\[
                    h(c'\mid t,W,\zeta)=h_c .
\]
Indeed apply Lemma~\ref{ce:lem:selected} with $Q_0$ in place of $S$,
retaining the moving $Q_0$ point. The shifted $c$ is a function
of that point even in the limit, by the single marginal and
bounded measurable tests. Given its relative Pinsker factor,
this point is independent of $t,W,\zeta$. Adjoining that factor
costs zero entropy over $t$ and hence also over $t,W,\zeta$.
Apply these two statements to the conditional rates of each
finite partition of the observation process to obtain the
equality. In particular the extra observation cannot generally
be made free by conditioning on the stationary word. When
$Q_0$ also commutes with $S$, taking $w(n)=a(T^n x)$ covers
the ordinary triple with bounded disk inputs. A positive bound
at positive rate does not imply divergence of that triple.

\subsection{The sharp bound and a fixed observation}

Pouly \cite[Lemma~10.3]{PoulyBohr} proves the strict intermediate-rate
bound for independent fair signs joined with a process of bounded
entropy rate, including nonergodic partners. See also
\cite[Proposition~3.1]{PoulyJoin} for the ergodic case with a mask.
We use the analogous sign-channel argument conditionally.
The selected multiplier below can itself have high entropy.
Only the additional entropy over the retained process is charged.
We also bound the gap using a finite block distribution.

Throughout this section use the original pair case of
Theorem~\ref{ce:thm:rate} with $Y=X$, $\nu=\mu$, $p$ the identity,
$U=T$, $C=X$ and $f(s,t)=b(s)$. Thus $V_b$ uses the side factor
$\mathcal I=\mathcal I(TS^{-1})$.

\subsubsection{Independent signs}

Suppose the sequence $(b(S^n s))_{n\in\mathbb Z}$ consists of
independent fair signs and is independent of $\mathcal I$.
Let $H_2(p)=-p\log p-(1-p)\log(1-p)$ with continuous endpoint
values, and take its inverse on $[0,1/2]$. The value in
Theorem~\ref{ce:thm:rate} is the classical fair-sign distortion-rate
curve expressed as a reward,
\[
           1-2H_2^{-1}\big((\log 2-r)_+\big).
\]
Indeed from a comparison output draw independent signs conditionally
on the output, with conditional means $\operatorname{Re}z(n)$.
This preserves the real reward $\rho$ and cannot increase block
information. At nonnegative reward each sign has error probability
$p=(1-\rho)/2$. The conditional entropy of the source block given
these signs and $\mathcal I$ is at most $k H_2(p)$ since the
error indicators suffice to reconstruct it. Its entropy given
$\mathcal I$ alone is $k\log 2$. Thus the information rate is at
least $\log 2-H_2(p)$. Independent flips at probability $p$ attain
this bound in the comparison coupling.
\subsubsection{A gap from finite block statistics}

\begin{proposition}\label{ce:prop:ratestrict}
In the fair sign case put $\rho=L_b(c)>0$, $0<r<\log 2$
and $h_c\le r$. Let $Q$ be any finite disk quantizer
with pointwise error at most $\epsilon\le1$, and write
\[
 H_k=H_{\lambda_c}\big((Q(c'_i))_{0\le i<k}\mid t\big),
 \qquad
 \delta=H_2\big((1-\rho)/2\big)-(\log 2-r),
\]
where $(t,c')$ has the limiting joint law of the moving $T$
point and the shifted word. For every $k\ge1$,
\begin{equation}\label{ce:eq:rategap}
 \exp\big(k(\log 2-H_2(\epsilon/2))-H_k\big)-1
 \ \le\ 2k\delta\big((1+1/\rho^2)^k-1\big).
\end{equation}
For a finite alphabet no quantization is needed and one can take
$\epsilon=0$. In general first take $\epsilon$ small, then $k$
large so the left side is positive, since
$\lim_k H_k/k\le r$. This gives a strict quantitative improvement
for one observed process in terms of its conditional block laws.
For $c_n(x)=g(Q_0^n x)$ with $Q_0$ commuting with $T$,
$H_k$ is just the entropy of the quantized $g$ block given
$\mathcal I(TQ_0^{-1})$ in the original system.

In particular $L_b(c)<V_b(r)$ for every such fixed $c$.
\end{proposition}

\begin{proof}
Use the selected law in the upper bound of Theorem~\ref{ce:thm:rate}
for this $c$. Put $B_j=b(S^j s)$ and denote the partition by
$B_0$ by $B$. By Lemma~\ref{ce:lem:selected},
$h(B\mid\mathcal D)=h(B\mid\mathcal P)=h(B\mid\mathcal I)=\log 2$.
The second equality uses the zero relative rate of $\mathcal P$.
Thus every block of $k$ signs has conditional entropy $k\log 2$,
so the signs are independent and fair given $\mathcal D$.
Enlarge $\mathcal D$
by the entire $v'$ word and then by an independent two-sided
sequence of independent uniform random variables $U_j$ on
$[0,1]$, writing $\mathcal D'$ for the result.
The first enlargement has zero relative entropy and the
second is independent. Thus $h(B\mid\mathcal D')=\log 2$ and
$B$ is still a fair independent process given $\mathcal D'$.
Define a sign process by setting
$Z_j=1$ if
\[
       2U_j-1\le\operatorname{Re}(\zeta W(j)v'(j)c'_j)
\]
and $Z_j=-1$ otherwise. Then
$\mathbb E[B_0 Z_0]=\rho$ and $h(Z\mid\mathcal D')\le r$.
Using the same uniforms and the quantized letters predicts each
$Z_j$ with error probability at most $\epsilon/2$. Hence
\[
 H(Z[0,k)\mid\mathcal D')\le H_k+kH_2(\epsilon/2).
\]
Indeed the uniform variables are known on the enlarged base,
and it suffices to add the binary error pattern after revealing
the quantized block.

Put $p=(1-\rho)/2$ and $E_j=B_jZ_j$.
The error process given $\mathcal D'$ and the whole $Z$ process
has entropy rate at least $\log 2-r$ by entropy addition.
Thus the mean relative entropy of the conditional $k$-block
law of $E$ from the product of $k$ copies of its unconditional
one-letter law is at most $k\delta$, by subtracting its conditional
block entropy from $kH_2(p)$. For each nonempty
$J\subset\{0,\ldots,k-1\}$ put
$m_J=\mathbb E[\prod_{j\in J} Z_j\mid\mathcal D']$.
Conditional Pinsker's inequality and Jensen give
\[
           \rho^{2|J|}\mathbb E|m_J|^2\le 2k\delta.
\]
Indeed the conditional mean of the product of $B_j$ over $J$
given $\mathcal D'$ vanishes. Replacing the error block by
the product law makes that mean $\rho^{|J|}m_J$. For each
fixed value of the base and the sign process $Z$, the square
of the change in expectation is bounded by four times squared
total variation, hence by twice relative entropy. Conditioning
back onto $\mathcal D'$ cannot increase the mean square.

For each conditional law $P$ of the sign block of $Z$ given
$\mathcal D'$, Jensen under $P$ bounds its relative entropy
from uniform by $\log(2^k\sum_z P(z)^2)$. By orthogonality
of the sign monomials the logarithm's argument equals
$1+\sum_{J\ne\varnothing}|m_J|^2$. Average over the base and
use Jensen once more to obtain
\[
 k\log 2-H(Z[0,k)\mid\mathcal D')
 \le \log\left(1+\sum_{J\ne\varnothing}\mathbb E|m_J|^2\right).
\]
Exponentiate and sum the preceding estimates over nonempty
subsets to obtain \eqref{ce:eq:rategap}.
\end{proof}
\subsubsection{No universal rate of continuity}
\begin{proposition}
The convergence of $V_b(r)$ to $V_b(0)$ as $r\downarrow0$ may
be arbitrarily slow even on a mixing system with trivial
$\mathcal I$ and $V_b(0)=0$.
\end{proposition}
\begin{proof}
Fix any positive function $\eta(r)$
tending to zero at zero. For $j\ge1$ choose $r_j\downarrow0$
with $\eta(r_j)\le 4^{-j}$. Take a countable independent product
of stationary two-state Markov chains of fair signs with flip
probabilities $p_j\in(0,1/2)$ satisfying $H_2(p_j)\le r_j$.
Let $S$ shift all chains and take $T$ to be the identity.
The system is mixing by approximation by finite products, so
$\mathcal I$ is trivial. Write $X_j$ for the sign at zero on
chain $j$ and $b=\sum_{j\ge1}2^{-j} X_j$. Each sign has zero
projection on the Pinsker factor. For example any zero entropy
factor leaves the entropy rate of this sign process unchanged.
The conditional block argument at rate zero thus bounds its
projection norm by
$\|\mathbb E(X_j\mid (X_j\circ S^n)_{n<-m})\|_1
  =(1-2p_j)^{m+1}$ for every $m$, by the Markov property.
This proves $V_b(0)=0$. The factor of the $j$th chain has
entropy $H_2(p_j)$ and the projection there is $2^{-j}X_j$,
so $V_b(r_j)/\eta(r_j)\ge 2^j$.
\end{proof}

\subsection{Preserving the pair laws at almost every start}\label{ce:sec:edits}

We now keep two actual orbits and allow changes to the third
observation. We prescribe the empirical law of every pair, including
the pairs involving the changed word, separately at almost every
starting point. These constraints fix all the entropy rates determined
by those laws. Even if the probability of a change at time $n$ tends
to zero, there is a single word assignment realizing every compatible
stationary triple law as a subsequential limit. The new word need
not come from a commuting transformation.

Let $S,T,Q$ be commuting probability automorphisms on a nonatomic
standard probability space $(X,\mu)$. Work in a compact metric orbit
model in which they are homeomorphisms. Let $g$ be an observation
in a compact metric alphabet $A$, included as a continuous coordinate.
For example one can code the translates of $g$ and of a countable
separating family and take the closure. Put
\[
 z_n(x)=(S^n x,T^n x),\qquad u_n(x)=g(Q^n x)\quad (n\in\mathbb Z).
\]
Use the left shift $\sigma$ on $A^{\mathbb Z}$. For a word $c$ set
\[
 M_N(x,c)=\frac1N\sum_{n=1}^N
      \delta_{(S^nx,T^nx,\sigma^nc)} .
\]
All three pair marginals of $M_N(x,u(x))$ converge weakly almost surely
by the commuting pair theorem \cite{GXZ}, using countably many
continuous product tests. In this assertion the whole shifted word
counts as one coordinate. Denote by $K_x$ the set of all invariant
probabilities for $S\times T\times\sigma$ with these three limiting
pair marginals. It is compact and nonempty almost surely, since it
contains every cluster law of $M_N(x,u(x))$.

\begin{theorem}\label{ce:thm:edits}
Suppose $1\ge p_n\downarrow0$ and
\begin{equation}\label{ce:eq:editbudget}
                      \sum_{n\ge1}\frac{p_n}{n}=\infty .
\end{equation}
There is a measurable word $c(x)\in A^{\mathbb Z}$ with
$\mu\{c_n\ne u_n\}\le p_n$ for every $n\ge1$, such that almost surely
the set of subsequential limits of $M_N(x,c(x))$ is exactly $K_x$.
In particular the three pair limits are unchanged. If the sum is finite,
every replacement under these bounds leaves the original cluster
set unchanged almost surely.
\end{theorem}

Consequently for every continuous real $F$ on the triple the largest
possible oscillation of $\int F\,dM_N$ with the pair limits prescribed
at the given start is
\[
                 \max_{\lambda\in K_x}\int F\,d\lambda
                  -\min_{\lambda\in K_x}\int F\,d\lambda .
\]
The same replacement realizes these oscillations simultaneously
on one conull set. Any measurable $\lambda_x\in K_x$ can be realized
by measurable choices of lengths tending to infinity, using the first
length at least $j$ with weak distance less than $1/j$ to $\lambda_x$.
This also gives convergence after integration against any bounded
function of the start.

At a deterministic time $n$, the joint law of a fixed finite word
window around $n$ with \emph{all} the original data changes in total
variation by $o(1)$, by a union bound. Thus for any uniformly bounded
tests of that window and the original data the difference of averages
tends to zero in every finite $L^p$, $p\ge1$, uniformly over intervals
of positive integers of growing length. Indeed average the $L^p$ norms
of the differences. This also works for deterministic probability
weights giving vanishing mass to every finite set.

\subsubsection{Lifting a generic orbit}

We give the elementary approximation needed here. Compare Kamae's
lifting theorem for symbolic systems as stated in
\cite[Theorem 1.2]{DWlift}, and the results of Pouly on simultaneous
lifting with compatible conditional laws \cite[\S5]{PoulyNormal}
and on realizing joinings with a prescribed partner marginal at
relative time \cite[\S6]{PoulyBohr}. For one point realizing
all compatible joint limits with an ergodic partner marginal
under weak specification, see \cite[Theorem~3.4 and \S6]{PoulyNormal}.
Here the target measures vary
with the start, and we need control of the probability of an edit
at each individual time.

Let $z$ be generic for $\rho$ under a homeomorphism $D$ of a compact
metric space $Z$, and let $\lambda$ be an invariant probability on
$Z\times A^{\mathbb Z}$ over $\rho$. For any finite list of continuous
tests of modulus at most one using word coordinates in $[-r,r]$, and
any $\epsilon>0$, there is a word $v$ whose averages paired with $z$
are within $\epsilon$ of the target integrals for all sufficiently
long prefixes.

Take $\epsilon\le1$ without loss and choose $k$ with
$2r/k<\epsilon/8$. Partition $Z$ into finitely many
$\rho$-continuity sets so fine that at each $0\le i<k$, replacing
$D^i z'$ by $D^i z''$ for $z',z''$ in one cell changes each test
by at most $\epsilon/4$ at the same word. Use uniform continuity
and balls with null boundaries. For each cell of positive mass
take the law of the word block $[0,k)$ under $\lambda$ conditional
on that cell. Assign an arbitrary block law to null cells.

On each interval $[l^2,(l+1)^2)$, $l\ge1$, independently choose a
uniform residue modulo $k$. On every contained complete $k$-block
whose start $n$ has that residue, sample the block law for the cell
of $D^n z$. Use independent randomness on different intervals.
Fill remaining letters with a fixed symbol. Ignore the first and last
$k$ sites of each interval at vanishing density. At every other
site each offset $0\le i<k$ in its block has probability $1/k$.
Dropping the $2r$ offsets whose windows meet the exterior of the
block costs at most $4r/k$ including the corresponding target terms.
For each remaining offset $i$ the expected test at site $n+i$,
conditional on that offset, is a function of $D^n z$ continuous
off the cell boundaries. Its $\rho$-integral differs from the target
by at most $\epsilon/4$, by the choice of cells and invariance
of $\lambda$. Genericity therefore bounds the limiting upper error
of the expected averages by $\epsilon/2$.

After omitting the boundary sites the interval sums are independent
and bounded by their respective lengths, so the variance of a
normalized prefix is $O(N^{-1/2})$. Chebyshev and Borel--Cantelli
along fourth powers, then bounded interpolation, give the claimed
word for the entire finite list.

\subsubsection{The construction}

\begin{proof}[Proof of Theorem~\ref{ce:thm:edits}]
Choose measurable $\lambda_j(x)\in K_x$ with every tail dense in
$K_x$. We recall the selection argument. In a compact metric space
one may test feasibility of countably many closed inequalities,
continuous in the unknown and measurable in the parameter, inside
any fixed nonempty closed set. For each finite sublist take the
infimum of its maximum positive violation on a fixed countable
dense subset of the closed set and test for zero. Compactness then
gives the infinite test. Select a point by successive feasible
choices in nested finite closed covers of decreasing diameter.
For $K_x$ use countably many tests for invariance and the specified
marginals. Make selections in the closures of a countable basis
of open balls whenever feasible, with an arbitrary selection from
$K_x$ otherwise. Repeat the list with every index occurring infinitely
often. Work throughout on the conull set of pair convergence.

Use a countable dense list of real continuous cylinder tests in the
unit ball for the triple, including countable determining lists
for the three marginals. At rank $j$ choose measurably a positive
threshold $H_j(x)$ and a word $v_j(x)$ so that for the first $j$
tests the integrals against $M_N(x,v_j(x))$ and $\lambda_j(x)$
differ by at most $1/j$ for all $N\ge H_j(x)$. This is feasible
by the preceding approximation applied to $z=(x,x)$, $D=S\times T$
and the first pair limit. Use the least feasible threshold and
the same compact selection argument on the word space.

In round $j$ set $b_j=j+1$. Begin at a deterministic positive integer
$L_j$ beyond the preceding round and large enough that
$\mu\{H_j>L_j\}\le2^{-j}$. Use consecutive stages
\[
             (L_j b_j^{a-1},L_j b_j^a],\qquad a=1,2,\ldots .
\]
The sum of $p_n$ at their right endpoints diverges by
\eqref{ce:eq:editbudget} and monotonicity, since the sum of $1/n$
on each stage is at most $\log b_j$ and one may use $p_n$ at its
left endpoint as upper bound. Stop at a finite list of stages
whose right endpoint bounds sum to at least one.
By nonatomicity partition $X$ among these stages, each piece
having measure at most the bound at the corresponding right endpoint.
For a point assigned to a stage use $v_j(x)$ on that stage at
its original indices. Elsewhere in the round leave $u(x)$ unchanged.
Also keep $u(x)$ on gaps and at nonpositive times. This gives the
required probability bound.

Almost surely all sufficiently late rounds meet their threshold.
At the right endpoint of the stage assigned to $x$ in round $j$,
the empirical law approaches $\lambda_j(x)$ in weak distance as
$j\to\infty$. For each fixed cylinder test the preceding prefix
costs at most $2/b_j$ and the two boundaries cost a vanishing
fraction. Hence every member of $K_x$ occurs as a cluster law.

To exclude further limits, fix one of the prescribed marginal tests.
For $u(x)$ its prefix errors from the prescribed limit tend to zero.
For $v_j(x)$ the errors for prefixes of lengths at least $L_j$ are
at most $1/j$ for all sufficiently large $j$. Thus on a portion
$(L,N]$ from the left end of any stage or gap, the unnormalized
error is $o(N)$ as $L$ grows, by subtracting two prefixes.
The right ends of the stages grow at least geometrically.
Each gap ends at the start of a stage, so the sum of all preceding
segment ends and the current prefix end is $O(N)$. Summing the
errors and discarding a fixed initial part therefore gives $o(N)$.
The $O(\log N)$ boundaries cost $o(N)$ for this fixed cylinder.
This proves convergence of the three marginals. Invariance follows
from the prefix boundary estimate.

If the sum in \eqref{ce:eq:editbudget} is finite, integration shows that
$\sum_n 1_{\{c_n\ne u_n\}}/n$ is finite almost surely. Kronecker's
lemma gives edit density zero, which preserves all cylinder limits
along every subsequence.
\end{proof}

\subsubsection{Maximal oscillation with a stationary word}\label{ce:sec:editsigns}

Let $a,b,u$ be three independent two-sided sequences of independent
fair signs. Let $S,T,Q$ shift only the first, second and third
rows respectively, and observe the sign at zero of the corresponding
row. The original product averages tend to zero almost surely by
Birkhoff for the simultaneous shift. Under \eqref{ce:eq:editbudget}
with the monotonicity above, one can preserve all three pair limits
and have
\[
 \limsup_N\frac1N\sum_{n=1}^N a_n b_n c_n=1,\qquad
 \liminf_N\frac1N\sum_{n=1}^N a_n b_n c_n=-1
       \quad\text{almost surely},
\]
with $c$ itself distributed as independent fair signs and independent
of each of the first two rows separately.

Indeed use the same rounds with $v_j(n)=(-1)^j a_n b_n$. Each of
the two possible words has the required pair limits almost surely.
By Birkhoff, in the moving rows of each pair one sees two independent
fair sign sequences, with the unmoved rows held fixed at the start.
For either candidate paired with $S$ this uses independence of
$a$ and $\pm ab$, and for $T$ that of $b$ and $\pm ab$.
One may verify the assertion on cylinder products, taking the
unmoved tests outside the average. Choose each partition of starts
using only the nonpositive letters of $u$, whose law is nonatomic.
The preceding proof gives the pair limits and the probability bound,
and the assigned endpoints give the displayed oscillation.

Given the nonpositive letters of $u$ and all of $a$, the positive
letters of $c$ are independent fair signs. The same holds with $b$
in place of $a$. Since the nonpositive letters of $c$ equal those
of $u$, the distribution and the two independence assertions follow.
This example imposes stationarity of the replacement word's own law.
It gives no equivariance requirement relating replacements at
different starting points.

\subsubsection{Arbitrary bounds on the probabilities of changes}

The following criterion also handles very irregular bounds.
Assume $0\le p_n\le1$ and $p_n\to0$. For integers $l\ge k\ge1$
form
\[
 I_{l,k}=(2^{l-k},2^l]\cap\mathbb Z,\qquad
 q_{l,k}(\eta)=\text{the $\lceil\eta|I_{l,k}|\rceil$-th
 smallest of the $p_n$ on $I_{l,k}$}.
\]
Repeated values are counted with multiplicity.
\begin{theorem}\label{ce:thm:quantiles}
For the conclusion of Theorem~\ref{ce:thm:edits} realizing the whole set of allowed laws
with change probabilities at most $p_n$ to hold for every
nonatomic system above, it is necessary and sufficient that
\begin{equation}\label{ce:eq:quantiles}
    \sum_{l\ge k} q_{l,k}(\eta)=\infty
          \qquad (k\ge1,\ 0<\eta<1).
\end{equation}
The same criterion characterizes the possibility of attaining
both extreme signs in the fair-sign example, even with the
prescribed stationary word law and separate independence there.
\end{theorem}

\begin{proof}
For sufficiency start each successive round $j$ beyond the
previous round and beyond a deterministic threshold at which
the probability of failure of the $j$th prefix approximation
is at most $2^{-j}$. Use $k=j$ and $\eta=2^{-2j}$.
Some residue class of $l$ modulo $k$ gives a divergent sum
in \eqref{ce:eq:quantiles}. Its blocks are disjoint. Use sufficiently
many successive blocks of that class, starting beyond the
threshold, for the sum of the quantiles to reach one. Partition
the starting space into measurable pieces assigned to these
blocks, with mass of each piece at most the corresponding
quantile. This uses only nonatomicity.

On a piece assigned to $I_{l,k}$ use the prescribed replacement
there except at sites $n$ with $p_n<q_{l,k}(\eta)$, where
the original letter is used. The probability bound holds at
every site. The omitted sites number at most $\eta |I_{l,k}|$.
For a prefix ending inside that block their contribution to
the fraction of changed decisions compared with the unmasked
construction is at most $2^k\eta=2^{-j}$, even at the beginning
of the block. The total relative cost from earlier complete
blocks tends to zero by disjointness, since after each fixed
round the relative losses per block tend uniformly to zero.
A fixed window of letters only multiplies the bound by its
size, up to a vanishing boundary error. Thus the completed
endpoints still realize every required limit and the prescribed
marginals still converge on the full sequence. Indeed the
active endpoints grow at least geometrically, their starting
to ending ratios tend to zero and gaps use the original
letters, just as in the preceding construction. In the sign
example choose the partition using only the nonpositive original
third-row letters. The further site mask is deterministic, so
the same conditional independence and stationary law persist.

For necessity suppose \eqref{ce:eq:quantiles} fails for fixed
$k,\eta$. In the independent fair sign example write the
three rows as $A_n,B_n,U_n$. Take a deterministic set $J_l$
of the $\lceil\eta|I_{l,k}|\rceil$ sites with smallest bounds
in each such interval, breaking ties by index. For either
choice of sign, almost surely at least one third of $J_l$
eventually satisfies $U_n\ne\pm A_n B_n$, by independence,
Chebyshev and $\sum_l |J_l|^{-1}<\infty$. For any proposed
replacement the expected fraction of edits on $J_l$ is at most
$q_{l,k}(\eta)$. Summability implies that fraction tends to
zero almost surely. Thus at least $|J_l|/6$ mismatches with
each target persist at all large $l$. For $2^l\le N<2^{l+1}$
this is at least $\eta N/24$ mismatches in the prefix.
Neither extreme can be reached. Both target laws satisfy the
pair constraints, so this also rules out the universal assertion.
\end{proof}

When $p_n$ is nonincreasing, each quantile lies between
$p_{2^l}$ and $p_{2^{l-k}}$. Thus \eqref{ce:eq:quantiles} reduces
to divergence of $\sum_n p_n/n$ by dyadic grouping.

\section{Polynomial weights and uniform maximal cancellation for commuting ergodic averages}\label{app:polyweights}

Throughout this appendix, write $\mathbb T=\mathbb R/\mathbb Z$ and $e(t)=\exp(2\pi\mathrm i t)$.

\subsection{Irrational cubic phases against commuting pairs}\label{pw:sec:cubic}

Let $R_1,R_2$ be arbitrary commuting probability automorphisms
on $(Y,\nu)$, and $|f_i|\le1$. Put
\[
 A_N(w)=\frac1N\sum_{n=1}^N w(n)f_1(R_1^n y)f_2(R_2^n y).
\]
The systems and observations may change at every lower cutoff.

\begin{theorem}\label{pw:thm:cubic}
For each fixed irrational $\alpha$ one has
\[
 \lim_{J\to\infty}\ \sup_{Y,R_i,f_i,\beta,\gamma}
    \int\sup_{N\ge J}|A_N(e(\alpha n^3+\beta n^2+\gamma n))|\,d\nu=0 ,
\]
where $\beta,\gamma$ are arbitrary real numbers, fixed throughout
each integral.
\end{theorem}

It suffices to prove the assertion with $\beta=\gamma=0$.
Adjoin a Haar two-torus with $D(x,z)=(x+\beta,z+x)$,
using $D$ on the first lift and $D^2$ on the second.
The added observations $e(-2z),e(z)$ give
$e(-z+\beta n^2)$ in the product. An extra independent Haar
circle rotated by $\gamma$ on the first lift and fixed on the
second supplies the linear phase up to another initial factor of
modulus one.

\subsubsection{A periodic estimate}

Let $w$ be disk-valued on $\mathbb Z/q\mathbb Z$, extended
periodically. Use normalized averages on this group. Write
$\Delta_a w(t)=w(t+a)\overline{w(t)}$ and
\[
           \|w\|_{U^3}^8
           =\mathbb E_{a,b}|\mathbb E_t\Delta_a\Delta_b w(t)|^2 .
\]

\begin{lemma}\label{pw:lem:periodic}
For each $\epsilon>0$ there are $C_\epsilon,K_\epsilon<\infty$
such that for all $q\ge1$,
\[
 \int\left(\sup_{N\ge K_\epsilon q}|A_N(w)|-\epsilon\right)_+\,d\nu
                \le C_\epsilon\|w\|_{U^3}^{1/6}.
\]
For $w(n)=e(p n^3/q)$ with $(p,q)=1$ the right side can be
replaced by $C_\epsilon q^{-1/48}$.
\end{lemma}

\begin{proof}
We specify how we use the small-edge triangular estimate of
Lemma~\ref{um:lem:triangle}, based on \cite[Proposition~4.1]{GXZ}.
Let the coarse labels $u,z,t$ range over intervals of at most
$10D$ integers and $i,j$ over two finite probability sets with
uniform measure. Use disk-valued arrays $A(u,z,i)$, $B(z,t,i,j)$,
$C(t,u,j)$, and write
\[
  \eta=D^{-2}\sum_{z,t}\|B(z,t,\cdot,\cdot)\|_{\rm op}
\]
for the sum of norms from probability $L^2(j)$ to probability
$L^2(i)$ with this normalization. Write
$k_K(s)=1_{\{1\le s\le K\}}/K$.
For each $\delta>0$, when the integers $K=K(u,z,i)$ are above
a fixed $K_0(\delta)$, the proof there gives
\begin{align}
 &D^{-2}\left|\sum_{u,z,t}\mathbb E_{i,j}
           A(u,z,i)B(z,t,i,j)C(t,u,j)k_K(u+z+t)\right|\notag\\
 &\hspace{18mm}\le
 \delta D^{-2}\sum_{u,z}\mathbb E_i |A(u,z,i)|
                         +C_\delta\eta^{1/6}.                 \label{pw:eq:paid}
\end{align}
Indeed for $\eta\le1$ use the smooth kernel from
\cite[Lemmas~5.2 and 6.1]{GXZ} as in the last paragraph of the
proof of Lemma~\ref{um:lem:triangle}. The smooth difference and fixed
reference term there cost $C_\delta(\eta^{1/6}+\eta)$.
The counting $\ell^1$ error of at most $\delta$ is incurred
separately at each $(u,z,i)$ on summing first in $t$, giving
the indicated factor $|A(u,z,i)|$. Real and imaginary parts
can use a correspondingly smaller tolerance. For $\eta>1$
the bound is immediate after enlarging $C_\delta$.

Fix a finite upper length $M$ and an integer $D$ with $qD>M$.
Average over starting shifts $R_1^{-a}R_2^{-b}$ with
$0\le a,b<qD$. At each shifted start with a maximum larger than
$\epsilon$ choose a maximizing $N$ in $[K_\epsilon q,M]$ and
a phase making the average nonnegative real. Use this phase on
the active rows and zero elsewhere. Write
\[
     a=qu+x,\qquad b=qz+i,\qquad n-a-b=qt+j,
           \qquad 0\le x,i,j<q .
\]
The two observations now have arguments
\[
      R_1^{qt+j+b}R_2^{-b}y,\qquad R_1^{-a}R_2^{qt+j+a}y .
\]
They are arrays $B_0(z,t,i,j)$ and $C_x(t,u,j)$ respectively,
while the mask and phase give $A_x(u,z,i)$. We may take
$-2D\le t<D$ and $0\le u,z<D$. Replace the averaging kernel by
\[
 k_N(q(u+z+t)+x+i+j)\quad\longmapsto\quad
             q^{-1}k_K(u+z+t),\qquad K=\lfloor N/q\rfloor .
\]
For each fixed active row the error summed over $t,j$ is
$O(q/N)$, since the replacement is uniform on a consecutive
interval of $qK$ integers with both endpoints displaced by at
most $4q$. All its terms lie in the chosen ranges. Choose
$K_\epsilon$ so this costs at most $\epsilon/2$ per active row
and $K\ge K_0(\epsilon/2)$. On inactive rows use any allowed $K$.

For fixed $x$ the rounded average is the form in \eqref{pw:eq:paid}
with $A_x,C_x$ and fixed edge
\[
              B_x(z,t,i,j)=B_0(z,t,i,j)w(x+i+j).
\]
Indeed $1/q$ in the new kernel makes $j$ a probability variable,
and one averages also in $x,i$. The two errors together cost
at most $\epsilon$ times the active fraction. Thus after
subtracting that amount and integrating it suffices to bound
the mean in $x$ of $\eta_x^{1/6}$.

At each fixed $z,t$ the fourth power of the operator norm is at
most $\operatorname{tr}((B_x B_x^*)^2)$ on the probability
spaces. Expand and average in $x$. The four $B_0$ entries are
independent of $x$, so taking absolute values after the $x$
average gives the upper bound
\[
   \mathbb E_{i,i',j,j'}
        \left|\mathbb E_s\Delta_{i'-i}\Delta_{j'-j}w(s)\right|
        \le \|w\|_{U^3}^4 .
\]
For the cubic the inner absolute value is exactly
$1_{\{q\mid6(i'-i)(j'-j)\}}$. Its average is $O(q^{-1/2})$.
Indeed for $q'=q/\gcd(q,6)$, the condition $q'\mid ab$
requires $g\mid a$, $q'/g\mid b$ for some divisor $g$ of $q'$.
The union bound costs at most $2\sqrt{q'}/q'$.
Taking fourth roots and then Jensen in \eqref{pw:eq:paid} gives
both estimates. The constants are independent of $M$, so
monotone convergence finishes the proof.
\end{proof}

\subsubsection{Between successive convergents}

For $w(n)=e(\alpha n^3)$ write
$B_L=\max_{L\le N\le2L}|A_N(w)|$. We use the following elementary
band estimate, with $\|\cdot\|$ denoting distance to the integers:
\begin{equation}\label{pw:eq:cubicband}
 \left(\int B_L\,d\nu\right)^4\ll
 \frac1L+\frac1{L^2}\sum_{1\le a,b\le L}
             \min\left(1,\frac1{L\|6\alpha ab\|}\right).
\end{equation}
Indeed as in Subsection~\ref{gr:sec:chargrid}, average over shifts $R_1^h R_2^k$
with $1\le h,k\le L$, choosing the length and phase per row
and writing $v=n+h+k\in[1,4L]$. After alignment, normalization
by $4L$ retains at least one quarter of the row maximum.
The first observation depends on $v,k$ and the second on $v,h$.
Apply Cauchy--Schwarz to duplicate $h$ and then $k$, keeping $v$
single. The four length masks give one interval. The alternating
product of the four weights $w(v-h-k)$ is a linear phase in $v$
of frequency $6\alpha(h-h')(k-k')$, up to sign and a constant.
Take the modulus of its interval sum, and use the geometric
sum bound. Coincidences cost $O(1/L)$, and each pair of absolute
differences has probability at most $4/L^2$. Integrate and use
Jensen for \eqref{pw:eq:cubicband}.

Fix $0<\epsilon<1$. For each sufficiently large dyadic $L$
choose consecutive continued fraction convergents $p/q,P/Q$
of $\alpha$ with $q^2\le L<Q^2$. In particular
\[
 \frac1{2qQ}<|\theta|<\frac1{qQ},\qquad
 \theta=\alpha-p/q,\qquad
 |\alpha-P/Q|<1/Q^2 .
\]
We show that the positive parts $(B_L-2\epsilon)_+$ have
a uniformly negligible tail supremum.

If $L^3\le c\epsilon qQ$, with $c$ a sufficiently small
absolute constant, the error in replacing $w(n)$ by $e(pn^3/q)$
for $n\le2L$ is at most $\epsilon$. For a given $q$ apply
Lemma~\ref{pw:lem:periodic} \emph{once} to the supremum over
all these bands. Indeed $L\ge q^2\ge K_\epsilon q$ for large
$q$. The integrated positive part after both tolerances is at
most $C_\epsilon q^{-1/48}$. These bounds sum over convergents
because the denominators grow at least geometrically every
two steps.

Suppose $L^3>c\epsilon qQ$ but $L\le\sqrt Q/5$. If $q\nmid6ab$
then $\|6\alpha ab\|\ge 1/(2q)$ since $6|\theta|L^2<1/(2q)$.
This costs $O(q/L)$ in \eqref{pw:eq:cubicband}. Otherwise the
distance is $6|\theta|ab$. The contribution of these pairs is
$O(q^{-1/2})$ by the same divisor count as before, using
$\lfloor L/g\rfloor\le L/g$. It is also bounded by
\[
  \frac1{L^2}\sum_{1\le a,b\le L}
          \left(\frac{qQ}{Lab}\right)^{1/2}
            \ll (qQ/L^3)^{1/2}.
\]
Taking the geometric mean and then the fourth root gives
\[
        \int B_L\,d\nu\ll
               (q/L)^{1/4}+q^{-1/16}(qQ/L^3)^{1/16}.
\]
Summing on these dyadic bands costs
$O_\epsilon(q^{-1/4}+q^{-1/16})$ for each $q$.

Finally suppose $\sqrt Q/5<L<Q^2$. Put $s=6ab\le6L^2$.
Its multiplicity is $O_\delta(L^\delta)$ for every $\delta>0$
by the elementary divisor bound. This bound follows by absorbing
each prime power's divisor count into a fixed small power of
that prime power, with extra constants for finitely many small
primes. In any block of $Q$ successive $s$, the residues
$Ps/Q$ are equally spaced. Up to a common translation the
perturbations to $\alpha s$ have size at most $1/Q$, so each
arc of length $1/Q$ contains $O(1)$ points. Consequently the
right side of \eqref{pw:eq:cubicband} is at most
\[
 \frac{C}{L}
   +C_\delta L^\delta
       \left(\frac1Q+\frac1{L^2}\right)
       \left(1+\frac{Q\log(2Q)}{L}\right).
\]
Here $\sqrt L<Q<25L^2$. Taking $\delta=1/8$ gives a power
saving summable after the fourth root over dyadic $L$.

These estimates cover all sufficiently large bands. Their
summable bounds, grouped by denominator in the first two cases,
are independent of the system and observations. Each fixed
denominator covers only finitely many bands. Thus the integral
of the full tail supremum has uniform upper limit at most
$2\epsilon$. Sending $\epsilon$ to zero proves
Theorem~\ref{pw:thm:cubic}.

\subsubsection{The unweighted criterion on abelian affine bases}

Let $Q,T_1,T_2$ be commuting affine automorphisms of a compact
metrizable abelian group $X$ with Haar probability $\mu$.
Put $V_0=Q$, $V_i=T_iQ^{-1}$ for $i=1,2$, and
$\partial_{i,m}u=(u\circ V_i^m)\bar u$. Use an arbitrary
probability extension $p:Y\to X$ carrying commuting lifts $R_i$
of $T_i$ and arbitrary disk observations $f_i$ on $Y$.

\begin{corollary}\label{pw:cor:cubicaffine}
For bounded $b$ one has
\[
 \lim_{J\to\infty}\sup_{Y,p,R_i,f_i}
 \int\sup_{N\ge J}
 \left|\frac1N\sum_{n=1}^N b(Q^n p(y))\prod_{i=1}^2 f_i(R_i^n y)\right|
       \,d\nu(y)=0
\]
if and only if $\widehat b(\chi)=0$ for every character $\chi$
such that $\partial_{0,m}\partial_{1,m}\partial_{2,m}\chi=1$
for some $m\ge1$.
\end{corollary}
\begin{proof}
If the mixed difference is one, the extension construction of
Subsection~\ref{gr:sec:chargrid} (splitting a mixed difference) detects the coefficient with constant weight one.
For sufficiency, reduce to single characters by Fourier approximation
and the ordinary $Q$ maximal tail bound as in Theorem~\ref{gr:thm:chargrid}.
If the mixed difference is nonconstant for every $m$, its
linear character is always nontrivial. This is the vanishing
case of that theorem, even allowing one deterministic weight.

It remains to treat a character whose mixed difference is
a constant $e(\xi)$ for some $m$, but never one at any power.
Then $\xi$ is irrational. Indeed replacing $m$ by $km$ raises
that constant to the $k^3$ power by factoring each difference.
For each residue $0\le r<m$ the character times a constant
$\chi\circ Q^r$ has the same mixed difference. By the splitting
construction of Subsection~\ref{gr:sec:chargrid} (splitting a mixed difference), on a further extension,
for some unit functions $a_0,a_1,a_2$ and commuting lifts
$\widetilde R_i$ of $R_i$,
\[
 \chi(Q^{mj+r}p(y))=
  e(\xi j^3/6)\,a_0\prod_{i=1}^2 a_i\circ\widetilde R_i^{mj}.
\]
Here the original $y$ denotes the projection, and functions
on $Y$ are pulled back when needed. Indeed one can take the
fiber product with the splitting extension by sampling its
Haar kernel over $p(y)$ independently at each given $y$ in the
sense of disintegration. Equivariance gives the two commuting
lifts. The correcting coefficient in that construction is
$-\xi/(6m^3)$ on the left, giving the displayed sign on the
right. No residue variable is needed here.

Apply Theorem~\ref{pw:thm:cubic} to $\widetilde R_i^m$ and
observations $a_i(f_i\circ R_i^r)$. The finitely many terms at
$j=0$ cost $O(m/J)$ and the shortest remaining prefix tends to
infinity with $J$. Summing the residue bounds proves sufficiency.
\end{proof}

\subsection{Which polynomial weights force cancellation?}
\label{pw:sec:polytail}

\subsubsection{A bound from the last pair of labels}\label{pw:sec:slicecube}

Let $h\in\prod_{i=1}^d H_i$ have independent uniform labels on
nonempty finite sets. Let $v$ range over a finite probability
space. For $0<a\le1$, let $\rho$ be the fraction of rows with
\[
       \left|\mathbb E_v B(h,v)\prod_i F_i(h_{\ne i},v)\right|\ge a ,
\]
where the factors are disk-valued. Take two independent copies
of each label and write $h^\omega_i=h_i^{\omega_i}$,
$\omega\in\{0,1\}^d$. Put $a_0=a$ and $a_{j+1}=a_j^2/2$.

\begin{lemma}\label{pw:lem:slicecube}
Suppose
\[
 \left|\mathbb E_v\prod_\omega\mathcal C^{|\omega|} B(h^\omega,v)\right|
                \ge a_d
 \quad\Longrightarrow\quad
              (h_i^0,h_i^1)_{i=1}^d\in\mathcal R .
\]
Then, writing $H'$ for all pairs except the last and
$\mathcal C$ for conjugation, one has
\[
 \rho^{\,2^{d-1}}\le C_{a,d}\,
   \mathbb E_{H'}\max_{t\in H_d}\Pr_{t'\in H_d}
                             ((H',t,t')\in\mathcal R).
\]
\end{lemma}

\begin{proof}
Fix all labels except the first. On its successful labels choose
phases to align the averages, and take the uniform average over
those labels only. If there are any, Cauchy--Schwarz in $v$
removes $F_1$ and gives
\[
 a^2\le\mathbb E_{t,t'\ {\rm successful}}
     \left|\mathbb E_v B(t,\cdot,v)\overline{B(t',\cdot,v)}
           \prod_{i>1} F_i(t,\cdot,v)\overline{F_i(t',\cdot,v)}
     \right|
\]
where the dots denote the remaining relevant labels, held fixed.
At least a fraction $a_1$ of these ordered pairs have inner
modulus at least $a_1$. When $d=1$ and $\rho>0$, there are
therefore at least $a_1\rho^2 |H_1|^2$ pairs in $\mathcal R$
with both labels successful. Bounding the number of second
labels per successful first label gives the result.

For $d>1$, fix a pair $t,t'$ on the first axis, and let
$\rho_{t,t'}$ be the fraction of remaining rows with the new
modulus at least $a_1$. The ordered pair count and Jensen on the
densities of the original slices give
$\mathbb E_{t,t'}\rho_{t,t'}\ge a_1\rho^2$, now using all pairs.
The new factors still omit their respective labels. The last
alternating product in $d-1$ dimensions is exactly the one
in the hypothesis with this first pair fixed. Apply induction
at threshold $a_1$ and average, using
$(a_1\rho^2)^{2^{d-2}}\le\mathbb E_{t,t'}\rho_{t,t'}^{\,2^{d-2}}$.
\end{proof}

In particular take $H_i=[1,L]$ and let the relation be
\[
                 q'\mid \prod_{i=1}^d(h_i^0-h_i^1),\qquad
                 1\le q'\le L .
\]
Distribute the factors of $q'$ over $d$ positive integers
$g_i$ with $\prod_i g_i=q'$, requiring
$g_i\mid h_i^0-h_i^1$. These relations cover the given one,
including any zero difference. For a fixed distribution the
conditional probability on the last axis is at most $2/g_d$
uniformly in the first label of that axis. The preceding
conditions together have probability at most
$\prod_{i<d} (2/g_i)$. Thus
\begin{equation}\label{pw:eq:slicediv}
 \rho\le C_{a,d}\left(\frac{\tau_d(q')}{q'}\right)^{1/2^{d-1}},
\end{equation}
where $\tau_d$ counts ordered factorizations into $d$ factors.

\subsubsection{Fixed polynomials}

For a real polynomial $P$ and $d\ge1$ put
\[
 \mathcal U_{d,J}(P)=\sup_{Y,R_i,f_i}
    \int\sup_{N\ge J}\left|\frac1N\sum_{n=1}^N
        e(P(n))\prod_{i=1}^d f_i(R_i^n y)\right|\,d\nu(y),
\]
where $R_1,\ldots,R_d$ are commuting probability automorphisms
of $(Y,\nu)$ and $|f_i|\le1$. The polynomial in each integral is
fixed. Its \emph{highest irrational degree} is the largest
positive exponent with irrational coefficient, or zero if
there is none.

\begin{theorem}\label{pw:thm:polytail}
For $d=1,2$, $\mathcal U_{d,J}(P)\to0$ if and only if the
highest irrational degree $k$ is greater than $d$.
For every $d$ the necessity holds. For $d\ge3$ a sufficient
condition when $k>d$ is that the consecutive convergent denominators
$q,Q$ of the coefficient $\alpha$ at degree $k$ satisfy
\begin{equation}\label{pw:eq:polyden}
 \sum_{q,Q} \log(2Q)
       \left(\frac{\tau_d(q)}q\right)^{1/2^{d-1}}<\infty .
\end{equation}
In particular this holds for $\log Q=O(q^\gamma)$ with some
$0<\gamma<2^{1-d}$, by the divisor bound below and geometric
growth every two convergents.
In all positive cases the conclusion is uniform over arbitrary
coefficients of degrees below $k$, keeping the terms of degrees
at least $k$ fixed.
\end{theorem}

\begin{proof}
The rational terms above $k$ give a periodic weight and can be
expanded in a fixed finite Fourier sum. We first treat sufficiency
in their absence. For $d=2$, $k=3$ use Theorem~\ref{pw:thm:cubic}.
We give the other base cases below.

Suppose the assertion for fixed $d$ holds at degree $k-1>d$
for every fixed nonzero integer multiple of $\alpha$ and all
lower coefficients. For disk numbers $z_n$ and $N\ge H$,
\[
 \left|\frac1N\sum_{n=1}^N z_n\right|^2
 \le \frac1H+\frac2H\sum_{h=1}^{H-1}
        \left|\frac1N\sum_{n=1}^N z_{n+h}\bar z_n\right|
                      +O(H/N).
\]
Indeed average the $H$ shifts starting at zero, apply
Cauchy--Schwarz in $n$ and translate each correlation to
start at one, paying the boundary errors. With our summands
the new observations are $(f_i\circ R_i^h)\bar f_i$, and the
leading coefficient of the new polynomial is $kh\alpha$.
Take the supremum over $N\ge J$, integrate and use Jensen.
First send $J$ to infinity with $H$ fixed, and then let $H$
increase. This proves the induction. It remains to handle
degree $d+1$, also with any fixed nonzero integer multiple
$r\alpha$ in place of $\alpha$.

For necessity, suppose $k\le d$. Each monomial $e(\beta n^l)$
of degree $1\le l\le d$ can be canceled by the $d$ observations
up to a factor depending only on the initial point. Indeed on
the Haar $l$-torus take the map
\[
 D(x_1,\ldots,x_l)=(x_1-\beta,x_2+x_1,\ldots,x_l+x_{l-1})
\]
with just the first update when $l=1$. For $i\le l$ use $D^i$
at position $i$, observing the last coordinate via
$e((-1)^{l-i}\binom li x_l)$. For $i>l$ use the identity and
observation one. The last coordinate at time $t$ is the original
last coordinate plus
$\sum_{j=1}^{l-1}\binom tj x_{l-j}-\binom tl\beta$.
Taking the $l$th difference with step $n$ gives $-\beta n^l$,
and omitting the term at zero costs only an initial phase.
Take a product of these systems. To handle the remaining
periodic weight of period $m$ adjoin an independent uniform
residue modulo $m$, advanced by $R_1$ only, and multiply its
observation by the indicator of residue zero. On the set of
initial residue zero the absolute averages tend to $1/m$.
This proves necessity. The same construction with the opposite
sign absorbs any polynomial of degree at most $d$ in an upper
bound, uniformly in its coefficients.

We now check the degree $d+1$ estimates for $d=1$ and $d\ge3$.
We may discard the lower terms by this absorption. Write $B_L$
for the maximum over $L\le N\le2L$ with weight $e(r\alpha n^{d+1})$,
$L$ dyadic. With $c=(d+1)!\,|r|$,
\begin{equation}\label{pw:eq:polyband}
 \left(\int B_L\,d\nu\right)^{2^d}
 \ll_d \frac1L+
 \frac1{L^d}\sum_{1\le a_1,\ldots,a_d\le L}
          \min\left(1,\frac1{L\|c\alpha a_1\cdots a_d\|}\right).
\end{equation}
Here $\|\cdot\|$ is distance to the integers. Use the proof of
\eqref{pw:eq:cubicband} with $d$ shifts and $v=n+\sum_i h_i$.
Each of the $d$ observations omits its own shift. After doubling
all $d$ shifts the alternating product of the weights is a linear
phase in $v$ with frequency, up to sign, $c\alpha$ times the
product of absolute differences. The masks intersect in one
interval. Coincidences cost $O_d(1/L)$ and each list of positive
differences has probability at most $(2/L)^d$.

Take $q^2\le L<Q^2$ as before and put $\theta=\alpha-p/q$.
First suppose $L^d>Q/(2c)$. Use the convergent with denominator
$Q$ on integers $s=c a_1\cdots a_d\le cL^d$.
Their multiplicities are $O_{d,c,\delta}(L^\delta)$ for every
$\delta>0$. Indeed the number of ordered $d$-factorizations
of a prime power $p^a$ is $\binom{a+d-1}{d-1}$, bounded by
$p^{a\delta/d}$ for all sufficiently large primes uniformly in
$a\ge1$, and up to constants for the remaining primes.
The same arc count as in the proof of Theorem~\ref{pw:thm:cubic}
bounds the right side of \eqref{pw:eq:polyband} by
\[
 O_{d,c,\delta}\left(
 L^{-1}+L^\delta(Q^{-1}+L^{-d})(1+Q\log(2Q)/L)\right).
\]
Since $\sqrt L<Q<2cL^d$, this gives a power saving with
$\delta=1/8$.

For $L^d\le Q/(2c)$ the perturbation $|s\theta|$ is at most
$1/(2q)$. Outside $q\mid s$ the cost is $O(q/L)$.
For $d\ge3$ fix a tolerance $0<\epsilon<1$ and test the
rows at the shifted starts in the proof of \eqref{pw:eq:polyband}.
For each starting point let $E$ be the rows with maximum
at least $\epsilon$, choosing a maximizing length per row.
Use Lemma~\ref{pw:lem:slicecube} with $a=\epsilon/(d+2)$,
$v$ uniform on $[1,(d+2)L]$, and $B(h,v)$ the weight at
$n=v-\sum_i h_i$ times the selected interval mask.
The other factors omit their indicated labels. On a cube for
which $q\nmid c\prod_i(h_i^0-h_i^1)$ the normalized alternating
sum in $v$ has modulus $O(q/L)$ by the geometric sum estimate
on the common interval. Since $L\ge q^2$, for all large $q$
this is below the fixed threshold $a_d$ of that lemma.
Thus \eqref{pw:eq:slicediv} applies with $q'=q/\gcd(q,c)$.
By invariance and $\tau_d(q')\le\tau_d(q)$ this gives
\[
 \nu\{B_L\ge\epsilon\}\le
 C_{d,c,\epsilon}\left(\frac{\tau_d(q)}q\right)^{1/2^{d-1}}.
\]
There are at most $O(\log(2Q))$ bands per denominator.
By \eqref{pw:eq:polyden} these probabilities have uniformly
summable tails. This proves the assertion by boundedness,
since $\epsilon$ was arbitrary.

For $d=1$ we avoid any condition on $\log Q$. Fix $\epsilon>0$.
If $L^2>\epsilon qQ$ and $L\le Q/(2c)$, the contribution
from $q\mid ca$ in \eqref{pw:eq:polyband} is $O_c(1/q)$.
It is also $O_c((qQ/L^2)^{1/2})$ by
$\|ca\alpha\|=ca|\theta|\ge ca/(2qQ)$ there and summation of
$a^{-1/2}$. Taking the geometric mean gives
\[
        \int B_L\,d\nu\ll_c
            (q/L)^{1/2}+q^{-1/4}(qQ/L^2)^{1/8},
\]
summable on these bands and over denominators.

It remains to treat all $L^2\le\epsilon qQ$ with the same
$q$ together. Replacing the phase by $e(rpn^2/q)$ costs
$O_r(\epsilon)$ pointwise. For any periodic weight $w$ of
period $q$, average over starts $R_1^{-h}y$, $0\le h<q$.
Writing $v=n-h$, replace $[1-h,N-h]$ by the first
$\lfloor N/q\rfloor$ complete periods in the positive integers,
with normalization by their total length. This costs $O(1/q)$
uniformly for $N\ge q^2$. What remains at each $h$ consists of
ordinary $R_1^q$ averages starting at time zero of
\[
         g_h(y)=q^{-1}\sum_{v=1}^q w(v+h)f_1(R_1^v y).
\]
The $L^2$ maximal ergodic inequality and Cauchy--Schwarz bound
the integrated row mean of their absolute suprema by
$C(\mathbb E_h\|g_h\|_2^2)^{1/2}$. For each $y$, cyclic
Plancherel bounds the mean square by
$\max_j|\widehat w(j)|^2$ with normalized Fourier coefficients.
For $w(n)=e(rpn^2/q)$ this last quantity is at most
$\gcd(2r,q)/q$ by squaring the sum, fixing the difference of
indices and summing the resulting linear phase. Thus after a
single pointwise tolerance $O_r(\epsilon)$ the grouped bounds
are summable over denominators. Each denominator occurs only
finitely often. Send the cutoff to infinity and then $\epsilon$
to zero. This finishes all cases.
\end{proof}

\subsubsection{Coefficients chosen at the starting point}

Uniformity in the coefficients outside an integral is different
from uniformity at individual points. For $l\ge0$ put
\[
 \mathcal U^{(l)}_{d,J}(P)=\sup_{Y,R_i,f_i}
 \int\sup_{\substack{N\ge J\\D\in\mathbb R[t],\ \deg D\le l}}
 \left|\frac1N\sum_{n=1}^N e(P(n)+D(n))
                        \prod_{i=1}^d f_i(R_i^n y)\right|\,d\nu(y).
\]
Rational coefficients of $D$ suffice by continuity at each
length. In particular $l=0$ gives the previous quantity.

\begin{theorem}\label{pw:thm:freephase}
For $d=1,2$ and each $l\ge0$, the limit of
$\mathcal U^{(l)}_{d,J}(P)$ is zero exactly when the highest
irrational degree $k$ of $P$ exceeds $d+l$. For general $d$
the necessity still holds, and $k>d+l$ suffices under
\eqref{pw:eq:polyden}. In the vanishing assertions one may again
take a supremum over all lower coefficients of $P$ outside
the integral.
\end{theorem}

\begin{proof}
For sufficiency remove the higher rational terms as before.
Use the van der Corput inequality in the proof of
Theorem~\ref{pw:thm:polytail} with the chosen polynomial $D$.
Each fixed positive lag replaces $D$ by a polynomial of degree
at most $l-1$. Enlarge the supremum separately at each lag to
all such polynomials before integration. After $l$ steps, keeping
the lags fixed in each limit, the remaining leading coefficient
is a nonzero integer multiple of the original irrational
coefficient and its degree is $k-l>d$. The proof of
Theorem~\ref{pw:thm:polytail} covers these multiples with the
original denominators. Equivalently, induct on $l$ simultaneously
for all nonzero integer multiples, taking the cutoff to infinity
before each shift range.

Suppose $k\le d+l$. We can remove degrees up to $l$ with $D$,
and restrict the higher rational terms to a single residue class
as in the necessity proof above. For each remaining monomial
$\beta n^j$ with $l<j\le k$ we give a separate torus system
whose contribution cancels it up to a polynomial of degree at
most $l$ depending on the starting point. Choose integers
$c_1,\ldots,c_{j-l}$ with
\[
 \sum_{i=1}^{j-l} c_i i^r=0\quad(l<r<j),\qquad
                     B=\sum_{i=1}^{j-l} c_i i^j\ne0.
\]
This follows from the Vandermonde determinant after taking out
$i^{l+1}$ from each column and clearing denominators.
Use on the $j$-torus the same triangular map as before with
first coordinate translated by $-j!\beta/B$. Use its $i$th
power at position $i$ with observation $e(c_i x_j)$,
and identity maps with observations one at unused positions.
The last coordinate at time $t$ is polynomial modulo one with
leading coefficient $-\beta/B$. Evaluating at $t=in$ and summing
with the coefficients $c_i$ gives $-\beta n^j$ plus terms of
degree at most $l$. Take the product over monomials and include
the residue clock. At each starting point choose $D$ canceling
the remaining terms of degree at most $l$. The same choice
works at every length. This gives a positive lower bound on
the limiting integral.
\end{proof}

For instance, a cubic phase of irrational leading coefficient
forces uniform cancellation for a commuting pair, but permitting
even a linear phase chosen at the starting point removes that
conclusion.

\subsubsection{Comparison with interval means}

Frantzikinakis, Lesigne and Wierdl \cite[Proposition~4.2]{FLW}
prove $L^2$ cancellation on long intervals with centered Riemann
integrable functions of a polynomial having irrational leading
coefficient and degree greater than the number of maps. Their
proof uses van der Corput to decrease both the number of maps
and the degree. We keep the maps when reducing degrees because
the maximal length is chosen at the point. Our torus construction
also uses the triangular transformation of
\cite[proof of Proposition~3.2]{FLW}.

In Theorem~\ref{pw:thm:polytail}, in each case of vanishing, one can
replace $e(P(n))$ by $g(P(n))$ with any fixed Riemann integrable
function $g$ on the circle of integral zero. Indeed approximate
$g$ in $L^1$ by a trigonometric polynomial of integral zero.
The approximation error in absolute value is Riemann integrable.
Its ordinary averages along $P(n)$ tend to its integral,
uniformly in the coefficients below degree $k$. To see this,
use continuous upper and lower approximations with arbitrarily
small integral gap and trigonometric approximation for continuous
tests. The required vanishing for each nonconstant character
follows from the theorem, with the observations one and with
the corresponding nonzero integer multiple of the polynomial.
The same result handles the trigonometric polynomial multiplying
the original observations. This proves the assertion, including
uniformity over arbitrary common starting indices of the intervals
outside the integral. Indeed shifting $n$ by an integer changes
the lower coefficients, introduces only finitely many translates
of the higher rational periodic phase in each Fourier term, and
translates each observation by the corresponding power of its map.

\subsection{Counting cubes inside the successful rows}\label{pw:sec:successful}

Let $\mathcal H=\prod_{i=1}^d H_i$ be a product of nonempty finite
sets with uniform probability, $d\ge1$, and let $v$ range over
another finite probability space. Take functions $F_i(h_{\ne i},v)$
and $B(h,v)$ of modulus at most one. Write $m=2^d$,
$s=2^{d-1}$. For two independent copies of each coordinate use
$h^\omega=(h_i^{\omega_i})_{i=1}^d$, $\omega\in\{0,1\}^d$, and
write $\mathbb E_\square$ for expectation in those $2d$ labels.
The box form and its diagonal seminorm are
\[
 [g_\omega]=\mathbb E_\square\prod_\omega
       \mathcal C^{|\omega|}g_\omega(h^\omega),\qquad
 \|g\|_\square^m=[g,\ldots,g],
\]
with $\mathcal C$ complex conjugation. The diagonal is nonnegative
by conditioning on all but one pair of labels. The box
Cauchy--Schwarz inequality $|[g_\omega]|\le\prod_\omega\|g_\omega\|_\square$
follows by the same conditioning. Indeed each application of
Cauchy--Schwarz replaces the two opposite faces by two copies
of one face, taking the geometric mean over the choice of face.
Iterate over the axes.

\begin{lemma}\label{pw:lem:successful}
Suppose $E$ is the indicator of a set of rows of density $\rho$ on
each of which
\[
       \left|\mathbb E_v B(h,v)\prod_i F_i(h_{\ne i},v)\right|
                  \ge a>0 .
\]
Then $C_E=\|E\|_\square^m\ge\rho^m$ and
\begin{equation}\label{pw:eq:successful}
 a^m C_E\le\mathbb E_\square\left(\prod_\omega E(h^\omega)\right)
          \left|\mathbb E_v\prod_\omega
                 \mathcal C^{|\omega|} B(h^\omega,v)\right|.
\end{equation}
If a relation on the cubes permits at most $\delta|H_i|$ choices
of the label $h_i^1$ for every fixed choice of all other labels,
its contribution to the right side is at most
$\delta C_E/\rho^s$ when $\rho>0$.
\end{lemma}

\begin{proof}
The lower bound on $C_E$ follows by the box inequality with $E$
at one vertex and ones elsewhere. Choose a phase $\alpha(h)$
aligning the average on each successful row. Multiply the
resulting row inequality at the zero vertex by $\prod_\omega
E(h^\omega)$ and average over cubes. For each $v$ the integrand
after averaging over cubes is a box form with root $E\alpha B_v$,
where $B_v(h)=B(h,v)$. At the neighbor with only bit $i$ set, use
$E\overline{F_i}$, since that neighbor has the same labels off
axis $i$ as the root. At the remaining vertices use $E$.
All nonroot entries have box seminorm at most $\|E\|_\square$
by pointwise domination. Consequently
\[
 a C_E\le C_E^{(m-1)/m}\mathbb E_v\|E\alpha B_v\|_\square .
\]
Apply Jensen, expand the $m$th power and take the absolute value
after the $v$ average. The phase factors drop out, proving
\eqref{pw:eq:successful}.

Fix the labels off axis $i$. Write $r$ for the fraction of
single labels on axis $i$ that give a full face of successful
rows. Then $C_E=\mathbb E r^2$, and $\mathbb E r\ge\rho^s$ by the
box bound on the other $d-1$ axes and Jensen, with equality for
$d=1$. The contribution in question is at most $\delta\mathbb E r$.
Now use $\mathbb E r^2\ge(\mathbb E r)^2$.
\end{proof}

For instance, if the inner absolute value in
\eqref{pw:eq:successful} is at most $a^m/2$ on every cube with
$h_i^0\ne h_i^1$ for all $i$, then
\[
             \rho\le
         \left(\frac{2}{a^m}\sum_i |H_i|^{-1}\right)^{1/s}.
\]
In the martingale grid argument of Lemma~\ref{gr:lem:gridcube}, let $H$
be the minimum size of a coordinate set. The second term of
the probability bound can therefore be replaced by
$(2d/(a^m H))^{1/s}$, where $a=\epsilon/(d+2)$.
Indeed the union bound on nondegenerate cubes is unchanged,
and integration of the density on the remaining set gives
the stated contribution by invariance.

\subsection{Spectral concentration on a Gaussian system}\label{pw:sec:gausslocal}

Let $Q,T_1,\ldots,T_d$ be commuting probability automorphisms of
$(X,\mu)$. Write $V_0=Q$ and $V_i=T_iQ^{-1}$ for $1\le i\le d$.
Assume that an isonormal Gaussian family $W$ on a separable real
Hilbert space $H$ generates $X$, and that
$W(u)\circ V_i=W(U_i u)$ for commuting orthogonal operators $U_i$.
Thus the $W(u)$ are jointly centered Gaussian with covariances
$\langle u,u'\rangle$.
For bounded $b$ put
\[
 M_J(b)=\sup_{Y,p,R_i,f_i,w}
      \int\sup_{N\ge J}\left|\frac1N\sum_{n=1}^N
      w_n b(Q^np(y))\prod_{i=1}^d f_i(R_i^ny)\right|\,d\nu(y).
\]
Here the $R_i$ are arbitrary commuting probability automorphisms
of $(Y,\nu)$ with $p_*\nu=\mu$, $pR_i=T_i p$, and
$|f_i|,|w_n|\le1$. The word $w$ is deterministic, common to all
points and lengths in the integral.

Let $H_a$ be the closed sum of the individual pure point
subspaces of $U_0,\ldots,U_d$, using complexification and taking
the real form. Write $H_c=H_a^\perp$, and
$\mathcal A=\sigma(W(H_a))$. Both spaces reduce all the operators.
For $u\in H_c$ let $q_{i,u}(L)$ be the supremum of the mass of
an arc of normalized length $1/L$ for the spectral measure of
$u$ under $U_i$, of total mass $\|u\|^2$.

\begin{theorem}\label{pw:thm:gausslocal}
Suppose on a dense subset of $H_c$ we have, with $s=2^{d-1}$,
\begin{equation}\label{pw:eq:qgau}
 q_{0,u}(L)\log\log L\longrightarrow0,\qquad
 \sum_{j=1}^\infty\max_{1\le i\le d}
           q_{i,u}(2^j)^{1/s}<\infty .
\end{equation}
Then $\lim_J M_J(b)=0$ if and only if
$\mathbb E(b\mid\mathcal A)=0$.
\end{theorem}

For comparison, \cite[\S2]{PS} gives pointwise convergence on
the Gaussian action itself without \eqref{pw:eq:qgau}.
Here the other observations may use unrelated extensions.
We prove the upper bound also on an independent product with
an arbitrary commuting system, enlarging $\mathcal A$ by its
whole algebra.

\subsubsection{The spectral bound and a dense family}
For any $i$, any interval $I$ of $L$ integers and $a\in H$,
\begin{equation}\label{pw:eq:gframe}
       \frac1L\sum_{j\in I}|\langle U_i^j u,a\rangle|^2
          \le C q_{i,u}(L)\|a\|^2 .
\end{equation}
By translation take $I=[1,L]$. Project $a$ onto the complex
cyclic subspace of $u$ and represent it in $L^2$ of the spectral
measure. Majorize the sum by twice the sum over $|j|<2L$
with weights $1-|j|/(2L)$. Its kernel before normalization is
the Fej\'er kernel of order $2L$, at most $C L/(1+L^2t^2)$
at circular distance $t$ from zero. Splitting into arcs of
length $1/L$ bounds both row and column integrals by
$C L q_{i,u}(L)$, proving the estimate by Cauchy--Schwarz.

By independence and finite-dimensional Fourier uniqueness the
orthogonal complement of $L^2(\mathcal A)$ is spanned densely
by
\[
   b=\tfrac12\left(e^{\mathrm i W(u)}-e^{-\|u\|^2/2}\right)
                         e^{\mathrm i W(u')},\qquad
          u\in H_c,\quad u'\in H_a,
\]
where $u$ satisfies \eqref{pw:eq:qgau}. Indeed approximate by
finite-coordinate functions and use continuity of the
exponentials in $L^2$ in their vector parameters. On an
independent product include another factor of modulus at most
one from the second system. The limiting cost of any bounded
approximation error is at most its $L^1$ norm, by the ordinary
ergodic theorem for $Q$ applied to its modulus and bounded
convergence. Fix one such $b$, with $u\ne0$.

\subsubsection{A band estimate}
Fix $0<\epsilon<1$ and a dyadic $L$. Call a point successful
if some length $N\in[L,2L]$ gives modulus at least $\epsilon$.
For $h\in[1,L]^d$ test success at $R^hy$, using products of
the commuting powers. Let $E(h)$ be the success indicator
and $\rho=\rho(y)$ its density. Choose a successful length $N_h$
on each such row, arbitrarily in the band elsewhere. Write
$x=p(y)$, $P=(d+2)L$ and $v=n+\sum_i h_i$.
In Lemma~\ref{pw:lem:successful} take $a=\epsilon/(d+2)$,
$v$ uniform in $[1,P]$, and
\[
 B(h,v)=1_{1\le n\le N_h}w_n\, b(Q^v V_1^{h_1}\cdots V_d^{h_d} x),
 \qquad
 F_i=f_i\left(R_i^{v-\sum_{j\ne i}h_j}
                            \prod_{j\ne i}R_j^{h_j} y\right),
\]
extending $w$ by zero for $n\le0$. These satisfy the hypothesis
since $N_h/P\ge1/(d+2)$.

For fixed labels of a cube let
$u_\omega=\prod_i U_i^{h_i^{\omega_i}}u$, with $1\le i\le d$
in the product. Call the cube exceptional in the horizontal
directions if $|\langle u_0,u_\omega\rangle|>\delta$ for
some $\omega\ne0$. Fix such an $\omega$ and an $i$ with
$\omega_i=1$. By \eqref{pw:eq:gframe}, after fixing all other
labels, the proportion of possibilities for $h_i^1$ satisfying
this inequality is at most $C\delta^{-2}\|u\|^2 q_{i,u}(L)$.
Here one moves the other orthogonal factors to the opposite
side of the inner product. Lemma~\ref{pw:lem:successful} thus
bounds the contribution of all such cubes to
\eqref{pw:eq:successful} by
\[
 C_{\delta,d,u}\, C_E\,\rho^{-s}\max_{i\ge1}q_{i,u}(L)
\]
when $\rho>0$.

On every other cube the masks intersect in a single interval
of $v$. Fix first any deterministic such interval, and form
the normalized alternating sum in \eqref{pw:eq:successful} using
that mask. Condition on $W(H_a)$ and the independent system,
if present. Only the centered factors involving $W(U_0^v u_\omega)$
are random. The modulus of the conditional expectation is at
most $C_d\delta$. Indeed for each $v$ replace $W(U_0^v u_0)$
by an independent copy. This gives expectation zero. Expand
the centered exponentials before and after the replacement.
The variance of each linear combination in the expansion changes
by at most $2(m-1)\delta$, where $m=2^d$, so the estimate
follows from the Lipschitz bound for $\exp(-t/2)$ on $t\ge0$.
Choose $\delta$ so this error is at most $a^m/8$.

The real and imaginary parts as functions of finitely many
independent standard normal coordinates of $W(H_c)$ have
Lipschitz constants at most $C_d q_{0,u}(L)^{1/2}$. In fact
a translation by $z\in H_c$ changes the sum by at most
\[
   \sum_\omega \frac1P\sum_{v=1}^P
                         |\langle U_0^v u_\omega,z\rangle|
          \le C_d q_{0,u}(L)^{1/2}\|z\|
\]
by \eqref{pw:eq:gframe} and commutation. For clarity, a smooth real
function $G$ with gradient norm bounded by $D$ on standard
Gaussian space satisfies
$\Pr(|G-\mathbb E G|>t)\le2\exp(-2t^2/(\pi^2 D^2))$.
For independent standard vectors $X_1,X_2$, use Jensen to
compare the centered exponential moment with that of
$G(X_2)-G(X_1)$. Integrate the derivative on
$X_1\cos r+X_2\sin r$, $0\le r\le\pi/2$, and use Jensen again.
The velocity at each $r$ is an independent standard vector
relative to the position, giving moment bound
$\exp(\pi^2 D^2\lambda^2/8)$ at parameter $\lambda$.
Optimize and use both signs.

Rounding the two interval endpoints to a deterministic grid of
$O_{a,d}(1)$ points changes each sum by at most $a^m/8$, since
the summands have modulus at most one. Take all endpoints at
small $P$. A union bound now shows that on each horizontally
nonexceptional cube the chance of exceeding $a^m/2$ in absolute
value for any interval is at most
\[
              C_{a,d}\exp(-c_{a,d}/q_{0,u}(L)).
\]
This event depends only on $x$ because the word is common.
Let $D(x)$ be the fraction among all cubes that are horizontally
nonexceptional and have this event. Its integral is bounded by
the same expression.

Thus either the horizontal contribution is at least
$a^m C_E/4$, or $D(x)\ge a^m C_E/4\ge a^m\rho^m/4$. Bounding
$\rho$ accordingly, integrating by Jensen and using invariance
of the starting law under $R^h$ gives
\[
 \nu(\text{success})=\int\rho\,d\nu
    \le C_{\epsilon,d,u}\left(
          \max_{i\ge1} q_{i,u}(L)^{1/s}
            +\exp(-c_{\epsilon,d}/q_{0,u}(L))\right).
\]
The first term is summable over dyadic bands by hypothesis.
The second is eventually at most $(\log L)^{-2}$ times a constant
by \eqref{pw:eq:qgau}. This proves uniform vanishing of the maximal
tails by boundedness and then approximation.

\subsubsection{Necessity on the Gaussian base}
Bounded eigenfunctions of $V_i$ from its pure point Gaussian
subspace generate the algebra of that subspace. Indeed complex
eigenvectors give complex Gaussian eigenfunctions whose modulus
can be truncated invariantly. The real and imaginary parts
generate the required Gaussian variables by $L^2$ approximation.
Hence products $\prod_{i=0}^d g_i$ with $g_i\circ V_i=\lambda_i g_i$,
$|g_i|\le1$, $|\lambda_i|=1$, span densely in $L^2(\mathcal A)$
by the bounded algebra approximation theorem. If the projection
of $b$ is nonzero, choose such a product with nonzero correlation.
Take the original system with $f_i=\bar g_i$, $1\le i\le d$,
and $w_n=(\lambda_0^{-1}\prod_{i=1}^d\lambda_i)^n$.
Multiply by $\bar g_0(x)$ outside the average and integrate.
Changing variables to $Q^nx$ gives exactly that correlation
at every time, proving necessity.

\subsubsection{Sharpness in the time direction}\label{pw:sec:gaugbound}

The condition $q_{0,u}(L)=o(1/\log\log L)$ cannot in general be
relaxed to $O(1/\log\log L)$, even with a constant exterior
product and one fixed real disk-valued word. We give an example
with $H_a=0$, and $q_{i,u}(L)=O_u(1/L)$ for all $i\ge1$ on a
dense set. Only the weighted assertion is at issue here.

Fix a small $\eta>0$, an
integer $R>1$ and a large $A>0$, chosen in this order below.
Put
\[
       r_j=2^j,\qquad L_j=\lceil\exp(\exp(A r_j))\rceil ,
                     \qquad j\ge0 .
\]
Inside $(0,1/4)$ start with one interval of length $L_0^{-3}$.
At each stage $j\ge1$ retain in each preceding interval its two
closed end intervals of length $L_j^{-3}$, each with half the
parent's mass. Let $\lambda$ be the resulting continuous
probability measure and write $\theta_{j,l}$ for the midpoints
of the $r_j$ level-$j$ cells. These midpoints have separation
at least $L_{j-1}^{-3}/2$. If $L_{j-1}<L\le L_j$, an arc of
length $1/L$ meets at most one level-$(j-1)$ cell, so its mass
is at most $2/r_j=O_A(1/\log\log L)$.

Take the realification of
$H=L^2(\lambda\otimes m_{\mathbb T}^{\otimes d};\mathbb C)$
where $m_{\mathbb T}$ denotes Haar probability.
Let $U_i$ be multiplication by $e(t_i)$ with $t_0$ the first
coordinate and $t_1,\ldots,t_d$ the remaining coordinates.
These commute and act orthogonally. Use their Gaussian action,
setting $Q=V_0$, $T_i=V_0 V_i$. Equivalently take the Gaussian
law of all translates of a countable generating set of vectors,
with the coordinate shifts. The spectral measures are the
symmetrizations of the corresponding projections of
$|u|^2\,d(\lambda\otimes m_{\mathbb T}^{\otimes d})$.
Thus there are no eigenvectors, and the claimed spectral bounds
hold for all bounded $u$. For $u=1$ each arc of length $1/L_j$
covering a full cell has mass at least $1/(2r_j)$ after
symmetrization. More generally the support is covered by
$2r_j$ such arcs including the reflected cells, so for any
nonzero $u$ at least one arc has mass $\|u\|^2/(2r_j)$ or more.
Thus the little-oh condition fails on every nonzero vector.

Put $G_n=W(U_0^n1)$ and $b=\sin W(1)$. Then $b$ is centered and
\[
       \frac1N\sum_{n=1}^N\sin^2 G_n \longrightarrow
                     \kappa=(1-e^{-2})/2>0
                \quad\text{almost surely}.
\]
Indeed the covariance of $\sin^2 G_0,\sin^2 G_n$ is bounded in
modulus by $C|\langle 1,U_0^n1\rangle|$, by expansion into
exponentials. Its Ces\`aro mean in absolute value tends to zero
by \eqref{pw:eq:gframe}. This gives convergence in $L^2$ to the
constant, and Birkhoff gives the assertion.

Approximate $G_n$ by replacing $t_0$ on each cell by its midpoint.
Writing $r=r_j$, the approximation has the form
\[
 P_{j,z}(n)=r^{-1/2}\sum_{l=1}^r
    \left(z_{l,1}\cos(2\pi n\theta_{j,l})
                    +z_{l,2}\sin(2\pi n\theta_{j,l})\right)
\]
with $z=Z_j$ a standard real Gaussian vector of dimension $2r$.
Its coordinates are $W$ applied to $\sqrt r$ times each cell
indicator and $\mathrm i$ times that vector, orthonormal in
the real Hilbert space. For $1\le n\le L_j$ the difference
has variance at most $4\pi^2 L_j^{-4}$. Summing this estimate
over times and levels, and using Chebyshev for $\|Z_j\|^2$
of mean $2r$ and variance $4r$, gives almost surely eventually
\[
  \max_{1\le n\le L_j}|G_n-P_{j,Z_j}(n)|\le\eta,\qquad
                       \|Z_j\|\le2\sqrt r.
\]

A deterministic $\eta\sqrt r$-net of the ball of radius $2\sqrt r$
has at most $(1+4/\eta)^{2r}$ points by packing disjoint balls.
For all $N\ge L_{j-1}^5$ and every $z,z'$ one has
\[
  \frac1N\sum_{n\le N}|P_{j,z}(n)-P_{j,z'}(n)|^2
                    \le 2\|z-z'\|^2/r .
\]
In fact take the real part of the exponential sum with complex
coefficients $z_{l,1}-\mathrm i z_{l,2}$, and likewise for $z'$.
The normalized Gram matrix for the exponentials has unit diagonal
and off-diagonal entries of modulus at most $C L_{j-1}^3/N$
by separation and the geometric sum. The off-diagonal row sums
are at most one.

For each $j\ge1$, beginning at $N_0=L_{j-1}^5$, assign successive
blocks $(N/R,N]$, $N=N_0 R^k$ with $k=1,2,\ldots$, to the net
points, twice each, once for each sign $\sigma=\pm1$. On the
block for $(z',\sigma)$ put $w_n=\sigma\sin P_{j,z'}(n)$, setting
unused entries to zero. Take $A>2\log(1+4/\eta)$ sufficiently
large that
\[
    5\log L_{j-1}+2(1+4/\eta)^{2r_j}\log R\le\log L_j
\]
at every stage. Then the blocks fit and never overlap.

Almost surely, at each sufficiently late stage there is a net
point within $\eta\sqrt r$ of $Z_j$. At both of its endpoints $N$
we have
\[
 \frac{\sigma}{N}\sum_{n=1}^N w_n\sin G_n
 \ge \frac1N\sum_{n=1}^N\sin^2 G_n
          -2/R-(1+\sqrt2)\eta .
\]
Indeed the earlier times cost at most $2/R$, and the mean absolute
error on the remaining block with denominator $N$ is bounded by
the two approximation estimates and the Lipschitz property of
sine. Choose $\eta$ small and then $R$ large so the combined
loss is less than $\kappa/2$. Thus the weighted averages almost
surely have positive limsup and negative liminf. In particular
their integrated maximal tails do not vanish.

\section{Moving polynomial phases for a single transformation}\label{app:onepoly}

For completeness, we include the self-contained quantitative jump bound and almost sure convergence proof for moving polynomial phases along a single probability-preserving transformation, which together with Theorem~\ref{pg:thm:allupgrade} supplies the single-position simultaneous nilsequence convergence used in Appendices~\ref{app:weighted}--\ref{app:class}.

Write $e(t)=\exp(2\pi\mathrm i t)$. A circle polynomial of degree
at most $d$ is a real polynomial of degree at most $d$ reduced modulo
one on the integers. The coefficients may equivalently be given on
the circle. We allow the constant term.

\begin{theorem}\label{mp:thm:movingpoly}
Let $R$ preserve a probability measure $\nu$ on $Z$. For each fixed
measurable family of circle polynomials $P_y$ of degree at most $d$
and each fixed bounded measurable $a$, the averages
\[
 A_N(z)=\frac1N\sum_{n=1}^N a(R^nz)e(P_{R^nz}(n))
\]
converge almost surely. In fact if $|a|\le1$ and $0<\lambda<1$, then
\[
 \nu\{J_\lambda(A)\ge m\}\le C_d\lambda^{-C_d}m^{-c_d},
 \qquad m\ge1 ,
\]
for constants $C_d<\infty$ and $c_d>0$ depending only on $d$, where $J_\lambda$ is the supremum of the number of
ordered disjoint increments of magnitude greater than $\lambda$.
An increment uses two integer lengths $N<N'$ and the next may start
at $N'$.
\end{theorem}

On an orbit, each endpoint $v$ supplies a phase function of the
origin $u$, namely $e(P_{R^v z}(v-u))$. We group nearby phases
starting with the longest interval. A group chosen there serves
on every descendant interval. Two estimates control this procedure.
A quantitative Weyl argument gives small mean square for the terms
still ungrouped, and an entropy bound controls changes in the
densities of the groups already chosen.

\subsubsection{Covering the correlated phases}

We give details of the elementary Weyl bound we use. Here and below
a polynomial bound in $1/\rho$ means $C_d\rho^{-C_d}$ with constants
allowed to increase at each occurrence. If
\[
 \left|L^{-1}\sum_{n=1}^L e\left(\sum_{j=0}^d \alpha_j n^j\right)\right|
 \ge\rho,\qquad 0<\rho<1,
\]
then for a positive integer $q$ of polynomial size in $1/\rho$,
\[
 \|q\alpha_j\|_{\mathbb R/\mathbb Z}
 \le C_d\rho^{-C_d}L^{-j},\qquad 1\le j\le d.                 \tag{W}
\]
For $L$ of polynomial size the claim follows by increasing the
constants and taking $q=1$. We may thus take $L$ larger than any
fixed polynomial needed in the argument.

Induct on the degree, using the geometric sum for degree one.
For $d\ge2$ expand the square of the sum by differences. For at
least $c\rho^2 L$ positive shifts $h<L$, the sum on $1\le n\le L-h$
of the exponential of the difference polynomial has magnitude at
least $c\rho^2 L$, for an absolute $c>0$. Indeed the diagonal costs
$L$, and each shift costs at most $L$. Apply induction to these
prefixes, whose lengths are at least $c\rho^2 L$. By pigeonholing
the denominator, for a single positive $q_0$ of polynomial size
there are at least $\sigma L$ shifts with
\[
 \|h q_0d\alpha_d\|_{\mathbb R/\mathbb Z}\le
 \xi=C_d\rho^{-C_d}L^{1-d},
 \qquad \sigma^{-1}\le C_d\rho^{-C_d}.
\]
Take $\xi<\sigma/20$. A gap $l\le 2/\sigma$ between two such
shifts gives $\beta=\|l q_0d\alpha_d\|\le2\xi$.
On a residue modulo $l$ of length $M\ge\lfloor L/l\rfloor$ with
density at least $\sigma$ of good positions (using $[1,L]$),
the rotation has signed step of absolute value $\beta$. If
$\beta>0$, lifting to the real line bounds the number of hits by
$(M\beta+2)(2\xi/\beta+1)$. Hence $\beta\le C\xi/(\sigma M)$,
also true for $\beta=0$. This proves the desired approximation
for the top coefficient.

Write $\alpha_d$ as a rational of polynomial denominator plus an
error of size at most $C_d\rho^{-C_d}L^{-d}$. The rational monomial
gives a periodic phase whose finite Fourier expansion has polynomially
bounded absolute coefficient sum. The error monomial gives a phase
of polynomially bounded total variation on $[1,L]$. Thus Fourier
expansion and summation by parts yield a prefix on which a sum
for the lower polynomial, modified by a rational linear phase of
polynomial denominator, has magnitude at least $c_d\rho^{C_d}L$.
Apply induction again and clear denominators. This proves (W).

It follows that on any interval $I$ of $L$ integers, for any one
polynomial phase $\phi$ of degree at most $d$, those polynomial
phases $\psi$ satisfying
\[
 \left|L^{-1}\sum_{u\in I}\phi(u)\overline{\psi(u)}\right|\ge\rho
\]
can be covered by at most $C_d(\rho t)^{-C_d}$ balls of radius
$t$, $0<t<1$, in the supremum norm on $I$. In coordinates translated
to $[1,L]$, use (W) on the difference. For each allowed $q$ and
rational center, cover the coefficient intervals by grids of
spacing $c_d t L^{-j}$, including the constant with spacing $c_dt$.
The number of centers and grid points is polynomial in
$1/(\rho t)$, and the phase error is at most $t$ for small enough
$c_d$. This also covers degree zero.

\subsubsection{Grouping and entropy}

Take a finite interval $I_0$ of power-of-two length and its dyadic
tree down to singletons. At each site $v$ let $0\le b_v\le1$ and
let $\phi_v$ be an arbitrary polynomial phase in $u$ of degree at
most $d$. All lengths and counts in this proof are discrete.
Fix $0<\delta\le 1/2$ and a radius $t_\delta=\delta^a$, with
$a>0$ sufficiently small depending only on $d$.

Proceed from the root down. At $I$, while some ball of radius
$t_\delta$ in supremum norm on $I$, centered at a polynomial phase,
contains still unassigned sites of total weight at least
$\delta|I|$ in $I$, assign all such sites to a new label $p$.
Keep the center $\psi_p$ and birth interval $I_p=I$ permanently.
Sites assigned earlier keep their labels. The procedure is finite.
Use any fixed choices, made before selecting the evaluation point
$u$. Let $E_I^\delta$ be the sites of $I$ assigned by the end
of the step at $I$. The residual satisfies for every $B\subset I$
\[
 \frac1{|I|}\sum_{u\in I}
 \left|\frac1{|I|}\sum_{v\in B\setminus E_I^\delta}
                    b_v\phi_v(u)\right|^2
 \le C_d\delta^a .                                                \tag{R}
\]
Indeed expand the square. For each fixed $v$ the partners of
correlation at least $\rho=\delta^a$ in modulus have unassigned
weight at most $C_d(\rho t_\delta)^{-C_d}\delta|I|$ by the covering.
All other pairings cost at most $\rho$. Choose $a$ so that
$1-2a C_d\ge a$ for the covering exponent.

For each $I$ let $p_I^\delta$ be the vector of assigned weights in
$I$ divided by $|I|$, one coordinate per label born on the branch
through $I$ up to and including $I$, zero in all other coordinates.
Its $\ell^1$ norm is at most one. The following estimate holds for
any selection of nodes, including the root and the leaves.
Use an edge $I\to J$ when $I$ is the nearest selected strict ancestor
of a selected $J$. Then
\[
 \sum_{I\to J}|J|\,\|p_J^\delta-p_I^\delta\|_1^2
 \le C |I_0|(1+\log(1/\delta)).                                  \tag{E}
\]
For the old coordinates at $I$, the vectors on the next selected
descendants average to the vector at $I$ with weights $|J|/|I|$.
For each positive old density $x$ and its new value $y$ charge
\[
 y\log(y/x)-y+x\ \ge\ (y-x)^2/(2(x+y)),
\]
using continuity at zero and the second derivative of $s\log s$.
A zero old density stays zero. By Cauchy--Schwarz the squared
$\ell^1$ change on old coordinates is at most four times the sum
of these charges. For each label separately insert its birth
node into the selected tree if absent and sum below it. The extra
edges from birth have nonnegative charge. The weighted sum telescopes
for $s\log s$ since linear terms cancel, and is at most
$|I_p|x_p\log(1/x_p)$ with $x_p\ge\delta$ its birth density, since
all terminal densities are at most one. The birth masses sum to
at most $|I_0|$. For newly appearing coordinates the squared
$\ell^1$ change is at most their mass fraction. Its weighted sum
is at most $|I_0|$, since each site enters at most once along
its branch. This proves (E) by the squared triangle inequality.

\subsubsection{From a single node to all intervals}

Call $B$ admissible at $I$ if it is an integer subinterval of $I$
of length at least $|I|/16$. Write
\[
 S_{I,B}^\delta(u)=|B|^{-1}\sum_{v\in B\cap E_I^\delta} b_v\phi_v(u),
 \qquad H_I^\delta(u)=\sum_p p_I^\delta(p)\psi_p(u).
\]
We only evaluate at $u\in I$. In particular
$|S_{I,I}^\delta-H_I^\delta|\le t_\delta$ there.

Fix $0<\eta<1/2$ and set $h=\lceil\log_2(1/\eta)\rceil$.
Mark $I$ exceptional if
\[
 \sum_{J}\frac{|J|}{|I|}\|p_J^\delta-p_I^\delta\|_1>\eta
\]
where $J$ ranges over the descendants $h$ levels below, using
singletons if reached earlier. The sum of the lengths of exceptional
nodes is at most
\[
 C h\eta^{-2}(1+\log(1/\delta))|I_0|.                            \tag{F}
\]
Indeed apply (E) on each of the $h$ residue classes of depths,
adding the root and leaves, and use Jensen on the children at
distance $h$ or less at the end. At every other node,
\[
 \sup_{u\in I,\ B\ {\rm admissible}}
    |S_{I,B}^\delta(u)-H_I^\delta(u)|\le t_\delta+C\eta.            \tag{G}
\]
For this assertion replace the phases of sites already assigned at
$I$ by their representatives. On each $J$ the densities of these
sites are exactly the old coordinates of $p_J^\delta$. The total
error from the density change on full cells in $B$ is at most
$\eta |I|$ before normalization. At most two partial cells cost
at most $4\eta |I|$ in total, and for singleton cells there is no
boundary error. Divide by $|B|$.

We claim that for some $b>0$ depending only on $d$, with $u$
uniform in $I_0$,
\[
 \Pr\left\{
 \sup_{I\ni u,\ B\ {\rm admissible}}
 |S_{I,B}^\delta(u)-S_{I,B}^{\delta/2}(u)|>C_d\delta^b
 \right\}\le C_d\delta^b .                                       \tag{H}
\]
No nesting of the two assignments is needed. Use $\eta=\delta^b$
for small $\delta$, with $b=a/12$. Starting at the root, select
a new node at the first change of more than $\eta$ in $\ell^1$
from the last selected ancestor in either of the two vectors,
and iterate down the tree. By (E) for each vector with these
same stops, the sum of selected lengths is at most
$C\eta^{-2}(1+\log(1/\delta))|I_0|$. On the path of any $u$,
between stops both $H$ functions differ by at most $\eta$ from
their values at the last stop, evaluated at this same $u$.

For every selected node test the difference in (H) with $B=I$.
For every node exceptional for either vector, also test a mesh
of $O(\eta^{-2})$ intervals $B$ of length at least $|I|/32$.
One can round both ends to a grid of spacing
$\max(1,\lfloor\eta|I|/64\rfloor)$, including the outer boundaries.
Every admissible average is within $C\eta$ of a tested one on
those nodes, by boundedness. For each fixed test the mean square
over $I$ is at most $C_d\delta^a$ by subtracting both assigned
sums from the same full sum and using (R). Thus the probability
of any tested difference exceeding $\eta$ on a node containing $u$
is at most
\[
 C_d h(1+\log(1/\delta))\eta^{-6}\delta^a,
\]
by (F), Chebyshev and the sum of the selected lengths.
Outside this event we have the estimate on exceptional nodes.
Elsewhere use (G), the last stop comparison for $H$, and
$|S_{I,I}^\delta-H_I^\delta|\le t_\delta$ at the stop, also
at threshold $\delta/2$. This proves (H), increasing the
constant for larger $\delta$.

Let $S_B(u)=|B|^{-1}\sum_{v\in B}b_v\phi_v(u)$. For dyadic
$\delta$ sum (H) over $\delta,\delta/2,\ldots$. On this finite
tree each positive-weight site is assigned already at the root
for all sufficiently small cutoffs, by considering a ball around
its own phase. Hence
\[
 \Pr\left\{\sup_{I\ni u,\ B\ {\rm admissible}}
 |S_B(u)-S_{I,B}^\delta(u)|>C_d\delta^b\right\}\le C_d\delta^b .
                                                                    \tag{J}
\]

\subsubsection{Forward averages}

Fix $m\ge1$ and $0<\lambda<1$. Choose dyadic $\delta$ comparable
to $c_d(\lambda/m)^{1/b}$ with $c_d$ small enough that the error
in (J) is at most $\lambda/16$ and its probability at most $1/m$.
Use (F) and (G) at this cutoff with $\eta=c\lambda$ for sufficiently
small $c$, and select stops again for this single vector at change
greater than $\eta$. Outside the event in (J), on every
nonexceptional node through $u$ the full averages over all
admissible intervals are within $\lambda/4$ of $H^\delta$ at the
last stop, evaluated at $u$. The expected number of stops and
exceptional nodes through $u$ is bounded by
\[
 C_d\lambda^{-2}(1+\log(1/\lambda))(1+\log(m/\lambda)).
\]

For integer $N\ge1$ take $L(N)$ to be the least power of two
at least $8N$. Call $N$ covered at $u$ if $L(N)\le |I_0|$
and $[u+1,u+N]$ is contained in the dyadic cell through $u$
of length $L(N)$. That interval is admissible. In an ordered
list of at most $m$ disjoint increments of the forward averages
$S_{[u+1,u+N]}(u)$ of magnitude greater than $\lambda$, count
only increments with both endpoints covered.
Outside the event in (J) those with nonexceptional endpoints
must cross a stop, and each transition of stops serves at most
one such increment by monotonicity of $L(N)$.
Each exceptional level accounts for $O(1/\lambda)$ increments.
Indeed at most two intervals can straddle the boundaries
of its length range, and within the range $L/16<N\le L/8$
the estimate
\[
 |S_{[u+1,u+N']}(u)-S_{[u+1,u+N]}(u)|\le 2(N'-N)/N'
 \quad(N<N')
\]
bounds the number of disjoint increments. On the exceptional event
in (J) use $m$. The expected count of covered increments is thus at
most $C_d\lambda^{-C_d}(1+\log m)$, even for lists chosen pointwise.

To transfer, fix a horizon $N\le K$ and take $|I_0|=L(K)$
with $I_0=[0,L(K)-1]$. At $z$ assign $b_v=|a(R^v z)|$
and let $\phi_v(u)$ be $e(P_{R^vz}(v-u))$ times the unit phase
of $a(R^vz)$, using one at zero. These finite-tree bounds
hold pointwise in $z$. No measurable choice of the phase groups
is needed. At each $R^u z$ use a fixed measurable rule to choose
the first $m$ increments from a longest list up to the horizon,
or all of that list if shorter. The count and selected lengths
depend only on $R^u z$. Integrate in $z$ and average over uniform
$u\in I_0$. By preservation of measure the law of the chosen
list does not depend on $u$. Each fixed length fails coverage
on at most $1/8$ of the origins by the dyadic partition.
Each chosen increment is therefore counted with probability at
least $3/4$. At covered endpoints the finite sums are exactly
the required averages. Thus the integral of the jump count capped
at $m$ through this horizon is at most
$C_d\lambda^{-C_d}(1+\log m)$. Let $K$ increase to infinity
and divide by $m$ to obtain the theorem with $c_d=1/2$.
Finiteness of the jump counts at all positive rational thresholds
below one gives almost sure convergence.

\begin{lemma}\label{mp:lem:grouping}
In the finite tree argument, replace the phases by complex
functions $\phi_v(u,x)$ bounded by one, allowing an auxiliary
probability variable $x$. Suppose that for each dyadic cutoff
$\delta$ sites can be assigned once and for all down each branch,
in groups born with weight at least $\delta$ times the node length.
Each group must have a representative function bounded by one,
approximating its members within $\delta^a$ throughout the birth
interval for every $x$. Assume that (R) holds on every node for
each fixed subset, with integration also in $x$, with right hand
side $C\delta^a$ for fixed $a>0,C<\infty$. The assignments must
be independent of $u,x$ and all positive sites must be assigned
at the root for sufficiently small cutoffs.
Then for any list of at most $m$ disjoint jumps of size greater
than $\lambda$, chosen measurably at each $(u,x)$, the expected
number with both endpoints covered is at most
$C'\lambda^{-C'}(1+\log m)$ with $C'$ depending only on $C,a$.
\end{lemma}
\begin{proof}
The proof from (E) through the count of covered jumps applies
verbatim with integration in $x$. Indeed only the fixed tests
at the selected and exceptional nodes use (R). Both the nodes
and their meshes are independent of $x$, and comparisons of
representatives between stops hold at every $(u,x)$. This gives
(J) in the product probability and then the asserted count.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}